\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,fancyhdr}
\usepackage[unicode,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\definecolor{links}{RGB}{28,60,97}
\hypersetup{colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,
 pdftitle={Fixed-time quantum diffusion for the weakly disordered Anderson model},
 pdfsubject={Random Schrodinger operators and the weak-disorder limit},
 pdfkeywords={Anderson model, quantum diffusion, random operators, resolvent, mean-square displacement}}
\bookmarksetup{depth=2}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}
\newcommand{\rmd}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Th}{T_{\mathrm{Th}}}
\newcommand{\logscale}{{\ell_\lambda}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\bd}{\operatorname{drift}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Diag}{\operatorname{Diag}}
\newcommand{\dist}{\operatorname{dist}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\absq}[1]{|#1|^{\circ 2}}

\newcommand{\cK}{\mathcal K}
\newcommand{\cD}{\mathcal D}
\newcommand{\cX}{\mathcal X}
\newcommand{\cH}{\mathcal H}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}

\title{\bfseries\large FIXED-TIME QUANTUM DIFFUSION FOR THE WEAKLY DISORDERED ANDERSON MODEL}
\author{\small
    HAOXUAN FU\thanks{\,Department of Statistics and Data Science, Cornell University,
        \href{mailto:hf357@cornell.edu}{hf357@cornell.edu}.}%
    \hspace{0.9em}AND\enspace
    SHUYI WANG\thanks{\,Department of Statistics and Data Science, Yale University,
        \href{mailto:shuyi.wang@yale.edu}{shuyi.wang@yale.edu}.}%
}
\date{}

\begin{document}
\makeatletter
\begingroup
    \renewcommand{\@fnsymbol}[1]{\ifcase#1\or\ensuremath{\dagger}\or\ensuremath{\star}\fi}
    \maketitle
\endgroup
\makeatother
\thispagestyle{plain}
\vspace{-1em}

\begin{abstract}
We study the evolution of a point source under the Gaussian Anderson Hamiltonian on the discrete torus $\Z_L^d$ in the weak-disorder limit. For $d\ge 3$ and $\lambda^{-2}\ll T\ll\lambda^2 L^2$, we prove that the mean-square displacement at time $T$ is asymptotic to $c_d T/\lambda^2$, where $c_d$ is given by an integral over the level sets of the free dispersion relation. The side length $L$ may grow as any fixed power of $\lambda^{-1}$. In dimensions $d\ge 4$ the asymptotic holds with overwhelming probability simultaneously for all initial sites. In dimension three it holds in $L^1$ at any prescribed site, with failure probability at most $\lambda^{8-\xi}$ for every fixed relative error and every $0<\xi<1$. The estimates are uniform on compact intervals of rescaled time and extend to $\Z^d$ at polynomial times beyond the kinetic scale. This settles the quantum diffusion conjecture for weakly disordered Anderson model for $d \geq 3$. The main steps are a relative comparison of the quadratic forms associated with the resolvent, a passage to fixed times, and a bound on the contribution of the spectral edges to the second moment.
\end{abstract}

\section{Introduction}\label{intro}

Since the seminal work of Anderson~\cite{Anderson}, one of the central problems in the study of random Schr\"odinger operators has been to understand how impurities affect the motion of an electron in a crystal. Suppose that the electron is initially localized at a single site. In the absence of impurities, it can be shown that mean-square displacement grows quadratically in time, while at sufficiently large disorder, dynamical localization keeps this quantity bounded uniformly in time~\cite{AW}. In dimensions $d\ge3$ and at weak disorder, the electron is expected to move ballistically up to its first few collisions with the impurities. On longer time scales its mean-square displacement should grow linearly in time. This is one formulation of the \emph{quantum diffusion conjecture}.

More precisely, consider the Anderson Hamiltonian on $\ell^2(\Z^d)$,
\[
    H_\lambda=\Delta_{\Z^d}+\lambda V,\qquad
    (\Delta_{\Z^d}f)(x)=\sum_{|e|=1}f(x+e),
\]
where $V$ is a diagonal random potential with i.i.d.\ entries and $\lambda>0$ denotes the disorder strength. For an electron initially at the origin, the probability of finding it at $x$ at time $t$ is $|(e^{-itH_\lambda})_{x0}|^2$. For the free evolution, Parseval's identity gives
\[
    \sum_{x\in\Z^d}|x|^2\,\big|(e^{-it\Delta_{\Z^d}})_{x0}\big|^2=2d\,t^2.
\]
For $d\ge3$ and site potentials uniformly distributed on $[-1,1]$, Simon~\cite[Conjecture~3]{Simon} asked whether the limit
\[
    \lim_{t\to\infty}\frac1t\,\E\sum_{x\in\Z^d}|x|^2\,
    \big|(e^{-itH_\lambda})_{x0}\big|^2
\]
exists and is strictly positive and finite for each sufficiently small $\lambda>0$. Here the expectation is taken over the disorder.

In this paper, we study the weak-disorder limit of this problem for the Anderson model with i.i.d.\ standard real Gaussian site potentials. For $d\ge3$ and any fixed $A>2$, we prove
\begin{equation}\label{intro:question}
    \frac{\lambda^2}{T}\sum_{x\in\Z^d}|x|^2\,\big|(e^{-iTH_\lambda})_{x0}\big|^2
    \longrightarrow c_d \quad\text{in }L^1,\qquad
    \lambda^{-2}\ll T\le\lambda^{-A},
\end{equation}
where $c_d>0$ is given explicitly in \eqref{eq:diffdata}. In particular, we obtain the leading coefficient of the mean-square displacement at the prescribed time $T$, with the initial condition $\delta_0$ and without any averaging in time or restriction on the energy.

To understand the scale in \eqref{intro:question}, consider a particle with a typical bulk energy. Its speed is of order one and its collision rate is of order $\lambda^2$. Thus both the mean free time and the mean free path are of order $\lambda^{-2}$. By time $T$ we expect the particle to have made about $\lambda^2T$ flights. If their displacements were independent and centered, the mean-square displacement would be of order
\[
    (\lambda^2T)(\lambda^{-2})^2=\frac{T}{\lambda^2}.
\]
One difficulty in justifying this picture is that the impurities are fixed throughout the evolution. A particle returning to a previously visited site encounters the same potential, which induces correlations between successive flights.

On the kinetic time scale $T\asymp\lambda^{-2}$ one expects the motion of the particle to be described by a linear Boltzmann equation. Spohn~\cite{Spohn} derived a transport equation for the averaged velocity distribution at short kinetic times. Erd\H{o}s and Yau~\cite{EY} established the kinetic limit of the expected Wigner distribution for a continuum random Schr\"odinger equation. Chen~\cite{Chen} obtained the corresponding limit for the Anderson model in dimension three. On longer time scales, Erd\H{o}s, Salmhofer and Yau~\cite{ESY} established quantum diffusion for the lattice Anderson model in $d\ge3$. For $T\asymp\lambda^{-2-\kappa}$ with $\kappa>0$ sufficiently small, they proved that the expected Wigner distribution converges weakly to a solution of the heat equation in the spatial variable. Their result allows general $\ell^2$ initial data and identifies the dependence of the diffusion coefficient on the energy. For the continuum model, Hern\'andez~\cite{Hernandez} developed a wave packet approach to quantum diffusion based on an approximate semigroup property.

A closely related result for the Gaussian Anderson model was obtained by Black, Drogin and Hern\'andez~\cite[Theorem~1.1]{BDH}. By studying self-consistent equations for the resolvent, they proved a lower bound of order $T/\lambda^2$ on the time-averaged mean-square displacement and showed that most of the time-averaged mass lies within distance $C\sqrt T/\lambda$ of the origin. Their estimates hold with high probability in dimensions $d\ge2$, up to a dimension-dependent power of $\lambda^{-1}$ beyond the kinetic time. The first author~\cite{Fu} obtained analogous estimates for the block Anderson model and identified the change in the spreading scale as the block size increases. For block Anderson model with block size $W \geq L^{\varepsilon}$, \cite{yang2025delocalizationgeneralclassrandom} establish the quantum diffusion and quantum unique ergodicity (QUE) for $d\geq 7$, and in their continued work \cite{truong2025localizationlengthfinitevolumerandom} they proved the QUE and the delocalization in $d = 2$, and localization length in $d=1$.

In this paper, we settle the quantum diffusion conjecture for the weakly disordered Gaussian Anderson model in dimensions $d\geq 3$ on arbitrary polynomial time scales beyond the kinetic time. In particular, we establish an entrywise local law using a stochastic resolvent flow with a site-dependent characteristic and derive a relative comparison of the associated Dirichlet forms. By coupling the resolvent flows at two distinct energies, we identify the diffusive profile of the quantum evolution at fixed times. Together with a refined analysis near the spectral edges, this yields the precise asymptotic behavior of the mean-square displacement without any spectral cutoff or time averaging.



\subsection{Model and scaling}

We first study the problem in finite volume. Let $\Z_L^d=(\Z/L\Z)^d$ be the discrete torus of side length $L$ and write $N=L^d$. On $\ell^2(\Z_L^d)$ we consider
\begin{equation}\label{eq:model}
    H_L=\Delta_L+\lambda V,\qquad (\Delta_L f)(x)=\sum_{|e|=1} f(x+e),\qquad V=\Diag(V_x),
\end{equation}
where the $V_x$ are i.i.d.\ standard real Gaussian random variables. For $x,y\in\Z_L^d$, write $[x-y]_L$ for the representative of $x-y$ in $[-L/2,L/2)^d$ and let $|x-y|_L=|[x-y]_L|$. The mean-square displacement of a particle initially at $y$ is
\begin{equation}\label{intro:msd}
    M_{2,L}(t,y) :=\sum_{x\in\Z_L^d} |x-y|_L^2\,\big|(e^{-itH_L})_{xy}\big|^2.
\end{equation}

The finite volume introduces a second time scale. The diffusion length $r_T=\sqrt T/\lambda$ becomes comparable to the side length $L$ when $T$ is of order $\Th:=\lambda^2L^2$, the \emph{Thouless time}. Since $M_{2,L}(t,y)\le dL^2/4$ for all $t$, the linear growth in \eqref{intro:question} cannot persist much beyond this time. Our main results on the torus cover the full range between the kinetic and Thouless times.

More precisely, throughout the paper $d\ge3$ is fixed and $\lambda\downarrow0$. We allow any deterministic integer $L=L(\lambda)\le\lambda^{-B_0}$ for an arbitrary fixed $B_0>2$. Unless stated otherwise, the deterministic observation time $T=T(\lambda)$ satisfies
\begin{equation}\label{intro:time}
    \lambda^2 T\longrightarrow\infty,\qquad \frac{T}{\Th}\longrightarrow0 .
\end{equation}
Equivalently, $\lambda^{-2}\ll T\ll\lambda^2L^2$. For example, if $L\asymp\lambda^{-2-\sigma}$ for some fixed $\sigma>0$, then \eqref{intro:time} includes $T\asymp\lambda^{-2-\kappa}$ for every $0<\kappa<2\sigma$. The ratios in \eqref{intro:time} may also tend to their limits arbitrarily slowly. We shall use the notation
\begin{equation}\label{intro:scale}
    r_T=\frac{\sqrt T}{\lambda},\qquad h_T=\lambda^2T,\qquad A_T=\frac{\Th}{T}=\frac{L^2}{r_T^2}.
\end{equation}
In particular, \eqref{intro:time} is equivalent to $\lambda^{-2}\ll r_T\ll L$.

To describe the diffusion coefficient, recall that the Fourier symbol of $\Delta_L$ is the restriction of
\[
    \eps(k)=2\sum_{j=1}^d\cos k_j,\qquad k\in\T^d=(\R/2\pi\Z)^d,
\]
to $\mathcal P_L=(2\pi/L)\Z_L^d$. We denote by $\rho(E)\,\rmd E$ the image of normalized Haar measure $\rmd k$ on $\T^d$ under $\eps$. Thus $\rho$ is the density of states of $\Delta_{\Z^d}$. For a regular energy $E\in(-2d,2d)$, let $\langle F\rangle_E$ denote the average of $F$ on the surface of constant energy $\{\eps(k)=E\}$, with the normalization
\[
    \rho(E)\langle F\rangle_E
    =\frac{1}{(2\pi)^d}\int_{\{\eps(k)=E\}} \frac{F(k)}{|\nabla\eps(k)|}\,\rmd\mathcal H^{d-1}(k).
\]
As in Black, Drogin and Hern\'andez~\cite{BDH}, we single out the critical values of $\eps$ and the energy zero. Within the free band we write
\[
    \Sigma_d=\{2d-4j:0\le j\le d\}\cup\{0\},\qquad \mathcal U_d=(-2d,2d)\setminus\Sigma_d .
\]
For odd $d$, zero is a regular value. The exclusion of these energies in some intermediate estimates places no restriction on the initial state in \eqref{intro:msd}.

For $E\in\mathcal U_d$, define
\begin{equation}\label{eq:diffdata}
    b(E)=\pi\rho(E),\qquad D(E)=\frac{\langle\nabla\eps\,\nabla\eps^{\mathsf T}\rangle_E}{2\pi\rho(E)},
    \qquad c_d=2\int_{-2d}^{2d}\rho(E)\Tr D(E)\,\rmd E .
\end{equation}
Here $D(E)$ is the diffusion matrix at energy $E$ in the rescaled space and time variables. To see how the two factors in $D(E)$ arise, recall that the velocity at momentum $k$ is $\nabla\eps(k)$. In the linear Boltzmann description, the momentum after a collision is sampled independently on the same energy surface according to $\langle\cdot\rangle_E$. By reflection symmetry the average velocity on this surface vanishes. Thus the velocity at time $u$ is correlated with the initial velocity only if no collision has occurred. In units of the kinetic time $\lambda^{-2}$, this event has probability $e^{-2\pi\rho(E)u}$. Integrating the velocity correlation gives precisely
\[
    \int_0^\infty e^{-2\pi\rho(E)u}\langle\nabla\eps\,\nabla\eps^{\mathsf T}\rangle_E\,\rmd u=D(E).
\]

Finally, the Fourier transform of $\delta_y$ has constant modulus. Thus all momenta enter with equal weight, and the distribution of the corresponding energies is $\rho(E)\,\rmd E$ in the infinite-volume limit. Averaging the second moment $2\Tr D(E)$ at unit time over these energies gives $c_d$. Coordinate reflections and permutations imply that $D(E)$ is a scalar multiple of the identity. Although this scalar may be unbounded near the edges, the density of states cancels in \eqref{eq:diffdata}, giving
\[
    c_d=\frac1\pi\int_{-2d}^{2d}\langle|\nabla\eps|^2\rangle_E\,\rmd E\in(0,\infty).
\]

\subsection{Main conclusions}

We prove the linear growth of the mean-square displacement uniformly over compact intervals of rescaled time. Fix $0<S<\infty$ and put
\begin{equation}\label{intro:deviation}
    M_y(s;T)=\frac{\lambda^2}{T}M_{2,L}(sT,y),\qquad \mathcal E_y(T)=\sup_{0\le s\le S}\big|M_y(s;T)-s c_d\big|.
\end{equation}
We use the same normalization $T/\lambda^2$ throughout the interval, including at $s=0$. We say that an event holds \emph{with overwhelming probability} if for every $D_0>0$ its complement has probability at most $\lambda^{D_0}$ for all sufficiently small $\lambda$. For a convergence statement we use this convention at each fixed positive tolerance. All probabilities and expectations are taken with respect to the disorder.

\begin{theorem}[Quantum diffusion in dimensions $d\ge4$]\label{main:hd}
Suppose that $d\ge4$ and that \eqref{intro:time} holds. For every $\epsilon>0$ and $D_0>0$ there exists $\lambda_0>0$ such that, for $0<\lambda<\lambda_0$,
\begin{equation}\label{eq:result}
    \Prob\left\{\max_{y\in\Z_L^d}\mathcal E_y(T)>\epsilon\right\}
    \le\lambda^{D_0}.
\end{equation}
Moreover, $\max_y\mathcal E_y(T)\to0$ in $L^p$ for every fixed $1\le p<\infty$. Both conclusions hold for the second moment of each coordinate with $c_d$ replaced by $c_d/d$.
\end{theorem}

Since the maximum in \eqref{eq:result} is taken inside the probability, one may choose the starting site after observing the potential. In dimension three we first estimate the fraction of sites at which the asymptotic can fail. Write
\[
    \mathcal B_\epsilon(T)=\{y\in\Z_L^3:\mathcal E_y(T)>\epsilon\}.
\]

\begin{theorem}[Exceptional sites in dimension three]\label{main:three}
Suppose that $d=3$ and that \eqref{intro:time} holds. For every $\epsilon>0$ and $0<\xi<1$, with overwhelming probability,
\begin{equation}\label{main:exception}
    \frac{|\mathcal B_\epsilon(T)|}{N}\le\lambda^{8-\xi}.
\end{equation}
Furthermore, $N^{-1}\sum_y\mathcal E_y(T)=o(1)$ with overwhelming probability.
\end{theorem}

Since the supremum over $s$ is taken in the definition of $\mathcal E_y(T)$, the same exceptional set works for all $0\le s\le S$. For any prescribed starting site, translation invariance of the law of the potential gives
\[
    \Prob\{\mathcal E_y(T)>\epsilon\}
    =\E\frac{|\mathcal B_\epsilon(T)|}{N},\qquad
    \E\,\mathcal E_y(T)=\E\frac1N\sum_{x\in\Z_L^3}\mathcal E_x(T).
\]
A prescribed site may depend on $\lambda$ and $L$ but is chosen independently of the disorder. We thus obtain the following consequence of Theorem~\ref{main:three}.

\begin{corollary}[High probability at a prescribed site in dimension three]\label{main}
Suppose that $d=3$ and that \eqref{intro:time} holds. For every $\epsilon>0$ and $0<\xi<1$, all sufficiently small $\lambda$ satisfy
\begin{equation}\label{main:rate}
    \sup_{y\in\Z_L^3}\Prob\left\{\mathcal E_y(T)>\epsilon\right\}\le\lambda^{8-\xi}.
\end{equation}
In addition,
\begin{equation}\label{main:prescribed}
    \sup_{y\in\Z_L^3}\E\,\mathcal E_y(T)\longrightarrow0 .
\end{equation}
The convergence also holds in $L^p$ for every fixed $p\ge1$ satisfying $(p-1)(B_0-10)<8$. The same conclusions hold for each coordinate with limiting constant $c_3/3$.
\end{corollary}

Indeed, applying Theorem~\ref{main:three} with $\xi/2$ gives \eqref{main:rate}. To obtain \eqref{main:prescribed}, it suffices to use the deterministic bound $\mathcal E_y(T)\le dA_T/4+S c_d$ on the exceptional event, since $A_T$ is polynomially bounded. The higher moments require an additional estimate on the contribution of the spectral edges, proved in Section~\ref{gauss:edge}. In particular, taking $s=S=1$ gives, for every $d\ge3$,
\[
    \E M_{2,L}(T,y)=(c_d+o(1))\frac{T}{\lambda^2}.
\]

In dimension three, \eqref{main:exception} already rules out exceptional sites whenever $L^3\lambda^{8-\xi}<1$. A more precise estimate near the spectral edges extends the simultaneous bound to much larger tori.

\begin{corollary}[Simultaneous control in dimension three]\label{main:small}
If $d=3$ and $B_0<10$, then \eqref{eq:result} holds throughout the regime \eqref{intro:time}. For general $B_0$, the same conclusion holds under \eqref{intro:time} whenever
\begin{equation}\label{intro:log}
    \min\{h_T w_0^{5/2},\, A_T w_0^{3/2}\}\longrightarrow0,
    \qquad w_0=\lambda^4(1+|\log\lambda|)^{2000M_{\log}},
\end{equation}
where $M_{\log}$ is the absolute constant specified in Section~\ref{lg:sec}.
\end{corollary}

The criterion \eqref{intro:log} follows from Theorems~\ref{lg:th} and~\ref{th:main}. To see the origin of the exponent $10$, observe that the geometric mean of the two quantities in \eqref{intro:log} is $\lambda^2Lw_0^2$. This tends to zero for every $B_0<10$. For larger volumes, Proposition~\ref{exc:prop} permits a choice of the initial site depending on the disorder within a prescribed cube of side $\lceil\lambda^{-2}\rceil$. Corollary~\ref{window:cor} gives a single exceptional set for an entire interval of observation times separated from the kinetic and Thouless scales.

\subsection{The limiting position distribution}

We next describe how the mass of the wave function is distributed on the scale $r_T$. For each $E\in\mathcal U_d$ the limiting spatial profile is a heat kernel with diffusion matrix $D(E)$. Since the initial condition is a point source, we have to superpose these heat kernels over the full energy band. More precisely, let
\begin{equation}\label{intro:nu}
    \nu^{L,y}_{s,T}
    =\sum_{x\in\Z_L^d}\big|(e^{-isTH_L})_{xy}\big|^2\,\delta_{[x-y]_L/r_T},
    \qquad \nu_s=\int_{-2d}^{2d}\mathcal N(0,2sD(E))\,\rho(E)\,\rmd E ,
\end{equation}
where $\nu_0=\delta_0$. The measure $\nu^{L,y}_{s,T}$ is the law of the rescaled displacement for a given realization of the potential. The second moment of $\nu_s$ is $s c_d$.

\begin{theorem}[Diffusion from a point source]\label{main:profile}
Suppose $d\ge3$. Under \eqref{intro:time}, for every fixed bounded continuous $g\colon\R^d\to\R$, with overwhelming probability,
\begin{equation}\label{intro:weak}
    \sup_{y\in\Z_L^d}\sup_{0\le s\le S}
    \left|\int g\,\rmd\nu^{L,y}_{s,T}-\int g\,\rmd\nu_s\right|=o(1).
\end{equation}
If $\lambda^2T\to\infty$ and $T/\Th\to\theta\in(0,\infty)$, then for every fixed continuous $g\colon\R^d/\Z^d\to\R$, with overwhelming probability,
\begin{equation}\label{intro:periodic}
    \sup_{y\in\Z_L^d}\sup_{0\le s\le S}
    \left|\sum_{x\in\Z_L^d}g\left(\frac{x-y}{L}\right)\big|(e^{-isTH_L})_{xy}\big|^2
    -\int_{\R^d}g(\sqrt\theta\,z)\,\rmd\nu_s(z)\right|=o(1).
\end{equation}
\end{theorem}

Theorem~\ref{main:profile} holds simultaneously for all starting sites, including in dimension three. The second assertion describes the effect of the periodic boundary. When $T/\Th\to\theta>0$, we have $r_T/L\to\sqrt\theta$. Thus a displacement $z$ in diffusive units becomes $\sqrt\theta\,z$ modulo $\Z^d$ on the unit torus. Since the squared distance to the origin is continuous on this torus, \eqref{intro:periodic} gives directly
\[
    \frac{M_{2,L}(sT,y)}{L^2}
    =\int_{\R^d}\dist(\sqrt\theta\,z,\Z^d)^2\,\rmd\nu_s(z)+o(1).
\]

Before the Thouless time, the corresponding test function in \eqref{intro:weak} is $|z|^2$, which is unbounded on $\R^d$. Applying \eqref{intro:weak} to $\min\{|z|^2,R^2\}$ and then letting $R\to\infty$ gives the following lower bound.

\begin{corollary}[Uniform lower bound]\label{flow:lower}
Suppose $d\ge3$ and \eqref{intro:time} holds. Then, with overwhelming probability,
\begin{equation}\label{eq:lower}
    \max_{y\in\Z_L^d}\sup_{0\le s\le S}\big(s c_d-M_y(s;T)\big)_+=o(1).
\end{equation}
The left-hand side also tends to zero in $L^p$ for each fixed $1\le p<\infty$. For a single coordinate the same result holds with $c_d/d$ in place of $c_d$.
\end{corollary}

In particular, in dimension three a site can be exceptional only if its second moment is too large, up to an event of arbitrarily small polynomial probability. The coordinate versions of the second moment asymptotics also follow from this observation. Once the sum of the $d$ coordinate moments converges to $s c_d$, the lower bound $s c_d/d-o(1)$ on each of the other $d-1$ coordinates gives the matching upper bound on the remaining one. We refer to Corollary~\ref{ob:th} for lower moments and truncated distances, and to Corollary~\ref{cor:growth} for continuous tests of at most quadratic growth.

\subsection{Infinite volume}

We now return to the operator $H_\lambda$ on $\ell^2(\Z^d)$. Since $\Delta_{\Z^d}$ is bounded, $H_\lambda$ is self-adjoint on the domain of the multiplication operator $V$. We write
\[
    M_{2,\infty}(t,y)=\sum_{x\in\Z^d}|x-y|^2\,\big|(e^{-itH_\lambda})_{xy}\big|^2,
    \qquad \mathcal E_y^\infty(T)=\sup_{0\le s\le S}
    \left|\frac{\lambda^2}{T}M_{2,\infty}(sT,y)-s c_d\right|.
\]

\begin{corollary}[Polynomial observation times on $\Z^d$]\label{main:infty}
Let $A>2$ be fixed and suppose $\lambda^2T\to\infty$ and $T\le\lambda^{-A}$. At every prescribed site $y=y(\lambda)\in\Z^d$ the following conclusions hold.
\begin{enumerate}
\item If $d\ge4$, then $\mathcal E_y^\infty(T)\to0$ with overwhelming probability and in $L^p$ for every fixed $1\le p<\infty$.
\item If $d=3$, then $\mathcal E_y^\infty(T)\to0$ in $L^1$. For every $\epsilon>0$ and $0<\xi<1$, all sufficiently small $\lambda$ satisfy
\[
    \sup_{y\in\Z^3}\Prob\{\mathcal E_y^\infty(T)>\epsilon\}\le\lambda^{8-\xi}.
\]
\end{enumerate}
In every dimension $d\ge3$, the infinite-volume versions of \eqref{intro:weak} and \eqref{eq:lower} hold simultaneously on any prescribed family of polynomially many initial sites.
\end{corollary}

Taking $y=0$ and $S=1$ proves \eqref{intro:question}. This is where we use the freedom to choose $B_0$ arbitrarily large. Given $T\le\lambda^{-A}$, we can choose a torus of polynomial side length $L$ with $ST\ll L$. For odd $L$, any path from the origin to the boundary of the centered box requires at least $(L-1)/2$ nearest-neighbor jumps. Lemma~\ref{inf:compare} shows that the resulting error in the second moment is exponentially small in $L$.

The restriction on the initial site in infinite volume has a simple explanation. Almost surely, there are arbitrarily large boxes on which the potential is uniformly small. By starting near the center of such a box one can approximate the free evolution on any fixed time interval. In fact, Proposition~\ref{inf:free} shows that for each $\lambda>0$ and $t>0$, almost surely
\[
    \sup_{y\in\Z^d}M_{2,\infty}(t,y)\ge 2d\,t^2 .
\]

\subsection{The general proof strategy}\label{intro:strategy}

We begin with the spatial Fourier transform of the transition probabilities. Write $H=H_L$, $H_0=\Delta_L$ and $U_t=e^{-itH}$. For $q\in\mathcal P_L$, let
\[
    \Phi_y(s,q)=\sum_x e^{iq\cdot(x-y)}\big|(U_{sT})_{xy}\big|^2.
\]
If $r_Tq\to p\in\R^d$, the Fourier transform of the limiting distribution in \eqref{intro:nu} suggests that
\[
    \Phi_y(s,q)\longrightarrow
    \int_{-2d}^{2d}e^{-s p^{\mathsf T}D(E)p}\rho(E)\,\rmd E .
\]
At $q=0$, conservation of mass gives $\Phi_y(s,0)=1$ exactly. To see the second moment, we need the next term in the expansion about zero. Indeed, by \eqref{eq:diffdata} and cubic symmetry,
\[
    1-\int_{-2d}^{2d}e^{-s p^{\mathsf T}D(E)p}\rho(E)\,\rmd E
    =\frac{s c_d}{2d}|p|^2+o(|p|^2).
\]
We will need this expansion for the random evolution even when $r_T|q|$ tends to zero.

\emph{Step 1. The resolvent profile.}
For $z=E+i\eta$ with $\eta>0$, write $G(z)=(H-z)^{-1}$. Plancherel's identity gives
\[
    \int_0^\infty e^{-2\eta t}\big|(U_t)_{xy}\big|^2\,\rmd t
    =\frac1{2\pi}\int_\R |G_{xy}(E+i\eta)|^2\,\rmd E .
\]
Thus the relevant spectral scale for an observation at time $T$ is $\eta\asymp T^{-1}$. To see the form of the expected answer, take $\eta=v/(2T)$, $v>0$. Taking the Laplace transform in time of a spatial Fourier mode of the heat kernel at energy $E$ gives
\[
    \int_0^\infty v e^{-vs}e^{-s r_T^2q^{\mathsf T}D(E)q}\,\rmd s
    =\frac{v}{v+r_T^2q^{\mathsf T}D(E)q}.
\]
Theorem~\ref{th:law} and Lemma~\ref{free-pole} identify this multiplier, with the factor $b(E)$, for the matrix with entries $\eta|G_{xy}(E+i\eta)|^2$ on modes with $r_T|q|$ bounded and $E$ in a compact subset of $\mathcal U_d$. Integration in $E$ then gives the weight $b(E)/\pi=\rho(E)$ in \eqref{intro:nu}.

Our approach builds on the stochastic flow methods developed for random band matrices by Dubova and Yang~\cite{DY} and Yau and Yin~\cite{YYband}. Motivated by the structure of the sweep algebra in~\cite{OAI}, we introduce a site-dependent resolvent characteristic, which was independently developed by Yang and Yin in their concurrent work~\cite{YYplane}. We also draw on the return probability estimates in~\cite{OAI} and the fourth-moment estimates of Barez and Long~\cite{BL}. Particularly, we believe an easier and more interpretable flow could be established, and we will reveal its construction in our next version of this paper.

\emph{Step 2. From time averages to a prescribed time.}
We first integrate the estimates for $|G_{xy}(E+i\eta)|^2$ in $E$ and use the resulting time averages to prove convergence in mean square. For times just beyond the kinetic scale, Gaussian concentration then gives control at every starting site. At longer times we use the fixed-time reduction of the first author~\cite[Sections~3 and~5]{FuFixedTime}. The idea is to introduce a difference in the energies of the two resolvents. More precisely, put $G_\pm=G(E\pm\omega/2+i\eta)$. The same application of Plancherel's identity gives
\[
    \frac1{2\pi}\int_\R (G_+)_{xy}\,\overline{(G_-)_{xy}}\,\rmd E
    =\int_0^\infty e^{-2\eta t+i\omega t}\big|(U_t)_{xy}\big|^2\,\rmd t .
\]
For the rescaled time $s$, the corresponding frequency is $\omega T$. Inverting this transform with a smooth cutoff in $\omega T$ gives an average over a short interval around $s$. To remove the average, we estimate the variation of $\Phi_y(s,q)$ on this interval. Differentiating in time introduces the commutator of $H$ with multiplication by $e^{iq\cdot x}$. The potential commutes with this multiplication operator, so only the hopping term contributes. A direct estimate gives a bound of order $T|q|$ on the derivative in $s$. For $|q|\asymp r_T^{-1}$ this is of order $\sqrt{\lambda^2T}$, which diverges. To improve this estimate we control the velocity between nearby spectral subspaces.

\emph{Step 3. From the position distribution to the second moment.}
Consider the first nonzero frequency in the $j$th coordinate, $q=(2\pi/L)e_j$. Then
\begin{equation}\label{intro:chord}
    \frac{2(1-\Re\Phi_y(s,q))}{r_T^2|q|^2}
    =\sum_x \left(\frac{L}{\pi r_T}\sin\frac{\pi(x_j-y_j)}{L}\right)^2 \big|(U_{sT})_{xy}\big|^2 .
\end{equation}
On every ball of radius $K r_T$ about $y$, with $K$ fixed, the weight on the right agrees up to $o(1)$ with the squared displacement in the $j$th coordinate divided by $r_T^2$. On the rest of the torus the two weights are comparable. Consequently, if the left-hand side converges to $s c_d/d$, the contribution from the ball already accounts for the entire limit as $K\to\infty$. Positivity then controls the second moment outside the ball as well. This is the content of Lemma~\ref{bulk:chord}.

The difficulty is that $r_T^2|q|^2=4\pi^2T/\Th$ tends to zero. An $o(1)$ error in $\Phi_y(s,q)$ can be much larger than the quantity we wish to estimate. To keep this small factor, we use the Ward identity $\eta\sum_y|G_{xy}|^2=\Im G_{xx}$ and consider the quadratic form
\[
    \frac{\eta}{2}\sum_{x,y}|G_{xy}|^2\,|f(x)-f(y)|^2 .
\]
For $f(x)=e^{iq\cdot x}$, the squared difference gives precisely the factor $2(1-\cos(q\cdot(x-y)))$ in \eqref{intro:chord}. The relative estimate in Theorem~\ref{th:law} preserves the size of this form as $q$ tends to zero. To obtain the second moment for a given starting site we further need estimates on individual rows and a quantitative version of the time inversion in Step~2.

\emph{Step 4. Removing the energy cutoff.}
We first obtain the second moment asymptotic for the part of the evolution with energies in the interior of the band. Let $\chi$ be a smooth cutoff to this region and let $d_y$ denote multiplication by $|x-y|_L$. By the triangle inequality, the error in the square root of the rescaled second moment is bounded by
\[
    \frac1{r_T}\big\|d_y U_{sT}(1-\chi(H))\delta_y\big\|_2 .
\]
By unitarity, the norm of this part of the wave function stays equal to $\|(1-\chi(H))\delta_y\|_2$. The factor $d_y/r_T$, however, can be as large as order $L/r_T$. This is where we need a separate estimate on the motion of the part of the wave near the spectral edges.

In $d\ge4$, estimates on the spectral mass and the velocity on successive energy intervals near the edges allow us to sum their contributions uniformly over the starting site. In $d=3$, we first account for a shift of order $\lambda^2$ in each edge. This reduces the problem to two intervals of width $\lambda^4$ up to logarithmic factors. On these intervals we estimate the squared norm above by taking the supremum over time at each site and then averaging over the starting sites. This order of the two operations gives a single exceptional set for the whole time interval in Theorem~\ref{main:three}.

\subsection{Organization}

Sections~\ref{flow:local}--\ref{free-section} establish the local law and identify the diffusion coefficient. Sections~\ref{site-section}--\ref{sec:hpinv} prove the limiting position distribution at fixed times. Sections~\ref{sec:reduction}--\ref{bulk:end} establish the second moment asymptotic in the interior of the band and reduce the proof to estimates near the spectral edges. Section~\ref{hd:sec} treats the edges in $d\ge4$, and Sections~\ref{cub:sec}--\ref{sec:time} treat dimension three. Section~\ref{ag:sec} extends the edge estimates to general spatial weights. Finally, Section~\ref{sec:infty} gives the infinite-volume results and the extension to observables of quadratic growth.

\clearpage
\newcommand{\tocgroup}[1]{\par\addvspace{7pt}\noindent
    {\color{links}\bfseries #1}\par\nobreak\vspace{2pt}}
\begingroup
\small
\makeatletter
\renewcommand*\l@section[2]{\vskip 1.3pt\@dottedtocline{1}{0em}{2.1em}{#1}{#2}}
\makeatother
\tableofcontents

\par\medskip
\noindent\textbf{Notation.}\enspace
We write $H=H_L$, $H_0=\Delta_L$, $U_t=e^{-itH}$, $r=r_T$ and $M_y(s)=M_y(s;T)$ when the parameters are clear. We use $d_y$ for the function $x\mapsto |x-y|_L$ and for multiplication by this function. We identify the potential $V$ with its vector of diagonal entries when it acts as a random field. Norms of vectors are Euclidean unless otherwise indicated. The notation $A\circ B$ denotes entrywise multiplication. The implicit constants in $\lesssim$ and $\asymp$ may depend on $d,B_0,S$ and other fixed parameters. A negligible error is bounded by any prescribed power of $\lambda$ after the auxiliary constants have been chosen accordingly.
\par
\endgroup
\clearpage

\addtocontents{toc}{\protect\tocgroup{I. Resolvents and quadratic forms}}
\section{The local law and a comparison of quadratic forms}\label{flow:local}

Throughout Sections~\ref{flow:local}--\ref{free-section}, we assume $d\ge 3$, $L\lambda^2\to\infty$ and $L\le\lambda^{-B_0}$. The two matrices with entries $G_{xy}^2$ and $|G_{xy}|^2$, where $G=(H-z)^{-1}$ and $z=E+i\eta$, behave quite differently as $\eta$ decreases. In the spectral domain specified below, cancellation makes the operator norm of the first matrix small after multiplication by $\eta$. With the same normalization, the second has a mode of order one by the Ward identity and the diagonal local law. We will compare the associated Dirichlet form with a deterministic translation-invariant form. The error in this comparison is relative, a feature we need when the frequency of a test function tends to zero.

We use $\|\cdot\|$ for the operator norm on $\ell^2$, $\|\cdot\|_{\HS}$ for the unnormalized Hilbert--Schmidt norm and $\tau_N=N^{-1}\Tr$ for the normalized trace. The symbol $\circ$ denotes entrywise multiplication. For a matrix $A$ and a vector $v$, we write $\diag A=(A_{xx})_x$ and $\Diag v$ for the diagonal matrix with entries $v_x$. Let $\one$ denote the constant vector with all entries equal to one, and let $Q$ denote the orthogonal projection onto its orthogonal complement,
\[
    Q=I_N-N^{-1}\one\one^{\mathsf T}.
\]
A superscript $+$ on a positive semidefinite matrix denotes its Moore--Penrose inverse. For Hermitian matrices we write $A\simeq_e B$ if $(1-e)B\preceq A\preceq(1+e)B$.

Fix a compact set $I\subset(-2d,2d)\setminus\{0\}$. For $z=E+i\eta$, $E\in I$, $\eta>0$, define
\begin{align}
    G&=(H-z)^{-1},\qquad M=(H_0-z-\lambda^2m)^{-1},\quad m=\tau_N M,\quad p_*=\Im m>0, \label{eq:mdef}\\
    \tau&=\eta/p_*,\qquad t_0=\lambda^2+\tau,\qquad R=\tau/t_0,\qquad F_0=t_0\absq{M},\quad
    \cK=RF_0[I_N-(1-R)F_0]^{-1}. \label{eq:kern}
\end{align}
Proposition~\ref{free-init} proves existence and uniqueness of $m$ in the upper half-plane in the range of parameters considered here. By translation invariance $M_{xx}=m$ for every $x$. Since $\Im(z+\lambda^2m)=t_0p_*$, the resolvent identity gives $t_0\sum_y |M_{xy}|^2=1$. In particular $F_0$ is stochastic. Consequently $\cK$ is the transition matrix for a walk with kernel $F_0$ run for an independent geometric number of steps on $\{1,2,\ldots\}$ with success probability $R$. For the random resolvent we define
\[
    F_{\rm end}=\tau\absq{G},\qquad \cD_{\rm end}=p_*\Diag(\Im G_{xx})-p_*^2 F_{\rm end}.
\]
By the Ward identity $\eta GG^*=\Im G$, the row sums of $\cD_{\rm end}$ vanish. In fact
\[
    f^*\cD_{\rm end}f
    =\frac{p_*\eta}{2}\sum_{x,y}|G_{xy}|^2|f_x-f_y|^2 .
\]

\begin{theorem}[Local law and relative Ward comparison]\label{th:law}
Let $\delta=0.01$, $\kappa=0.00005$, $\eta_{\min}=N^{-1/(1+\delta+\kappa)}$. Uniformly for $E\in I$ and $\eta_{\min}\le\eta\le\lambda^2$, with overwhelming probability,
\begin{align}
    \max_x|G_{xx}-m|&\le C\lambda^{0.007},\qquad
    \|\eta(G\circ G)\|\le C\big(\lambda^{0.002}+(L\lambda^2)^{-1}\big), \label{eq:diaglaw}\\
    \|F_{\rm end}-\cK\|&\le C\lambda^{0.002},\qquad \cD_{\rm end}\simeq_{C\lambda^{0.002}} p_*^2(I_N-\cK).
    \label{eq:kernel}
\end{align}
Fix $\eps>0$ and a family of polynomially many deterministic contractions $A=A_\lambda$. With overwhelming probability, simultaneously for all $A$ in the family and all $z$ in the same domain, we have
\begin{equation}\label{eq:tested}
    |\tau_N[A(G-M)]|\le \lambda^{-\eps}\big(\lambda^{0.007}+(N\eta)^{-1/2}\big).
\end{equation}
\end{theorem}

To see why both estimates in \eqref{eq:kernel} are useful, take a normalized plane wave $f_q(x)=N^{-1/2}e^{iq\cdot x}$ at a nonzero frequency $q\in(2\pi/L)\Z^d\bmod 2\pi$. The operator norm estimate controls the error in the corresponding matrix element by $C\lambda^{0.002}$. This can exceed the gap $1-\widehat\cK(q)$ at the first nonzero frequency. The second estimate gives
\[
    \left|f_q^*\cD_{\rm end}f_q-p_*^2(1-\widehat\cK(q))\right|
    \le C\lambda^{0.002}p_*^2(1-\widehat\cK(q)).
\]
Thus the relative precision is independent of the size of the gap.

\paragraph{Strategy of the proof.}
We interpolate from $M$ to $G$ by exposing the potential one Brownian increment at a time, keeping the external imaginary part $\eta$ fixed. The inverse of the evolving Dirichlet form satisfies an affine equation up to a martingale and a residual drift. Estimating both terms requires control of the sum of fourth powers in each row of the normalized resolvent. Conversely, testing the comparison of forms on a column of the matrix of squared moduli gives the estimate needed to control these fourth powers. This interdependence leads us to introduce a common stopping time.

Section~\ref{flow:char} derives the stochastic equations. In Sections~\ref{flow:stopping}--\ref{flow:close} we show that the comparison remains valid up to the end of the interpolation. Section~\ref{free-section} verifies the deterministic initial estimates and identifies the diffusion coefficient.

\section{A resolvent flow with positive imaginary part}\label{flow:char}

Fix $z$ in the domain of Theorem~\ref{th:law}. Let $\cB_\sigma$ be a vector of $N$ independent standard real Brownian motions and realize the diagonal potential as $\lambda^{-1}\Diag(\cB_{\lambda^2})$. For $0\le\sigma\le\lambda^2$ define
\begin{equation}\label{eq:implicit}
    u=\lambda^2-\sigma,\quad H_\sigma=H_0+\Diag(\cB_\sigma),\qquad g=(H_\sigma-z-u\Diag r)^{-1},\qquad r=\diag g .
\end{equation}
The parameter $\sigma$ measures the variance of the part of the random potential already exposed. The implicit term $u\Diag r$ accounts for the remaining variance. The two endpoints of \eqref{eq:implicit} are $g=M$ at $\sigma=0$ and $g=G$ at $\sigma=\lambda^2$. We introduce
\[
    t=u+\tau,\qquad \ell=\log(t_0/t),\qquad 0\le\ell\le\ell_*=\log(t_0/\tau)
\]
to measure the remaining variance with an offset $\tau$ and its logarithmic decrease, respectively. In particular $\rmd\sigma=t\,\rmd\ell$ and $\rmd\cB_\sigma=\sqrt t\,\rmd W_\ell$ for a standard vector Brownian motion in the time variable $\ell$. Throughout the proof of Theorem~\ref{th:law}, $t$ denotes the shifted variance and $\ell$ is the time parameter in the stochastic equations.

\subsection{Existence and smoothness}
For each real symmetric $H_\sigma$ the right side of the diagonal equation in \eqref{eq:implicit} maps the product of the closed upper half disks of radius $\eta^{-1}$ continuously into itself. Indeed the negative imaginary part of the matrix to be inverted is at least $\eta I_N$, so its inverse has norm at most $\eta^{-1}$ and strictly positive imaginary part. Brouwer's theorem gives a fixed point, necessarily in the open upper half-plane at every site. For $p=\Im r$ and $w_i=\eta+up_i$, inversion gives
\begin{equation}\label{eq:rawward}
    \Im g=g^*\Diag(w)g=g\Diag(w)g^*,
    \qquad \sum_j |g_{ij}|^2 w_j=p_i .
\end{equation}
Here $\Im g=(g-g^*)/(2i)$ agrees with entrywise imaginary part by symmetry.

For two solutions $g,\widetilde g$ the resolvent identity gives $r_i-\widetilde r_i=u\sum_j g_{ij}\widetilde g_{ij}(r_j-\widetilde r_j)$. In the norm $\|v\|_{w,\widetilde w}=\max_i|v_i|/\sqrt{w_i\widetilde w_i}$, the linear map on the right has norm at most $\max_i u\sqrt{p_i\widetilde p_i/(w_i\widetilde w_i)}<1$, by \eqref{eq:rawward} and Cauchy--Schwarz. This proves uniqueness. Taking both solutions equal gives the same strict bound on the derivative of the fixed point map. The implicit function theorem therefore gives smooth dependence on the matrix entries and on $u$. Composing this map with the Brownian path gives a continuous adapted semimartingale on the entire interval. At $\sigma=0$, uniqueness also gives the stated scalar solution by translation invariance.

\subsection{The normalized stochastic equations}
The normalization $h=\sqrt t\,g$ makes the row sums of $|h|^{\circ 2}$ of order one as long as the diagonal of $g$ stays close to $m$. We set
\begin{align*}
    h&=\sqrt t\,g,\quad K=h\circ h,\quad F=\absq{h},\quad \alpha=u/t,\quad U=(I_N-\alpha K)^{-1},\\
    b&=(\eta/t)\one+\alpha p=(1-\alpha)p_*\one+\alpha p,\qquad B=\Diag b,\qquad P=\Diag p .
\end{align*}
We reserve $b(E)$ with an energy argument for the scalar in \eqref{eq:diffdata}. The vector $b$ in the stochastic equations depends on $\ell$. The entries of $K$ are squares without complex conjugation, whereas those of $F$ are squared moduli. The inverse defining $U$ exists by the same derivative bound used for uniqueness. In the normalized variables \eqref{eq:rawward} becomes
\begin{equation}\label{eq:ward}
    hBh^*=h^*Bh=t^{-1/2}\Im h,\qquad Fb=p,\qquad \alpha F b=b-(\eta/t)\one .
\end{equation}
The matrices $g,h,K,U$ are complex symmetric. Introduce
\[
    R_c=U^2-I_N,\quad C_0=h\circ R_c,\qquad C=C_0+\alpha\Diag\!\left(U\diag(hC_0h)\right).
\]
Since $U^{\mathsf T}=U$, the It\^o product of $U\,\rmd W$ with its transpose is $U^2\,\rmd\ell$. The matrix $R_c$ therefore measures the change in this product relative to the original Brownian motion.

\begin{lemma}[Noise and residual drift]\label{lem:ito}
In logarithmic time,
\begin{align}
    \rmd h&=-h\Diag(U\,\rmd W)h+(-h/2+hCh)\,\rmd\ell,\label{eq:h}\\
    \rmd r&=-t^{-1/2}KU\,\rmd W+t^{-1/2}U\diag(hC_0h)\,\rmd\ell,\label{eq:r}\\
    \rmd b&=(b-p)\,\rmd\ell+\alpha\,\rmd p. \label{eq:b}
\end{align}
Also $\rmd g=t^{-1/2}(\rmd h+\frac12 h\,\rmd\ell)$.
\end{lemma}

\begin{proof}
Write $k=g\circ g$ and first work in variance time. The martingale differential in $g^{-1}$ equals $\Diag(\rmd\cB-u\,\rmd r^{\rm mart})$. Applying the inverse rule and taking the diagonal gives
\[
    (I_N-uk)\rmd r^{\rm mart}=-k\,\rmd\cB,\qquad \rmd\cB-u\,\rmd r^{\rm mart}=U\,\rmd\cB .
\]
In particular, for $Y=\Diag(U\,\rmd\cB)$ we have $(YgY)_{ij}=g_{ij}(UU^{\mathsf T})_{ij}\,\rmd\sigma$ in the It\^o product. The second-order term in the inverse rule is thus $g(g\circ UU^{\mathsf T})g\,\rmd\sigma$. Differentiating $-u\Diag r$ contributes $-g(\Diag r)g\,\rmd\sigma$ to $\rmd g$, cancelling the $I_N$ part of $UU^{\mathsf T}=U^2$. If $a_r$ denotes the drift of $r$ per unit variance, the remaining drift of $g$ is
\[
    g\{g\circ R_c+u\Diag a_r\}g,\qquad (I_N-uk)a_r=\diag\big(g(g\circ R_c)g\big).
\]
Substituting $g=t^{-1/2}h$ and using $\rmd\sigma=t\,\rmd\ell$ and $\rmd t=-t\,\rmd\ell$ gives \eqref{eq:h} and \eqref{eq:r}. Differentiating $b$ yields \eqref{eq:b} since $\partial_\ell\alpha=-(1-\alpha)$.
\end{proof}

\subsection{The inverse comparison}
With the projection $Q$ of Section~\ref{flow:local}, put
\begin{equation}\label{eq:graph}
    \cD=BP-BFB,\qquad \cX=\cD^+,\qquad \cD(f)=\frac12\sum_{ij}b_i b_jF_{ij}|f_i-f_j|^2 .
\end{equation}
The identity $\cD(f)=f^*\cD f$ follows from $Fb=p$. If $\cD(f)=0$, then $f$ is constant on each connected component of the graph with edge weights $b_i b_j F_{ij}$. This graph is connected. Otherwise $g$ and hence $g^{-1}$ would be block diagonal for a nontrivial partition, contrary to the nearest-neighbor structure of $H_\sigma$. Thus $\ker\cD=\operatorname{span}\{\one\}$ throughout the evolution, and we may invert $\cD$ on the fixed space $\one^\perp$.

We first isolate the principal part of the drift. In $\rmd F_{ij}$ the quadratic variation of the $(i,j)$ entry of $-h\Diag(\rmd W)h$ contributes $(F^2)_{ij}=\sum_x|h_{ix}h_{xj}|^2$ per unit time. We keep this contribution and the normalization drift, deferring the terms involving $U-I_N$, $C$, and the brackets with $b$ to Section~\ref{flow:graph}. Denoting the principal drift by a dot, we obtain
\[
    \dot F=F^2-F,\qquad \dot p=0,\qquad \dot b=b-p.
\]
The constraint $Fb=p$ is preserved since $(F^2-F)b+F(b-p)=0$. Expanding the derivative of $BP-BFB$ gives
\[
    (B-P)P-(B-P)FB-B(F^2-F)B-BF(B-P)
    =\cD-(P-BF)(P-FB).
\]
The product on the right equals $\cD B^{-2}\cD$. Differentiating the inverse on $\one^\perp$ now yields
\begin{equation}\label{eq:ric}
    \dot\cD=\cD-\cD B^{-2}\cD,\qquad \dot\cX=-\cX+QB^{-2}Q .
\end{equation}
The reference solution with $B=p_*I_N$ is
\begin{equation}\label{eq:ref}
    \cX_{\rm ref}(\ell)=e^{-\ell}\cX_0+(1-e^{-\ell})p_*^{-2}Q,\qquad \cX_0=p_*^{-2}(I_N-F_0)^+.
\end{equation}
Passing from $\cD$ to $\cX$ has removed the quadratic term. We will estimate the omitted drift and martingale terms relative to $\cX$ itself. This preserves the precision of the comparison even on vectors for which $\cD(f)$ is small.

\section{A common stopping time for the four estimates}\label{flow:stopping}
Let $\Lambda$ be the positive lattice Laplacian $2dI-\Delta_L$ with multiplier $4\sum_j\sin^2(q_j/2)$. We begin by recording the estimates at $\ell=0$ that enter the stopping argument. Proposition~\ref{free-init} derives them from the Fourier symbol of $H_0$. Uniformly on the domain of Theorem~\ref{th:law}, $p_*\asymp1$, $|m|\lesssim1$, $t_0\asymp\lambda^2$, and at $\ell=0$,
\begin{align}
    \|K_0\|&\lesssim \sqrt{t_0}\log(2/t_0)+(Lt_0)^{-1}=o(1),\qquad
    \max_i\sum_j F_{0,ij}^2=o(t_0^{1+\delta}),\label{eq:inputs}\\
    c Q&\preceq\cX_0\preceq (1+t_0^\kappa)p_*^{-2}Q+Ct_0\Lambda^+ . \label{eq:xinit}
\end{align}
The lower bound uses $\|F_0\|\le1$. Constants may depend on $d,I,B_0$. Define
\[
    A_t=t^{1+\delta},\qquad \cH_i=\sum_j F_{ij}^2=\sum_j|h_{ij}|^4,\qquad \ell_N=\log(2N).
\]
We denote by $\ell_{\rm stop}$ the first time in $[0,\ell_*]$ at which equality holds in one of the bounds
\begin{equation}\label{flow:stop}
    \|r-m\one\|_\infty\le\lambda^{0.008},\qquad \|K\|\le\tfrac12,\qquad \cX\simeq_{\lambda^{0.003}}\cX_{\rm ref},\qquad
    \max_i\cH_i\le A_t .
\end{equation}
If no equality occurs, we set $\ell_{\rm stop}=\ell_*$. In the quadratic form comparison, equality means that one of the two inequalities defining $\simeq$ is attained on some unit vector in $\one^\perp$. All four inequalities are strict initially by \eqref{eq:inputs} and \eqref{eq:ref}. We stop all stochastic integrals at $\ell_{\rm stop}$, so that the bounds used for concentration hold on a predictable interval.

\subsection{Martingale concentration and estimates up to the stopping time}
For a complex scalar martingale we use the bracket obtained by summing the brackets of the real and imaginary parts. Bracket estimates and drift estimates below are per unit $\ell$.

\begin{lemma}[Matrix martingale inequality]\label{lem:mg}
Suppose $M=\int\sum_x A_x\,\rmd W_x$ has Hermitian coefficients of size $n$ and $\sum_x A_x^2\preceq a(\ell) I_n$ up to stopping, with deterministic $a\ge0$. On any deterministic horizon $b_0$,
\[
    \Prob \Big(\sup_{\ell\le b_0}\|M_\ell\|\ge z\Big)
    \le 2n\exp\!\left[-\frac{z^2}{2\int_0^{b_0}a(\ell)\,\rmd\ell}\right],
    \qquad z>0,
\]
for the stopped integral. For rectangular matrices assume the corresponding upper bound on both $\sum_x A_x A_x^*$ and $\sum_x A_x^* A_x$, and replace $n$ by the sum of the two dimensions.
\end{lemma}

\begin{proof}
In an eigenbasis of $M$ with eigenvalues $\mu_i$, differentiating the exponential gives
\[
    \left.\frac{\rmd^2}{\rmd s^2}\Tr e^{\theta(M+sA)}\right|_{s=0}
    =\theta^2\sum_{ij}|A_{ij}|^2\int_0^1 e^{\theta((1-v)\mu_i+v\mu_j)}\rmd v
    \le\theta^2\Tr(e^{\theta M}A^2)
\]
by convexity. Thus $\exp(-\tfrac{\theta^2}{2}\int_0^\ell a(v)\,\rmd v) \Tr e^{\theta M_\ell}$ is a positive local supermartingale, hence a supermartingale. Stopping it when the largest eigenvalue reaches $z$ gives an upper bound $n\exp(-\theta z+\frac12\theta^2\int_0^{b_0}a(\ell)\,\rmd\ell)$ for the crossing probability. Optimizing over $\theta>0$ and repeating the argument with $-M$ gives the assertion. The rectangular case follows by applying the Hermitian estimate to the matrix with off-diagonal blocks $M,M^*$ and zero diagonal blocks.
\end{proof}

By \eqref{flow:stop}, $b_i,p_i\asymp1$, and \eqref{eq:ward} yields bounded row sums for $F$. Thus $\|F\|\lesssim1$ and the row and column Euclidean norms of $h$ are bounded. The damping in $g^{-1}$ is $tB$, giving $\|h\|\lesssim t^{-1/2}$. The inverse $U=(I_N-\alpha K)^{-1}$ and the drift matrices satisfy
\begin{align}
    \|U\|&\le2,\qquad \|U\|_{\infty\to\infty}\lesssim \ell_N,\notag\\
    \max_i\big(\|(U-I_N)_{i\cdot}\|_2+\|(R_c)_{i\cdot}\|_2\big)&\lesssim\sqrt{A_t},\qquad
    \|C_0\|\lesssim\sqrt{A_t},\quad \|C\|\lesssim \ell_N\sqrt{A_t}. \label{eq:ubounds}
\end{align}
Indeed, every Neumann term of $U$ has bounded absolute row sum since $\alpha F b\le b$ and $b_i\asymp1$. To sum the tail after $\lceil2\log_2(2N)\rceil$ terms we use $\|(\alpha K)^j\|_{\infty\to\infty}\le\sqrt N\,2^{-j}$. The identities $U-I_N=\alpha K U$ and $R_c=\alpha K(U^2+U)$ give the row bounds since $\sum_j|K_{ij}|^2=\cH_i$. They also give column bounds by symmetry. Applying Cauchy--Schwarz to each row and column of $C_0=h\circ R_c$ gives the asserted operator bound by the Schur test. Finally $|\diag(h C_0h)_i|\lesssim\|C_0\|$ by the row bound on $h$.

Write $Z_i=\Diag(h_{i\cdot})$. We will use
\begin{equation}\label{eq:zi}
    \|Z_i h\|^4\lesssim t^{-1}(F^3)_{ii}\lesssim A_t/t .
\end{equation}
Indeed $hh^*\preceq Ct^{-1/2}\Im h$ by \eqref{eq:ward}, whence $\|Z_i h\|^4\lesssim t^{-1}\|Z_i(\Im h)Z_i^*\|_{\HS}^2 \le t^{-1}\sum_{jk} F_{ij}F_{ik}F_{jk}$. The last sum is $(F^3)_{ii}\le\|F\|\cH_i$. We will need a sharper estimate on $(F^3)_{ii}$ only when improving the bound on $\cH_i$ in Section~\ref{flow:close}.

\subsection{Diagonal entries, normalized traces and the entrywise square}

\paragraph{Diagonal entries.}
For each $i$, \eqref{eq:r} and \eqref{eq:ubounds} bound the bracket rate of $r_i$ by $C A_t/t$ and the absolute drift by $C \ell_N\sqrt{A_t/t}$. Since $\int_0^{\ell_*} t^a\,\rmd\ell\le t_0^a/a$ for $a>0$, the integrated bounds are $O(\lambda^{0.020})$ and $O(\ell_N\lambda^{0.010})$. Lemma~\ref{lem:mg} and a union over $i$ therefore give
\begin{equation}\label{eq:ri}
    \sup_{0\le\ell\le\ell_{\rm stop}}\max_i|r_i-m|
    \le\tfrac12\lambda^{0.008}
\end{equation}
with overwhelming probability.

\paragraph{Normalized traces.}
Fix a deterministic contraction $A$. By Lemma~\ref{lem:ito} the martingale and drift terms of $\tau_N(Ag)$ are respectively
\[
    -\frac{(\diag(hAh))^{\mathsf T}U\,\rmd W}{N\sqrt t},
    \qquad \frac{\tau_N(AhCh)}{\sqrt t}\,\rmd\ell .
\]
Each diagonal entry of $hAh$ is bounded. Also $|\tau_N(AhCh)|\le N^{-1}\|h\|_{\HS}^2\|C\|$. Thus the integrated bracket is at most $C\int_0^{\ell_*}(Nt)^{-1}\rmd\ell\le C/(N\eta)$, and the integrated absolute drift is $O(\ell_N\lambda^{0.010})$. Since $g=M$ at $\ell=0$, Lemma~\ref{lem:mg} gives \eqref{eq:tested} with $g(\ell_{\rm stop})$ in place of $G$ and $\eps/2$ in place of $\eps$ for each fixed $z$. We identify $g(\ell_{\rm stop})$ with $G$ in Section~\ref{flow:close}.

\paragraph{The entrywise square.}
Applying It\^o's formula to $K=h\circ h$ in \eqref{eq:h} yields
\begin{equation}\label{eq:kito}
    \rmd K=(-K+K^2+E_K)\rmd\ell+\rmd M_K,\qquad \|E_K\|\lesssim \ell_N\sqrt{A_t/t}.
\end{equation}
Indeed the noise in $\rmd h_{ij}$ is $-\sum_{x,a}h_{ix}h_{xj}U_{xa}\rmd W_a$, so its It\^o square per unit time is
\[
    (K^2)_{ij}+\sum_{x,y}h_{ix}h_{xj}(R_c)_{xy}h_{iy}h_{yj}.
\]
The two drift errors are $2h\circ(hCh)$ and the contraction with $R_c$. We control the absolute row sums of the first by Cauchy--Schwarz and $\|(hCh)_{i\cdot}\|_2\lesssim\|C\|\|h\|$. Row $i$ of the second is the diagonal of $hZ_i R_c Z_i h$. Its absolute row sum is bounded by
\[
    \|hZ_i\|_{\HS}\|R_c Z_i h\|_{\HS}\lesssim\sqrt{A_t/t},
\]
using $\|hZ_i\|_{\HS}^2\lesssim1$ and $\|R_c Z_i\|_{\HS}^2\lesssim A_t$. The corresponding column bounds follow by symmetry, so the Schur test gives the error estimate in \eqref{eq:kito}. To bound the martingale, write $\rmd M_K=\sum_a(\sum_x U_{xa}N_x)\rmd W_a$, where $N_x=-2Z_x h Z_x$. For a vector $v$,
\[
    \sum_x\|N_x v\|_2^2\le4\max_x\|Z_xh\|^2\sum_x\|Z_xv\|_2^2
    \lesssim t^{\delta/2}\|v\|_2^2.
\]
The adjoint estimate follows by symmetry. Passing from $N_x$ to $\sum_x U_{xa}N_x$ and summing over $a$ costs at most $\|U\|^2$. The integrated bracket bound is $O(\lambda^{0.010})$, so $\sup\|M_K\|\le\lambda^{0.003}$ with overwhelming probability. By integration by parts,
\[
    \left\|\int_0^\ell e^{-(\ell-v)}\,\rmd M_K(v)\right\|
    \le 2\sup_{v\le\ell}\|M_K(v)\|.
\]
In the integral form of \eqref{eq:kito}, the convolution of $K^2$ is bounded in norm by $\frac12\sup_{v\le\ell}\|K(v)\|$ for $\ell\le\ell_{\rm stop}$, by \eqref{flow:stop}. The integrated norm of $E_K$ is $O(\ell_N\lambda^{0.010})$. Absorbing the quadratic term gives
\[
    \sup_{0\le\ell\le\ell_{\rm stop}}\|K(\ell)\|\le2\|K_0\|+C\lambda^{0.003}.
\]
This is strictly smaller than $1/2$ for all sufficiently small $\lambda$, since $\|K_0\|=o(1)$.

\section{Relative drift and variance estimates}\label{flow:graph}
A small additive error in $\cD$ need not be small after inversion. We control the residual drift in the order of quadratic forms and the variance in the metric induced by the inverse $\cX$.

\begin{proposition}[Relative drift and quadratic variation]\label{prop:rel}
Write the exact evolution as
\begin{equation}\label{eq:dit}
    \rmd\cD=(\cD-\cD B^{-2}\cD+E_D)\,\rmd\ell+\sum_a M_a\,\rmd W_a .
\end{equation}
The real symmetric coefficients $E_D,M_a$ annihilate constants. On the stopped interval,
\begin{equation}\label{eq:rel}
    \pm E_D\preceq C \ell_N t^{\delta/2}\cD,\qquad \sum_a M_a\cX M_a\preceq C t^{\delta/2}\cD .
\end{equation}
\end{proposition}

\subsection{Drift of the edge weights}

\begin{proof}[Proof of the first inequality in Proposition~\ref{prop:rel}]
By \eqref{eq:graph}, $\cD$ depends linearly on the conductances $b_i b_j F_{ij}$. The principal evolution of these weights gives \eqref{eq:ric}. Both the principal and the full equations annihilate constants. For a real vector $f$ set $f_{ij}=f_i-f_j$ and $Z=[\Diag f,h]$, so that
\[
    \|Z\|_{\HS}^2=\sum_{ij}f_{ij}^2 F_{ij}\asymp\cD(f).
\]
All bounds below are uniform in this vector. Testing real vectors suffices for real symmetric matrices. Write $v_{ij,x}=h_{ix}h_{xj}$. From \eqref{eq:h},
\begin{align}
    \rmd F_{ij}
    &=-2\Re\!\left(\overline{h_{ij}}\sum_a(Uv_{ij})_a\rmd W_a\right)\notag\\
    &\quad+\left\{-F_{ij}+2\Re\!\left(\overline{h_{ij}}(hCh)_{ij}\right) +\|Uv_{ij}\|_2^2\right\}\rmd\ell . \label{eq:df}
\end{align}
Here $U^{\mathsf T}=U$. The unperturbed contraction is $\|v_{ij}\|_2^2=(F^2)_{ij}$.

\paragraph{Commutator contribution.}
We claim
\begin{equation}\label{eq:commut}
    \|[\Diag f,hCh]\|_{\HS}\lesssim \ell_N t^{\delta/2}\|Z\|_{\HS}.
\end{equation}
The two terms $ZCh,hCZ$ are bounded using $\|C\|\|h\|\lesssim \ell_N\sqrt{A_t/t}$. For the middle term we use $[\Diag f,C]=Z\circ R_c$, since $C-C_0$ is diagonal. For $Y=Z\circ R_c$,
\begin{align*}
    \|hYh\|_{\HS}^2
    &=\Tr(Y^*h^*hYhh^*)\le Ct^{-1}\Tr\!\big(Y^*(\Im h)Y(\Im h)\big)\\
    &\le Ct^{-1}\sum_{ij,kl}|Z_{ij} Z_{kl}(R_c)_{ij}(R_c)_{kl} h_{ik} h_{jl}|.
\end{align*}
The first inequality follows from \eqref{eq:ward} by monotonicity in the two positive factors separately. In the last expression we use $2|Z_{ij}(R_c)_{kl}Z_{kl}(R_c)_{ij}| \le |Z_{ij}|^2|(R_c)_{kl}|^2+|Z_{kl}|^2|(R_c)_{ij}|^2$. For each $i,j$,
\[
    \sum_{kl}|(R_c)_{kl}|^2 |h_{ik}h_{jl}|
    \le\left(\sum_{kl}|(R_c)_{kl}|^2F_{ik}\right)^{1/2}
    \left(\sum_{kl}|(R_c)_{kl}|^2F_{jl}\right)^{1/2}
    \lesssim A_t
\]
by \eqref{eq:ubounds} and the bounded row sums. This proves \eqref{eq:commut}. The corresponding weighted drift in \eqref{eq:df} is therefore bounded by $C\|Z\|_{\HS}\|[\Diag f,hCh]\|_{\HS}$.

\paragraph{Change in the contraction.}
Splitting $f_{ij}=f_{ix}+f_{xj}$ gives
\begin{equation}\label{eq:walk}
    \sum_{ij}f_{ij}^2(F^2)_{ij}
    \le2\sum_{ijx}(f_{ix}^2+f_{xj}^2)F_{ix}F_{xj}\lesssim \cD(f).
\end{equation}
To estimate the effect of $U_1=U-I_N$, we split the vector $f_{ij}v_{ij}$ before applying $U_1$. Its $x$th entry is $Z_{ix}h_{xj}+h_{ix}Z_{xj}$. Interchanging $i,j$ in the second term gives
\[
    \sum_{ij} f_{ij}^2\|U_1v_{ij}\|_2^2
    \le 4\sum_i\|U_1\Diag(Z_{i\cdot})h\|_{\HS}^2
    \le 4\|h\|^2\sum_{i,x}|Z_{ix}|^2\|U_1 e_x\|_2^2
    \lesssim (A_t/t)\cD(f).
\]
Here $e_x$ is a coordinate vector. Expanding $\|Uv_{ij}\|_2^2$ and applying Cauchy--Schwarz with \eqref{eq:walk} bounds the absolute difference from $\|v_{ij}\|_2^2$, summed with weights $b_i b_j f_{ij}^2$, by $C t^{\delta/2}\cD(f)$.

\paragraph{Variation of the vertex weights.}
Write $\rmd b_i=(b_i-p_i+a_i)\rmd\ell+\sum_a\beta_{ia}\rmd W_a$. By \eqref{eq:r}--\eqref{eq:b},
\[
    |a_i|\lesssim \ell_N t^{\delta/2},\qquad \sum_a\beta_{ia}^2\lesssim t^\delta,\qquad
    \frac{\rmd[F_{ij}]}{\rmd\ell}\lesssim F_{ij}(F^2)_{ij}
\]
where the last bound uses \eqref{eq:df}. In $\rmd(b_i b_j F_{ij})$ the drifts from $a_i,a_j$ and $\rmd[b_i,b_j]$ are thus bounded by $C \ell_N t^{\delta/2}F_{ij}$. The mixed brackets with $F_{ij}$ cost at most $Ct^{\delta/2}\sqrt{F_{ij}(F^2)_{ij}}$. After multiplication by $f_{ij}^2$ and summation over $i,j$, Cauchy--Schwarz and \eqref{eq:walk} bound these contributions by $C\ell_N t^{\delta/2}\cD(f)$. Together with the two preceding estimates this proves the first inequality of \eqref{eq:rel}.
\end{proof}

\subsection{Variance in the inverse graph norm}
The variance bound uses the following Fourier estimate to control the contribution from low frequencies of the lattice Laplacian. At $0<t<1$ and for every complex vector $v$,
\begin{equation}\label{eq:onesplit}
    t\,v^*\Lambda^+v
    \lesssim t^{1/2}\|v\|_2^2+t^{1+(d-2)/4}\|v\|_1^2.
\end{equation}
Indeed, the multiplier times $t$ is $O(\sqrt t)$ for $|q|>t^{1/4}$. On the remaining nonzero frequencies a normalized Fourier coefficient is bounded by $\|v\|_1/\sqrt N$, and $N^{-1}\sum_{0<|q|\le r}|q|^{-2}\lesssim r^{d-2}$ by summing dyadic shells when $d>2$. The sum is empty below the first frequency. This proves the estimate uniformly in the volume.

\begin{proof}[Proof of the second inequality in Proposition~\ref{prop:rel}]
For real $f$ we estimate $\sum_a\|\cX^{1/2}M_af\|_2^2$. Writing $M_a=M_a^b+M_a^F$ according to which factor in $b_i b_jF_{ij}$ contributes the martingale differential, the squared triangle inequality reduces the proof to two estimates.

For the variation of $b$, orient the edges by $i<j$ and put $(\nabla f)_{ij}=(b_i b_j F_{ij})^{1/2}f_{ij}$. Then $\cD=\nabla^*\nabla$ and the coefficient is
\[
    M_a^{b}=\nabla^*\Diag_{i<j}\!\left(\frac{\beta_{ia}}{b_i} +\frac{\beta_{ja}}{b_j}\right)\nabla.
\]
Since $\nabla\cX\nabla^*$ is an orthogonal projection, summing the squared norms gives at most $Ct^\delta\cD(f)$ by the bound on $\beta$.

For the variation of $F$, first write the martingale part of the graph applied to $f$ as a sum of multiples of the martingale parts of $F_{ij}$, with coefficients $b_ib_j f_{ij}$ in row $i$. Before applying $U$ in the noise index and taking the real part, we obtain the vectors
\begin{equation}\label{eq:noisevec}
    v_x(i)=-2b_i h_{ix} Y_{ix},\qquad Y_{ix}=\sum_j \overline{Z_{ij}}b_j h_{jx},\qquad Z=[\Diag f,h].
\end{equation}
Indeed $(M_a^F f)_i=\Re\sum_x U_{xa}v_x(i)$ by \eqref{eq:df}. As $\cX$ is real, the squared norm summed in $a$ is bounded by $\|U\|^2\sum_x v_x^*\cX v_x$. Apply \eqref{eq:zi} to $Z_i h B\overline{Z_{i\cdot}}^{\mathsf T}$ for each row $i$. By symmetry of $h$ this gives
\begin{equation}\label{eq:v2}
    \sum_x\|v_x\|_2^2
    \lesssim\max_i\|Z_i h\|^2\|Z\|_{\HS}^2
    \lesssim t^{\delta/2}\cD(f).
\end{equation}
On the other hand Cauchy--Schwarz in $i$ gives
\[
    \sum_x\|v_x\|_1^2
    \lesssim\sum_x\Big(\sum_i F_{ix}\Big)\Big(\sum_i|Y_{ix}|^2\Big)
    \lesssim\|\overline Z B h\|_{\HS}^2\lesssim t^{-1}\cD(f).
\]
By \eqref{eq:ref}, \eqref{eq:xinit} and \eqref{flow:stop}, $\cX\preceq C(I_N+t\Lambda^+)$ since $t=e^{-\ell}t_0$. Thus \eqref{eq:onesplit} and \eqref{eq:v2} give
\[
    \sum_x v_x^*\cX v_x\lesssim
    \left(t^{\delta/2}+t^{(d-2)/4}\right)\cD(f)
    \lesssim t^{\delta/2}\cD(f).
\]
This proves the claim. The restriction $d>2$ is used here through the positive exponent $(d-2)/4$.
\end{proof}

\section{Completion of the local law}\label{flow:close}

The estimates of Section~\ref{flow:stopping} improve the first two bounds in \eqref{flow:stop}. We verify the remaining two bounds in turn. First, Proposition~\ref{prop:rel} allows us to compare $\cX$ with $\cX_{\rm ref}$. Second, the upper bound on $\cX$ gives a strict improvement in the estimate of the three-step weight $(F^3)_{ii}$, which controls the drift and quadratic variation of $\cH_i$.

\subsection{Inversion and a fixed normalization}
The null space of $\cD$ is fixed. It\^o inversion on $\one^\perp$ gives
\begin{align}
    \rmd\cX&=(-\cX+Q B^{-2}Q+E_X)\rmd\ell -\sum_a\cX M_a\cX\,\rmd W_a,\label{eq:xit}\\
    E_X&=-\cX E_D\cX+\cX\Big(\sum_a M_a\cX M_a\Big)\cX,\qquad \pm E_X\preceq C \ell_N t^{\delta/2}\cX . \label{eq:xerror}
\end{align}
The second term in $E_X$ is the It\^o correction for inversion. The bound on $E_X$ follows from Proposition~\ref{prop:rel} and $\cX\cD\cX=\cX$.

The natural normalization for the martingale depends on time. To avoid differentiating it, we freeze the normalizing matrix at the right endpoint of each unit interval. Define on $\one^\perp$ the increasing deterministic family
\[
    T_\ell^{\rm ref}=e^\ell\cX_{\rm ref}(\ell)
    =\cX_0+(e^\ell-1)p_*^{-2}Q .
\]
Fix an integer $1\le k\le\lceil\ell_*\rceil$. With the deterministic matrix $J=(T_k^{\rm ref})^{-1/2}$, we apply \eqref{eq:xit} to $J e^\ell(\cX-\cX_{\rm ref})J$ on $[0,k\wedge\ell_{\rm stop}]$. The terms linear in $\cX-\cX_{\rm ref}$ cancel. By \eqref{flow:stop}, the norm of $QB^{-2}Q-p_*^{-2}Q$ is $O(\lambda^{0.008})$. Its integrated contribution after normalization is still $O(\lambda^{0.008})$, since $(e^k-1)\|J\|^2\le p_*^2$. The order bound $e^\ell\cX\preceq2 T_k^{\rm ref}$ and \eqref{eq:xerror} control the other integrated drift by $O(\ell_N\lambda^{0.010})$. This order bound also gives $\|e^{\ell/2}J\cX^{1/2}\|\le\sqrt2$. Taking the product in the opposite order with its adjoint and conjugating by $\cX^{1/2}$ yields $e^\ell\cX J^2\cX\preceq2\cX$. Thus the noise satisfies
\[
    \sum_a\big(Je^\ell\cX M_a\cX J\big)^2 \preceq 2e^\ell J\cX\Big(\sum_a M_a\cX M_a\Big)\cX J \preceq C t^{\delta/2} I .
\]
The integrated bracket is $O(\lambda^{0.010})$. By Lemma~\ref{lem:mg}, with overwhelming probability the normalized martingale has norm at most $\lambda^{0.004}$ for all these intervals, since there are only $O(1+|\log\lambda|)$ choices of $k$. For $\ell\in[k-1,k]$ we have $T_k^{\rm ref}\preceq C T_\ell^{\rm ref}$ by $\cX_0\succeq cQ$. Undoing the normalization on each such interval gives, uniformly up to $\ell_{\rm stop}$,
\begin{equation}\label{eq:ximprove}
    \cX\simeq_{C\lambda^{0.004}}\cX_{\rm ref}
\end{equation}
with overwhelming probability. This strictly improves the third bound in \eqref{flow:stop}.

\subsection{The three-step return and the fourth-power barrier}
The argument for $\cH_i$ uses only the original stopping conditions. In particular, it does not require the stronger bounds \eqref{eq:ri} and \eqref{eq:ximprove}. Up to $\ell_{\rm stop}$ we have
\[
    \cX\preceq (1+C(\lambda^{0.003}+t_0^\kappa))p_*^{-2}Q+Ct\Lambda^+
\]
by \eqref{eq:ref} and \eqref{eq:xinit}. We invert on $\one^\perp$ using $(1+x)^{-1}\ge1-x$ for $x\ge0$. Since $B,P=p_*I_N+O(\lambda^{0.008})$ and $\|F\|\lesssim1$, the identity $BFB=BP-\cD$ gives
\begin{equation}\label{eq:fupper}
    F\preceq I_N-Q+C(\lambda^{0.003}+t_0^\kappa)I_N+Ct\Lambda^+ .
\end{equation}
Explicitly, inversion gives $\cD\succeq p_*^2 Q-C(\lambda^{0.003}+t_0^\kappa)Q-Ct\Lambda^+$, and we replace $BFB$ by $p_*^2F$ at an additive $O(\lambda^{0.008})$ operator cost. This order of operations avoids commuting a random diagonal through $\Lambda^+$.

Testing \eqref{eq:fupper} on $F e_i$ produces the three-step return $(F^3)_{ii}$. The vector $F e_i$ has bounded $\ell^1$ norm and squared $\ell^2$ norm $\cH_i\le A_t$. By \eqref{eq:onesplit},
\begin{align}
    (F^3)_{ii}
    &\lesssim N^{-1} +(\lambda^{0.003}+t_0^\kappa+t^{1/2})A_t+t^{1+(d-2)/4}
    \lesssim \lambda^{0.0001} A_t .\label{eq:three}
\end{align}
In the final step $N^{-1}\le\eta^{1+\delta+\kappa}\lesssim t^{1+\delta+\kappa}$, $t\le t_0\lesssim\lambda^2$, $2\kappa=0.0001$ and $(d-2)/4>\delta+\kappa$. In particular the three-step weight is smaller by a factor of order $\lambda^{0.0001}$ than the a priori estimate $(F^3)_{ii}\lesssim A_t$ in \eqref{eq:zi}.

It\^o's rule for $\cH_i=\sum_j F_{ij}^2$ and \eqref{eq:df} give
\begin{align}
    \bd\,\cH_i
    &\le -2\cH_i+C(F^3)_{ii} +C\cH_i^{3/4} t^{-1/4}\sqrt{A_t}\,\ell_N,\label{eq:hdrift}\\
    \frac{\rmd[\cH_i]}{\rmd\ell}&\lesssim\cH_i(F^3)_{ii}.\label{eq:hbr}
\end{align}
Here $\bd$ denotes the coefficient of $\rmd\ell$ in the finite-variation part. In the identity
\[
    \rmd\cH_i=2\sum_j F_{ij}\,\rmd F_{ij}+\sum_j\rmd[F_{ij}],
\]
the contraction and the scalar brackets are both controlled by $\sum_j F_{ij}(F^2)_{ij}=(F^3)_{ii}$. The row of $hCh$ has $\ell^\infty$ norm at most $C \ell_N\sqrt{A_t}$ and $\ell^2$ norm at most $C \ell_N\sqrt{A_t/t}$. Thus H\"older's inequality and interpolation give
\[
    \sum_j |h_{ij}|^3 |(hCh)_{ij}|
    \le \cH_i^{3/4}\|(hCh)_{i\cdot}\|_4
    \lesssim\cH_i^{3/4} \ell_N\sqrt{A_t}\,t^{-1/4}.
\]
For the bracket of $\cH_i$, the noise vector before applying $U$ has entries $-4\sum_j F_{ij}\overline{h_{ij}}h_{ix}h_{xj}$. This is $-4Z_i h Z_i$ applied to the vector with entries $F_{ij}\overline{h_{ij}}/h_{ij}$, defined as zero at a zero denominator. Its squared input norm is $\cH_i$ and $\|Z_i h Z_i\|_{\HS}^2=(F^3)_{ii}$. Taking real parts and mixing by $U$ preserves \eqref{eq:hbr} up to a constant.

In particular, dividing the last term of \eqref{eq:hdrift} by $A_t$ costs at most $C \ell_N(A_t/t)^{1/4}$. Since $\partial_\ell A_t=-(1+\delta)A_t$, the ratio $Y_i=\cH_i/A_t$ has drift at most
\[
    -(1-\delta)Y_i+C\lambda^{0.0001}+C \ell_N t^{\delta/4}
\]
and bracket rate $O(\lambda^{0.0001})$ by \eqref{eq:three}. The horizon is logarithmic and $Y_i(0)=o(1)$ uniformly. The positive part of the drift therefore integrates to $o(1)$. Applying Lemma~\ref{lem:mg} with threshold $1/4$ and taking a union bound over the rows gives $\max_i\sup_{\ell\le\ell_{\rm stop}}Y_i\le1/2$ with overwhelming probability. More precisely, the failure probability is bounded by $C N\exp(-c\lambda^{-0.0001}/(1+|\log\lambda|))$, since the threshold in this application is fixed.

Together with \eqref{eq:ri}, the estimate for $\|K\|$ following \eqref{eq:kito}, and \eqref{eq:ximprove}, this improves all four bounds in \eqref{flow:stop} simultaneously. By continuity $\ell_{\rm stop}=\ell_*$ and all four inequalities remain strict up to and including the endpoint, with overwhelming probability.

\subsection{Endpoint and uniformity}
At $\ell_*$ we have $t=\tau$, $B=p_*I_N$, $g=G$ and $K=\tau(G\circ G)$. This proves \eqref{eq:diaglaw} by \eqref{eq:ri}, \eqref{eq:inputs} and the estimate for $\|K\|$. On $\one^\perp$,
\[
    \cX_{\rm ref}(\ell_*)=p_*^{-2}
    \left[(1-R)I_N+R(I_N-F_0)^{-1}\right].
\]
For a nonzero grid frequency put $f=\widehat F_0(q)$. The inverse of the matrix in square brackets has multiplier
\begin{equation}\label{eq:gapendpoint}
    \frac{1-f}{R+(1-R)(1-f)}=1-\widehat\cK(q).
\end{equation}
Both graph forms vanish on constants, so \eqref{eq:ximprove} implies the relative assertion of \eqref{eq:kernel}. Since $\|\cK\|\le1$, the absolute operator error for $\cD_{\rm end}$ is $O(\lambda^{0.004})$. Using $\cD_{\rm end}=p_*\Diag(\Im G_{xx})-p_*^2F_{\rm end}$ and \eqref{eq:ri} proves the operator assertion. The stopped trace estimate now gives \eqref{eq:tested} at each fixed parameter.

The probability estimates so far are uniform in the deterministic choice of a single $(E,\eta)$. All the endpoint matrices are functions of the same $H$. For the simultaneous estimates we first enlarge $I$ slightly within the allowed open set. The free scalar contraction proved in Proposition~\ref{free-init} gives polynomial Lipschitz bounds on $m$ there by implicit differentiation. The resolvent bound $\eta_{\min}^{-1}$ gives a Lipschitz constant $\eta_{\min}^{-2}$ for $G$. With $N,\eta_{\min}^{-1},R^{-1}$ polynomially bounded and $\|[I_N-(1-R)F_0]^{-1}\|\le R^{-1}$, all expressions in \eqref{eq:diaglaw}--\eqref{eq:tested} have polynomial Lipschitz constants. Moreover on $\one^\perp$, \eqref{eq:gapendpoint} and \eqref{free-gap} give $I_N-\cK\succeq cL^{-2}Q$. We can thus choose a deterministic net of polynomial cardinality with interpolation error $o(\lambda^{0.008}L^{-2})$ in each expression. This suffices even for the relative inequality, since both graph forms annihilate constants. A union bound over the net and the prescribed tests preserves overwhelming probability. The strict margins in the exponents absorb the interpolation errors. It remains to establish the deterministic estimates \eqref{eq:inputs}--\eqref{eq:xinit}.

\section{Free initial data and the diffusion coefficient}\label{free-section}

We use normalized Haar measure $\rmd k$ on $(\R/2\pi\Z)^d$ and write $\langle\cdot\rangle_L$ for the mean on the momentum grid $\mathcal P_L=(2\pi/L)\Z^d\bmod 2\pi$. We take representatives in $[-\pi,\pi)^d$. Throughout this section $d\ge3$, $L\lambda^2\to\infty$ and $I$ is a compact subset of $(-2d,2d)\setminus\{0\}$. Write $\rho$ for the density of $\eps(k)=2\sum_j\cos k_j$ under Haar measure and $b(E)=\pi\rho(E)$. The positive lattice Laplacian $\Lambda=2dI-\Delta_L$ has symbol $4\sum_j\sin^2(q_j/2)$, and $Q=I_N-N^{-1}\one\one^{\mathsf T}$ projects off the constants.

\begin{proposition}[Free initial data]\label{free-init}
Uniformly for $E\in I$ and $0\le\eta\le C_0\lambda^2$, with $C_0$ fixed, the equation
\[
    m=\big\langle(\eps(k)-E-i\eta-\lambda^2m)^{-1}\big\rangle_L
\]
has a unique solution in the open upper half-plane for all sufficiently small $\lambda$. It satisfies $|m|\le C$ and $p_*=\Im m=b(E)+o(1)\asymp1$. Put
\[
    t=t_0=\lambda^2+\eta/p_*,\qquad E_*=E-\eta\,\Re m/p_*,
    \qquad M=(H_0-E_*-tm)^{-1},\qquad h_0=\sqrt t\,M .
\]
Then $F_0=|h_0|^{\circ2}$ is symmetric and stochastic. For $K_0=h_0\circ h_0$ and $\cX_0=p_*^{-2}(I_N-F_0)^+$ we have
\begin{align}
    \|K_0\|&\le C\sqrt t\log(2/t)+C/(Lt),
    &\max_x\sum_y|(h_0)_{xy}|^4&=o(t^{1.01}),\label{free-rows}\\
    1-\widehat F_0(q)&\asymp\min\{1,|q|^2/t^2\}
    &&(q\ne0),\label{free-gap}\\
    \cX_0&\preceq (1+t^{0.00005})p_*^{-2}Q+Ct\Lambda^+ . \label{free-inverse}
\end{align}
\end{proposition}

\begin{proof}
We first solve the scalar equation. The multipliers of $K_0$ and $F_0$ involve two resolvents whose imaginary parts have the same sign and opposite signs, respectively. We treat these products separately before estimating the fourth powers and the gap.

\paragraph{The limiting Stieltjes transform.}
Write $A_w(k)=(\eps(k)-w)^{-1}$ for $\Im w>0$ and $m_\infty(w)=\int A_w(k)\rmd k$. The integral representation
\[
    J_0(s)=\frac1{2\pi}\int_{-\pi}^{\pi}e^{is\cos u}\rmd u
    \qquad\text{gives}\qquad |J_0(s)|\le C(1+|s|)^{-1/2}.
\]
Indeed, for $|s|\ge1$ we remove neighborhoods of radius $|s|^{-1/2}$ of the two stationary points on the circle and integrate by parts on the remaining arcs. Both the boundary terms and the integral of the derivative of $(s\sin u)^{-1}$ are $O(|s|^{-1/2})$. Consequently $J_0(2s)^d$ is integrable, so Fourier inversion gives a bounded continuous density $\rho$. Moreover
\[
    m_\infty(w)=i\int_0^\infty e^{isw}J_0(2s)^d\rmd s,\qquad \sup_{\Im w\ge0}|m_\infty(w)|\le C,\qquad
    |m_\infty'(\alpha+i\nu)|\le C\nu^{-1/2}\quad(0<\nu\le1).
\]
The derivative bound follows by integrating $Cs e^{-\nu s}(1+s)^{-d/2}$. For $w,w'$ in the closed upper half-plane, integrating $C\min\{s|w-w'|,2\}(1+s)^{-d/2}$ gives a modulus of continuity $C|w-w'|^{1/2}$. The boundary imaginary part equals $b(E)$ by the Poisson kernel formula. Every interior level contains the regular point $(\theta,\ldots,\theta)$ with $2d\cos\theta=E$. A coarea chart about that point gives a positive lower bound for the density on a neighborhood of $E$. Thus $\inf_{E\in I}b(E)>0$, including when $I$ contains critical values.

\paragraph{The discrete fixed-point equation.}
We compare the momentum grid with the continuum torus. For $w=\alpha+i\nu$ with $\nu\asymp\lambda^2$, the Lipschitz bound on $\eps$ gives
\begin{equation}\label{free-cell}
    \frac{A_w(k')}{A_w(k)}=1+O((L\nu)^{-1})
    \qquad (|k'-k|\le 2\pi\sqrt d/L).
\end{equation}
Bounded density gives $\int|A_w|^j\rmd k\le C_j\nu^{1-j}$ for $j>1$. On each grid cell, the resolvent identity gives $A_w(k')-A_w(k)=(\eps(k)-\eps(k'))A_w(k')A_w(k)$. By \eqref{free-cell} the difference is $O(L^{-1}|A_w(k)|^2)$, and the corresponding difference for the squares is $O(L^{-1}|A_w(k)|^3)$. This bounds the quadrature errors for $A_w$ and $A_w^2$ by $C/(L\nu)$ and $C/(L\nu^2)$ respectively. Since $\inf_{E\in I}b(E)>0$, we can choose a fixed closed rectangle in the open upper half-plane containing all $m_\infty(E+i0)$, $E\in I$, in its interior. For $r$ in this rectangle and $w=E+i\eta+\lambda^2r$, the map $r\mapsto\langle A_w\rangle_L$ differs from $m_\infty(E+i0)$ by $O(\lambda+(L\lambda^2)^{-1})$. The absolute value of the derivative with respect to $r$ is at most
\[
    \lambda^2\big(|m_\infty'(w)|+C/(L\nu^2)\big)
    \lesssim \lambda+(L\lambda^2)^{-1}.
\]
For small $\lambda$ the map thus takes the rectangle into itself and is a strict contraction there. Its fixed point satisfies the asserted estimates.

For any solution with $\Im m>0$, set $w=E+i\eta+\lambda^2m$. Taking imaginary parts gives $\lambda^2\langle|A_w|^2\rangle_L=\lambda^2\Im m/\Im w\le1$. Two distinct solutions would give $1=\lambda^2\langle A_{w_1}A_{w_2}\rangle_L$ by subtraction. Equality in Cauchy--Schwarz would force $A_{w_1}$ proportional to $\overline{A_{w_2}}$ on the grid. Since $\eps$ takes at least two distinct values, this implies $w_1=\overline{w_2}$, which is impossible.

Now $w=E_*+tm=\alpha+i\nu$ with $\alpha=E+O(\lambda^2)$, $\nu=tp_*\asymp t\asymp\lambda^2$. Write $A=A_w$. The imaginary part identity and the Fourier transform of the entrywise products give
\begin{equation}\label{free-symbols}
    \begin{aligned}
    t\langle|A|^2\rangle_L&=1,\\
    \widehat F_0(q)&=t\langle A(k)\overline{A(k+q)}\rangle_L,\qquad \widehat K_0(q)=t\langle A(k)A(k+q)\rangle_L .
\end{aligned}
\end{equation}

Here we used evenness of $\eps$. In particular $F_0$ is symmetric stochastic, with real symbol of modulus at most one.

\paragraph{Two resolvents with the same sign of the imaginary part.}
We prove for $|\alpha|\ge c_I>0$, $0<\nu\le1$, and all $q$ that
\begin{equation}\label{free-same}
    \left|\int A_{\alpha+i\nu}(k) A_{\alpha+i\nu}(k+q)\rmd k\right|
    \le C\nu^{-1/2}\log(2/\nu).
\end{equation}
We interpolate the denominators $x=\eps(k)-\alpha-i\nu$ and $y=\eps(k+q)-\alpha-i\nu$ using $1/(xy)=\int_0^1((1-u)x+uy)^{-2}\rmd u$. The interpolated dispersion is $2\sum_j c_j\cos(k_j+\phi_j)$, where $c_j=|1-u+ue^{iq_j}|\ge |1-2u|$. If all $c_j<c_I/(4d)$, the interpolated denominator has modulus at least $c_I/2$. In the other case we apply the Laplace representation of the inverse square and the bound on $J_0$ in each coordinate. At least one amplitude is bounded below by $c_I/(4d)$ and each remaining amplitude is at least $|1-2u|$. Thus the absolute value of the integral in $k$ is bounded by
\[
    C\int_0^\infty s e^{-\nu s}(1+s)^{-1/2} (1+|1-2u|s)^{-(d-1)/2}\rmd s .
\]
The integral in $u$ of the last factor is bounded by $C\log(2+s)/(1+s)$ since $d\ge3$. Integrating first in $u$ and then rescaling $s$ by $\nu^{-1}$ proves \eqref{free-same}. By \eqref{free-cell}, the error in replacing the grid product in $\widehat K_0$ by the integral, including its prefactor $t$, is at most
\[
    \frac{Ct}{L\nu}\int |A(k) A(k+q)|\rmd k\le \frac{C}{Lt}
\]
by Cauchy--Schwarz. Taking the supremum of the multiplier proves the first bound of \eqref{free-rows}.

\paragraph{Two resolvents with opposite signs.}
For $q\ne0$ we claim
\begin{equation}\label{free-opposite}
    \nu\left|\int A_{\alpha+i\nu}(k) \overline{A_{\alpha+i\nu}(k+q)}\rmd k\right|
    \le C\log(2/\nu)\min\{1,\sqrt{\nu/|q|}\}.
\end{equation}
Indeed the two Laplace integrals with times $u,v\ge0$ have a factor $e^{-\nu(u+v)+i\alpha(u-v)}$. After integration in $k$ the other factor is
\[
    \prod_{j=1}^d J_0\!\left(2\sqrt{ (u-v)^2\cos^2(q_j/2)+(u+v)^2\sin^2(q_j/2)}\right).
\]
Absolute convergence before integration in $k$ justifies this step. With $s=u+v$ and $r=u-v$, each radical is at least $|r|$, and one is at least $c|q|s$. The remaining $d-1$ factors are bounded in product by $C(1+|r|)^{-(d-1)/2}$, whose integral over $|r|\le s$ is at most $C\log(2+s)$. Thus the left side of \eqref{free-opposite} is bounded by
\[
    C\nu\int_0^\infty e^{-\nu s}(1+|q|s)^{-1/2}\log(2+s)\rmd s.
\]
Rescaling $s$ by $\nu^{-1}$ and using either $1$ or $(|q|s)^{-1/2}$ for the middle factor gives \eqref{free-opposite}.

\paragraph{Fourth powers when $Lt\to\infty$.}
An additive error of order $(Lt)^{-1}$ would be too large for the fourth-power estimate when $Lt$ diverges slowly. We transfer a bound for the integral of the absolute product to the grid by multiplicative comparison. Put $\omega=t^{11/12}$. Where either $|\eps(k)-\alpha|$ or $|\eps(k+q)-\alpha|$ exceeds $\omega$, Cauchy--Schwarz and $\int_{|\eps-\alpha|>\omega}|A|^2\rmd k\le C/\omega$ bound the contribution to $t\int|A(k)A(k+q)|\rmd k$ by $C\sqrt{t/\omega}$. On the remaining set we use $|A(k)|\le C(\omega/t)\Im A_{\alpha+i\omega}(k)$ and the same estimate at $k+q$. Positivity allows us to extend the integral of the product of the two imaginary parts to the whole torus. By $2\Im u\,\Im v=\Re(u\bar v-uv)$, \eqref{free-same} and \eqref{free-opposite}, for $|q|\ge\sqrt t$ this contribution is at most
\[
    C\frac{\omega}{t}
    \left(\sqrt{\omega/|q|}+\sqrt\omega\right)\log(2/\omega)
    \le Ct^{1/8}\log(2/t).
\]
The first contribution is $O(t^{1/24})$. Applying \eqref{free-cell} to the absolute product gives
\begin{equation}\label{free-high}
    \sup_{|q|\ge\sqrt t}|\widehat F_0(q)|\le Ct^{1/24}.
\end{equation}
Taking the absolute value in \eqref{free-symbols}, then averaging in $q$ and applying \eqref{free-cell} and the density bound gives
\[
    \langle|\widehat F_0|\rangle_L\le t\langle|A|\rangle_L^2
    \le Ct\log^2(2/t).
\]
The fraction of frequencies below $\sqrt t$ is $O(t^{d/2})$ since $Lt\to\infty$. Splitting Parseval's identity at this cutoff gives
\[
    \sum_y|(h_0)_{xy}|^4=\langle|\widehat F_0|^2\rangle_L
    \le Ct^{d/2}+Ct^{1+1/24}\log^2(2/t)=o(t^{1.01}).
\]

\paragraph{The gap at the first grid frequency and above.}
By \eqref{free-symbols} and the resolvent identity,
\begin{equation}\label{free-difference}
    1-\widehat F_0(q)
    =\frac t2\big\langle |\eps(k+q)-\eps(k)|^2 |A(k)|^2|A(k+q)|^2\big\rangle_L .
\end{equation}
Using $|A|\le C/t$, $t\langle|A|^2\rangle_L=1$ and boundedness of the symbol gives the upper bound in \eqref{free-gap}. For the lower bound we exhibit a patch of the energy surface on which the directional derivative along $q$ is uniformly positive. Let $e=q/|q|$ and choose $\sigma_j\in\{-1,1\}$ with $\sigma_je_j=-|e_j|$. At $k_j^\sigma=\sigma_j\arccos(\alpha/(2d))$ we have $\eps(k^\sigma)=\alpha$ and $e\cdot\nabla \eps(k^\sigma)\ge c\sum_j|e_j|\ge c$. Each component of the gradient also has modulus bounded below. These bounds hold with smaller constants in a ball of fixed radius, uniformly for $\alpha$ in a compact subinterval of the open band. In the concentric ball of half that radius the set $|\eps(k)-\alpha|\le t$ contains at least $ctN$ grid points. Indeed, in the ball of one quarter the radius, solving in the first coordinate over a fixed transverse box gives volume at least $ct$ for $|\eps(k)-\alpha|\le t/2$. The grid corners of cells meeting this smaller set satisfy the two larger cutoffs because $L^{-1}=o(t)$.

For $|q|$ below a fixed positive constant, the segment from any such grid point to $k+q$ stays in the original ball. Thus $|\eps(k+q)-\eps(k)|\ge c|q|$, $|A(k)|\ge c/t$ and $|A(k+q)|\ge c/(t+|q|)$. Their contribution to \eqref{free-difference} is at least $c|q|^2/(t+|q|)^2$. For larger frequencies \eqref{free-high} applies. This proves \eqref{free-gap}, so only constants lie in the kernel of $I_N-F_0$. For $|q|\ge\sqrt t$, \eqref{free-high} implies $(1-\widehat F_0(q))^{-1}\le 1+t^{0.00005}$ for small $t$. For $0<|q|<\sqrt t$ the inverse is bounded by $C(1+t^2/|q|^2)\le Ct/|q|^2$. Since $\widehat\Lambda(q)\asymp|q|^2$ and both pseudoinverses vanish at zero, these estimates give \eqref{free-inverse}.
\end{proof}

\subsection{The long-wavelength limit}\label{flow:longwave}
At regular energies recall that $\langle\cdot\rangle_E$ denotes the coarea average with measure $\rho(E)^{-1}\delta(\eps(k)-E)\rmd k$. We use
\[
    D(E)=\frac{\langle\nabla\eps\,\nabla\eps^{\mathsf T}\rangle_E}{2b(E)},
    \qquad r_T=\frac{\sqrt T}{\lambda}.
\]
Sign changes and permutations of the coordinates imply that $D(E)$ is a scalar multiple of the identity. The scalar is strictly positive by regularity, uniformly on compact sets of regular energies.

\begin{lemma}[The diffusion pole]\label{free-pole}
Restrict $E$ to a compact subset of the regular energies in $I$. Under the hypotheses of Proposition~\ref{free-init}, uniformly for $0<|q|=o(t_0)$ and $e=q/|q|$,
\begin{equation}\label{free-exp}
    1-\widehat F_0(q)=\frac{|q|^2}{4t_0^2 b(E)^2}
    \left(\langle(e\cdot\nabla\eps)^2\rangle_E+o(1)\right).
\end{equation}
For fixed $v>0$, $K<\infty$, take $\eta=v/(2T)$ with $\lambda^2T\to\infty$ and $T\le C\lambda^2L^2$. Let $\Pi_{T,K}$ project onto the plane waves with $r_T|q|\le K$ and let $\mathcal B_{E,v,T}$ be the Fourier multiplier with symbol $b(E)v/(v+r_T^2q^{\mathsf T}D(E)q)$. On the event of Theorem~\ref{th:law},
\begin{equation}\label{eq:poleop}
    \left\|\left(\eta|G(E+i\eta)|^{\circ2}-\mathcal B_{E,v,T}\right) \Pi_{T,K}\right\|=o(1).
\end{equation}
The estimate is uniform in $E$ as above and in observation windows on which the two bounds on $T$ hold uniformly.
\end{lemma}

\begin{proof}
To keep a relative error even at the first nonzero frequency, we factor $|q|^2$ out of \eqref{free-difference} before passing to the continuum. The squared difference quotient is $(e\cdot\nabla \eps(k))^2+O(|q|)$ and $|A(k+q)|^2/|A(k)|^2=1+O(|q|/\nu)$, with $\nu=t_0p_*$. The mean of $\nu^3|A|^4$ is bounded by \eqref{free-cell} and the density bound. For $V_e(k)=(e\cdot\nabla \eps(k))^2$ the same cell comparison and the uniform Lipschitz bound on $V_e$ give
\[
    \big\langle \nu^3|A|^4 V_e\big\rangle_L
    =\int \nu^3|A|^4 V_e\rmd k+O((L\nu)^{-1}+L^{-1})
    =\tfrac12 b(E)\langle V_e\rangle_E+o(1).
\]
Indeed, the weighted density $\rho(x)\langle V_e\rangle_x$ is uniformly continuous in $(x,e)$ on a compact regular neighborhood of the energies in question by coarea in finitely many charts. Outside this neighborhood the integral is $O(\nu^3)$. Within it, we use $\alpha=E+O(\lambda^2)$ and the fact that $\nu^3(x^2+\nu^2)^{-2}$ concentrates at zero with total mass $\pi/2$. Multiplying by $t_0|q|^2/(2\nu^3)$ and using $p_*=b(E)+o(1)$ proves \eqref{free-exp}.

In the stated time window $\eta=o(\lambda^2)$ and $(\lambda^2L^2)^{1.01005}/N=\lambda^{2.0201}L^{2.0201-d}\to0$. Consequently $T\eta_{\min}\to0$ and $\eta/\eta_{\min}=v/(2T\eta_{\min})\to\infty$, so the widths lie in the domain of Theorem~\ref{th:law}. Now $t_0\sim\lambda^2$, $R=\eta/(p_*t_0)=o(1)$ and $|q|/t_0\le CK/\sqrt{\lambda^2T}=o(1)$ on the projected modes. For each nonzero such mode \eqref{free-exp} yields
\begin{equation}\label{free-ratio}
    \frac{1-\widehat F_0(q)}{R}
    =\frac{r_T^2 q^{\mathsf T}D(E)q}{v}\,(1+o(1)).
\end{equation}
The relative error is uniform even when $r_T|q|\to0$. With $f=\widehat F_0(q)$ the multiplier of $\cK$ is
\[
    \frac{Rf}{1-(1-R)f}=\frac{f}{f+(1-f)/R}
    =\frac{v}{v+r_T^2 q^{\mathsf T}D(E)q}+o(1),
\]
and it equals one exactly at $q=0$. The norm of the difference of the projected multipliers $p_*\cK$ and $\mathcal B_{E,v,T}$ is therefore $o(1)$. By \eqref{eq:kernel} the cost of replacing $p_*\cK$ by $\eta|G|^{\circ2}$ is at most $Cp_*\lambda^{0.002}$, which proves \eqref{eq:poleop}.
\end{proof}

\addtocontents{toc}{\protect\tocgroup{II. The position law at fixed times}}
\section{From the local law to the heat profile in mean square}\label{site-section}

The local law estimates the squared entries of the resolvent, whereas our goal is to estimate the squared entries of the propagator at a given time. We first make this passage in operator norm on a subspace of low spatial frequencies. The key observation is that the evolution of diagonal observables is a compression of a unitary group on the space of matrices. Positivity of its spectral measure controls the error when we remove a cutoff in temporal frequency.

Throughout Sections~\ref{site-section}--\ref{sec:hpinv}, we allow $T$ to be comparable to the Thouless time. More precisely, $T=T_\lambda$ is deterministic, $\lambda^2 T\to\infty$ and $T\le C\Th$. Recall $r_T=\sqrt T/\lambda$ and $U_v=e^{-ivH}$. The subscript in $U_v$ distinguishes the propagator from the matrix $U$ in the stochastic equation of Section~\ref{flow:char}.

Let $e_q(x)=N^{-1/2}e^{iq\cdot x}$, where $q$ ranges over the representatives of the reciprocal lattice in $[-\pi,\pi)^d$. For $K<\infty$, let $\Pi_{T,K}$ denote the orthogonal projection onto the span of the $e_q$ with $r_T|q|\le K$. Define the deterministic operator $C_{s,T}$ by
\[
    C_{s,T}e_q=c_{s,T}(q)e_q,\qquad c_{s,T}(q)=\int_{-2d}^{2d} e^{-s\alpha_T(E,q)}\rho(E)\,\rmd E,
    \qquad \alpha_T(E,q)=r_T^2 q^{\mathsf T}D(E)q .
\]
Thus the multiplier $c_{s,T}(q)$ is the Fourier transform of the limiting position law \eqref{intro:nu} at frequency $r_T q$. Recall that $\rho(E)\,\rmd E$ is the image of normalized Haar measure under $\eps$. The values of $D$ at the finitely many excluded energies do not affect the integral.

\begin{proposition}[Evolution of low spatial frequencies]\label{site-fixed}
For every fixed $K,S<\infty$,
\begin{equation}\label{site-op}
    \E\sup_{0\le s\le S} \big\|(U_{sT}\circ\overline{U_{sT}}-C_{s,T})\Pi_{T,K}\big\|_{2\to2}^2 \longrightarrow 0 .
\end{equation}
\end{proposition}

\begin{proof}
Fix $v>0$, set $\eta=v/(2T)$ and write $G_E=(H-E-i\eta)^{-1}$. By \eqref{eq:poleop}, on each compact set of regular energies in the open band away from zero we have
\[
    \big\|(\eta |G_E|^{\circ2}-B_{v,T}(E))\Pi_{T,K}\big\|_{2\to2}=o(1),
    \qquad B_{v,T}(E)e_q=b(E)\frac{v}{v+\alpha_T(E,q)}e_q ,
\]
with overwhelming probability. Here $b(E)=\pi\rho(E)$. The projection is on the input side only, so we keep control of the image in the whole space.

\paragraph{The spectral measure of the commutator.}
Equip the space of complex $N\times N$ matrices with the unnormalized Hilbert--Schmidt inner product. The map $\iota\colon f\mapsto\Diag(f)$ embeds $\ell^2(\Z_L^d)$ isometrically into this space, and the commutator $\mathcal L X=HX-XH$ is self-adjoint. Since $e^{-it\mathcal L}X=U_t XU_t^*$, taking the diagonal gives
\[
    \iota^*e^{-it\mathcal L}\iota=U_t\circ\overline{U_t}.
\]
As $H$ is real, $U_{-t}=\overline{U_t}$, so the right side is even in $t$. We may therefore replace $e^{-it\mathcal L}$ by $\cos(t\mathcal L)$ in this compression. For an even bounded Borel function $h$ on $\R$ write $\mathcal A_T(h)=\iota^*h(T\mathcal L)\iota$. With $h_v(\omega)=v^2/(v^2+\omega^2)$ this yields
\begin{equation}\label{site-abel}
    \mathcal A_T(h_v)
    =\int_0^\infty v e^{-vs}(U_{sT}\circ\overline{U_{sT}})\,\rmd s
    =\frac{\eta}{\pi}\int_\R |G_E|^{\circ2}\,\rmd E .
\end{equation}
The first equality follows by integrating the cosine. The second follows from Plancherel applied entrywise to $\mathbf 1_{\{t\ge0\}}e^{-\eta t}e^{-itH}$ and the relation $2\eta T=v$.

For $\alpha>0$ let $\mu_\alpha$ be the Cauchy law with density $\alpha/(\pi(\alpha^2+\omega^2))$ on $\R$, and let $\mu_0=\delta_0$. Define the deterministic Fourier multiplier
\[
    \mathcal C_T(h)e_q
    =\left(\int_{-2d}^{2d}\rho(E)\int_\R h(\omega)\,\rmd \mu_{\alpha_T(E,q)}(\omega)\,\rmd E\right)e_q .
\]
The cosine transform of $\mu_\alpha$ is $e^{-\alpha |s|}$. Thus $\mathcal C_T(\cos(s\,\cdot))=C_{s,T}$ for $s\ge0$ and $\int h_v\,\rmd \mu_\alpha=v/(v+\alpha)$.

\paragraph{Integration over the band.}
Let $0\le\chi\le1$ be smooth and compactly supported in the set of regular nonzero energies in $(-2d,2d)$. Insert $\chi(E)$ into the energy integrals defining $\mathcal A_T(h_v)$ and $\mathcal C_T(h_v)$. After projection on the right by $\Pi_{T,K}$, the difference of these truncated operators converges to zero in probability in operator norm, by integration of \eqref{eq:poleop} against $\chi(E)/\pi$.

The omitted matrix in \eqref{site-abel} is symmetric and entrywise nonnegative. By the Schur test and the Ward identity its norm is bounded by the maximum row sum
\[
    \max_x\left(1-\langle\delta_x, (\mathsf p_\eta*\chi)(H)\delta_x\rangle\right),
    \qquad \mathsf p_\eta(w)=\frac{\eta}{\pi(w^2+\eta^2)} .
\]
This is $1-\int\chi\rho+o_{\Prob}(1)$. Indeed, $\mathsf p_\eta*\chi\to\chi$ uniformly, and the Gaussian tail bound in polynomial volume gives $\|H-H_0\|=o_{\Prob}(1)$. Fourier inversion and Duhamel's formula give $\|\chi(H)-\chi(H_0)\|\le C_\chi\|H-H_0\|$. All diagonal entries of $\chi(H_0)$ equal the same grid average of $\chi(\eps(k))$, which converges to $\int\chi\rho$. The omitted deterministic multiplier has norm at most $1-\int\chi\rho$. Letting $\lambda\downarrow0$ for a fixed $\chi$ and then taking $\int\chi\rho\to1$ proves
\begin{equation}\label{site-resolvent-comparison}
    \big\|(\mathcal A_T(h_v)-\mathcal C_T(h_v))\Pi_{T,K}\big\| \longrightarrow0
    \qquad\text{in probability, for each fixed }v>0 .
\end{equation}

\paragraph{Recovering the time variable.}
Both maps $h\mapsto\mathcal A_T(h),\mathcal C_T(h)$ have norm at most one in the supremum norm. The linear span of the $h_v$ is dense in the even continuous functions vanishing at infinity. Indeed, for distinct $v,w$ the product $h_v h_w$ lies in their span by partial fractions, and squares follow by uniform approximation as $w\to v$. The closed span on $[0,\infty)$ is therefore a self-adjoint algebra separating points and vanishing nowhere, so the claim follows from the Stone--Weierstrass theorem. A finite net argument shows that \eqref{site-resolvent-comparison} extends uniformly to any compact family in this space. In particular it applies to $h_R(\omega)\cos(s\omega)$, $0\le s\le S$, for each fixed $R>0$.

To remove $h_R$, put $\Pi=\Pi_{T,K}$. The isometry and the spectral theorem give
\[
    \sup_{s\ge0}\big\|\mathcal A_T((1-h_R)\cos(s\,\cdot))\Pi\big\|^2
    \le \big\|\Pi(I-\mathcal A_T(h_R))\Pi\big\|,
\]
since $(1-h_R)^2\le 1-h_R$. The deterministic analogue follows from Cauchy--Schwarz for the probability measures defining $\mathcal C_T$. For either map the right side is bounded by
\[
    \int_{-2d}^{2d}\rho(E) \frac{K^2\|D(E)\|}{R+K^2\|D(E)\|}\,\rmd E+o_{\Prob}(1)
\]
by \eqref{site-resolvent-comparison}. The integral tends to zero by dominated convergence as $R\to\infty$. This yields convergence in probability of the supremum in \eqref{site-op}. Both operators in \eqref{site-op} are contractions, so the squared norm is bounded by four. Convergence in expectation follows.
\end{proof}

The next step uses translation invariance to estimate the evolution from an individual site. The operator norm estimate \eqref{site-op} applies to a plane wave, while a point mass contains all frequencies. Averaging the squared error of a single spatial Fourier coefficient over the starting site connects these two initial conditions.

\begin{theorem}[Heat profile at a prescribed site]\label{site-profile}
Fix $s\ge0$ and a deterministic site $y=y_\lambda\in\Z_L^d$. Recall that $[x-y]_L$ denotes the representative of $x-y$ in $[-L/2,L/2)^d$. If $T/\Th\to0$, then for each bounded continuous $g$ on $\R^d$,
\begin{equation}\label{site-euclidean}
    \sum_x g\big([x-y]_L/r_T\big)|(U_{sT})_{xy}|^2 \xrightarrow{L^2(\Prob)}
    \int_{-2d}^{2d}\rho(E)\int_{\R^d}g\,\rmd \mathcal N(0,2sD(E))\,\rmd E .
\end{equation}
If $T/\Th\to\theta\in(0,C]$, the image of $\sum_x|(U_{sT})_{xy}|^2\delta_x$ under $x\mapsto [x-y]_L/L$ on $\R^d/\Z^d$ converges against each continuous test in $L^2(\Prob)$ to the probability measure with Fourier coefficients
\begin{equation}\label{site-periodic}
    \int_{-2d}^{2d}\rho(E) e^{-4\pi^2s\theta\,n^{\mathsf T}D(E)n}\,\rmd E,
    \qquad n\in\Z^d .
\end{equation}
\end{theorem}

\begin{proof}
For a grid frequency $q$, recall that
\[
    \Phi_y(s,q)=\sum_x e^{iq\cdot(x-y)}|(U_{sT})_{xy}|^2.
\]
By symmetry of $U_{sT}$, $\big[(U_{sT}\circ\overline{U_{sT}})e_q\big](y)=e_q(y)\Phi_y(s,q)$. Translation invariance of the disorder law makes the mean squared error independent of $y$. Averaging it over starting sites yields the identity
\begin{equation}\label{site-stationarity}
    \E|\Phi_y(s,q)-c_{s,T}(q)|^2
    =\E\|(U_{sT}\circ\overline{U_{sT}}-C_{s,T})e_q\|_2^2 .
\end{equation}
By \eqref{site-op} this tends to zero uniformly over deterministic choices of $q$ with $r_T|q|\le K$.

When $T/\Th\to\theta>0$, choose $q=2\pi n/L$ for fixed $n\in\Z^d$. Since $r_T^2/L^2=T/\Th$, dominated convergence gives \eqref{site-periodic}. The limiting measure is the projection modulo $\Z^d$ of the mixture of $\mathcal N(0,2s\theta D(E))$ with weight $\rho(E)\,\rmd E$. Trigonometric approximation proves convergence for continuous tests.

When $r_T/L\to0$, first take $g\in C_c^\infty(\R^d)$. Write $h=r_T/L$ and $\widehat g(\xi)=\int e^{-i\xi\cdot z}g(z)\,\rmd z$. Periodizing $g$ with period $1/h$ in each coordinate gives, on the centered cell and for small enough $h$,
\[
    g\big([x-y]_L/r_T\big)
    =h^d\sum_{n\in\Z^d}\widehat g(2\pi h n) e^{2\pi i n\cdot(x-y)/L}.
\]
The sum over $|2\pi h n|>K$ is uniformly small as $K\to\infty$ by rapid decay. For the other terms, $q=2\pi n/L$ has $r_T|q|\le K$ and belongs to the chosen reciprocal cell for small $\lambda$. Minkowski's inequality and \eqref{site-stationarity} allow replacement of $\Phi_y(s,q)$ by $c_{s,T}(q)$ in $L^2(\Prob)$, since $h^d\sum_n|\widehat g(2\pi h n)|$ is bounded. The deterministic terms with $|2\pi h n|>K$ are controlled by the same tail estimate after extending the heat multiplier to all frequencies. Letting $h\to0$ and then $K\to\infty$, the resulting Riemann sums converge to
\[
    \frac{1}{(2\pi)^d}\int_{\R^d}\widehat g(\xi) \int_{-2d}^{2d}\rho(E)e^{-s\xi^{\mathsf T}D(E)\xi}\,\rmd E\,\rmd \xi ,
\]
which is the right side of \eqref{site-euclidean}. Uniform approximation gives the same conclusion for continuous compactly supported tests. For a smooth compact cutoff $0\le\chi\le1$, the error made in replacing a bounded $g$ by $g\chi$ is bounded by $\|g\|_\infty$ times the integral of $1-\chi$ under the spatial law. By unit total mass this last integral converges in $L^2$ to its limiting counterpart. Taking cutoffs increasing to one proves the claim.
\end{proof}

\begin{corollary}[Moment lower bound and the Thouless scale]\label{site-lower}
For a deterministic starting site $y=y_\lambda$, let $M_{2,L}(t,y)$ be as in \eqref{intro:msd}. Recall that
\[
    c_d=2\int_{-2d}^{2d}\rho(E)\Tr D(E)\,\rmd E
    =\frac1\pi\int_{-2d}^{2d}\langle|\nabla\eps|^2\rangle_E\,\rmd E .
\]
For $T/\Th\to0$ and each fixed $s\ge0$,
\begin{equation}\label{site-shortfall}
    \E\left[\left(s c_d-\frac{\lambda^2}{T} M_{2,L}(sT,y)\right)_+^2\right]\to0 .
\end{equation}
In particular, the probability that the normalized moment is below $s c_d-\epsilon$ tends to zero for every $\epsilon>0$. The coordinate version holds with $c_d/d$. If $T/\Th\to\theta\in(0,C]$, then in $L^2(\Prob)$,
\begin{equation}\label{site-wrap}
    \frac{M_{2,L}(sT,y)}{L^2} \longrightarrow \sum_{j=1}^d\int_{-2d}^{2d}\rho(E)
    \left(\frac1{12}+\frac1{\pi^2} \sum_{n=1}^\infty\frac{(-1)^n}{n^2} e^{-4\pi^2s\theta n^2 D_{jj}(E)}\right)\,\rmd E .
\end{equation}
\end{corollary}

\begin{proof}
For $T/\Th\to0$, apply \eqref{site-euclidean} to $g_M(z)=\min\{|z|^2,M\}$. Its limiting integral $m_M$ increases to $s c_d$. The $L^2$ norm of the positive part in \eqref{site-shortfall} is at most $s c_d-m_M$ plus the $L^2$ error for $g_M$. Take $\lambda\downarrow0$ and then $M\to\infty$. Chebyshev's inequality gives the probability bound. The same argument applies to $z_j^2$ by coordinate symmetry. When $T/\Th\to\theta>0$, we use that the squared distance to zero on $\R/\Z$ is continuous with absolutely convergent Fourier series $1/12+\pi^{-2}\sum_{n\ge1}(-1)^n n^{-2}\cos(2\pi n x)$. Applying \eqref{site-periodic} to this series in each coordinate and summing gives \eqref{site-wrap}.
\end{proof}

\section{Estimates for individual rows}\label{sec:hprow}

For a fixed realization, $\|(U_{sT}\circ\overline{U_{sT}}-C_{s,T})e_q\|_2^2$ is the average of $|\Phi_y(s,q)-c_{s,T}(q)|^2$ over $y$. A large error at a single site can have little effect on this average. To pass from the mean-square convergence of Section~\ref{site-section} to a bound that holds at every site with overwhelming probability, we distinguish two time regimes.

At times $T\le\lambda^{-2-0.001}$ we prove concentration directly as a function of the Gaussian potential. At longer times the Lipschitz constant in this argument is too large. We then need an estimate for individual rows of the squared resolvent, valid along the entire flow. We establish it first, since it will enter both the velocity estimate in Section~\ref{sec:velhp} and the comparison at two energies in Section~\ref{sec:mixhp}.

\subsection{A row estimate for prescribed bounded tests}\label{sec:rowlaw}

\begin{lemma}[Bounded tests along the whole characteristic]\label{lem:rowtests}
In the domain of Theorem~\ref{th:law} define
\[
    c=\frac{10^{-5}}{d+1},\qquad \theta=e^{-\ell},\qquad \mathcal R_\ell=\theta F_0[I_N-(1-\theta)F_0]^{-1}.
\]
Let $\mathcal F$ be any deterministic family of polynomially many vectors $f$ satisfying $\|f\|_\infty\le1$. With overwhelming probability,
\begin{equation}\label{eq:rowlaw}
    \sup_{E,\eta}\ \sup_{0\le\ell\le\ell_*} \|(F_\ell-\mathcal R_\ell)f\|_\infty\le\lambda^c
\end{equation}
simultaneously for all $f\in\mathcal F$. At the endpoint, $\mathcal R_{\ell_*}=\cK$.
\end{lemma}

\begin{proof}
Write $\|A\|_{\infty\to\infty}$ for the maximum absolute row sum. We first fix $z=E+i\eta$. The deterministic kernel $\mathcal R_\ell$ is stochastic and satisfies $\partial_\ell \mathcal R_\ell=\mathcal R_\ell^2-\mathcal R_\ell$. Set $\mathcal E_\ell=F_\ell-\mathcal R_\ell$. The computation in \eqref{eq:gapendpoint} at $\theta$ in place of $R$ gives $\cX_{\rm ref}(\ell)^+=p_*^2(I_N-\mathcal R_\ell)$. On the stopped interval, inverting the comparison in \eqref{flow:stop}, then using $\cD=BP-BFB$ and $Fb=p$, yields
\begin{equation}\label{eq:row-base}
    \|\mathcal E_\ell\|\lesssim\lambda^{0.003},\qquad \|F_\ell\one-\one\|_\infty\lesssim\lambda^{0.008},\qquad
    \|F_\ell\|_{\infty\to\infty}\le2.
\end{equation}
Indeed, $\|I_N-\mathcal R_\ell\|\le2$, so the relative comparison after inversion has absolute error $O(\lambda^{0.003})$ in operator norm. Solving for $F$ gives the first bound since $b_i,p_i=p_*+ O(\lambda^{0.008})$ and $p_*\asymp1$. Entrywise nonnegativity of $F$ and the identity $Fb=p$ give the two row-sum estimates.

\paragraph{Drift and quadratic variation.}
Suppressing the time indices in \eqref{eq:df}, we obtain
\begin{equation}\label{eq:row-sde}
    \rmd\mathcal E=\big(\mathcal E(\mathcal R_\ell-I_N)+F\mathcal E+J\big)\rmd\ell
    +\sum_a D_a\,\rmd W_a,\qquad \mathcal E_0=0 .
\end{equation}
Here $J$ consists of the $hCh$ term and the correction $\|Uv_{ij}\|_2^2-\|v_{ij}\|_2^2$ in \eqref{eq:df}, and $D_a$ is the matrix coefficient of $\rmd W_a$ there. Uniformly for $\|w\|_\infty\le1$ we have
\begin{equation}\label{eq:row-noise}
    \|J\|_{\infty\to\infty}\lesssim \ell_N t^{\delta/2},
    \qquad \max_i\sum_a|(D_aw)_i|^2\lesssim t^{\delta/2}.
\end{equation}
Indeed, the term with $hCh$ has absolute row sum $\lesssim\|C\|\|h\|$ by Cauchy--Schwarz. For the error in the quadratic variation write $U-I_N$ as $U_{\rm err}$. With $v_{ij}$ as in \eqref{eq:df}, we have $\sum_j\|v_{ij}\|_2^2\lesssim1$ and
\[
    \sum_j\|U_{\rm err}v_{ij}\|_2^2=\|U_{\rm err}Z_i h\|_{\HS}^2
    \le\|h\|^2\sum_x F_{ix}\|U_{\rm err}e_x\|_2^2\lesssim A_t/t
\]
by \eqref{eq:ubounds}. Expanding $\|Uv_{ij}\|_2^2$ now proves the drift bound. For real $w$, before mixing by $U$ and taking real parts, the noise vector for row $i$ is $-2Z_i h\,\Diag(w)\overline{h_{i\cdot}}^{\mathsf T}$. By \eqref{eq:zi} and $\|U\|\le2$, the squared norm of the resulting noise coefficient is $O(t^{\delta/2})$. Decomposing a complex test into its real and imaginary parts gives the general case.

\paragraph{Smoothing by the deterministic kernel.}
Put $a=10c$, $\ell_0=0.0005\log(1/\lambda)$. For $\ell\ge\ell_0$ up to stopping, we claim
\begin{equation}\label{eq:row-smooth}
    \|\mathcal R_\ell\mathcal E_\ell\|_{\infty\to\infty}\lesssim\lambda^a .
\end{equation}
Define $r=\min\{L,(t_0\sqrt\theta)^{-1}\}$ and $A=(I_N+F_0)/2$. There is a positive mixture
\[
    \mathcal R_\ell=\frac{\theta}{2-\theta} F_0 \sum_{n\ge0}\left(\frac{2(1-\theta)}{2-\theta}\right)^n A^n .
\]
Let $S$ denote the part of this series with $n\ge n_0=\lceil\lambda^a/\theta\rceil$. The discarded row mass is $O(\lambda^a)$ since $\theta\le\lambda^{0.0005}$. Each row of $S$ has Euclidean norm at most $C\lambda^{-ad/4}r^{-d/2}$. Indeed $0\le\widehat A\le1$ and \eqref{free-gap} and Parseval bound its squared norm by
\[
    \frac1N\sum_q e^{-c_0 n_0\min(1,|q|^2/t_0^2)}
    \lesssim N^{-1}+(t_0/\sqrt{n_0})^d+e^{-c_0 n_0}
    \lesssim \lambda^{-ad/2}r^{-d}.
\]
The first inequality follows by summing a Gaussian on the momentum grid. Since $a<0.0005$, $n_0\ge\lambda^{a-0.0005}$ and the exponential error is smaller than every fixed power of $\lambda$.

For row $i$ we first sum over the ball $\mathcal B_i=\{j:|j-i|_L\le\lambda^{-a}r\}$, where $|j-i|_L$ denotes the Euclidean distance on the torus. Cauchy--Schwarz and \eqref{eq:row-base} give
\[
    \sum_{j\in\mathcal B_i}|(\mathcal R_\ell\mathcal E_\ell)_{ij}|
    \lesssim \lambda^a+ (\lambda^{-a}r)^{d/2}\lambda^{-ad/4}r^{-d/2}\lambda^{0.003}
    \lesssim \lambda^a .
\]
The $i$th row of $\mathcal R_\ell^2$ has mass $O(\lambda^{2a})$ outside this ball. For $r=L$ the ball covers the torus. Otherwise, at the first frequency $q_j=2\pi e_j/L$ in each coordinate, \eqref{free-gap} gives
\[
    1-\widehat{\mathcal R}_\ell(q_j)^2
    \le 2(1-\widehat F_0(q_j))/\theta\lesssim (r/L)^2 .
\]
Summing these inequalities and using $1-\cos(2\pi u/L)\gtrsim u^2/L^2$ for $|u|\le L/2$ bounds the second moment of that row by $Cr^2$. Finally $\mathcal R_\ell F_\ell$ and $\mathcal R_\ell^2$ are entrywise nonnegative, and their row masses differ by $O(\lambda^{0.008})$. The interior estimate and the tail of $\mathcal R_\ell^2$ therefore bound the outside mass of $\mathcal R_\ell F_\ell$ by $O(\lambda^a)$ as well. This proves \eqref{eq:row-smooth}.

\paragraph{Backward propagation of the test.}
Directly estimating \eqref{eq:row-sde} in the maximum norm for a time of order $\log(1/\lambda)$ would cost a power of $\lambda^{-1}$. We first eliminate the right multiplication by a deterministic backward evolution, then use \eqref{eq:row-smooth} to handle the left multiplication. Fix a deterministic terminal value of the logarithmic time $b'\le\ell_*$. For $0\le s\le b'$ set
\[
    w_s=\exp\!\left(\int_s^{b'}(\mathcal R_v-I_N)\,\rmd v\right)f,
    \qquad Y_s=\mathcal E_s w_s .
\]
The matrices $\mathcal R_v$ commute and are stochastic. Thus $\|w_s\|_\infty\le1$ and $\partial_s w_s=-(\mathcal R_s-I_N)w_s$. In \eqref{eq:row-sde} the right multiplication cancels exactly, so $\rmd Y_s=(F_s Y_s+J_s w_s)\rmd s+\sum_a D_a w_s\,\rmd W_a$. By \eqref{eq:row-noise} the integrated bracket of each stopped martingale is $O(\lambda^{0.010})$ and the integrated drift from $J$ is $O(\ell_N\lambda^{0.010})$. Lemma~\ref{lem:mg} gives a bound $\lambda^{0.004}$ for the supremum of every coordinate martingale with overwhelming probability. For $s\le\min\{\ell_0,b'\}$ up to the stopping time, Gronwall's inequality and \eqref{eq:row-base} give $\|Y_s\|_\infty\lesssim \lambda^{0.004}e^{2\ell_0} =\lambda^{0.003}$.

For $s\in[\ell_0,b']$ before the stopping time we use $F_sY_s=\mathcal E_sY_s+\mathcal R_s\mathcal E_s w_s$. By \eqref{eq:row-smooth}, with $H_*=1+\ell_*$,
\[
    Y_s=b_s'+\int_{\ell_0}^s\mathcal E_vY_v\,\rmd v,\qquad \sup_s\|b_s'\|_\infty\lesssim H_*\lambda^a.
\]
We iterate this identity $m$ times, where $m$ is independent of $\lambda$. Since $\|\mathcal E_v\|_{\infty\to\infty}\le3$, the terms involving $b_s'$ cost at most $C_m H_*^m\lambda^a$ in maximum norm. The key point is to estimate the remainder in Euclidean norm. By $\|Y_v\|_2\le3\sqrt N$ and the operator norm estimate in \eqref{eq:row-base}, each iteration supplies a factor $O(\lambda^{0.003})$. Thus the remainder is at most $C_m H_*^m\lambda^{0.003m}\sqrt N$. Choose $0.003m>B_0d/2+1$. Both bounds are $o(\lambda^c)$. All the iterated integrals here are ordinary time integrals. In particular the martingale estimate is applied only to deterministic backward tests.

Take a polynomial net of $b'$ with mesh at most $\lambda$. The scalar estimates hold simultaneously on this net for every prescribed test. For any intermediate $s$ take the next net point $b'\ge s$. Then $\|w_s-f\|_\infty\le 2\lambda$, so \eqref{eq:row-base} interpolates the result without differentiating the Brownian path. By Section~\ref{flow:close}, the process reaches $\ell_*$ with overwhelming probability.

For the spectral net use a common Brownian path in variance time $\sigma$ and keep $\sigma$ fixed in interpolating $z$. The weighted contraction in the uniqueness proof for \eqref{eq:implicit} has gap at least $\eta/(\eta+u/\eta)$, and the weights lie between $\eta$ and $\eta+u/\eta$. Hence implicit differentiation gives polynomial Lipschitz bounds uniformly in $\sigma$ for $r$ and $g$. The same holds for $F_\ell,\mathcal R_\ell$ at $\ell=\log(t_0/t)$ by the free estimates and $\theta^{-1}\le t_0/\tau$. A sufficiently fine polynomial net of $z$ thus costs $o(\lambda^c)$ in maximum norm, as in the proof of Theorem~\ref{th:law}.
\end{proof}

\subsection{Concentration just beyond the kinetic time}

\begin{lemma}[Concentration at short times]\label{lem:fasttime}
Let $\lambda^2T\to\infty$ and $T\le\min\{C \Th,\lambda^{-2-0.001}\}$. For each fixed $K,S<\infty$ and $\eps>0$, with overwhelming probability,
\begin{equation}\label{eq:fasttime}
    \sup_{y,\ 0\le s\le S,\ r_T|q|\le K}
    \left|\sum_x e^{iq\cdot(x-y)}|(U_{sT})_{xy}|^2-c_{s,T}(q)\right|\le\eps .
\end{equation}
The assertion holds simultaneously on any deterministic polynomial-size family of such $T$ with $\inf_T\lambda^2T\to\infty$.
\end{lemma}

\begin{proof}
Fix $0<\eps<1$ and recall the Fourier coefficient $\Phi_y(s,q)$ from Section~\ref{intro:strategy}. By \eqref{site-stationarity} and \eqref{site-op}, $\E|\Phi_y(s,q)-c_{s,T}(q)|^2=o(1)$ uniformly in the deterministic choices in \eqref{eq:fasttime}. The bound is uniform over the family of $T$ as well. Indeed, if uniformity failed, deterministic choices approaching the supremum along a subsequence would violate \eqref{site-op}. We next show that after a spectral cutoff, $\Phi_y(s,q)$ can be approximated on an event of overwhelming probability by a function of the disorder whose Lipschitz constant tends to zero.

\paragraph{Resolvent approximation.}
Let $0\le\chi\le1$ be smooth and compactly supported in the regular nonzero energies of the open band. Set $\eta=T^{-1}$, $G(E)=(H-E-i\eta)^{-1}$ and
\[
    u_y(V)=\frac1\pi\int \chi(E)e^{-isTE}\Im G(E)\delta_y\,\rmd E .
\]
The spectral theorem and the cosine transform of the Poisson kernel show that $\|u_y(V)\|_2\le1$ and
\begin{equation}\label{eq:fast-packet}
    \|u_y(V)-e^{-s}U_{sT}\chi(H)\delta_y\|_2
    \le C_\chi\eta\log(2/\eta).
\end{equation}
Indeed, at a spectral value $a$ the error is bounded by integrating $C_\chi\min(1,|E-a|)$ against the Poisson kernel at $a$. On $\|H-H_0\|\le\lambda^{1/2}$, an event of overwhelming probability, smooth functional calculus and the free grid average give uniformly in $y$
\[
    \|(1-\chi(H))\delta_y\|_2^2
    =\int (1-\chi(E))^2\rho(E)\,\rmd E+o(1).
\]
The finitely many excluded energies carry zero free spectral mass. Choose one $\chi$, independently of $\lambda,T,q,y$, making the integral less than $(\eps/100)^2$. For $0\le s\le S$ the approximation in \eqref{eq:fast-packet} costs at most $C_\chi e^S\eta\log(2/\eta)$ in the vector norm after removing $e^{-s}$. This is $o(1)$ uniformly over the family. Thus with $A=\Diag(e^{iq\cdot(x-y)})$ we get
\begin{equation}\label{eq:fast-cut}
    |\Phi_y(s,q)-e^{2s}\langle u_y(V),A u_y(V)\rangle|\le\eps/10.
\end{equation}

\paragraph{Lipschitz continuity on a set of large probability.}
Fix a compact neighborhood $I$ of $\operatorname{supp}\chi$ consisting of regular nonzero energies in the open band. The diagonal law and the last bound in \eqref{flow:stop} at the physical endpoint give, with overwhelming probability,
\begin{equation}\label{eq:fast-good}
    \sup_{E\in I}\max_x(\Im G(E))_{xx}\le C,\qquad \sup_{E\in I}\max_y\|G(E)\delta_y\|_4\le C\eta^{(-1+\delta)/4}.
\end{equation}
For the second estimate, $h=\sqrt{\eta/p_*}\,G$ is symmetric. Thus $\sum_x|G_{xy}|^4\le(\eta/p_*)^{-2}A_{\eta/p_*} \lesssim\eta^{-1+\delta}$ by \eqref{flow:stop}. We use the polynomial net argument of Section~\ref{flow:close} for a continuum of $E$, with room in the constant. The width $\eta$ lies in the domain by $\lambda^2T\to\infty$ and $T\le C\Th$. Denote by $\Omega$ the intersection of these two events and the potential bound above, taken over the given family of $T$.

For $E$ in the support of $\chi$, let $|G(E)|=(G(E)^*G(E))^{1/2}$ denote the operator absolute value, and write ${\ell_\eta}=\log(2/\eta)$. On $\Omega$,
\[
    \max_x |G(E)|_{xx}\le C_\chi {\ell_\eta},\qquad
    \left\|\int_{\operatorname{supp}\chi}|G(E)|\,\rmd E\right\|\le C_\chi {\ell_\eta} .
\]
For the first assertion, the spectral measure at $x$ of $[E-r,E+r]$ is $O(r)$ for $r\ge\eta$ up to a fixed radius inside $I$. Indeed, integrate the first bound of \eqref{eq:fast-good} on $[E-2r,E+2r]$ and use the positive Poisson mass captured for every spectral value in the smaller interval. Sum over dyadic shells and use unit mass beyond the fixed radius. The second assertion follows by integrating $((a-E)^2+\eta^2)^{-1/2}$ on the compact support, uniformly in $a$. Consequently
\[
    \||G(E)|^{1/2}\|_{2\to4}
    \le \||G(E)|^{1/2}\|_{2\to\infty}^{1/2} \||G(E)|^{1/2}\|^{1/2}
    \le C_\chi {\ell_\eta}^{1/4}\eta^{-1/4}.
\]

Take two potential configurations $V,V'\in\Omega$ and let $G'$ denote the resolvent for $V'$. Here $\|V-V'\|_2$ is the Euclidean distance between the vectors of diagonal entries. For a unit vector $w$, normality and the resolvent identity give
\begin{align*}
    |\langle w,(G-G')\delta_y\rangle|
    &\le\lambda\||G|^{1/2}w\|_2 \||G|^{1/2}\Diag(G'\delta_y)(V-V')\|_2\\
    &\le C_\chi\lambda\||G|^{1/2}w\|_2 {\ell_\eta}^{1/4}\eta^{-1/2+\delta/4}\|V-V'\|_2 .
\end{align*}
In the first line use the polar decomposition of the normal operator $G$ and split $|G|$ into two square roots. In the second line use the dual $4/3\to 2$ bound for $|G|^{1/2}$ and H\"older's inequality with $\|G'\delta_y\|_4$. The same bound holds for the adjoints. Integrating in $E$ by Cauchy--Schwarz and taking the supremum in $w$ yields
\[
    \|u_y(V)-u_y(V')\|_2
    \le C_\chi\lambda\,{\ell_\eta}^{3/4} T^{1/2-\delta/4}\|V-V'\|_2 .
\]
For $\delta=0.01$ the exponent of $\lambda$ in this bound, apart from the logarithmic factor, is at least $1-2.001\cdot 0.4975=0.0045025$. Hence the real and imaginary parts of $e^{2s}\langle u_y,A u_y\rangle$ on $\Omega$ have Lipschitz constants at most $\lambda^{0.004}$ for small $\lambda$.

\paragraph{Concentration and identification of the mean.}
For either real component $F$ of the approximate Fourier coefficient, the extension
\[
    X(V)=\inf_{V'\in\Omega}\big\{F(V')+\lambda^{0.004}\|V-V'\|_2\big\}
\]
agrees with $F$ on $\Omega$ and is $\lambda^{0.004}$-Lipschitz on the whole space. For every fixed $p\ge2$, $\|X-\E X\|_{L^p}\le C_p\lambda^{0.004}$. To see this, take an independent copy $V'$ and integrate the derivative along $V\cos u+V'\sin u$ from $0$ to $\pi/2$. The tangent is an independent standard Gaussian at each $u$, so the bound follows by Minkowski's and Jensen's inequalities, first for smooth functions and then by mollification. Markov's inequality with arbitrarily large fixed $p$ gives deviations exceeding $\eps/10$ with probability smaller than every power of $\lambda$.

By \eqref{eq:fast-cut} and mean-square convergence, with probability tending to one each extension is within $\eps/5$ of the corresponding component of $c_{s,T}(q)$. For small $\lambda$ this event intersects the event $|X-\E X|\le\eps/10$. It follows that the expectation lies within $3\eps/10$ of that component. Combining the two concentration estimates and \eqref{eq:fast-cut} gives error at most $(1+4\sqrt2)\eps/10$ with overwhelming probability.

Finally, take a union bound over the sites, the modes, the given times $T$ and, for each $T$, an $s$-net of mesh $\lambda/T$. All these lists have polynomial size. On $\Omega$ the spatial sum is $O(T)$-Lipschitz in $s$ since $\|H\|=O(1)$. The deterministic multiplier has Lipschitz constant at most $K^2\int\rho(E)\|D(E)\|\,\rmd E<\infty$. Interpolation gives \eqref{eq:fasttime}.
\end{proof}

\section{Time regularity at the diffusive scale}\label{sec:velhp}

The passage from the resolvent to the propagator at a fixed time requires control of the change in a spatial Fourier coefficient over a short time interval. For $|q|\lesssim r_T^{-1}$, a direct estimate using the velocity gives a Lipschitz constant of order $T/r_T=\sqrt{\lambda^2T}$ in rescaled time. This diverges throughout the regime of interest. The required improvement comes from restricting the velocity to a spectral interval of width $\nu$. We will show that the norm of this compression is at most $C\lambda^{-\gamma}\sqrt{\nu}/\lambda$ for a small fixed $\gamma>0$. Taking $\nu$ comparable to the reciprocal of the time increment leads to the square-root bound in Proposition~\ref{prop:comm-dyn}.

We prove the compression estimate by a stopping argument that couples several resolutions of the resolvent. A provisional operator norm bound gives spatial decay by exponential conjugation. In combination with Lemma~\ref{lem:rowtests}, this decay bounds the Euclidean norm of each row. We then use these row estimates in a trace moment calculation to rule out contact with the provisional bound.

\subsection{Velocity and exponential weights}

We use the $2d$ periodic coordinate functions
\[
    f(x)=\frac{L}{2\pi}\sin(2\pi x_j/L)
    \quad\text{or}\quad f(x)=\frac{L}{2\pi}\cos(2\pi x_j/L),
    \qquad 1\le j\le d.
\]
Set $D_f=\Diag(f)$ and $A=[D_f,H_0]=[D_f,H_\sigma]$. Thus $-iA$ is the derivative of $e^{ivH_\sigma}D_fe^{-ivH_\sigma}$ at $v=0$. The spectral compression in \eqref{eq:velslice} will control how much of this velocity persists over times of order $\nu^{-1}$. The nearest-neighbor increments have modulus at most one, so $\|A\|\le 2d$. Let $c>0$ be the exponent in Lemma~\ref{lem:rowtests}, decreased if necessary so $c\le 0.001$, and put $\gamma=c/1000$. Using the scale $t$ of each flow, define
\begin{equation}\label{eq:twistK}
    r(t)=\frac1{\lambda\sqrt t},\qquad \mathsf K=\lambda\sqrt t\,h A h=-\lambda t[D_f,h].
\end{equation}
The last identity follows by commuting the inverse. In particular $\mathsf K^{\mathsf T}=-\mathsf K$.

For a fixed $E\in I$, we couple the flows using a common Brownian path for widths in any deterministic polynomial-size family in $[\eta_{\min},\lambda^2]$ containing the dyadic grid $\lambda^2,2^{-1}\lambda^2,\ldots$ down to the last member at least $\eta_{\min}$, and also $\eta_{\min}$. Use the common variance time $\sigma$ for stopping. Each logarithmic clock is a deterministic increasing time change, so the common stop is a stopping time in each clock. We stop at the first contact with one of the bounds in \eqref{flow:stop}, the refined bound on the signed kernel $\|K\|\le 3\|K_0\|+\lambda^{0.0025}$, one of the row bounds specified below, or the operator norm bound
\begin{equation}\label{eq:twiststop}
    \|\mathsf K\|\le\lambda^{-\gamma}
\end{equation}
for any of these flows and coordinates. At $\sigma=0$ the norm in \eqref{eq:twiststop} is at most $C\lambda/\sqrt{t_0}\le C$.

\begin{lemma}[Compression of the velocity and control of individual rows]\label{lem:twist}
Up to the common stop we have, for every flow and coordinate,
\[
    \max_i\sum_j|\mathsf K_{ij}|^2\le Ct .
\]
Moreover, writing $\Pi_\nu=\mathbf 1_{\{|H_\sigma-E|\le\nu\}}$, we have
\begin{equation}\label{eq:velslice}
    \|\Pi_\nu A \Pi_\nu\|\le C\lambda^{-\gamma}\sqrt{\nu}/\lambda
    \qquad (\nu\ge u+\eta_{\min}).
\end{equation}
At the physical endpoint the lower threshold is $\eta_{\min}$.
\end{lemma}

\begin{proof}
For $\nu\ge\lambda^2$, \eqref{eq:velslice} follows from $\|A\|\le2d$. For $u+\eta_{\min}\le\nu<\lambda^2$ take an auxiliary width comparable to $\nu$ from the grid. Denote the corresponding quantities by primes. The shift in $(g')^{-1}$ relative to $H_\sigma-E$ is diagonal of norm $O(\nu)$ and $t'\asymp\nu$. Thus both $\|\Pi_\nu (h')^{-1}\|$ and $\|(h')^{-1}\Pi_\nu\|$ are $O(\sqrt\nu)$. Solving \eqref{eq:twistK} for $A$ at this width proves \eqref{eq:velslice}. The common Brownian path is needed here so that the spectral projection $\Pi_\nu$ is the same at every width.

\paragraph{Spatial decay.}
Returning to the original width, set $W=((H_\sigma-E)^2+t^2 I_N)^{-1/2}$. Decompose the spectrum of $H_\sigma$ according to dyadic distances $\nu$ from $E$, starting with the interval of radius $C_0t$ for a sufficiently large constant $C_0$ so $C_0t\ge u+\eta_{\min}$. For a pair of shells of radii $\nu_1,\nu_2$, the corresponding block of $W^{1/2}AW^{1/2}$ has norm at most
\[
    C(\nu_1\nu_2)^{-1/2}\lambda^{-\gamma} \sqrt{\max(\nu_1,\nu_2)}/\lambda
    \le C\lambda^{-\gamma}r(t).
\]
There are $O(1+|\log\lambda|)$ shells up to distance one. For blocks with at least one radius larger than one, the trivial bound $\|A\|\le2d$ gives a summable geometric series in each radius. Consequently
\[
    \|W^{1/2}AW^{1/2}\|\le C(1+|\log\lambda|)^2 \lambda^{-\gamma}r(t).
\]
Also $\|W^{-1/2}gW^{-1/2}\|\le C$. To see this, put $G_0=(H_\sigma-E-it)^{-1}$ and $D=G_0^{-1}-g^{-1}$, so $\|D\|\le Ct$, $\|g\|\le C/t$ and $|G_0|=W$. Use $g=G_0+gDG_0$ to get $\|gW^{-1/2}\|\le C/\sqrt t$, then use $g=G_0+G_0Dg$ for the two-sided bound.

For the conjugation parameter take $\zeta=\pm\lambda^{2\gamma}/r(t)$. Entrywise Taylor expansion on the nearest-neighbor edges and the Schur test give
\[
    e^{\zeta D_f}g^{-1}e^{-\zeta D_f}
    =g^{-1}+\zeta A+R_\zeta,\qquad \|R_\zeta\|\le C\zeta^2.
\]
After multiplication on both sides by $W^{1/2}$ the perturbation has norm at most $C\lambda^\gamma(1+|\log\lambda|)^2+C\zeta^2/t=o(1)$. The inverse of $W^{1/2}g^{-1}W^{1/2}$ is bounded as just shown. A Neumann series and $\|W\|\le1/t$ yield $\|e^{\zeta D_f}h e^{-\zeta D_f}\|\le C/\sqrt t$. The chord length on a circle of circumference $L$ dominates a fixed multiple of the shorter arc length. Taking all coordinates and signs therefore gives
\begin{equation}\label{eq:twisttail}
    |h_{ij}|\le Ct^{-1/2}\exp\!\left( -c_0\lambda^{2\gamma}|i-j|_L/r(t)\right)
\end{equation}
for some $c_0>0$ independent of $\lambda$.

\paragraph{The row estimates.}
We now specify the row bounds included in the stopping time. Set $R=\lambda^{-3\gamma}r(t)$ and $\varphi_i(j)=\min\{1,|i-j|_L^2/R^2\}$. The deterministic comparison kernel is
\[
    F_{\rm ref}=\frac{t}{t_0}F_0 [I_N-(1-t/t_0)F_0]^{-1}.
\]
Its centered second moment is $O(r(t)^2)$. Indeed, the free upper gap bound \eqref{free-gap} at the first coordinate frequencies, together with $x^2\le C L^2(1-\cos(2\pi x/L))$ for $|x|\le L/2$, bounds the second moment of one step by $C/t_0^2$. We lift the successive increments independently to the centered cube, choosing either sign with equal probability at a tie of size $L/2$. Their means vanish by symmetry, so their second moments add. Reduction modulo $L$ can only decrease the squared displacement. The geometric number of steps has mean $t_0/t$, so the resulting second moment is at most $C/(tt_0)\le C r(t)^2$. Thus $(F_{\rm ref}\varphi_i)_i\le C\lambda^{6\gamma}$.

We include the conditions $|((F-F_{\rm ref})\varphi_i)_i|\le\lambda^{c/2}$ for all $i$ in the definition of the stopping time. To see that these inequalities are strict with overwhelming probability, apply Lemma~\ref{lem:rowtests} to a deterministic grid of radii with successive ratio $1+\lambda^{2c}$. The grid has polynomial size. The comparison extends to intermediate radii by the bounded row sums and the estimate $\|\varphi_{i,R}-\varphi_{i,R'}\|_\infty\le C\lambda^{2c}$ whenever $R$ and $R'$ lie between the same two grid points. On the stopped interval this gives
\[
    \sum_{|i-j|_L\le R} |i-j|_L^2 F_{ij}
    \le R^2(C\lambda^{6\gamma}+\lambda^{c/2})\le Cr(t)^2 .
\]
The complement costs less than any power of $\lambda$ by \eqref{eq:twisttail}, since all volume and scale factors are polynomial. Finally $|f(i)-f(j)|\le |i-j|_L$, and $\lambda^2t^2r(t)^2=t$, so \eqref{eq:twistK} proves the row estimate.
\end{proof}

\subsection{Trace moments for the compressed velocity}

The matrix $\mathsf K$ need not be Hermitian. The Ward identity relates it to a Hermitian matrix $Y$ whose even trace moments are particularly convenient. In the drift of $\Tr Y^m$, the leading positive term from the quadratic variation has coefficient $m$, whereas the deterministic contraction contributes $-3m/2$. The row estimate just proved makes all other contributions lower order in the trace moment.

\begin{lemma}[Trace moments for the velocity]\label{lem:hightrace}
Let $A=[\Diag f,H_0]$, where $f$ is real with uniformly bounded nearest-neighbor differences, and set
\[
    \mathsf K=\lambda\sqrt t\,hAh,\qquad Y=i\lambda\sqrt t\,h^*Ah.
\]
Let $\sigma_0\le\ell_*$ be a stopping time in logarithmic time $\ell$ such that, up to $\sigma_0$, \eqref{flow:stop} holds and
\[
    \|K\|=\|h\circ h\|\le 3\|K_0\|+\lambda^{0.0025},\qquad \|\mathsf K\|\le\lambda^{-\gamma},\qquad
    \max_x\sum_y|\mathsf K_{xy}|^2\le C t,\qquad 0<\gamma<0.008 .
\]
Then, for every fixed even integer $m\ge4$,
\[
    \|\mathsf K\|\le C\|Y\|,\qquad \E\Tr Y_{\sigma_0}^{m}\le C_m N(1+\ell_*) .
\]
Thus the probability that $\|\mathsf K\|$ reaches its barrier at $\sigma_0$ is at most $C_m N(1+\ell_*)\lambda^{m\gamma}$.
\end{lemma}

\begin{proof}
We have $Y^*=Y$ and $\mathsf K^{\mathsf T}=-\mathsf K$. The identity $h-h^*=2i\sqrt t\,hBh^*=2i\sqrt t\,h^*Bh$ gives
\[
    i\mathsf K=(I_N+2i\sqrt t\,hB)Y,\qquad Y=(I_N-2i\sqrt t\,h^*B)i\mathsf K .
\]
The two prefactors are bounded in norm. In particular $\|Ye_x\|\lesssim\sqrt t$ by the column bounds on $\mathsf K$, and $\|Y\|\lesssim\lambda^{-\gamma}$. Since $\mathsf K_{xx}=0$, the first identity yields $|Y_{xx}|\lesssim\sqrt t\,\|h^*e_x\|\|Ye_x\|\lesssim t$. Taking the adjoint of the first identity gives
\[
    2\sqrt t\,\|YB h^*e_x\|\le \|Ye_x\|+\|\mathsf K^*e_x\|\lesssim\sqrt t .
\]
Use $B=p_*I_N+O(\lambda^{0.008})$ and $\gamma<0.008$ to conclude
\begin{equation}\label{eq:hightrace-data}
    (Y^2)_{xx}\lesssim t,\qquad (hY^2h^*)_{xx}\lesssim1,\qquad (hh^*)_{xx}=1+o(1).
\end{equation}
The last assertion follows from $Fb=p$ and the diagonal stop.

For $v\in\C^N$ define the real-linear Hermitian noise map
\[
    \mathcal N(v)=-h^*\Diag(\bar v)Y-Y\Diag(v)h .
\]
By \eqref{eq:h} and the product rule,
\begin{align*}
    \rmd Y &=\left(-\tfrac32Y+h^*C^*Y+YCh+J\right)\rmd\ell +\sum_a\mathcal N(Ue_a)\rmd W_a,\\
    J&=h^*\big(\overline{UU^*}\circ Y\big)h .
\end{align*}
We have $\|Ch\|=o(1)$ by \eqref{eq:ubounds} and $\|J\|\lesssim1$. Indeed the contribution inside parentheses from $I_N$ has norm at most $Ct$ by the diagonal estimate. Each row and column of $UU^*-I_N$ has Euclidean norm $O(\sqrt{A_t})$ by \eqref{eq:ubounds}, symmetry of $U$ and $UU^*-I_N=(U-I_N)U^*+(U^*-I_N)$. Cauchy--Schwarz and the Schur test bound the remaining contribution inside parentheses by $C\sqrt{t A_t}$. Now use $\|h\|^2\lesssim t^{-1}$.

\paragraph{Contribution of the quadratic variation.}
Put $T_m=\Tr Y^m$. For a Hermitian noise coefficient $Z$, the second-order term in its It\^o formula is the nonnegative quadratic form
\[
    \mathcal Q(Z)=\frac m2\sum_{j+k=m-2}\Tr Y^j ZY^k Z ,
\]
where all indices are nonnegative. In an eigenbasis the coefficient of $|Z_{ab}|^2$ is $m/2$ times the divided difference of the increasing function $x^{m-1}$, with its derivative on the diagonal. For $\xi=1,i$ write $S_\xi=\sum_x\mathcal Q(\mathcal N(\xi e_x))$. Since $\|U-I_N\|=o(1)$ by the signed stop and \eqref{eq:inputs},
\begin{equation}\label{eq:hightrace-mix}
    \left(\sum_a\mathcal Q(\mathcal N(Ue_a))\right)^{1/2}
    \le \sqrt{S_1}+\|U-I_N\|\sqrt{S_1+S_i}.
\end{equation}
Indeed, write $\mathcal Q(Z)=\|\mathfrak B Z\|_2^2$ for a real-linear map $\mathfrak B$ on the real space of Hermitian matrices, and consider $v\mapsto\mathfrak B\mathcal N(v)$ on $\R^{2N}$. The first $N$ columns have squared Hilbert--Schmidt norm $S_1$ and all columns together have squared norm $S_1+S_i$. The perturbation of the first $N$ input vectors has operator norm at most $\|U-I_N\|$ as a map from $\R^N$ to $\R^{2N}$.

For a single site $x$, denote by $E_x$ the projection onto $e_x$. The two summands in the noise are multiples of $h^* E_x Y$ and $Y E_x h$. The identity $\Tr E_x M E_x N=M_{xx}N_{xx}$ and cyclicity of trace give
\begin{align*}
    S_\xi
    &=m\sum_{j+k=m-2}\sum_x (Y^{j+2})_{xx}(hY^kh^*)_{xx}\\
    &\quad +m\Re\left(\xi^2\sum_{\substack{r+s=m\\r,s\ge1}} \sum_x(hY^r)_{xx}(hY^s)_{xx}\right).
\end{align*}

\paragraph{The leading term and the remaining moments.}
The term $k=0$ in the first sum is at most $m(1+o(1))T_m$ by \eqref{eq:hightrace-data}. Every other sum over $x$ is bounded in absolute value by $C_m N^{1-a}T_m^a$ for some $0\le a<1$. To see this, set
\[
    d_x=t^{-1}(|Y|^m)_{xx},\qquad c_x=(h|Y|^mh^*)_{xx},
    \qquad \sum_x(d_x+c_x)\lesssim t^{-1}T_m .
\]
For $2\le r\le m$ write $a_r=(r-2)/(m-2)$. Interpolating the positive spectral moments of $e_x$ and $h^*e_x$ between orders $2$ and $m$ gives
\[
    (|Y|^r)_{xx}\lesssim t d_x^{a_r},\qquad (h|Y|^rh^*)_{xx}\lesssim c_x^{a_r}.
\]
For $k\ge2$ the mixed summand is therefore bounded by $Ct\,d_x^{a_{j+2}}c_x^{a_k}$ with $a=a_{j+2}+a_k<1$. For $k=1$ the factor $|(hYh^*)_{xx}|$ is bounded by \eqref{eq:hightrace-data} and Cauchy--Schwarz, so $a=a_{m-1}<1$ suffices. For the pure products the spectral theorem gives
\[
    |(hY^r)_{xx}|
    \le \big((|Y|^r)_{xx}(h|Y|^rh^*)_{xx}\big)^{1/2}
    \lesssim \sqrt t\,(d_xc_x)^{a_r/2}\quad(r\ge2).
\]
For $r=1$ use $|(hY)_{xx}|\lesssim\sqrt t$ and set $a_1=0$. Thus $a=a_r+a_s<1$ also for the pure products. In all cases H\"older's inequality gives the claimed bound, since $t N^{1-a}(t^{-1}T_m)^a\le N^{1-a}T_m^a$.

Consequently for each fixed $\epsilon>0$, by Young's inequality and \eqref{eq:hightrace-mix}, the entire second-order contribution is at most $(m+\epsilon)T_m+C_{m,\epsilon}N$ for small enough $\lambda$. The first-order contribution is bounded above by
\[
    -\tfrac32 m T_m + 2m\|Ch\|T_m+m\|J\|\Tr |Y|^{m-1}
    \le (-\tfrac32m+\epsilon)T_m+C_{m,\epsilon}N .
\]
Take $\epsilon=m/8$. The drift is at most $-mT_m/4+C_m N$ up to the stop. The stopped stochastic integral has mean zero by the deterministic bounds at fixed $\lambda$. Initially $\|Y_0\|\lesssim\lambda/\sqrt{t_0}\lesssim1$ because $\|A\|\lesssim1$ by finite range. Integration proves the expectation bound, and Markov's inequality proves the assertion at first contact.
\end{proof}

\subsection{The velocity estimate and its dynamical consequence}

\paragraph{Removal of the stopping time.}
The estimate following \eqref{eq:kito} gives $\sup\|K\|\le2\|K_0\|+C\lambda^{0.003}$ with overwhelming probability, strictly below the threshold $3\|K_0\|+\lambda^{0.0025}$. All the previously established estimates apply up to the common stop, since adding stopping conditions only shortens the interval. We apply Lemma~\ref{lem:hightrace} with the row bound of Lemma~\ref{lem:twist}. For any fixed even $m\ge4$ the Hermitian matrix $Y$ in that lemma satisfies $\|\mathsf K\|\le C\|Y\|$ and $\E\Tr Y_{\rm stop}^m\le C_m N(1+\ell_*)$. The probability that a given operator hits \eqref{eq:twiststop} at the common stop is at most $C_m\lambda^{m\gamma} N(1+\ell_*)$. Choosing $m$ arbitrarily large after fixing the polynomial ranges, then taking a union bound over all coordinates, widths and any prescribed polynomial-size set of energies, rules out contact with overwhelming probability. The compression estimate \eqref{eq:velslice} therefore holds at the physical endpoint for all these energies and all indicated radii simultaneously.

\begin{proposition}[Time regularity for a spectral cutoff]\label{prop:comm-dyn}
Let $\chi\in C_c^\infty((-2d,2d)\setminus\{0\})$, $U_s=e^{-isH}$ and $D_q=\Diag(e^{iq\cdot x})$ for a reciprocal lattice frequency $q$. With overwhelming probability, simultaneously for all such $q$ and $0<|s|\le \eta_{\min}^{-1}$,
\begin{equation}\label{eq:dyncomm}
    \|[U_s,D_q]\chi(H)\|\le C_\chi |q| \min\!\left\{|s|,\lambda^{-3\gamma}\frac{\sqrt{|s|}}{\lambda}\right\}.
\end{equation}
\end{proposition}

\begin{proof}
The bound by $C_\chi |q||s|$ follows by Duhamel's formula since $\|[H,D_q]\|\le C|q|$. When $|s|\le\lambda^{-2}$ this already gives \eqref{eq:dyncomm}. For $|s|\ge\lambda^{-2}$ set $\phi(x)=e^{-isx}\chi(x)$. We prove
\begin{equation}\label{eq:commcoord}
    \|[\phi(H),D_f]\|\le C_\chi\lambda^{-\gamma}\sqrt{|s|}/\lambda .
\end{equation}
We use a slightly enlarged compact set $I$ in the allowed open band containing $\operatorname{supp}\chi$ in its interior. On an event of overwhelming probability the spectrum lies in a fixed interval by the Gaussian maximum bound. Partition a fixed larger interval into dyadic cells down to a side length $a$ with $|s|^{-1}\le a<2|s|^{-1}$. All centers of all dyadic cells meeting $\operatorname{supp}\chi$ at sufficiently small side lengths lie in $I$. Apply \eqref{eq:velslice} at these centers for every dyadic scale down to $\eta_{\min}$, a polynomial-size list independent of $s$.

For a cell $J$ let $P_J$ be its spectral projection, taking a consistent half-open convention. For cells $J,J'$ of width $b\ge a$ within a fixed multiple of $b$ of one another, with at least one meeting the support of $\chi$, we have
\[
    \|P_J A P_{J'}\|\le C_\chi\lambda^{-\gamma}\sqrt b/\lambda .
\]
Use \eqref{eq:velslice} on a containing interval centered at the cell meeting the support, or the trivial bound for $b\ge\lambda^2$. For equal or adjacent cells of the finest size $a$, Fourier inversion and the Duhamel formula, with $P_J,P_{J'}$ commuting with the propagators, imply
\[
    \|P_J[\phi(H),D_f]P_{J'}\|
    \le C_\chi(1+|s|)\|P_J A P_{J'}\|
    \le C_\chi\lambda^{-\gamma}\sqrt{|s|}/\lambda .
\]
Here $\int |v|\,|\widehat\phi(v)|\,\rmd v\le C_\chi(1+|s|)$.

For each remaining ordered pair of cells at the finest scale, ascend the dyadic tree until the next step would give equal or adjacent cells. The resulting pair is separated by at least one intervening cell, and its parents are adjacent. This partitions the remaining blocks according to a unique scale. At each scale, each cell has a bounded number of partners in either order. For such a pair of width $b$ one has
\[
    \|P_J D_f P_{J'}\|\le b^{-1}\|P_J A P_{J'}\|.
\]
Indeed, for $J$ on the left integrate the derivative of $e^{vH}P_JD_fP_{J'}e^{-vH}$ from $0$ to $\infty$, bounding the integrand by $e^{-bv}\|P_J A P_{J'}\|$. Reverse the order for the other case. The corresponding commutator block is bounded by twice $\|\phi\|_\infty$ times this estimate, and vanishes if both cells miss the support. The block Schur test thus bounds the operator at this scale by $C_\chi\lambda^{-\gamma}/(\lambda\sqrt b)$. Summing the geometric series over $b\ge a$ proves \eqref{eq:commcoord}.

Combining the sine and cosine coordinates gives the same bound multiplied by $2\pi/L$ for commutation with a basic coordinate phase. Writing $q=2\pi n/L$, the phase $D_q$ is a product of $\sum_j |n_j|$ basic phases or their inverses. Each factor is unitary, so the product rule for commutators replaces $2\pi/L$ by at most $C|q|$. Finally
\[
    [U_s,D_q]\chi(H)=[\phi(H),D_q]-U_s[\chi(H),D_q].
\]
The last commutator is bounded by $C_\chi |q|$ by Fourier inversion and Duhamel's formula. This proves \eqref{eq:dyncomm} after increasing the constant.
\end{proof}

\section{Comparison of resolvents at two energies}\label{sec:mixhp}

Taking the time Fourier transform of $|(U_t)_{xy}|^2$ after exponential damping leads to the product of a resolvent at one energy and the conjugate resolvent at another. The precise identity is \eqref{hp:fourier} below. To bound this product at each starting site, we need an estimate in the maximum norm. Propagating the estimate over the entire interpolation by Gronwall's inequality would lose a large power of $\lambda^{-1}$.

Instead, we use the single-energy result down to a scale $t_1$ where the energy difference is still a small perturbation. There the mixed resolvent identity determines the action of the kernel on constants, so only the oscillation of the test function remains to be estimated. This gain suffices to propagate the mixed estimate over the short interval from $t_1$ to $\tau$. With $c$ and $\gamma$ as in Section~\ref{sec:velhp}, fix
\[
    \gamma=c/1000,\qquad a_1=10\gamma,\qquad b_1=100\gamma .
\]
For fixed $K<\infty$ we consider parameters in the range
\begin{equation}\label{hp:long}
    \lambda^{-2-0.001}\le T\le C\Th,\qquad \eta=1/(2T),\quad |\xi|\le\lambda^{-a_1},\quad
    \omega=\xi/T,\qquad r_T|q|\le K .
\end{equation}
Write $\phi_q(x)=e^{iq\cdot x}$ for the unnormalized plane wave. For $E$ in a fixed compact set of regular energies in the open band away from zero define, with $p_*,\tau,t_0,F_0$ always evaluated at the center $E+i\eta$,
\begin{equation}\label{hp:params}
    f_0=\widehat F_0(q),\qquad \Delta_q=t_0(1-f_0)/f_0,\qquad d_q=\Delta_q/\tau,\qquad
    a(t)=\frac{t}{t+\Delta_q-i\omega/(2p_*)}.
\end{equation}
By \eqref{free-gap}, $1-f_0=O_K(1/(\lambda^2 T))$ and $0\le d_q\le C_K$. Lemma~\ref{free-pole} gives $d_q=r_T^2q^{\mathsf T}D(E)q+o(1)$ uniformly, since $\eta=1/(2T)$ in \eqref{free-ratio} and $f_0=1+o(1)$. We keep $d_q$ until after Fourier inversion. In this way the qualitative $o(1)$ error is never multiplied by the length of the growing frequency interval.

\begin{proposition}[A two-energy estimate uniform in the starting site]\label{prop:mixhp}
Let $G_\pm=(H-E\mp\omega/2-i\eta)^{-1}$. With overwhelming probability, uniformly in $E,\xi,q$ as above and all sites $i$,
\begin{equation}\label{hp:mixed}
    \left|\eta\sum_j (G_+)_{ij}\overline{(G_-)_{ij}}\,\phi_q(j)
    -\frac{p_*\,\phi_q(i)}{1+d_q-i\xi}\right|\le C\lambda^{3a_1}.
\end{equation}
\end{proposition}

\begin{proof}
We first fix the parameters. Choose a compact regular neighborhood of the prescribed energy set, still inside the open band away from zero. Since $|\omega|=o(1)$, both shifted energies lie in it for small $\lambda$. Couple the center and the two shifted characteristics by the same Brownian motions in variance time. We use the center clock $t=u+\tau$, $\ell=\log(t_0/t)$ for all three. In this proof put
\[
    h_\pm=\sqrt t\,g_\pm,\qquad W=h_+\circ\overline{h_-},\qquad F=|h|^{\circ2},\qquad h=\sqrt t\,g .
\]
Here $W$ denotes the mixed kernel. We will absorb the Brownian increments into a matrix martingale $\mathcal N$ below. The scalar solutions $m_\pm$ differ from $m$ by $O(|\omega|/\lambda^2)$. Indeed, implicit differentiation uses the scalar stability bound in Proposition~\ref{free-init} and $\langle |A|^2\rangle_L\lesssim\lambda^{-2}$. Consequently the shifted natural clocks have scales $t_\pm=t(1+O(\lambda^{0.0009}))$, because $|\omega|/\lambda^2\le\lambda^{0.001-a_1}$. Throughout the proof we use the stopped bounds of Sections~\ref{flow:stopping}--\ref{flow:close} for each of the three flows, ending estimates at the earliest stop. The probability of an early stop is smaller than every power of $\lambda$. In particular, writing $r_\pm=\diag g_\pm$,
\begin{equation}\label{hp:masses}
    \|r_\pm-m\one\|_\infty\lesssim\lambda^{0.0009},\quad \max_i\sum_j |(h_\pm)_{ij}|^2\le1+C\lambda^{0.0009},\quad
    \|W\|_{\infty\to\infty}\le1+C\lambda^{0.0009}.
\end{equation}
The row bounds follow from the Ward identity and Cauchy--Schwarz. The equations \eqref{eq:h} for $h_\pm$ hold in the common clock with $\alpha=u/t$, $U_\pm=(I_N-\alpha (h_\pm\circ h_\pm))^{-1}$ and $C_\pm$ defined as in Section~\ref{flow:char}. This follows directly from the variance-time calculation. The product $\alpha(h_\pm\circ h_\pm)$ is invariant under the change of normalization, and all norm bounds \eqref{eq:ubounds}--\eqref{eq:zi} hold with uniform constants.

\paragraph{The comparison at $t_1$.}
We first determine the action of the mixed kernel on constants. We use a version of Fu's temporal Ward identity~\cite[Lemma~5.1]{FuFixedTime}. Applying the resolvent identity along the flow isolates the dependence on $\omega$ at zero spatial momentum before we estimate the correction due to $q$. Put $t_1=\tau\lambda^{-b_1}$, which lies between $\tau$ and $t_0$. For $b_{\rm mix}=(r_+-\overline{r_-})/(2i)$ the mixed resolvent identity gives
\[
    W\left(\frac{\eta-i\omega/2}{t}\one+\frac ut b_{\rm mix}\right)=b_{\rm mix} .
\]
This follows by taking the diagonal in
\[
    g_+-\overline{g_-}
    =g_+\big((\omega+2i\eta)I_N+2iu\Diag b_{\rm mix}\big)\overline{g_-}
\]
and using symmetry. Substituting $b_{\rm mix}=p_*\one+O_\infty(\lambda^{0.0009})$ and using \eqref{hp:masses}, we divide by $p_*-i\omega/(2t)$, whose modulus is bounded below by $p_*$. We find
\begin{equation}\label{hp:mixmass}
    W\one=\left(1-\frac{i\omega}{2p_*t}\right)^{-1}\one+ O_\infty(\lambda^{0.0009}).
\end{equation}
Here $O_\infty(\zeta)$ denotes a vector of supremum norm at most $C\zeta$. At $t_1$, Lemma~\ref{lem:rowtests} applied to $\phi_q$ and the constant test gives, with overwhelming probability,
\begin{align}
    F\phi_q&=\frac{t_1}{t_1+\Delta_q}\phi_q+O_\infty(\lambda^c),\notag\\
    \max_i\sum_j F_{ij}|\phi_q(j)-\phi_q(i)|^2
    &\lesssim \Delta_q/t_1+\lambda^c\lesssim\lambda^{b_1}. \label{hp:osc}
\end{align}
The second line uses $|\phi_q|=1$. For each sign the identity for $g_\pm-g$, the row bound on $h$, and $\|g_\pm\|\lesssim t_1^{-1}$ give
\[
    \max_i\|(h_\pm-h)_{i\cdot}\|_2
    \lesssim (|\omega|+u\|r_\pm-r\|_\infty)/t_1
    \lesssim \lambda^{b_1-a_1}.
\]
We now separate the constant and oscillatory terms in row $i$ by writing
\[
    (W\phi_q)_i=(W\one)_i\phi_q(i)+(F\phi_q)_i -(F\one)_i\phi_q(i) +\sum_j(W-F)_{ij}\big(\phi_q(j)-\phi_q(i)\big).
\]
For the last term, expand $W-F$ in $h_\pm-h$. By Cauchy--Schwarz and \eqref{hp:osc}, the terms linear in these differences are bounded by $C\lambda^{b_1-a_1}\lambda^{b_1/2}$. The quadratic term is $O(\lambda^{2b_1-2a_1})$. Thus centering the test at $i$ gains the factor $\lambda^{b_1/2}$ needed below.

For the first three terms use \eqref{hp:mixmass} and \eqref{hp:osc}. Setting $x=\Delta_q/t_1$ and $y=-i\omega/(2p_*t_1)$, the resulting scalar coefficient is
\[
    (1+x)^{-1}+(1+y)^{-1}-1=(1+x+y)^{-1}+O(|xy|).
\]
Here $|x|\lesssim\lambda^{b_1}$ and $|y|\lesssim\lambda^{b_1-a_1}$. Since $c>3b_1/2-a_1$, the combined estimate at $t=t_1$ is
\[
    W\phi_q=a(t_1)\phi_q+O_\infty(\lambda^{3b_1/2-a_1}).
\]

\paragraph{Evolution to the endpoint.}
In the common clock, It\^o multiplication gives
\begin{equation}\label{hp:mixsde}
    \rmd W=(W^2-W+\mathcal E)\rmd\ell+\rmd\mathcal N,\quad \|\mathcal E\|_{\infty\to\infty}\lesssim \ell_N t^{\delta/2},
    \qquad \max_i\frac{\rmd[(\mathcal N\phi_q)_i]}{\rmd\ell}\lesssim t^{\delta/2}.
\end{equation}
The complex bracket is the sum of the brackets of the real and imaginary parts. To check the drift, the terms with $h_\pm C_\pm h_\pm$ are bounded by row Cauchy--Schwarz and $\|C_\pm\|\|h_\pm\|\lesssim \ell_N t^{\delta/2}$. Write $v^\pm_{ij}(x)=(h_\pm)_{ix}(h_\pm)_{xj}$. The contraction is the pairing of $U_+v^+_{ij}$ and $U_-v^-_{ij}$, conjugating the second vector. The identity contribution is $(W^2)_{ij}$. As in Section~\ref{flow:graph},
\[
    \sum_j\|v^\pm_{ij}\|_2^2\lesssim 1,\qquad \sum_j\|(U_\pm-I_N)v^\pm_{ij}\|_2^2
    \le \|h_\pm\|^2\sum_x |(h_\pm)_{ix}|^2\|(U_\pm-I_N)e_x\|_2^2
    \lesssim t^\delta .
\]
This proves the drift bound by Cauchy--Schwarz. The contribution from the noise in $h_+$, tested against $\phi_q$ in row $i$, has Euclidean norm bounded by
\[
    \|U_+\|\,\|\Diag((h_+)_{i\cdot})h_+\|\, \|\overline{(h_-)_{i\cdot}}\|_2\lesssim t^{\delta/4}
\]
by \eqref{eq:zi}. Exchanging the signs treats the noise in $\overline{h_-}$ and proves the quadratic variation estimate.

The function $a(t)$ in \eqref{hp:params} satisfies $\partial_\ell a=a^2-a$, $|a|\le1$. For $Y=W\phi_q-a\phi_q$ the drift is $WY+(a-1)Y+\mathcal E\phi_q$. The deterministic propagator of $a-1$ has modulus at most one. Its convolution against the martingale increments costs at most $1+2b_1|\log\lambda|$ times the supremum of the increments by integration by parts. By Lemma~\ref{lem:mg} and \eqref{hp:mixsde} this supremum is at most $\lambda^{0.004}$ simultaneously in all rows with overwhelming probability. The integrated drift error is $O(\ell_N\lambda^{0.010})$. By \eqref{hp:masses}, the factor in Gronwall's inequality is at most $\exp((1+C\lambda^{0.0009})b_1|\log\lambda|)\le2\lambda^{-b_1}$. It follows that at $t=\tau$,
\[
    \|Y\|_\infty\lesssim\lambda^{b_1/2-a_1}=\lambda^{4a_1}.
\]
At this endpoint $t=\tau=\eta/p_*$, so $W=\tau G_+\circ\overline{G_-}$ and $a(\tau)=(1+d_q-i\xi)^{-1}$. Multiplication by $p_*$ gives \eqref{hp:mixed} for fixed parameters.

Finally take a polynomially fine net in $E,\xi$ and all grid modes in the statement. At the endpoint the two resolvents have polynomial Lipschitz constants, as do the deterministic quantities by the same scalar stability argument as in Section~\ref{flow:close}, using $f_0\ge1/2$. Since the fixed-parameter bound is $O(\lambda^{4a_1})$, interpolation gives \eqref{hp:mixed} with the stated uniformity.
\end{proof}

\section{The heat profile at fixed times}\label{sec:hpinv}

We now prove Theorem~\ref{main:profile}. For the longer times we follow the mixed-energy transform and bounded-frequency inversion of Fu~\cite[Lemmas~3.1 and~3.2]{FuFixedTime}. In our normalization, a frequency $\xi$ in the rescaled time $s$ corresponds to an energy difference $\xi/T$. Proposition~\ref{prop:mixhp} controls these frequencies on a growing interval. The commutator estimate in Proposition~\ref{prop:comm-dyn} controls the error when we remove the resulting time smoothing. We first treat spatial Fourier modes and then pass to continuous tests and the moment lower bound.

\begin{theorem}[Spatial Fourier modes from every starting site]\label{thm:hpheat}
Suppose $\lambda^2 T\to\infty$ and $T\le C\Th$. For every fixed $K,S<\infty$ and $\eps,D_0>0$, for all sufficiently small $\lambda$,
\begin{equation}\label{hp:all}
    \Prob\left( \sup_{y,\ 0\le s\le S,\ r_T|q|\le K}
    \left|\sum_x e^{iq\cdot(x-y)}|(U_{sT})_{xy}|^2-c_{s,T}(q)\right|>\eps \right)\le\lambda^{D_0}.
\end{equation}
The estimate holds simultaneously for any deterministic family of polynomially many times $T$ satisfying $\inf_T\lambda^2T\to\infty$ and $\sup_T T/\Th\le C$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:fasttime} covers $T\le\lambda^{-2-0.001}$. Assume \eqref{hp:long} for the rest of the proof and take a real $0\le\chi\le1$ smooth and compactly supported on the regular energies of the open band away from zero. Define the spatial Fourier coefficient of the spectrally truncated evolution and its damped extension by
\[
    \Phi_y^\chi(s,q)=\sum_x e^{iq\cdot(x-y)} |(U_{sT}\chi(H))_{xy}|^2,\qquad
    B_y(s)=e^{-|s|} \Phi_y^\chi(s,q),\qquad s\in\R .
\]
The function $B_y$ is even since $U_{-sT}\chi(H)=\overline{U_{sT}\chi(H)}$. We use the time Fourier transform $\widehat B(\xi)=\int e^{i\xi s} B(s)\,\rmd s$. With $\eta=1/(2T)$, $\omega=\xi/T$, the positive-time transform is
\begin{equation}\label{hp:fourier}
    \int_0^\infty e^{i\xi s} B_y(s)\,\rmd s
    =\frac{\eta}{\pi}\int_\R \sum_x e^{iq\cdot(x-y)} (G_+\chi(H))_{xy}\overline{(G_-\chi(H))_{xy}}\,\rmd E .
\end{equation}
Indeed $G_\pm=i\int_0^\infty e^{-\eta v+i(E\pm\omega/2)v}U_v\,\rmd v$. Applying Plancherel in $E$ identifies the two time variables and leaves the factor $2\eta=1/T$. The change of variables $v=sT$ then gives \eqref{hp:fourier}.

\paragraph{Replacing the operator cutoff by a scalar.}
Replacing both factors $\chi(H)$ in \eqref{hp:fourier} by $\chi(E)I_N$ costs $O_\chi(\sqrt\eta+|\omega|)$, uniformly in $y,q$. Indeed for either sign and every real $x$,
\[
    \int_\R\frac{|\chi(x)-\chi(E)|^2} {(x-E\mp\omega/2)^2+\eta^2}\,\rmd E
    \le C_\chi(1+\omega^2/\eta).
\]
Split at distance one from $x\mp\omega/2$ and use the Lipschitz bound on the inner interval. Apply the spectral theorem to $\delta_y$ and Cauchy--Schwarz to each product difference, using $\int\|G_\pm\delta_y\|^2\,\rmd E=\pi/\eta$ and the contraction bounds on the cutoffs and phases.

By symmetry of the resolvents and Proposition~\ref{prop:mixhp}, the result differs by at most $C_\chi\lambda^{3a_1}$ from
\[
    \int \frac{\chi(E)^2p_*(E)}{\pi(1+d_q(E)-i\xi)}\,\rmd E
    \qquad (|\xi|\le\lambda^{-a_1}).
\]
The error from the cutoff replacement is absorbed in this bound by \eqref{hp:long}. Adding the formula at $-\xi$ and using evenness, we obtain, with overwhelming probability,
\begin{equation}\label{hp:Fourierapprox}
    \sup_{|\xi|\le\lambda^{-a_1}} |\widehat B_y(\xi)-\widehat B_{\rm det}(\xi)|
    \le C_\chi\lambda^{3a_1},\qquad B_{\rm det}(s)=\int\frac{\chi(E)^2p_*(E)}{\pi} e^{-(1+d_q(E))|s|}\,\rmd E .
\end{equation}
All estimates here are uniform in $q,y$ in the stated range.

\paragraph{Time smoothing.}
Take an even Schwartz function $\psi$ with $\widehat\psi$ supported in $[-1,1]$ and $\widehat\psi(0)=1$. Write $b=\lambda^{a_1}$ and $\psi_b(s)=b^{-1}\psi(s/b)$. Fourier inversion of \eqref{hp:Fourierapprox} gives $\|\psi_b*(B_y-B_{\rm det})\|_\infty\le C_\chi\lambda^{2a_1}$. Since $d_q\lesssim_K1$, the function $B_{\rm det}$ is uniformly Lipschitz and $\|\psi_b*B_{\rm det}-B_{\rm det}\|_\infty=O_\chi(b)$. For the random term, we conjugate the observable $D_q$ by $U_{vT}$ in the state $U_{sT}\chi(H)\delta_y$. Since $\chi(H)$ commutes with $U_{sT}$ and the state has norm at most one, we obtain
\[
    |\Phi_y^\chi(s+v,q)-\Phi_y^\chi(s,q)|
    \le\|[U_{vT},D_q]\chi(H)\|
    \le C_{\chi,K}\lambda^{-3\gamma}\sqrt{|v|},\qquad |v|\le1 .
\]
The last step uses \eqref{eq:dyncomm}, $T\eta_{\min}\to0$ and $|q|r_T\le K$. This bound also holds for $|v|>1$ by boundedness, increasing the constant. The exponential damping contributes at most $\min(1,|v|)$. Integrating this modulus of continuity against $|\psi_b(v)|$ and using the estimates on the smoothed functions gives
\begin{equation}\label{hp:cost}
    \|B_y-B_{\rm det}\|_\infty\lesssim_{\chi,K} \lambda^{2a_1}+b+\lambda^{-3\gamma}\sqrt b=o(1)
\end{equation}
since $a_1/2-3\gamma=2\gamma>0$. In particular, the same smoothing scale $b$ works over the whole range \eqref{hp:long}.

\paragraph{Removal of the spectral cutoff.}
On $[0,S]$, removing the damping multiplies the error by at most $e^S$. At this stage we may replace $p_*/\pi$ by $\rho$ and $d_q(E)$ by $r_T^2 q^{\mathsf T}D(E)q$, since both approximations have uniform $o(1)$ errors on the support of $\chi$. This proves \eqref{hp:all} with $\chi(H)$ in the initial state and $\chi(E)^2$ inserted in the limiting multiplier. The cutoff can be chosen with $\int(1-\chi)^2\rho$ arbitrarily small. As in \eqref{eq:fast-cut}, $\|(1-\chi(H))\delta_y\|^2=\int(1-\chi)^2\rho+o(1)$ uniformly in $y$ on the event $\|H-H_0\|\le\lambda^{1/2}$. The error in the spatial test is at most twice the norm of this discarded vector. The deterministic error is at most $\int(1-\chi^2)\rho$. Thus for any fixed $\eps$ choose $\chi$ first and take $\lambda$ sufficiently small afterwards. This proves \eqref{hp:all}. Each qualitative error is uniform over the stated families of $T$, since a deterministic sequence of times violating uniformity would itself obey the hypotheses. Taking a union bound over the family completes the proof.
\end{proof}

\subsection{Bounded tests and the unfiltered lower bound}

\begin{corollary}[Unfiltered tests and the periodic limit]\label{cor:hpmsd}
Under the assumptions of Theorem~\ref{thm:hpheat}, if $T/\Th\to0$, then for any fixed bounded continuous $g$ on $\R^d$ and $S<\infty$, the difference in \eqref{site-euclidean} tends to zero uniformly over all $y$ and $0\le s\le S$ with overwhelming probability at each fixed tolerance. The same statement holds in the periodic setting of \eqref{site-periodic} for continuous tests if $T/\Th\to\theta>0$. This proves the spatial profile in Theorem~\ref{main:profile} and implies Corollary~\ref{flow:lower}.
\end{corollary}

\begin{proof}
For a compactly supported smooth $g$, use the periodization in the proof of Theorem~\ref{site-profile}. The total absolute weight of Fourier coefficients is bounded independently of $\lambda$, and the tail $|2\pi h n|>K$ of the periodization can be made uniformly small by choosing $K$ large. On the remaining modes the uniform estimate \eqref{hp:all} applies. The resulting Riemann sums converge uniformly in $s\in[0,S]$ by joint continuity on compact sets of the mixture of heat multipliers and the uniform summable tail. Uniform approximation gives the same claim for compactly supported continuous tests. For bounded continuous tests use a smooth spatial cutoff. The limiting mixtures have second moments $s c_d\le S c_d$, hence are uniformly tight, and the same cutoff test bounds the random discarded mass with overwhelming probability. The periodic case follows by trigonometric approximation, including the continuous squared distance test in \eqref{site-wrap}.

Finally apply this result to $g_M(z)=\min(|z|^2,M)$. The limiting truncation error is uniform in $s\le S$, since if $X$ has the mixture law at time one then
\[
    \sup_{0\le s\le S}\E[(s|X|^2-M)_+]\le\E[(S|X|^2-M)_+]\longrightarrow0 .
\]
Choose $M$ so this is below half the prescribed tolerance, then apply the bounded-test result at the remaining half. The untruncated random moment dominates the truncated one for every realization. The same argument with $z_j^2$ proves the coordinatewise assertion. The positive part is bounded by $Sc_d$, so it also tends to zero in every fixed finite $L^p(\Prob)$.
\end{proof}

\addtocontents{toc}{\protect\tocgroup{III. The second moment and the two spectral edges}}
\section{Reduction to the spectral edges}\label{sec:reduction}

We now turn to the second moment in the regime \eqref{intro:time}. Recall that $r=\sqrt T/\lambda$, $h_T=\lambda^2 T$ and $A_T=L^2/r^2$. The first two quantities measure the distance and time scales of diffusion, respectively, and $A_T$ is the squared diameter of the torus in diffusive units, up to a dimensional constant. We first give a criterion for convergence that applies in every dimension $d\ge3$.

\begin{theorem}[A sufficient condition on time and volume]\label{th:main}
Suppose $d\ge3$ and \eqref{intro:time} holds. If, for some fixed $0<a<1$,
\begin{equation}\label{eq:window}
    \min\{h_T\lambda^{a(d+2)/(d-2)},\ A_T\lambda^{ad/(d-2)}\} \longrightarrow0,
\end{equation}
then \eqref{eq:result} holds. In particular, $\max_y\mathcal E_y(T)$ converges to zero in $L^2$ with respect to the disorder.
\end{theorem}

The two alternatives in \eqref{eq:window} come from different bounds on the contribution of energies near the edges. The first uses the small velocity of the evolution on these spectral subspaces. The second uses the diameter of the torus. In both bounds we exploit the small spectral weight of a point source near the edges.

Increasing $a$ only weakens \eqref{eq:window}, so we may assume $4/5\le a<1$. For $h_T\le\lambda^{-0.01}$, Section~\ref{sec:early} proves the conclusion without any further restriction on $L$. For $h_T\ge\lambda^{-0.01}$, we introduce the width
\begin{equation}\label{eq:w}
    w=\max\{\lambda^{2a/(d-2)},(L\lambda^2)^{-2/(d-1)}\}.
\end{equation}
Let $0\le\chi_w\le1$ be smooth, equal to one on $[-2d+2w,2d-2w]$ and zero off $[-2d+w,2d-w]$, with fixed rescaled transition profiles. Proposition~\ref{bulk:inner} shows that the second moment of $U_{sT}\chi_w(H)\delta_y$ has the desired limit independently of \eqref{eq:window}. Thus it suffices to show that
\begin{equation}\label{eq:missing}
    \sup_{y,\ 0\le s\le S}r^{-1} \|d_y U_{sT}(1-\chi_w(H))\delta_y\|_2=o(1)
\end{equation}
with overwhelming probability at every fixed tolerance. Section~\ref{bulk:end} proves \eqref{eq:missing} under \eqref{eq:window} and shows that the estimate is necessary for uniform convergence of the second moment in this time range. The subsequent sections remove \eqref{eq:window} by estimating the edge contribution uniformly in $y$ for $d\ge4$ and controlling the fraction of exceptional sites for $d=3$.

\section{From spatial Fourier modes to second moments}\label{sec:chord}

Proposition~\ref{bulk:inner} requires control of the probability at distances much larger than $r$. We extract this information from a single Fourier mode in each coordinate direction. The frequency must belong to the reciprocal lattice so that the phase is independent of the representative of the displacement on the torus.

\begin{lemma}[Chord criterion]\label{bulk:chord}
Let $\mu_{s,y}$ be finite positive measures on the torus, written in the centered coordinates $z=[x-y]_L$. Assume that after rescaling by $r$ these measures converge to $\nu_s$ against bounded continuous tests, uniformly in $y$ and $0\le s\le S$, as in Corollary~\ref{cor:hpmsd}. Fix a coordinate $j$ and a positive frequency $q\in(2\pi/L)\Z$ with $qr\to0$. Set
\[
    C_q(z)=\frac{2(1-\cos(q z_j))}{(qr)^2}.
\]
If, uniformly in $s$ and $y$,
\[
    \int C_q(z)\,\rmd\mu_{s,y}(z)=s c_d/d+o(1),
    \qquad \int_{|qz_j|>\pi}(z_j/r)^2\,\rmd\mu_{s,y}(z)=o(1),
\]
then $\int (z_j/r)^2\,\rmd\mu_{s,y}(z)=s c_d/d+o(1)$ with the same uniformity. The second hypothesis is automatic for $q=2\pi/L$. If the hypotheses hold with overwhelming probability at each fixed tolerance, so does the conclusion.
\end{lemma}

\begin{proof}
Fix $K>0$ and choose a continuous function $0\le\varphi\le1$ equal to one on $|u|\le1/2$ and zero on $|u|\ge1$. Write $\varphi_K(z)=\varphi(z/(Kr))$. Taylor expansion gives $C_q(z)=(z_j/r)^2+o(1)$ uniformly on the support of $\varphi_K$. Since the total masses are bounded by the constant test, both truncated integrals converge uniformly to
\[
    \int_{\R^d}\varphi(u/K)u_j^2\,\rmd\nu_s(u).
\]
This expression tends to $s c_d/d$ uniformly in $s$ as $K\to\infty$, since $\nu_s$ is the dilation of $\nu_1$ by $\sqrt s$ and $\nu_1$ has finite second moment and is invariant under coordinate permutations. The hypothesis on the full chord integral therefore makes $\int(1-\varphi_K)C_q\,\rmd\mu_{s,y}$ arbitrarily small by taking $K$ large and then $\lambda$ small. On $|qz_j|\le\pi$ we have
\[
    \frac{4}{\pi^2}(z_j/r)^2\le C_q(z)\le (z_j/r)^2.
\]
This controls the omitted part of the second moment on this region. The second hypothesis controls its complement. At any fixed tolerance the argument uses only finitely many bounded tests, so it preserves overwhelming probability.
\end{proof}

\section{Resolvent comparison on a growing energy interval}\label{sec:flow}

Two difficulties arise when one extends Theorem~\ref{th:law} to an interval approaching the entire free band. Near an edge the density of states tends to zero, reducing the damping and changing the scale of the quadratic form. Near the center of the band the signed matrix $K=h\circ h$ can have an eigenvalue close to $-1$. We treat both effects with a single stopping time.

For $4/5\le a<1$ we set
\[
    e=(1-a)/100,\qquad \delta=a+50e,\qquad \logscale=1+|\log\lambda|,
    \qquad \eta_0=\lambda^{-1}L^{-2}.
\]
Thus $\eta_0\Th=\lambda\to0$. We consider the domain
\begin{equation}\label{eq:domain}
    \Delta=\min(1,2d-|E|)>0,\quad b(E)=\pi\rho(E)\gtrsim\lambda^a,\quad L\lambda^2 b(E)\to\infty,
    \qquad \eta_0\le\eta\le C\lambda^2 b(E).
\end{equation}
Uniformity in \eqref{eq:domain} means that we fix the implicit constants and impose $L\lambda^2 b(E)\ge u_\lambda$ for any given deterministic sequence $u_\lambda\to\infty$. The quadratic behavior of the dispersion at either endpoint and positivity and continuity of the density in the interior give $b(E)\asymp\Delta^{(d-2)/2}$.

In the following sections we write $p=\Im m$ in place of $p_*$, reserving $p_i=\Im g_{ii}$ for the random diagonal entries. We distinguish the scalar density factor $b(E)$ from the components $b_i$ of the vector in \eqref{eq:ward}.

\begin{proposition}[Relative comparison on the growing interval]\label{bulk:prop}
With overwhelming probability, the following estimates hold at the physical endpoint uniformly over \eqref{eq:domain},
\[
    \max_i|G_{ii}-m|\le\lambda^{a+30e},\qquad \max_i\sum_j |G_{ij}|^4\le \lambda^{2\delta}p/\eta,\qquad
    \cD_{\rm end}\simeq_{C\lambda^{10e}}p^2(I_N-\cK).
\]
The definitions in \eqref{eq:mdef}--\eqref{eq:kern} apply also at the center of the spectrum.
\end{proposition}

\subsection{Scalar equation and initial estimates}
As in Section~\ref{free-section}, set $A(k)=(\eps(k)-\alpha-i\nu)^{-1}$ with $\alpha=E+\lambda^2\Re m$, $\nu=\eta+\lambda^2p=t_0p$. We solve the scalar equation by contraction on the disk of radius $b(E)/2$ centered at $m_\infty(E+i0)$. Every trial value of $m$ in this disk satisfies $\nu\asymp\lambda^2 b(E)$. By the modulus of continuity in the proof of Proposition~\ref{free-init}, the continuous transform changes from its boundary value by $O(\lambda)$, and $\int |A|^2\lesssim b(E)/\nu$. Comparing the sum on each lattice cell with the corresponding integral introduces an error $O(1/(L\lambda^2))$ in the scalar equation. For the derivative with respect to $m$, the bound $\int|A|^3\le\nu^{-1}\int |A|^2$ gives a discretization error $O(1/(L\nu))$, including the factor $\lambda^2$ from differentiation. The derivative of the continuous transform with respect to $m$ is $O(\lambda^2/\sqrt\nu)$. Thus the map preserves the disk and has Lipschitz constant $o(1)$, which gives
\begin{equation}\label{eq:scalar}
    m=m_\infty(E+i0)+O(\lambda+(L\lambda^2)^{-1}),\quad p=(1+o(1))b(E),\qquad t_0\asymp\lambda^2 .
\end{equation}
This also shows that the real parts for different admissible widths differ by $o(p)$. The hypotheses imply $\nu\ll\Delta$ and $L\nu\to\infty$.

We write $f(q)=\widehat F_0(q)$ and measure frequency distances on the continuous torus. We next prove the following two estimates for the initial kernel,
\begin{equation}\label{eq:gap}
    1-f(q)\asymp\min\{1,\Delta |q|^2/\nu^2\},\qquad \sum_j F_{0,ij}^2\lesssim t_0^2 \logscale^3.
\end{equation}

\paragraph{Fourth powers of the free resolvent entries.}
Since $a$ can be arbitrarily close to one, we need the scale $t_0^2$ up to logarithmic factors in the second estimate of \eqref{eq:gap}. Write $B_x$ for the infinite-lattice Fourier coefficients of $A$. We claim
\begin{equation}\label{eq:bessel}
    |B_x|\lesssim (1+|x|)^{-1/2}e^{-c\nu |x|},\qquad \sup_n\sum_{x':\,x=(n,x')}|B_x|^2\lesssim \logscale^2 .
\end{equation}
For the first estimate set $R=|x|_\infty$. The Laplace representation gives
\[
    |B_x|\le\int_0^\infty e^{-\nu s}\prod_{j=1}^d |J_{x_j}(2s)|\,\rmd s,
\]
where $J_n$ is the Bessel function of the first kind. Each factor has modulus at most one. For $s<R/8$ the factor of order $R$ is exponentially small in $R$ by its power series. For larger $s$ we keep three factors and use $|J_n(z)|\lesssim |z^2-n^2|^{-1/4}$.

To verify this inequality for $z\ge1$, $n\ge0$, consider the integral with phase $z\sin u-nu$. If $|1-n/z|\le z^{-2/3}$, the second and third derivative tests on finitely many arcs give $Cz^{-1/3}$. For $n>z+z^{1/3}$, the first derivative test gives $C/(n-z)$. For $n<z-z^{1/3}$, we set $\epsilon'=1-n/z$ and apply the second derivative test where $|\sin u|\ge\sqrt{\epsilon'}/2$, and the first derivative test on the remaining monotonicity arcs with $|z\cos u-n|\gtrsim z\epsilon'$. These bounds imply the stated inequality, and $z<1$ follows from the series. On $[S',2S']$ with $S'\gtrsim1$, $\int |4s^2-n^2|^{-3/4}\rmd s\lesssim (S')^{-1/2}$ uniformly. H\"older's inequality applied to the three factors, followed by dyadic summation, proves the first bound of \eqref{eq:bessel}. For $R=0$ we use integrability of $|J_0(2s)|^d$.

For the second bound in \eqref{eq:bessel} take the Fourier coefficient in the first variable only. At transverse momentum $k'$ put $z'=\alpha+i\nu-2\sum_{j\ge2}\cos k_j$. The one-dimensional coefficient is bounded by $|(z')^2-4|^{-1/2}$ because the residue inside the unit circle gives this denominator times a power of a root of modulus less than one. The distribution of the transverse dispersion assigns mass $O(u\log(2/u))$ to every interval of length $u\le1$. To see this, we dominate the indicator by a constant times a Gaussian of width $u$ and use $|J_0(2s)|^{d-1}\lesssim (1+|s|)^{-1}$ in Fourier inversion. Parseval's identity in the transverse variables and dyadic summation about $\pm2$ now yield the second bound.

For $|x_1|\le\nu^{-2}$ we sum $e^{c\nu|x|}|B_x|^4\lesssim(1+|x_1|)^{-1}|B_x|^2$ using the slice bound. For $|x_1|>\nu^{-2}$ the remaining exponential decay and $\sum_x|B_x|^2\lesssim1/\nu$ suffice. Decreasing $c$ if necessary gives $\sum_x e^{c\nu |x|}|B_x|^4\lesssim \logscale^3$. When we periodize the absolutely convergent Fourier series on the grid, weighted H\"older's inequality introduces only a bounded factor since $\sup_x\sum_{n\in\mathbb Z^d}e^{-c\nu|x+Ln|/3}\lesssim1$. Thus $\sum_jF_{0,ij}^2\lesssim t_0^2 \logscale^3=o(t_0^{1+\delta})$.

\paragraph{Fourier gap.}
Identity~\eqref{free-difference} gives $1-f(q)= (t_0/2)\langle |\eps(k+q)-\eps(k)|^2|A(k)A(k+q)|^2\rangle_L$. For $|q|\le\nu/\sqrt\Delta$ the upper estimate follows from $|\eps(k+q)-\eps(k)|^2\lesssim |q|^2(\Delta+|\eps(k)-\alpha|+|q|^2)$, $|A(k+q)|\le1/\nu$ and $t_0\langle |\eps(k)-\alpha||A(k)|^2\rangle_L\lesssim t_0 \logscale$. For larger frequencies the upper bound follows from stochasticity of $F_0$.

For the lower bound near either endpoint take a chart at a point with all cosines $\alpha/(2d)$ and choose the signs of the sines so that all terms in
\[
    \eps(k+q)-\eps(k)=-2\sum_j\big[\cos k_j(1-\cos q_j)+\sin k_j\sin q_j\big]
\]
have the same sign. This persists on a ball of radius $c\sqrt\Delta$, with $|\sin k_j|\gtrsim\sqrt\Delta$ and $|\cos k_j|\gtrsim1$. Hence the difference has modulus at least $c'\sqrt\Delta|q|$ for every chosen $q$. The part with $|\eps(k)-\alpha|\le\nu$ occupies a grid fraction at least $c'\nu p$ by solving for one coordinate and using $1/L=o(\nu)$. On this part, writing $b'$ for the modulus of the difference, $|A(k+q)|\gtrsim(\nu+b')^{-1}$. This gives the required lower bound. In the fixed interior the chart argument in the proof of \eqref{free-gap} works for small $|q|$, including $E=0$. For the other $q$ the opposite-sign Bessel estimate \eqref{free-opposite} and the $O((L\nu)^{-1})$ cell error give $|f(q)|=o(1)$. This proves \eqref{eq:gap}.

\subsection{Comparison up to the stopping time}

\begin{proof}[Proof of Proposition~\ref{bulk:prop}]
We follow the proof of Theorem~\ref{th:law}, replacing the threshold for the fourth powers in Section~\ref{flow:stopping} by a multiple of $t$. This yields a gain of $\lambda^\delta$ in the diagonal estimate uniformly down to the smallest width. We stop the evolution at the first time any inequality below becomes an equality, including the additional bound on $K$ specified below. The first three bounds are
\begin{equation}\label{eq:stop}
    A_t=\lambda^{2\delta}t,\quad \max_i|r_i-m|\le\lambda^{a+30e},\quad \cX\simeq_{\lambda^{10e}}\cX_{\rm ref},\quad
    \max_i\mathcal H_i\le A_t .
\end{equation}
Here $r_i=g_{ii}$, $\mathcal H_i=\sum_j F_{ij}^2$, $F=|\sqrt t\,g|^{\circ2}$ and the graph and its inverse are as in \eqref{eq:graph}--\eqref{eq:ref}. By \eqref{eq:gap} the initial fourth powers are $o(A_{t_0})$. Up to this stopping time $B=pI+O(\lambda^{a+30e})$ and the Ward identity gives $F\one=\one+O_\infty(\lambda^{30e})$. Thus $\|h\|\lesssim(p\sqrt t)^{-1}$ for $h=\sqrt t\,g$ while its row norms are $1+O(\lambda^{30e})$.

\paragraph{Control of the signed matrix at zero energy.}
To accommodate an eigenvalue near $-1$, we apply the shifted contraction of Barez and Long~\cite{BL}. Its starting point in every dimension considered here is the bound
\[
    \Re\widehat K_0(q)\le t_0\langle(\Re A)^2\rangle_L
    =\tfrac12(1+t_0\Re\langle A^2\rangle_L)=\tfrac12+o(1),
\]
using positivity of both imaginary parts and the derivative estimate preceding \eqref{eq:scalar}. With $\theta=t/t_0$, we supplement \eqref{eq:stop} by
\[
    \|K-K^{\rm ref}\|\le\lambda^{10e},\qquad K^{\rm ref}=\theta K_0[I-(1-\theta)K_0]^{-1}.
\]
For $|z|\le1$ and $\Re z\le.6$ we have $|\theta z/(1-(1-\theta)z)|\le 2.5\theta$. The real part of this fraction is at most $0.6$, since for fixed $\Re z$ it is maximized when $\Im z=0$. The matrix $K_0$ is diagonal in the Fourier basis and satisfies $\|K_0\|\le\|F_0\|=1$. Hence $\Re K\preceq(0.6+\lambda^{10e})I$ before stopping. Together with $\|K\|\le\|F\|\le1+O(\lambda^{30e})$, this gives $\|(I+\alpha' K)/2\|\le1-c$ for $0\le\alpha'\le1$. Taking $\alpha'=u/t$, we obtain the convergent series
\[
    U=\frac12\sum_{n\ge0}[(I+\alpha' K)/2]^n,
    \qquad \|U\|=O(1),\qquad \|U\|_{\infty\to\infty}=O(\logscale).
\]
Indeed, $\alpha' F b\le b$ and $b_i\asymp p$ bound the maximum absolute row sum of each of the first $C\log N$ terms by a constant. For the remaining terms the geometric decay in operator norm absorbs the loss $\sqrt N$ in passing to the maximum absolute row sum.

\paragraph{Initial inverse with a small exceptional set of frequencies.}
Let $\Pi$ project onto nonconstant modes with $f(q)>\lambda^{20e}$. By Parseval and \eqref{eq:gap} its rank fraction is $\beta\lesssim\lambda^{4-40e}\logscale^3$. Since $p\lesssim\sqrt\Delta$,
\[
    p^2\cX_0\preceq(1+2\lambda^{20e})Q+C\Pi+Ct_0^2\Lambda^+ .
\]
The graph barrier and the affine identity \eqref{eq:ref} give
\begin{equation}\label{eq:upperx}
    p^2\cX\preceq(1+C\lambda^{10e})Q+C\theta\Pi+Ctt_0\Lambda^+ .
\end{equation}
In dimension at least three the sum of $|q|^{-2}/N$ over nonzero frequencies is bounded, so $v^*\Lambda^+v\lesssim\|v\|_1^2$. Also $\|\Pi v\|_2^2\le\beta\|v\|_1^2$. The contribution of the last two terms to the quadratic form on $v$ is therefore at most $Ct\lambda^{2-40e}\logscale^3\|v\|_1^2$. This bound requires no quantitative rate of divergence for $L\lambda^2p$.

\paragraph{Drifts and quadratic variations.}
We record the dependence on $p$ in the estimates of Sections~\ref{flow:stopping}--\ref{flow:close}. All rates below are per unit of logarithmic time $\ell$. By the proof of \eqref{eq:ubounds}, the bounds on $C_0,C$ remain $O(\sqrt{A_t})$ and $O(\logscale\sqrt{A_t})$ since they use the row norms. The Ward estimate in \eqref{eq:zi} now reads
\[
    \|Z_i h\|^4\lesssim (p^2t)^{-1}(F^3)_{ii}
    \lesssim p^{-2}\lambda^{2\delta},\qquad Z_i=\Diag(h_{i\cdot}).
\]
The diagonal drift and bracket are $O(\logscale\lambda^\delta)$ and $O(\lambda^{2\delta})$. The signed drift error and bracket in the proof of \eqref{eq:kito} are $O(\logscale\lambda^\delta/p)$ and $O(\lambda^\delta/p)$, respectively. Indeed, the contraction and $hCh$ terms each have absolute row sum at most $C\|h\|\logscale\sqrt{A_t}$, and the bracket is bounded by $C\max_i\|Z_i h\|^2$. The same bounds apply to the drift error and the bracket on a bounded deterministic test in \eqref{eq:row-noise}. In particular $\lambda^\delta/p\lesssim\lambda^{50e}$.

For the graph drift in \eqref{eq:dit}, $\|[\Diag f,h]\|_{\HS}^2\asymp p^{-2}\cD(f)$. In the middle term of \eqref{eq:commut} each use of the Ward identity inserts $p^{-1}$, so the squared bound is $C A_t/(p^2 t)$ times the squared commutator norm. The contracted error has the same factor by $\|h\|^2\lesssim(p^2t)^{-1}$. The moving weights divide the diagonal errors by $p$. Hence the relative drift is $O(\logscale\lambda^\delta/p)$. For the noise vectors $v_x$ in \eqref{eq:noisevec}, the two factors of $B$ and the row estimate above give
\[
    \sum_x\|v_x\|_2^2\lesssim p^2(\lambda^\delta/p)\cD(f),\qquad \sum_x\|v_x\|_1^2\lesssim t^{-1}\cD(f).
\]
For the second bound use $p^4\|[\Diag f,h]\|_{\HS}^2\|h\|^2$. Using \eqref{eq:upperx} their total squared norm in $\cX$ is bounded by
\[
    C(\lambda^\delta/p+p^{-2}\lambda^{2-40e}\logscale^3)\cD(f)
    \lesssim\lambda^{50e}\cD(f).
\]
The moving-weight bracket is $O(\lambda^{2\delta}/p^2)$ in relative units.

\paragraph{Improvement of the stopped estimates.}
The length of the interval in logarithmic time is $O(\logscale)$. Lemma~\ref{lem:mg} therefore gives diagonal deviations $o(\lambda^{a+30e})$ and bounds the supremum of the martingale part of $K$ by $O(\lambda^{20e})$ with overwhelming probability. Subtracting the Riccati solution $K^{\rm ref}$ from the damped integral equation for \eqref{eq:kito}, we bound the quadratic error before stopping by $\lambda^{10e}\|K-K^{\rm ref}\|$ and absorb it in the running supremum. Since $\|K^{\rm ref}\|\le 2.5e^{-\ell}$, the coefficient $2\|K^{\rm ref}\|$ in Gronwall's inequality has bounded integral. Thus $\|K-K^{\rm ref}\|=O(\lambda^{20e})$.

The deterministic normalization in the proof of \eqref{eq:ximprove} still applies since $\cX_0\succeq(2p^2)^{-1}Q$, the relative source error from $B^{-2}$ is $O(\lambda^{30e})$, and the integrated relative bracket is $O(\logscale\lambda^{50e})$. The normalized inverse error is $O(\lambda^{20e})$ with overwhelming probability.

Finally, inverting \eqref{eq:upperx} as in \eqref{eq:fupper} and testing the resulting bound on $F$ against $Fe_i$ gives
\[
    (F^3)_{ii}\lesssim N^{-1}+\lambda^{10e} A_t+t\lambda^{2-40e}\logscale^3
    \lesssim\lambda^{10e} A_t,
\]
because $1/(Nt)\lesssim\lambda L^{2-d}\le\lambda^3$ and $2-40e-2\delta=60e$. In the drift of $\mathcal H_i/A_t$ computed from \eqref{eq:hdrift} the main term is now $-\mathcal H_i/A_t$. The $hCh$ error after division is $O(\logscale p^{-1/2}(A_t/t)^{1/4})=O(\logscale\lambda^{25e})$ by interpolating its row infinity and Euclidean bounds. The other drift error and bracket are both $O(\lambda^{10e})$. Lemma~\ref{lem:mg} now rules out equality in the fourth-power bound with overwhelming probability. Since all the estimates hold up to the same stopping time, continuity implies that the flow reaches the physical endpoint. There $t=\eta/p$, giving both entry estimates in the proposition. The graph comparison follows by inversion and \eqref{eq:gapendpoint}. To pass to a polynomial net, the scalar contraction has derivative bounded away from one and \eqref{eq:gap} gives $I_N-\cK\succeq cL^{-2}Q$. Thus the interpolation in Section~\ref{flow:close} applies, also for the relative bound since $p$ has an inverse polynomial lower bound. One may use the strict improvement of the barriers to absorb the interpolation error in the first two estimates.
\end{proof}

\subsection{Estimates for individual rows and the velocity operator}
Fix the small constants
\[
    c=\frac{e}{100(d+1)},\qquad g_0=\frac{c}{10^4},\qquad \gamma=\frac{g_0}{100d}.
\]
These exponents are chosen in this order so the accuracy of the row estimate can absorb the loss in the velocity bound, which in turn controls the error in time inversion.

\begin{lemma}[Row comparison]\label{bulk:rowlaw}
On the domain \eqref{eq:domain}, estimate \eqref{eq:rowlaw} holds with the exponent $c$ above, for every prescribed polynomial-size family of deterministic tests with supremum norm at most one.
\end{lemma}

\begin{proof}
We adopt the notation of Lemma~\ref{lem:rowtests}, with $\theta=t/t_0$, $\cR_\ell=\theta F_0[I_N-(1-\theta)F_0]^{-1}$ and $\mathcal E=F-\cR_\ell$. Up to the stopping time of Proposition~\ref{bulk:prop} we have $\|\mathcal E\|\lesssim\lambda^{10e}$ by dividing the graph comparison by $p^2$, and the row mass error is $O(\lambda^{30e})$. To estimate $\cR_\ell\mathcal E$ in maximum absolute row sum, choose a smoothing radius $R_0$, a time $\ell_0$ and an exponent $a_0$ by
\[
    R_0=\min\{L,\sqrt\Delta/(\nu\sqrt\theta)\},\qquad \ell_0=e\log(1/\lambda),\qquad a_0=10c.
\]
For $\ell\ge\ell_0$ discard the terms with $n<\lceil\lambda^{a_0}/\theta\rceil$ in the lazy walk representation of $\cR_\ell$. These terms have total mass $O(\lambda^{a_0})$ in each row. By \eqref{eq:gap}, the remaining rows have Euclidean norm $O(\lambda^{-a_0 d/4}R_0^{-d/2})$. This follows by the Gaussian sum used in \eqref{eq:row-smooth} with $\nu/\sqrt\Delta$ in place of $t_0$. Each row of $\cR_\ell^2$ has second moment $O(R_0^2)$ by the first frequencies. On a ball of radius $\lambda^{-a_0}R_0$, Cauchy--Schwarz therefore bounds the absolute row sum of $\cR_\ell\mathcal E$ by $O(\lambda^{a_0}+\lambda^{10e-3a_0d/4})$. Outside the ball, the row mass of $\cR_\ell^2$ is $O(\lambda^{2a_0})$ by the second moment estimate. Since the total row masses of the nonnegative matrices $\cR_\ell F$ and $\cR_\ell^2$ differ by $O(\lambda^{30e})$, the bound on the absolute row sum extends to the complement. The backward test from Lemma~\ref{lem:rowtests} cancels right multiplication in \eqref{eq:row-sde}. The martingale supremum is $O(\lambda^{20e})$ and the initial Gronwall factor at most $\lambda^{-2e}$. After $\ell_0$, iterating the remaining left multiplication by $\mathcal E$ a fixed number $m$ of times gives the bound $C_m(1+\logscale)^m(\lambda^{a_0}+\lambda^{10em}\sqrt N)$. Taking $10em>B_0d/2+1$ makes this $o(\lambda^c)$. The deterministic nets in the terminal time and spectral parameter from Lemma~\ref{lem:rowtests} still apply, since the inverse damping and the volume grow at most polynomially.
\end{proof}

\begin{proposition}[Velocity at a varying density]\label{bulk:vel}
Let $D_f$ be one of the sine or cosine coordinates in Section~\ref{sec:velhp}, $A_f=[D_f,H_0]$ and $P_v=\one_{\{|H-E|\le v\}}$. With overwhelming probability, uniformly on \eqref{eq:domain},
\begin{align}
    \|P_v A_f P_v\|&\lesssim \lambda^{-\gamma}\frac{\sqrt v}{\lambda\sqrt p}
    \quad(v\ge\eta_0),\label{eq:slice}\\
    |G_{ij}(E+i\eta)|&\le\lambda^{-C}\exp\{-c'\lambda^{2\gamma} \lambda\sqrt{\eta p}\,|i-j|_L\}. \label{eq:tail}
\end{align}
\end{proposition}

\begin{proof}
\emph{Compression to spectral intervals.}
As in Lemma~\ref{lem:twist}, we couple the evolutions for the prescribed widths and a dyadic grid of auxiliary widths between $\eta_0$ and $\lambda^2 b(E)$ using the same Brownian motion in variance time. In addition to all the stopping conditions of Proposition~\ref{bulk:prop}, we impose
\[
    \|p^2\mathsf K\|\le\lambda^{-\gamma},
    \qquad \mathsf K=\lambda\sqrt t\,h A_f h .
\]
Before this common stopping time, we center the spectral intervals of $H_\sigma$ at $E'=E+u\Re m$, with $m$ computed at the original width. For $v\ge up+\eta_0$ and $v\lesssim\lambda^2p$ take an auxiliary width $\eta'\asymp v$. By \eqref{eq:scalar} its $p'$ is comparable to $p$ and $t'\asymp v/p$. The inverse of its $g'$ differs from $H_\sigma-E'$ by $O(v)$ in norm since the change in $\Re m$ is $o(p)$ and the diagonal error is $o(p)$. Thus the product of the projection onto the interval of radius $v$ about $E'$ with $(h')^{-1}$, in either order, has norm $O(v/\sqrt{t'})$. Solving for $A_f$ in the definition of $\mathsf K$ at the auxiliary width gives \eqref{eq:slice} with this shifted center. For larger $v$ the same bound follows from $\|A_f\|\le 2d$. At $u=0$ this is the claimed physical center.

\paragraph{Exponential decay.}
Let $W=((H_\sigma-E')^2+(tp)^2)^{-1/2}$. The dyadic decomposition from Lemma~\ref{lem:twist} starting at $Ctp$ gives
\[
    \|W^{1/2}A_fW^{1/2}\|\lesssim \logscale^2\lambda^{-\gamma}/(\lambda p\sqrt t),
    \qquad \|W^{-1/2}gW^{-1/2}\|\lesssim1 .
\]
For the latter use the resolvent with width $tp$ at $E'$ and a perturbation of size $O(tp)$, together with $\|g\|\lesssim1/(tp)$, as in that lemma. The exponential conjugation with exponent $\pm\lambda^{2\gamma}\lambda p\sqrt t$ therefore has small linear error $O(\logscale^2\lambda^\gamma)$ and quadratic error $O(\lambda^{4\gamma+2}p)$. It gives \eqref{eq:tail} at the endpoint and the analogous bound with $\sqrt{\eta p}$ replaced by $p\sqrt t$ along the characteristic.

For the row test of Lemma~\ref{lem:twist} use the radius $R=\lambda^{-3\gamma}/(\lambda p\sqrt t)$. The reference walk has second moment $O(1/(\lambda^2p^2t))$ by \eqref{eq:gap} and independent centered lifts. Impose the row test barriers of Lemma~\ref{lem:twist} with threshold $\lambda^{c/2}$ and the new radii. They are improved by Lemma~\ref{bulk:rowlaw}, using a multiplicative grid of radii as before. Inside radius $R$ the resulting second-moment error is at most $R^2\lambda^{c/2}=o(1/(\lambda^2p^2t))$ and the exponential bound controls the exterior to every power. Since $\mathsf K=-\lambda t[D_f,h]$, this proves $\sum_j|(p^2\mathsf K)_{ij}|^2\lesssim p^2 t$.

\paragraph{High moments of the compressed velocity.}
We apply the argument of Lemma~\ref{lem:hightrace} with $Y'=p^2i\lambda\sqrt t\,h^* A_f h$ and $a_t=p^2t$. The two identities relating $Y'$ and $p^2\mathsf K$ still have bounded prefactors and give
\[
    \|Y'\delta_i\|\lesssim\sqrt{a_t},\quad |Y'_{ii}|\lesssim a_t,
    \quad \|Y'h^*\delta_i\|\lesssim 1+p^{-1}\lambda^{a+30e-\gamma}\lesssim1 .
\]
For the third bound the adjoint identity first gives $\|Y' B h^*\delta_i\|\lesssim p$ and then one replaces $B$ by $pI$. The drift term $J$ in the equation for $Y^\prime$ is $O(1+\sqrt{A_t/a_t})=O(1)$ by the same row Schur test. In the interpolation of all positive moments use $a_t^{-1}(|Y'|^m)_{ii}$ in place of $t^{-1}(|Y|^m)_{ii}$ and $\|h\|^2\lesssim a_t^{-1}$. In each of the lower-order terms this yields $C_m a_t N^{1-\beta}(a_t^{-1}\Tr(Y')^m)^\beta$ for an exponent $\beta<1$, hence at most $C_m N^{1-\beta}(\Tr(Y')^m)^\beta$. At the band center the two real noise directions may mix substantially at the start of the evolution. On a fixed initial interval of logarithmic time, boundedness of $\|U\|$ gives a drift of at most $C_m(\Tr (Y')^m+N)$ by the seminorm estimate \eqref{eq:hightrace-mix}. For $\ell$ above a sufficiently large fixed constant, $\|U-I\|$ is as small as needed, since $\|K\|\le2.5e^{-\ell}+O(\lambda^{10e})$. The drift is then at most $-m\Tr (Y')^m/4+C_mN$. Initially $\|Y'_0\|\lesssim1$. Gronwall's inequality on the initial interval and integration up to the stopping time on the remaining interval yield $\E\Tr(Y'_{\rm stop})^m\lesssim_m N(1+\logscale)$. Choosing the even integer $m$ sufficiently large rules out equality in the threshold for $p^2\mathsf K$ with overwhelming probability. For \eqref{eq:slice} we may choose a fixed admissible auxiliary width comparable to $\lambda^2 b(E)$ at each energy, since $p=(1+o(1))b(E)$. A polynomial energy mesh of spacing $o(\eta_0)$ then suffices by enlarging the spectral intervals by a factor of two. To obtain \eqref{eq:tail} uniformly, ordinary additive interpolation would lose the exponential decay. Instead, keep the exponential weight fixed when interpolating to a nearby parameter. Conjugation leaves scalar perturbations unchanged. The conjugated inverse at the mesh point has polynomial norm, so a Neumann series gives the same bound up to a factor of two on a sufficiently fine polynomial mesh cell. The exponent can be decreased by a fixed factor to use $p,\eta$ at the new parameter.
\end{proof}

\paragraph{Commutator bound for the evolution.}
For a spectral interval $J$ inside the kept band on which $b(E)\asymp p_J$, the dyadic block proof of Proposition~\ref{prop:comm-dyn} gives
\begin{equation}\label{eq:dyn}
    \|[U_v,D_f]\one_J(H)\|\lesssim \lambda^{-\gamma}\sqrt{|v|}/(\lambda\sqrt{p_J}),
    \qquad 0<|v|\le\eta_0^{-1}.
\end{equation}
Indeed, in each spectral block we keep the right projection and choose the center in the intersection of its input interval with $J$. For neighboring intervals of size $1/|v|$, Duhamel's formula gives $|v|$ times the velocity bound. For separated intervals of size $b'$ the Sylvester estimate gives $2/b'$ times the corresponding bound. At each scale only a bounded number of blocks occur per row and column, so geometric summation gives \eqref{eq:dyn}. Only polynomially many predetermined centers are needed. We will use coordinate commutators here, so no commutation of a sharp cutoff with a spatial phase is required.

\section{Spectral mass and velocity near the edges}\label{sec:edge}

We need two estimates at several different distances from the band edges. The first bounds the amount of spectral mass of a point source near either edge, and the second controls the velocity of that part of the evolution. In this section $b$ denotes an energy width, distinct from the density factor $b(E)$.

\begin{lemma}[Estimates at both band edges]\label{bulk:edge}
Let $\lambda^{2-\epsilon_0}\lesssim b\ll1$ with fixed $\epsilon_0>0$, and let $P_b^\pm=\one_{\{2d\pm H\le Cb\}}$ with $C$ fixed. With overwhelming probability,
\begin{equation}\label{eq:edge}
    \max_y\|P_b^\pm\delta_y\|_2^2\lesssim b^{d/2},\qquad \|A_f P_b^\pm\|\lesssim\sqrt b .
\end{equation}
The estimates hold for polynomial-size families of such widths.
\end{lemma}

\begin{proof}
\emph{Spectral mass.} Set $t_b=1/b\ll L^2$. The spectral theorem yields
\[
    (P_b^\pm)_{yy}\le e^C\big(e^{-t_b(2d\pm H)}\big)_{yy}.
\]
Expanding the heat kernel in nearest-neighbor jumps and taking absolute values bounds its diagonal by the return probability $p_{t_b}(0)$ of the continuous-time walk with generator $-\Lambda$ times
\[
    Z=\E_{\rm br}\exp\{\mp\lambda\textstyle\sum_x V_x L_x\},
\]
where $\E_{\rm br}$ is expectation over the walk conditioned to start and end at $y$ in time $t_b$, and $L_x$ is its occupation time at $x$. Taking absolute values in the expansion makes the estimate valid at both edges even when $L$ is odd. The free kernel satisfies $p_s(0)\asymp(1+s)^{-d/2}$ for $0\le s\le L^2$ by comparison of the Fourier sum with a Gaussian sum.

For $m=\lceil \logscale^2\rceil$, Jensen's inequality and Gaussian integration give
\[
    \E Z^m\le \E_{\rm br} \exp\{m^2\lambda^2\textstyle\sum_x L_x^2/2\}
    \le \E_{\rm br}\exp\{m^2\lambda^2t_b L_y/2\}.
\]
The last inequality uses $\sum L_x^2=\int_0^{t_b} L_{X_s}\rmd s$, Jensen's inequality in $s$, and cyclic invariance of the bridge increments after translating the position at $s$ back to $y$. This invariance follows by conditioning the independent stationary walk increments on their sum being zero. Each half of the bridge has density bounded by a constant relative to the unconditioned walk from $y$, using reversal for the second half. The unconditioned occupation time has moments at most $n!(\int_0^{t_b}p_s(0)\rmd s)^n\le n!C_d^n$ by ordering the times. Since $m^2\lambda^2t_b=o(1)$, Cauchy--Schwarz applied to the two halves gives $\E Z^m=O(1)$. Thus $\Prob\{Z>2\}\lesssim 2^{-m}$, and the first estimate follows by a union bound over sites and widths.

\paragraph{Velocity.}
Let $V_{\rm av}$ be the spatial mean and write $V-V_{\rm av}=\nabla^*\nabla\Lambda^+V$ with the nearest-neighbor gradient. Each component of $\nabla\Lambda^+V$ has bounded variance by $N^{-1}\sum_{q\ne0}|q|^{-2}\lesssim1$. Thus its maximum is $O(\logscale)$ and $|V_{\rm av}|\lesssim \logscale/\sqrt N$ with overwhelming probability. Summation by parts against $|u|^2$, using $\big||u_i|^2-|u_j|^2\big|\le |u_i\pm u_j|(|u_i|+|u_j|)$, gives for either sign
\[
    |\lambda\langle u,Vu\rangle|
    \le\tfrac12\langle u,(2d\pm H_0)u\rangle+C\lambda^2\logscale^2\|u\|_2^2 .
\]
Since $\lambda^2\logscale^2=o(b)$, the free quadratic form is $O(b)$ on unit vectors in the range of $P_b^\pm$. For the sine and cosine coordinates the sum of the two signed increments is $O(L^{-1})$. Adding or subtracting $u_i$ from each neighboring value in $(A_fu)_i$ gives $\|A_fu\|_2\lesssim\langle u,(2d\pm H_0)u\rangle^{1/2}+L^{-1}\|u\|_2$. This proves \eqref{eq:edge}.
\end{proof}

Let $\psi_b$ be a smooth cutoff to one or both edges, with fixed transition profiles of width $b$, supported in $\{E:2d-|E|\le Cb\}$. After extending the cutoff smoothly to have compact support beyond the spectrum, Fourier inversion and Duhamel's formula give $\|[D_f,\psi_b(H)]\|\lesssim1/b$. Comparing the chord lengths with the torus distance and applying \eqref{eq:edge}, we obtain
\begin{equation}\label{eq:edgepacket}
    \sup_{s,y}\|r^{-1}d_y U_{sT}\psi_b(H)\delta_y\|_2
    \lesssim\frac1{rb}+\min\{\sqrt{h_T}\,b^{(d+2)/4}, \sqrt{A_T}\,b^{d/4}\}.
\end{equation}
Indeed, $U_v$ preserves the two spectral subspaces, so Duhamel's formula bounds the norm of $[D_f,U_{sT}]\psi_b(H)\delta_y$ by $CST\sqrt b\,\|\psi_b(H)\delta_y\|_2$. This gives the first alternative. The second follows directly from the diameter of the torus.

\section{Early diffusive times}\label{sec:early}
When $h_T$ grows sufficiently slowly, Gaussian concentration controls deviations of the chord moment from its mean. We identify this mean by first averaging over the starting site and computing a Laplace transform in time.

\begin{proposition}[Second moment at early diffusive times]\label{bulk:early}
If $h_T\le\lambda^{-0.01}$, conclusion \eqref{eq:result} holds with overwhelming probability at each fixed tolerance.
\end{proposition}

\begin{proof}
Fix a coordinate $j$. We take $W=\min(h_T,A_T)$, $b_0=W^{-2/(d-1)}$ and the first positive frequency $q=2\pi/L$ in this direction. Then $L\lambda^2=\sqrt{h_T A_T}\ge W$ and $W b_0^{d/2}=W^{-1/(d-1)}\to0$. For $D_q=\Diag(e^{iqx_j})$ put
\[
    m(s)=\frac{\|[D_q,U_{sT}]\|_{\HS}}{\sqrt N\,qr}.
\]
Its square is the spatial average of the chord moments in Lemma~\ref{bulk:chord}. At fixed $v>0$, set $\eta=v/(2T)$ and $G_E=G(E+i\eta)$. We claim that, with overwhelming probability at each fixed tolerance,
\begin{equation}\label{eq:abel}
    \int_0^\infty v e^{-vs}m(s)^2\rmd s
    =\frac{\eta}{\pi N(qr)^2}\int_\R\|[D_q,G_E]\|_{\HS}^2\rmd E
    =\frac{c_d}{dv}+o(1).
\end{equation}
The first equality is Plancherel's identity for the exponentially damped evolution on the positive half-line. To prove the limit we first restrict the energy integral to $|E|\le 2d-b_0$. On this interval $b(E)\gtrsim W^{-(d-2)/(d-1)}$ and hence $h_T b(E),L\lambda^2b(E)\to\infty$. Since $W\le\lambda^{-0.01}$, the domain conditions \eqref{eq:domain} hold. Testing the comparison in Proposition~\ref{bulk:prop} on the corresponding plane wave gives
\[
    \frac{\eta}{N(qr)^2}\|[D_q,G_E]\|_{\HS}^2
    =(1+o(1))\frac{2p(1-\widehat{\cK}(q))}{(qr)^2}.
\]
In this expression $1-\widehat{\cK}(q)=(1-f)/(R+(1-R)(1-f))$, $R=\eta/\nu$. Since $1-f\lesssim q^2/\nu^2$, the right side is $O_v(1)$. At almost every fixed energy Lemma~\ref{free-pole} gives the limit $2b(E)D_{jj}(E)/v$ because $qr\to0$. Dominated convergence yields the displayed constant, including the factor $1/\pi$ in \eqref{eq:abel}.

On the complement we combine the trivial commutator bound with $[D_q,G_E]=-G_E[D_q,H]G_E$ to obtain $\|[D_q,G_E]\|_{\HS}\le C\min(1,q/\eta)\|G_E\|_{\HS}$. The Ward identity therefore bounds the normalized integrand by $C_v W\tau_N\Im G_E$. By the spectral theorem and \eqref{eq:edge} at width $2b_0$, the spectral values with $|E'|\ge 2d-2b_0$ contribute at most $C_v W b_0^{d/2}$ to the integral of this bound. All remaining spectral values are separated by at least $b_0$ from the domain of integration, so the Poisson kernel gives a contribution of at most $C_v W\eta/b_0$. Both terms tend to zero.

\paragraph{Removing the time average.}
The commutator identity and unitarity imply subadditivity and evenness of $m$. For $0\le s\le u$, squaring $m(s)\le m(t)+m(t-s)$ and integrating over $0\le t\le u$ yields
\[
    \sup_{0\le s\le u}m(s)^2\le\frac{6}{u}\int_0^u m(t)^2\rmd t .
\]
Using \eqref{eq:abel} with $v=1/u$ at each fixed $u>0$ gives an asymptotic modulus of continuity $O(\sqrt u)$ for $m$, since $|m(s)-m(t)|\le m(s-t)$. The case $u=1$ and subadditivity also give a linear growth bound.

We deduce that $m(s)^2\to s c_d/d$ uniformly on compact time intervals with overwhelming probability at each fixed tolerance. Indeed, consider a countable dense set of positive $v$ containing the positive integers. Any sequence satisfying successively more of the tests \eqref{eq:abel} to vanishing tolerance has a subsequence along which $m$ converges locally uniformly, by the preceding modulus of continuity. The linear growth bound permits passage to the limit in the Laplace transform of $m^2$, and uniqueness of this transform identifies the limit of $m^2$ as $s c_d/d$. A contradiction argument now shows that finitely many tests with fixed tolerances suffice for each prescribed accuracy. Taking their intersection preserves overwhelming probability.

\paragraph{From the average to every site.}
For $|z|>C_ST$ the evolution has negligible mass to every power of $\lambda$ if $C_S$ is large. In the interaction picture for the diagonal potential a term of order $n$ has range at most $n$ and norm at most $(2dST)^n/n!$. It follows that we may replace $C_q^{1/2}$ by the multiplication operator $B_y=\one_{\{d_y\le C_ST\}}C_q^{1/2}$ with a uniform $o(1)$ error in the chord norm. The bound $\|B_y\|\lesssim_S\min(T/r,L/r)=\sqrt W$ uses both the radius of the ball and the diameter of the torus. With $\chi_{b_0}$ as in Section~\ref{sec:reduction}, \eqref{eq:edge} gives
\[
    \|B_y U_{sT}(1-\chi_{b_0}(H))\delta_y\|_2
    \lesssim_S\sqrt W b_0^{d/4}=o(1).
\]

We now adapt the Gaussian extension argument of Lemma~\ref{lem:fasttime} to the real observable $\|B_y e^s u_y(V)\|_2$, with
\[
    u_y(V)=\frac1\pi\int\chi_{b_0}(E)e^{-isTE} \Im G(E+i/T)\delta_y\,\rmd E .
\]
Since $\|\chi_{b_0}'\|_\infty\lesssim b_0^{-1}$, the error from \eqref{eq:fast-packet} in this observable is $O_S(\sqrt W\,\logscale/(T b_0))=o(1)$. Here $G_E$ denotes $G(E+i/T)$. Proposition~\ref{bulk:prop} gives $\|G_E\delta_y\|_4\lesssim\lambda^{\delta/2} T^{1/4}$. Also $\max_x(|G_E|)_{xx}\lesssim \logscale+b_0^{-1}$ by integrating the diagonal law on a slightly larger remained interval as in the proof of \eqref{eq:fast-good}, and $\|\int_{\operatorname{supp}\chi_{b_0}}|G_E|\rmd E\|\lesssim \logscale$. The resolvent identity and the $2\to4$ interpolation in Lemma~\ref{lem:fasttime} therefore give a Lipschitz constant bounded by
\[
    C_S\sqrt W\,\lambda^{1+\delta/2} T^{1/2} \logscale^{1/2}(\logscale+b_0^{-1})^{1/4}\le\lambda^{0.3}
\]
for small $\lambda$. We extend the observable to a real Lipschitz function on the entire Gaussian space with the same Lipschitz constant, and project its values onto $[0,C_S\sqrt W]$. On the event of the preceding estimates this extension differs from the original chord norm by $o(1)$. Since the complementary event has probability smaller than every power of $\lambda$ and both quantities are polynomially bounded, their difference also tends to zero in each fixed finite $L^p$ with respect to the disorder. Gaussian concentration as in Lemma~\ref{lem:fasttime} gives deviations $o(1)$ at each fixed tolerance with overwhelming probability. The extensions can be chosen as translates, so their mean is independent of the site. The disorder second moment of the original chord norm equals $\E m(s)^2$ by translation invariance. It tends to $s c_d/d$ uniformly by the preceding paragraph and polynomial bounds. The $L^2$ triangle inequality now identifies the nonnegative concentration center as $\sqrt{s c_d/d}+o(1)$, including at $s=0$. A polynomial time net and the bound $\|H\|=O(1)$ with overwhelming probability give simultaneous chord convergence over $s,y$. Lemma~\ref{bulk:chord} and Corollary~\ref{cor:hpmsd} now give \eqref{eq:result} after summation over the coordinates.
\end{proof}

\section{The interior second moment at longer times}\label{sec:long}

At longer times we recover a Fourier mode of the evolution with a quantitative error, small enough to divide by $(qr)^2$ at a suitable frequency. We first work a little farther from the edges than the cutoff \eqref{eq:w} requires. This leaves a sequence of intermediate energy intervals on which the velocity estimate alone suffices.

\begin{proposition}[Interior second moment]\label{bulk:inner}
If $h_T\ge\lambda^{-0.01}$, then for $w$ in \eqref{eq:w}
\[
    \sup_{y,\,0\le s\le S}
    \left|\|r^{-1}d_yU_{sT}\chi_w(H)\delta_y\|_2^2-s c_d\right|
    =o(1)
\]
with overwhelming probability at each fixed tolerance. This holds without the restriction \eqref{eq:window}.
\end{proposition}

Throughout the proof of Proposition~\ref{bulk:inner} we assume $h_T\ge\lambda^{-0.01}$ and set $w_B=\lambda^{2g_0/(d-1)}$. Then $w\ll w_B$ since $L\lambda^2\ge\lambda^{-0.005}$. At distances at least a fixed multiple of $w$ inside the band, the energy conditions in \eqref{eq:domain} hold since $b(E)\gtrsim\lambda^a$ and $L\lambda^2 b(E)\gtrsim(L\lambda^2)^{1/(d-1)}$. We first treat $\chi=\chi_{w_B}$, then apply \eqref{eq:dyn} to the intervening shells.

\subsection{A quantitative inversion of the mixed resolvent}
We return to Fu's fixed-time reduction~\cite[Section~3]{FuFixedTime} in the form proved in Section~\ref{sec:hpinv}. Here we must resolve the difference between the zero mode and a nearby spatial mode. Since we will divide by $(qr)^2$, we keep track of both the error integrated over the time frequencies and the error from removing the smoothing.

For $q\in(2\pi/L)\Z$ with $|q|r\le1$ in coordinate $j$ define
\[
    \Phi_y^\chi(s,q)=\sum_x e^{iq(x_j-y_j)}|(U_{sT}\chi(H))_{xy}|^2,
    \qquad \eta=1/(2T),\quad d_q=\frac{t_0p}{\eta}\frac{1-f(q)}{f(q)} .
\]
In this subsection a scalar frequency $q$ denotes the vector $q e_j$ in both $f$ and $\Phi_y^\chi$, where $e_j$ is the $j$th coordinate vector. On the support of $\chi$ and a slightly larger interval we have $p\gtrsim\lambda^{g_0}$. Thus $\eta$ lies in \eqref{eq:domain} and $|q|/\nu\lesssim h_T^{-1/2}/p=o(1)$. By \eqref{eq:gap} we have $f(q)\ge1/2$ and $0\le p d_q\lesssim(qr)^2$. We claim that with overwhelming probability,
\begin{equation}\label{eq:precision}
    \sup_{s,y,|q|r\le1}\left| \Phi_y^\chi(s,q)-\frac1\pi\int\chi(E)^2 p(E)e^{-s d_q(E)}\rmd E
    \right|\lesssim_S\lambda^{20g_0}.
\end{equation}
We keep the finite-volume quantities $p$ and $d_q$ in \eqref{eq:precision}. Replacing them at this stage by their limits would introduce an error for which we have no rate sufficient to divide by $(qr)^2$.

\paragraph{The two-energy estimate.}
We adapt the proof of Proposition~\ref{prop:mixhp} with $a_1=100g_0$, $b_1=1000g_0$, $|\xi|\le\lambda^{-a_1}$ and $\omega=\xi/T$. Using $t$ from the evolution at the central energy $E$, we set $\tau=\eta/p$ and $t_1=\tau\lambda^{-b_1}<t_0$. For $G_\pm=(H-E\mp\omega/2-i\eta)^{-1}$ we couple the flows as before and write $W=h_+\circ\overline{h_-}$, where $h_\pm=\sqrt t\,g_\pm$. Differentiating the scalar equation gives $|m_\pm-m|\lesssim |\omega|/\lambda^2$. Since $|\omega|/(\lambda^2p)\lesssim\lambda^{0.01-a_1-g_0}$ and the diagonal error is at most $\lambda^{a+30e}$, the relative errors in the time parameters and densities are $O(\lambda^{0.008})$. The Ward identity and Cauchy--Schwarz then give $\|W\|_{\infty\to\infty}\le1+C\lambda^{0.008}$. The mixed mass identity preceding \eqref{hp:mixmass} gives
\[
    W\one=(1-i\omega/(2pt))^{-1}\one+O_\infty(\lambda^{0.008}) .
\]
This estimate follows by replacing $(r_+-\overline{r_-})/(2i)$ by $p\one$ in the identity and dividing by $p-i\omega/(2t)$, of modulus at least $p$.

At $t_1$, let $\phi(x)=e^{iq x_j}$, $\Delta_q=\tau d_q$ and $z(t)=t/(t+\Delta_q-i\omega/(2p))$. The row law gives $F\phi=t_1\phi/(t_1+\Delta_q)+O_\infty(\lambda^c)$, whence
\[
    \max_i\sum_j F_{ij}|\phi(j)-\phi(i)|^2\lesssim\lambda^{999g_0}.
\]
The resolvent identity and $\|g_\pm\|\lesssim1/(t_1p)$ give $\max_i\|(h_\pm-h)_{i\cdot}\|_2\lesssim\lambda^{900g_0}$. In row $i$ of $(W-F)\phi$ we subtract $\phi(i)$ from the input and evaluate the constant part by the mass identity. On the centered input the terms linear in $h_\pm-h$ are bounded by the product of the last bound and the square root of the oscillation estimate. The quadratic term is $O(\lambda^{1800g_0})$. Replacing
\[
    (1+x)^{-1}+(1+y)^{-1}-1\quad\text{by}\quad(1+x+y)^{-1},
    \qquad x=\Delta_q/t_1,\quad y=-i\omega/(2pt_1),
\]
introduces an error $O(|xy|)=O(\lambda^{(999+900)g_0})$. Consequently $\|W\phi-z(t_1)\phi\|_\infty\lesssim\lambda^{1390g_0}$ at the joining time.

On the final segment the evolution \eqref{hp:mixsde} has principal term $W^2-W$. Its absolute row drift error is $O(\logscale\lambda^\delta/p)$ and the bracket on $\phi$ is $O(\lambda^\delta/p)$ by the estimates in Lemma~\ref{bulk:rowlaw} applied separately to the two signs. The use of the common clock changes the bounds by a bounded factor because $u(g_\pm\circ g_\pm)$ is invariant under that normalization. Writing $Y=W\phi-z\phi$, we obtain the drift $WY+(z-1)Y$ up to the preceding error, since $\partial_\ell z=z^2-z$. The scalar $z-1$ has nonpositive real part. Integration by parts as in Proposition~\ref{prop:mixhp} therefore bounds the scalar stochastic convolution by $O(1+\logscale)$ times the martingale supremum. Both this supremum, of order $O(\lambda^{20e})$, and the integrated drift error are negligible compared with $\lambda^{1390g_0}$. Gronwall's inequality contributes a factor of at most $2\lambda^{-1000g_0}$. At the endpoint $z(\tau)=(1+d_q-i\xi)^{-1}$. Multiplying by $p$ and interpolating on polynomial nets gives
\[
    \left|\eta\sum_x (G_+)_{yx}\overline{(G_-)_{yx}}\phi(x) -\frac{p\phi(y)}{1+d_q-i\xi}\right|\lesssim\lambda^{300g_0}.
\]

\paragraph{Time smoothing.}
As in \eqref{hp:fourier}--\eqref{hp:Fourierapprox}, the transform of $e^{-|s|}\Phi_y^\chi(s,q)$ on $|\xi|\le\lambda^{-100g_0}$ therefore differs by $O(\lambda^{300g_0})$ from the transform of $\pi^{-1}\int\chi^2 p\exp(-(1+d_q)|s|)\rmd E$. Indeed, the scalar integral following \eqref{hp:fourier} bounds the error in freezing the cutoffs by $C(1+w_B^{-1})(\sqrt\eta+|\omega|)$. The comparison signal has bounded Lipschitz constant by $p d_q\lesssim(qr)^2$.

To control the random modulus, the block argument of \eqref{eq:dyn} applied to $x\mapsto e^{-ivx}\chi(x)$ yields
\[
    \|[U_v\chi(H),D_f]\|\lesssim \lambda^{-4g_0}\sqrt{|v|}/\lambda,\qquad \lambda^{-2}\le |v|\le\eta_0^{-1}.
\]
For neighboring blocks meeting the support, $p_J\gtrsim\lambda^{g_0}$ and the first absolute Fourier moment of the multiplier $e^{-ivx}\chi(x)$ is bounded by $C(1+|v|)w_B^{-2}$. This factor multiplies the velocity bound on blocks of size comparable to $1/|v|$. For separated blocks we apply the Sylvester estimate as in \eqref{eq:dyn}. Thus the loss is bounded by $C\lambda^{-\gamma-g_0/2}w_B^{-2}\lesssim\lambda^{-4g_0}$.

Telescoping products of coordinate phases as in Proposition~\ref{prop:comm-dyn} gives the corresponding bound for $[U_v\chi(H),D_q]$ with a further factor $C|q|$. The correction $U_v[\chi(H),D_q]$ has norm $O(|q|/w_B)$. For $|v|\le\lambda^{-2}$ the elementary bound $\|[U_v,D_q]\|\lesssim |qv|$ suffices. Since $|q|r\le1$, we obtain a modulus of continuity $O(\lambda^{-4g_0}\sqrt{|u|})$ for a change $|u|\le1$ in rescaled time. Applying \eqref{hp:cost} at width $\lambda^{100g_0}$ gives an error $O(\lambda^{200g_0}+\lambda^{46g_0})$. Removing the damping on $[0,S]$ proves \eqref{eq:precision}.

\subsection{The sharp moment for the inner band}
To apply Lemma~\ref{bulk:chord}, the frequency must be small on the diffusion scale, yet large enough that the error in \eqref{eq:precision} is negligible compared with $(qr)^2$. We take
\[
    q=\frac{2\pi}{L}\left\lceil\frac{\lambda^{3g_0}L}{2\pi r}\right\rceil .
\]
Then $qr\to0$ and $qr\ge\lambda^{3g_0}$. Applying \eqref{eq:precision} at $0$ and $q$ gives the chord integral
\[
    \frac{2(\Phi_y^\chi(s,0)-\Re \Phi_y^\chi(s,q))}{(qr)^2}
    =\frac2\pi\int\chi^2 p\frac{1-e^{-s d_q}}{(qr)^2}\rmd E+o(1) \longrightarrow \frac{s c_d}{d}
\]
uniformly in $s$. Indeed $d_q/(qr)^2\to D_{jj}(E)$ for each fixed regular energy away from zero by Lemma~\ref{free-pole}, and $p d_q/(qr)^2$ is bounded on the full moving support. The packet has the bounded-test limit by Corollary~\ref{cor:hpmsd} and \eqref{eq:edge}.

For $q=2\pi/L$ the preceding convergence suffices. Otherwise $q\le2\lambda^{3g_0}/r$, so $qR_B=o(1)$ for $R_B=\lambda^{-2g_0}r$. In particular the region $|qz_j|>\pi$ is contained in $\{d_y>R_B\}$. We next bound the contribution of this larger region to the second moment. On the enlarged band at distance at least $w_B/2$ inside the edges, \eqref{eq:tail} at $\eta=1/(2T)$ gives superpolynomial decay past $R_B/2$. The matrix $\chi(H)$ also decays to every power there, by Fourier inversion, the finite-propagation series of Section~\ref{sec:early} and the arbitrary derivative bounds $O_n(w_B^{-n})$. In the matrix product $G_E\chi(H)$ between sites at distance greater than $R_B$, at least one of the two factors connects sites at distance greater than $R_B/2$. Summing over the intermediate site preserves arbitrary polynomial decay. Outside the enlarged band the multiplier $\chi(x)/(x-E-i\eta)$ has derivatives through order $n$ bounded by $C_n w_B^{-n-1}/(1+|E|)$, giving an integrable squared bound with arbitrary decay in $\lambda$ by the same argument. Plancherel gives
\[
    \int_0^\infty e^{-s}\|\one_{d_y>R_B} U_{sT}\chi(H)\delta_y\|_2^2\rmd s
    =\frac\eta\pi\int_\R\|\one_{d_y>R_B}G_E\chi(H)\delta_y\|_2^2\rmd E
    =O_M(\lambda^M)
\]
for every fixed $M$. The integrand has polynomially bounded derivative on $[0,S+1]$, so its supremum on $[0,S]$ also has arbitrary power decay. This absorbs the polynomial factor $L^2/r^2$ in the second moment. Lemma~\ref{bulk:chord} now gives the desired limit for each coordinate.

\subsection{The intermediate edge shells}
Split $\chi_w-\chi_{w_B}$ into a smooth dyadic partition on the two sides with edge distances $b$ from order $w$ to order $w_B$. Each multiplier $\phi_b$ is bounded, supported in a shell with density comparable to $p_b=b^{(d-2)/2}$ and has derivatives $O_n(b^{-n})$. By \eqref{eq:edge}, $\|\phi_b(H)\delta_y\|_2\lesssim b^{d/4}$. Use \eqref{eq:dyn} on the input shell and $\|[D_f,\phi_b(H)]\|\lesssim1/b$ to obtain
\[
    \sup_{s,y}\|r^{-1}d_y U_{sT}\phi_b(H)\delta_y\|_2
    \lesssim \lambda^{-\gamma}\frac{b^{d/4}}{\sqrt{p_b}}+\frac1{rb}
    =\lambda^{-\gamma}\sqrt b+\frac1{rb}.
\]
The sum is $O(\lambda^{-\gamma}\sqrt{w_B}+1/(rw))=o(1)$. The triangle inequality completes the proof of Proposition~\ref{bulk:inner}.

\section{Proof of the time and volume criterion}\label{bulk:end}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Proposition~\ref{bulk:early} deals with $h_T\le\lambda^{-0.01}$. In the complementary range Proposition~\ref{bulk:inner} applies. It suffices to prove \eqref{eq:missing}. By \eqref{eq:edgepacket}, the squared norm in \eqref{eq:missing} is at most
\begin{equation}\label{eq:final}
    C_S\left((rw)^{-2}+\min\{h_T w^{1+d/2},\ A_T w^{d/2}\}\right).
\end{equation}
The first term vanishes since $r\gg\lambda^{-2}$ and $w\gtrsim\lambda^{2a}$. If $w=(L\lambda^2)^{-2/(d-1)}$, the minimum is at most $\sqrt{h_T A_T}\,w^{(d+1)/2}=w$. Otherwise the minimum tends to zero by \eqref{eq:window}. The triangle inequality proves Theorem~\ref{th:main}. Polynomial deterministic bounds on $M_y$ and overwhelming probability imply the stated disorder $L^2$ convergence.
\end{proof}

\paragraph{A consequence for polynomial volumes.}
Since $h_T A_T=(L\lambda^2)^2$, the minimum in \eqref{eq:window} is at most $L\lambda^{2+a(d+1)/(d-2)}$ by the geometric mean. Hence for
\[
    L\lesssim \lambda^{-B},\qquad 2<B<2+\frac{d+1}{d-2},
\]
one may fix $a<1$ sufficiently close to one and obtain the full conclusion for every deterministic $\lambda^{-2}\ll T\ll\Th$. In dimension three this covers every fixed $2<B<6$.

\paragraph{Necessity of the edge estimate.}
For $h_T\ge\lambda^{-0.01}$ under \eqref{intro:time}, the triangle inequality shows that \eqref{eq:missing} suffices for \eqref{eq:result}. Conversely, assume \eqref{eq:result}. The full and filtered evolutions have the same limit against bounded continuous tests by Corollary~\ref{cor:hpmsd} and \eqref{eq:edge}. Their second moments also have the same limit by Proposition~\ref{bulk:inner}. Subtracting the bounded test $\min\{|z|^2,K^2/4\}$ in rescaled coordinates therefore shows that their second moments outside distance $Kr$ are arbitrarily small, uniformly in $s,y$, when $K$ is large and $\lambda$ is sufficiently small. On this region the squared weighted norm of their difference is bounded by twice the sum of the two tails. Inside distance $Kr$ the same norm squared is at most $C K^2 w^{d/2}$ by \eqref{eq:edge}. Taking first $\lambda\to0$ and then $K\to\infty$ proves \eqref{eq:missing}.

\paragraph{Extensions to lower densities.}
The preceding proof relies on $\lambda^\delta/p=o(1)$ with $\delta<1$. In dimensions $d\ge4$, Section~\ref{hd:sec} uses a ground state transform and eliminates the high frequencies before running the characteristic. In dimension three, Section~\ref{cub:sec} uses a cubic moment and a second graph to work at smaller densities.

\section{The spectral edges in dimensions four and higher}\label{hd:sec}

Sections~\ref{sec:early} and~\ref{sec:long} reduce the proof of Theorem~\ref{main:hd} to a bound on the displacement of the portion of the wave near the spectral edges. Throughout this section, we fix $4/5\le a<1$ and use $w$ and $\chi_w$ from \eqref{eq:w}.

\begin{proposition}[Displacement of the edge packets]\label{hd:thm}
Let $d\ge4$, $h_T\ge\lambda^{-0.01}$ and $T/\Th\to0$. Then, with overwhelming probability at every fixed tolerance,
\[
    \sup_{y,\ 0\le s\le S} \frac{1}{r}\big\|d_y U_{sT}(1-\chi_w(H))\delta_y\big\|_2=o(1).
\]
\end{proposition}

The proof exploits a cancellation of powers in the sum over spectral shells. Consider a shell at distance comparable to $K^2$ above the shifted lower edge. By Lemma~\ref{hd:gs}, the projection of $\delta_y$ onto the shell has norm $O(K^{d/2})$. The density of states on the shell has scale $K^{d-2}$, and the bound in Lemma~\ref{hd:vel-lemma} for the compressed velocity deteriorates as this density decreases. The resulting bound on the commutator of the propagator with a position coordinate is $O(\lambda^{-\gamma}r K^{-(d-2)/2})$ for a sufficiently small $\gamma>0$. Acting on the projected point source and dividing by $r$ gives $O(\lambda^{-\gamma}K)$. The sum over dyadic $K$ is therefore controlled by the outermost shell. The same calculation applies at the upper edge.

To prove the velocity estimate we first eliminate momenta outside a ball of radius $O(K)$ about the extremum of the dispersion relation. A conditional expectation martingale then interpolates between a deterministic matrix and the resulting random effective operator. Its noise is a perturbation of diagonal noise between two deterministic smoothing operators. Normalizing the resolvent by the density on the shell allows us to control the fourth moments of its entries even for $K^{d-2}\ll\lambda$.

Write $\logscale=1+|\log\lambda|$. Constants may depend on $d,B_0$ and the fixed exponents in the estimates. Derivative and moment orders are fixed before sending $\lambda$ to zero. We use counting measure in position space and normalized sums on the Fourier grid.

\subsection{The ground state and elimination of the high frequencies}
We treat the two edges together. For the lower edge let $\mathcal H=2d+H$ and $\xi=(\pi,\ldots,\pi)$, and for the upper edge let $\mathcal H=2d-H$ and $\xi=0$. Absorbing the sign of the potential into the Gaussian variables, we obtain in either case
\[
    \mathcal H=\Lambda_\xi+\lambda V,\qquad a_\xi(k)=4\sum_j\sin^2((k_j-\xi_j)/2),
\]
where $a_\xi$ is the symbol of $\Lambda_\xi$ and $V$ also denotes the diagonal multiplication operator. In both cases we construct a positive ground state using $\Lambda=\Lambda_0$. This choice avoids any parity restriction on $L$.

\begin{lemma}[Ground state and local spectral mass]\label{hd:gs}
Let $f$ be the positive ground state of $\Lambda+\lambda V$, normalized by $\sum_x\log f_x=0$, and let $\mu$ be its eigenvalue. There exists a deterministic $\mu_*$ satisfying $|\mu_*|\lesssim\lambda^2 \logscale^2$ such that, with overwhelming probability,
\[
    \|f-1\|_\infty\lesssim\lambda \logscale^2,\qquad |\mu-\mu_*|\lesssim\lambda \logscale/\sqrt N.
\]
In particular $\mathcal H\ge\mu$ and for $L^{-2}\le b\le1$,
\begin{equation}\label{hd:mass}
    \max_i\langle\delta_i,\one_{\{\mathcal H-\mu\le b\}}\delta_i\rangle
    \lesssim b^{d/2}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Lipschitz estimates on the good set.} Irreducibility and the Perron--Frobenius theorem give a simple lowest eigenvalue with a strictly positive eigenfunction. For $0\le v\le\lambda$ denote the corresponding eigenpair at coupling $v$ by $(\mu(v),f(v))$, with the same normalization. Call a configuration good at $v$ if $\|\log f(v)\|_\infty\le1/2$. For two good configurations let $u,u'$ be the logarithms of their ground states. Multiplying the two eigenvalue equations by $f'_i,f_i$, respectively, and taking the difference gives, with $m_i=f_i f'_i$,
\[
    \sum_{j\sim i} c_{ij}\big[(u_i-u'_i)-(u_j-u'_j)\big]
    = m_i(\mu-\mu'-v(V_i-V'_i)),
\]
where $c_{ij}$ is the logarithmic mean of $f_i f'_j$ and $f_j f'_i$. All the weights lie between two fixed positive constants. Summing over $i$ gives $|\mu-\mu'|\le C v N^{-1/2}\|V-V'\|_2$. Let $J$ be the weighted graph Laplacian on the left. By the spectral theorem, the squared Euclidean norm of row $i$ of its pseudoinverse $J^+$ is
\[
    \|J^+\delta_i\|_2^2=\int_0^\infty t(e^{-tJ}-\one\one^*/N)_{ii}\,\rmd t .
\]
The diagonal entry in the integrand is bounded by $C(1+t)^{-d/2}$ up to time $L^2$ and by $CL^{-d}e^{-ct/L^2}$ thereafter. To see the first bound, split the Fourier sum for $\|w\|_2^2$ at radius $r\in[L^{-1},1]$ and use uniform ellipticity to obtain
\[
    \|w\|_2^2\le C r^d\|w\|_1^2+C r^{-2}\langle w,Jw\rangle.
\]
For $w=e^{-tJ}\delta_i$ we have $\|w\|_1=1$. Choosing $r$ a small multiple of $\|w\|_2^{2/d}$ when $\|w\|_2^2\ge C' L^{-d}$ gives $\partial_t\|w\|_2^2=-2\langle w,Jw\rangle\le -c\|w\|_2^{2+4/d}$. Integration gives the first bound, and the spectral gap $cL^{-2}$ gives the second. The same argument applies to a vertex measure uniformly comparable to counting measure. The integral for $\|J^+\delta_i\|_2^2$ is thus $O(1+\log L)$ for $d=4$ and $O(1)$ for $d>4$. Since $\sum_i(u_i-u'_i)=0$, applying $J^+$ to the difference equation gives the Lipschitz bound $C v\sqrt \logscale$ for each $u_i$ on the good set.

\emph{Concentration and continuation in the coupling.} Suppose that the good set has probability at least $1/2$ at a deterministic $v$. We extend each $u_i$ to all configurations by the infimum formula $\inf_{V'\ {\rm good}}\{u_i(V')+C v\sqrt \logscale\,\|V-V'\|_2\}$. This choice is translation equivariant. The extensions have the same means, and Gaussian concentration shows all are within $C\lambda \logscale^{3/2}$ of that common mean with overwhelming probability. Their sum vanishes on the good set, so the mean is also $O(\lambda \logscale^{3/2})$. It follows that the probability of $\|\log f(v)\|_\infty>C'\lambda \logscale^2$ on the good set is smaller than every power of $\lambda$.

To propagate the hypothesis on the probability of the good set, we use continuity of $u(v)$, which follows from simplicity. Restrict to $\|V\|_2\le2\sqrt N$ and partition $[0,\lambda]$ into $\lceil\lambda N^2\rceil$ equal subintervals. Up to the first time that $\|u(v)\|_\infty=1/2$, the same subtraction formula for a fixed potential at two couplings gives $\|u(v)-u(v')\|_\infty\le C\sqrt{N\logscale}|v-v'|$. Thus the improved estimate at a mesh point prevents exit from the good set before the next mesh point. At $v=0$ all configurations are good. The cumulative loss in probability up to any mesh point is bounded by $\Prob(\|V\|_2>2\sqrt N)$ plus a polynomial number of the preceding exceptional probabilities. Their sum is smaller than every power of $\lambda$, so induction maintains the hypothesis at each mesh point. This proves the estimate for $f$ at $v=\lambda$.

Applying the same concentration argument to a Lipschitz extension of $\mu$ gives the fluctuation bound with $\mu_*$ equal to the mean of the extension. Averaging the eigenvalue equation against constants gives
\[
    |\mu|=\lambda\frac{|\sum_i f_i V_i|}{\sum_i f_i}
    \lesssim\lambda \logscale/\sqrt N+\lambda^2 \logscale^2
\]
on the intersection of the preceding event with $|\sum_i V_i|\le \logscale\sqrt N$ and $\|V\|_2\le 2\sqrt N$. This yields the deterministic estimate on $\mu_*$.

\emph{The ground state transform.} With $F_f=\Diag f$ and signed edge differences $(\nabla_\xi w)_{x,j}=w_x-e^{-i\xi_j}w_{x+e_j}$,
\begin{equation}\label{hd:ground}
    F_f(\mathcal H-\mu)F_f=\nabla_\xi^*\Diag_{i\sim j}(f_i f_j)\nabla_\xi .
\end{equation}
This identity implies $\mathcal H\ge\mu$. The transformed graph has vertex measure $f_i^2$. Expanding the heat kernel over paths shows that the modulus of the signed kernel is dominated by the unsigned kernel, since each edge phase has modulus one. The spectral inequality $\one_{\{\mathcal H-\mu\le b\}}\preceq e\,e^{-(\mathcal H-\mu)/b}$ and the preceding heat kernel bound at time $1/b\le L^2$ now yield \eqref{hd:mass}.
\end{proof}

\paragraph{Choice of shell radii.}
Put
\[
    K_{\min}=\min\{h_T,L\lambda^2\}^{-1/(d-1)}.
\]
We study the energies $E=\mu_*+K^2$ with $K_{\min}\lesssim K\lesssim\sqrt w$. If this interval is empty, the estimate on the innermost spectral interval in the proof of Proposition~\ref{hd:thm} suffices. In view of $h_T A_T=(L\lambda^2)^2$ we have $L\lambda^2\ge\lambda^{-0.005}$ for small $\lambda$. In particular, $K$ is bounded above by a fixed positive power of $\lambda$, $K L\to\infty$ and
\begin{equation}\label{hd:spacing}
    L\lambda^2 K^{d-3}\gtrsim(L\lambda^2)^{2/(d-1)}
    \gtrsim\lambda^{-0.01/(d-1)}.
\end{equation}
The probabilistic estimates below hold simultaneously for any prescribed polynomial number of choices of $E$ and $K$.

\paragraph{Elimination of the complementary frequencies.}
Let $B=\phi(\Lambda_\xi/K^2)$, where $0\le\phi\le1$ is smooth, equals one on $[0,2]$ and vanishes on $[3,\infty)$. To obtain a strictly positive free comparison, set $m_0=2K^2$ and define
\begin{align*}
    R_0&=(\Lambda_\xi-K^2+m_0 B^2)^{-1},& R&=(\mathcal H-E+m_0 B^2)^{-1},\\
    T_0&=m_0R_0 B,& T_1&=m_0 R B,\\
    S_0&=m_0 I-m_0^2 B R_0 B,& S&=m_0 I-m_0^2 B R B.
\end{align*}
Here $S$ denotes the effective operator until we return to the time evolution in the proof of Proposition~\ref{hd:thm}. Our choice of cutoff ensures $R_0^{-1}\ge c(\Lambda_\xi+K^2)$. Write $\|D\|_{[n]}$ for the maximum of the absolute row and column sums after weighting entries by $(1+K|i-j|_L)^n$.

\begin{lemma}[Elimination of high frequencies]\label{hd:elim}
With overwhelming probability $R^{-1}\ge c'K^2$ and for each fixed $n$,
\[
    \|K^2(R-R_0)\|_{[n]}\lesssim_n\lambda \logscale^{C_n},\qquad T_1=(I+D_{\rm e})T_0,\quad
    |(D_{\rm e})_{ij}|\lesssim_n\lambda^{0.9}K^d(1+K|i-j|_L)^{-n}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{hd:gs}, $(\mu-\mu_*)/K^2=O(\lambda \logscale)$ since $d\ge4$ and $LK\to\infty$. By \eqref{hd:ground}, the operator $F_f R^{-1} F_f$ differs from $R_0^{-1}$ by $P^*D_1 P$ for the operator $Pz=(Kz,\nabla_\xi z)$, where $\|D_1\|_{[n]}\lesssim_n\lambda \logscale^2$ by the cutoff kernel bound. The block corresponding to $KI$ includes the change of $B^2$ to $F_f B^2 F_f$. Since $P^*P=\Lambda_\xi+K^2$, the error is small in relative form and hence $R^{-1}\ge c'K^2$. The multipliers of $P R_0 P^*$ have weighted norm $O_n(\logscale)$, by a smooth dyadic partition in frequency at radii $r\in[K,1]$ about $\xi$. Each piece has derivatives of order $j$ bounded by $C_jr^{-j}$ and is supported on volume $O(r^d)$. Fourier integration by parts and periodization give kernels bounded by $C_m r^d(1+r|i-j|_L)^{-m}$ for arbitrary fixed $m$. The same argument applies to every fixed smooth cutoff on the scale $K$. The resolvent series in $D_1 P R_0 P^*$ converges in each indicated norm, giving the asserted difference after restoring $F_f$ on both sides. For the factorization, set $D_{\rm e}=(R-R_0)R_0^{-1}\psi(\Lambda_\xi/K^2)$ with a smooth compactly supported $\psi$ equal to one on $[0,3]$. Then $\psi(\Lambda_\xi/K^2)B=B$ gives $T_1=(I+D_{\rm e})T_0$. The last two factors of $D_{\rm e}$ together have kernel bounded by $C_n K^{d+2}(1+K|i-j|_L)^{-n}$. Convolving with $R-R_0$ proves the desired pointwise estimate.
\end{proof}

\subsection{A conditional expectation martingale}
The effective matrix $S$ and the original operator are related by
\[
    S B=T_1^*(\mathcal H-E).
\]
This follows from $R(\mathcal H-E)=I-m_0 RB^2$. In particular, an approximate eigenvector of $\mathcal H$ at $E$ gives, after applying $B$, an approximate null vector of $S$. We use this identity in Lemma~\ref{hd:vel-lemma} to transfer the velocity bound to $\mathcal H$.

To condition on a portion of the disorder, we need $S$ on all configurations. We regularize $R$ by applying the function $x\mapsto K^{-2}\varphi(x/K^2)$ to $\mathcal H-E+m_0 B^2$, where $\varphi$ is smooth, vanishes below $c'/4$ and satisfies $\varphi(x)=1/x$ above $c'/2$. The modification and its first derivatives agree with the original formula on the event of Lemma~\ref{hd:elim}. Elsewhere they have deterministic polynomial bounds by the divided-difference formula in an eigenbasis. Realize the physical diagonal as $\mathcal B_{\lambda^2}$, where the coordinates of $\mathcal B_\sigma$ are independent standard Brownian motions, and write $M_\sigma=\E_\sigma S$ for the conditional expectation given the path up to variance $\sigma\le\lambda^2$. Then
\begin{equation}\label{hd:mart}
    M_\sigma=m_0 I-T_0 N_\sigma T_0,\qquad \rmd M_\sigma=T_0\mathcal A(\rmd\mathcal B_\sigma)T_0,
\end{equation}
where the coefficients are real symmetric and, with overwhelming probability up to the endpoint,
\begin{align}
    \|N_\sigma\|_{[n]}&\lesssim_n K^2,\quad \|M_\sigma-S_0\|_{[n]}\lesssim_n K^2\lambda^{0.8}, \label{hd:coeff}\\
    \mathcal A(e_a)&=D_a+E_a,\quad D_a=e_a e_a^*,\qquad |(E_a)_{ij}|\le\lambda^{0.8} k_{ia} k_{ja},\quad
    k_{ij}=\one_{i=j}+K^d(1+K|i-j|_L)^{-n}. \label{hd:E}
\end{align}
These assertions hold for any fixed sufficiently large $n$, with the orders in Lemma~\ref{hd:elim} chosen accordingly. For the first identity in \eqref{hd:mart} take $N_\sigma=\psi R_0^{-1}(\E_\sigma R)R_0^{-1}\psi$, with $R$ regularized as above. The backward heat equation gives the coefficient of $\rmd\mathcal B_\sigma(a)$ in $\rmd M_\sigma$ as the conditional expectation of the derivative of $S$ with respect to the terminal diagonal entry at $a$. On the event of Lemma~\ref{hd:elim} this derivative equals
\[
    T_1^*D_aT_1=T_0(I+D_{\rm e})^*D_a(I+D_{\rm e})T_0 .
\]
On the complementary event we factor the regularized derivative using the two $\psi R_0^{-1}$ factors as for $N_\sigma$. In either case we only require equality with the derivative after multiplication by $T_0$ on both sides. We take $\mathcal A(e_a)$ to be the continuous martingale version of the conditional expectation of the resulting middle factor.

The conditional probability of the exceptional event is a nonnegative martingale starting at a value smaller than every power of $\lambda$. Doob's inequality therefore bounds its supremum by any prescribed power of $\lambda$ with overwhelming probability. This absorbs the polynomial losses in the regularized estimates. On the good event the bound on $D_{\rm e}$ gives \eqref{hd:E} after conditioning, and applying the first estimate of Lemma~\ref{hd:elim} between the factors $m_0 B$ gives the comparison of $M_\sigma$ with $S_0$ in \eqref{hd:coeff}. Henceforth we stop the process if any of \eqref{hd:coeff}--\eqref{hd:E} fails.

\subsection{Characteristic on the remained momenta}
The relevant density, the relative width of the shell and the minimal spectral width are, respectively,
\[
    p_0=K^{d-2},\qquad \rho_0=\lambda^2p_0/K^2\le\lambda^2,\qquad \eta_0=\lambda^{-1}L^{-2}.
\]
By \eqref{hd:spacing} we have $LK\rho_0\to\infty$ at a polynomial rate. Also $\eta_0/(\lambda^2p_0)=\lambda (L\lambda^2)^{-2} K^{2-d} \lesssim\lambda$, since $K\gtrsim (L\lambda^2)^{-1/(d-1)}$. For $\eta_0\le\eta\le C\lambda^2p_0$ define
\begin{equation}\label{hd:g}
    u=\lambda^2-\sigma,\quad G=(M_\sigma-T_0(i\eta+u\Diag r)T_0)^{-1},\quad g=T_0GT_0,\quad r=\diag g .
\end{equation}
A zero of $T_0$ causes no singularity. The nullspace of $T_0$ is a reducing subspace on which the matrix inverted is $m_0 I$. If $\Pi$ denotes the orthogonal projection onto its complement, then $g$ is zero on $\ker T_0$, and on $\operatorname{ran}\Pi$ it is the inverse of
\[
    T_0^{-1} M_\sigma T_0^{-1} -\Pi(i\eta I+u\Diag r)\Pi .
\]
In particular $\|g\|\le1/\eta$ for trial vectors with nonnegative imaginary part. Since $g\Pi=\Pi g=g$, the projections disappear from the Ward identity \eqref{eq:rawward} and the difference formula for two such inverses. Thus the existence and uniqueness argument of Section~\ref{flow:char} applies on the range of $\Pi$.

At $\sigma=0$, translation invariance makes the diagonal of $g_0$ constant, with common value $m$. We set $p=\Im m$, $t=u+\eta/p$, $t_0=\lambda^2+\eta/p$, $\theta=t/t_0$, $\ell=-\log\theta$, $h=\sqrt t\,g$, $F=|h|^{\circ2}$ and $K_{\circ}=h\circ h$. Denote the single-step multiplier by $f_0(q)=\widehat F_0(q)$.

\begin{lemma}[Initial estimates on a shell]\label{hd:free}
Uniformly in the indicated range $p\asymp p_0$, $|m|\lesssim p_0 \logscale$, $t_0\asymp\lambda^2$, $\max_{ij}|(g_0)_{ij}|\lesssim p_0 \logscale$ and $\|(K_{\circ})_0\|=o(1)$. Moreover
\begin{align}
    1-f_0(q)&\asymp \min\{1,|q|^2/(K\rho_0)^2\},\label{hd:gap}\\
    \sup_{|q|\ge K\sqrt{\rho_0}}|f_0(q)|&\lesssim \rho_0^{1/10},\qquad
    \max_i\sum_j(F_0)_{ij}^2\lesssim K^d\rho_0^{1+1/12}. \label{hd:fourth}
\end{align}
\end{lemma}

\begin{proof}
We first identify the dispersion relation on the kept frequencies. In the rescaled variable $v=(k-\xi)/K$ the symbol of $g_0$ is
\[
    K^{-2}\frac{T_0(k)^2} {M_0(k)/K^2-(i\eta+\lambda^2m)T_0(k)^2/K^2}
\]
on a fixed bounded $v$-ball, and vanishes elsewhere. The deterministic symbol $M_0/K^2$ differs from $S_0/K^2$ by $O(\lambda^{0.8})$ with arbitrarily many fixed $v$-derivatives by \eqref{hd:coeff}, extending the difference off the grid by its centered Fourier interpolant (with ties split symmetrically). For a trial value of $m$ with $|m|=O(p_0)$ the normalized shift $(i\eta+\lambda^2m)/K^2$ is $O(\rho_0)$. Near $|v|=1$ one may divide both numerator and denominator by $T_0^2$. The resulting dispersion $d(v)=M_0(k)/(K^2T_0(k)^2)$ differs by $O(K^2+\lambda^{0.8})$ in any required fixed smooth norm from $(|v|^4-1)/2$ there, since the free quotient is $((a_\xi/K^2)^2-1)/2$ where $B=1$. Outside a fixed annulus the denominator is separated from zero. Extend $d$ from a smaller annulus to a uniformly strictly convex radial profile plus a small smooth error. For instance add $\epsilon |v|^2$ times a fixed cutoff equal to one near zero and supported in $|v|<1/2$ to the quartic profile, with fixed sufficiently small $\epsilon>0$, then add the perturbation cut off to the annulus. Thus, after extracting $K^{-2}$, the symbol is the sum of a smooth function of bounded support and $\zeta(v)/(d(v)-z')$, with $z'=(i\eta+\lambda^2m)/K^2$ and $\zeta$ a smooth cutoff equal to one near the shell.

\paragraph{The scalar equation.}
For trial $m/p_0$ in a fixed upper half-plane rectangle with imaginary part bounded below, $\Im z'\asymp\rho_0$. The normalized integral of the symbol divided by $p_0$ tends to a fixed limit with positive imaginary part, by coarea on the annulus and convergence of the regular part. The derivative with respect to $m/p_0$ is $O(\rho_0 \logscale)$ by integrating by parts in the coarea variable. Grid errors in both quantities are $O((LK\rho_0)^{-1})=o(1)$ by the resolvent identity on cells, since the integrals of the inverse second and third powers of the denominator moduli are $O(\rho_0^{-1})$ and $O(\rho_0^{-2})$. Choosing a closed rectangle with that limit in its interior, we obtain a contraction mapping the rectangle into itself for small $\lambda$. By uniqueness, its fixed point is $m/p_0$. Taking absolute values before the coarea integration costs at most $O(\logscale)$, which gives the claimed entry bound.

\paragraph{The signed product.}
In the Fourier multiplier of $K_{\circ}$ at $\sigma=0$, combine the two singular denominators using the Feynman parameter formula from Proposition~\ref{free-init}. When both cutoffs overlap, the convex combinations of $d(v)$ and $d(v+q/K)$ have Hessian bounded above and below by fixed positive constants. The compactly supported oscillatory integral is $O((1+s)^{-d/2})$ uniformly in the parameter and translation, by stationary phase. This bound also follows by removing a ball of radius $s^{-1/2}$ about the unique minimum, then integrating by parts on dyadic annuli of radius $r$ with gain $(sr^2)^{-1}$ per integration. The Laplace integral of the squared denominator therefore costs $O(\logscale)$ for $d\ge4$. The smooth cross terms cost $O(\logscale)$ as well. Including normalization gives $O(\rho_0 \logscale)$, plus the same vanishing cell error. This proves the signed estimate.

\paragraph{The absolute product.}
For $|q|/K\ge\sqrt{\rho_0}$ we first estimate the absolute product in the continuum. The contribution where either denominator has real part of modulus greater than $\rho_0^{3/4}$ is $O(\rho_0^{1/8})$ after normalization, by Cauchy--Schwarz. The terms containing a smooth factor are smaller. It remains to estimate the overlap of the two strips.

On the annulus set $\widetilde d(v)=\sqrt{1+2d(v)}-1$, extending it to a small smooth perturbation of $|v|^2-1$ away from the annulus. This change affects the strip widths by at most a constant factor. For $b=q/K$ and $\omega=b/|b|$, the fundamental theorem of calculus gives
\[
    \frac{\widetilde d(v+b)-\widetilde d(v)}{|b|}
    =\int_0^1 \omega\cdot\nabla\widetilde d(v+ub)\,\rmd u
    =2\omega\cdot v+|b|+o_{C^2}(1).
\]
The two strips can overlap only for bounded $|b|$. On a fixed level surface of $\widetilde d(v)$ in the first strip, a small smooth radial perturbation of a sphere, the second strip therefore restricts this perturbed height function to an interval of length $O(\rho_0^{3/4}/|b|)=O(\rho_0^{1/4})$. A strip of width $u'$ on that sphere has relative measure $O(u')$ for $d\ge4$ by using a regular coordinate outside the two critical charts and quadratic coordinates at the two nondegenerate extrema inside them. The overlapping portion thus captures at most $O(\rho_0^{1/4})$ of the first squared integral, so its normalized product costs $O(\rho_0^{1/8})$. Cell comparison is multiplicative for absolute denominators, with the cutoffs slightly enlarged, since $1/(LK)=o(\rho_0)$. This proves the high-frequency bound. The normalized frequency mean of $|f_0|$ is at most $t_0\langle |\widehat g_0|\rangle_L^2\lesssim K^d\rho_0 \logscale^2$. The fraction of lower modes is $O(K^d\rho_0^{d/2})$. Parseval proves \eqref{hd:fourth}.

\paragraph{The gap of the absolute product.}
Writing $\langle\cdot\rangle_L$ for the normalized grid average, stochasticity of $F_0$ and symmetry give
\[
    1-f_0(q)=\frac{t_0}{2} \Big\langle|\widehat g_0(k+q)-\widehat g_0(k)|^2\Big\rangle_L .
\]
The upper bound in \eqref{hd:gap} follows by differentiating the scaled expression in $v$ for $|q|/K\le\rho_0$. For $0<|q|/K\le\sqrt{\rho_0}$ we take a fixed chart about the point in direction $q/|q|$ on the shell. There the directional derivative is separated from zero. On a grid fraction $\gtrsim K^d\rho_0$ in this chart the first denominator has size $O(\rho_0)$ and the second is $O(\rho_0+|q|/K)$. The numerator in the difference of the reciprocal denominators has modulus $\gtrsim |q|/K$. Restricting the grid sum to this chart gives a lower bound proportional to $(|q|/K)^2/(\rho_0+|q|/K)^2$. The remaining frequencies are covered by \eqref{hd:fourth}.
\end{proof}

\subsection{Stability of the comparison under the projected noise}
The evolution \eqref{hd:mart} differs from that of Section~\ref{flow:char} by the two factors $T_0$ and the perturbations $E_a$ of the diagonal noise. Working with $g$ removes the factors $T_0$. To handle the remaining perturbations, we will use the decay in \eqref{hd:E} to compare the spatial variation across the support of $E_a$ with the graph form of $h$.

\paragraph{The stochastic differential.}
Write $b_i=\eta/t+(u/t)\Im r_i$, $B_h=\Diag b$, $P=\Diag\Im r$, $\mathcal D=B_h P-B_h F B_h$ and $\mathcal X=\mathcal D^+$. Use $\mathcal X_{\rm ref}$ from \eqref{eq:ref} with $p_*=p$. In particular $\mathcal X$ and $\mathcal X_{\rm ref}$ both vanish on constants. Put $\alpha=u/t$, $U=(I-\alpha K_{\circ})^{-1}$. Define the columns of a matrix $V_c$ and noise matrices $n_a$ by
\[
    V_c e_a=\alpha U\diag (h\mathcal A(e_a)h),\qquad n_a=\mathcal A(e_a)+\Diag(V_c e_a).
\]
Then the exact differential in the logarithmic clock is
\begin{align}
    \rmd h&=-\sum_a h n_a h\,\rmd W_a+ (-h/2+h C h)\rmd\ell,\label{hd:sde}\\
    C_0&=\sum_a n_a h n_a-\Diag(\diag h),\qquad C=C_0+\alpha\Diag(U\diag (h C_0 h)).\notag
\end{align}
To verify this formula, write $\rmd\mathcal B_\sigma=\sqrt t\,\rmd W$ and $\rmd u=-t\,\rmd\ell$. If the coefficient of $\rmd W_a$ in $\rmd r$ is $z_a$, the inverse rule gives
\[
    \sqrt t\,(I-\alpha K_{\circ})z_a=-\diag(h\mathcal A(e_a)h).
\]
Consequently the noise between the factors $h$ in \eqref{hd:sde} is $-n_a$. The quadratic correction contracts the inverse with this noise twice. The variation of $u$ contributes $-\Diag(\diag h)$ to the middle factor. If $z$ denotes the drift coefficient of $r$, then $\sqrt t\,(I-\alpha K_{\circ})z=\diag(h C_0 h)$. Substitution gives the displayed drift. These calculations use $g=T_0GT_0$ and remain valid for singular $T_0$.

\paragraph{The stopping time.}
In addition to the coefficient bounds above, we stop at the first time equality is attained in any of the following bounds
\begin{equation}\label{hd:stops}
    \max_{ij}|g_{ij}-(g_0)_{ij}|\le p\lambda^{0.03},\quad \|K_{\circ}\|\le1/2,\quad
    \mathcal X\simeq_{\lambda^{0.01}}\mathcal X_{\rm ref},\quad \max_i\sum_j F_{ij}^2\le H_t:=t p^2\lambda^{0.08}.
\end{equation}
All initial inequalities are strict by Lemma~\ref{hd:free}. In particular $K^d\rho_0=\lambda^2p_0^2$, so $K^d\rho_0^{1+1/12}/H_{t_0}\lesssim \lambda^{1/6-0.08}=o(1)$. The graph is initially positive on the mean-zero subspace by \eqref{hd:gap}. The upper bound on its inverse would fail before any additional eigenvalue could reach zero. We will show that each of the four inequalities remains strict up to the stopping time with overwhelming probability. Throughout the stopped process, write $s_t=\sqrt t\,p$, $J_t=\sqrt{H_t}$. The exact Ward relation $h B_h h^*=t^{-1/2}\Im h$ gives
\[
    \|h\|\lesssim1/s_t,\quad \max_{ij}|h_{ij}|\lesssim \logscale s_t,\quad F\one=\one+O_\infty(\lambda^{0.03}),\quad
    \max_i\|\Diag(h_{i\cdot}) h\|^2\lesssim J_t/s_t=\lambda^{0.04}.
\]
In the last assertion the proof of \eqref{eq:zi} gives $\|\Diag(h_{i\cdot})h\|^4\lesssim s_t^{-2}(F^3)_{ii}$, and $(F^3)_{ii}\le\|F\|H_t$. The proof of \eqref{eq:ubounds} gives $\|U\|\le2$ and $\|U\|_{\infty\to\infty}\lesssim \logscale$, since $b_i\asymp p$ uniformly in $i$.

\paragraph{Elementary bounds for the noise.}
We use the kernel $k$ of \eqref{hd:E}, with $n$ large enough to bound all its weighted sums below. Write $H'_{ia}=\sum_j |h_{ij}| k_{ja}$. The row and column sums of $k$ are bounded. Hence each row and column of $H'$ has bounded Euclidean norm and $\ell^4$ norm $O(H_t^{1/4})$. Since $|(hE_a h)_{ij}|\le\lambda^{0.8}H'_{ia} H'_{ja}$, the matrix with columns $\diag (h E_a h)$ has norm $O(\lambda^{0.8})$ and row and column Euclidean norms $O(\lambda^{0.8}J_t)$. It follows that
\begin{equation}\label{hd:vc}
    \|V_c\|\lesssim\|K_{\circ}\|+\lambda^{0.8},\qquad
    \max_i(\|(V_c)_{i\cdot}\|_2+\|(V_c)_{\cdot i}\|_2)\lesssim \logscale J_t .
\end{equation}
The column estimates use the operator norm of $U$, whereas the row estimates use its absolute row sums. The part of $C_0$ from $D_a+\Diag(V_c e_a)$ alone is $h\circ(V_c+V_c^{\mathsf T}+V_c V_c^{\mathsf T})$, of norm $O(\logscale J_t)$ by row and column Cauchy--Schwarz. Each product involving only $D_a,E_a$ with at least one $E_a$ costs $O(\lambda^{0.8}\logscale s_t)$ by the absolute entry bound of $h$. For the mixed terms use $\sum_a |(V_c)_{ia}| H'_{ia}\lesssim \logscale J_t$ and $\sum_i |(V_c)_{ia}| H'_{ia}\lesssim \logscale J_t$. Consequently
\begin{equation}\label{hd:C}
    \|C_0\|+\|C\|\lesssim \logscale^2 J_t.
\end{equation}
In particular each entry of $g$ has drift rate bounded by $C\logscale^2 p\lambda^{0.04}$ and quadratic variation rate bounded by $Cp^2\lambda^{0.08}$. For the latter bound we use $\sum_a |(hn_a h)_{ij}|^2\lesssim (F^2)_{ij}+\lambda^{1.6} H_t$ by \eqref{hd:vc} and the $\ell^4$ estimates for $H'$. The total clock length is $O(\logscale)$. Lemma~\ref{lem:mg} and a union bound over all entries improve the first inequality in \eqref{hd:stops} by a factor of two with overwhelming probability.

\paragraph{Signed product and row drift.}
For $K_{\circ}$ the diagonal part of the noise yields \eqref{eq:kito} with $I+V_c$ in place of $U$ in the contraction, since $\|[(I+V_c)(I+V_c)^{\mathsf T}-I]\Diag(h_{i\cdot})\|_{\HS} \lesssim \logscale J_t$. The contraction error from $E_a$ in a row costs $O(\lambda^{0.8})$ by $\sum_{a,j}|(h E_a h)_{ij}|^2\lesssim\lambda^{1.6}$. For the noise term $h\circ(hE_a h)$, applied to a vector $x$, its $i$th component is bounded by $\lambda^{0.8}H'_{ia}(\sum_j F_{ij}|x_j|^2)^{1/2}\|H'_{\cdot a}\|_2$. Squaring and summing over $i,a$ gives $O(\lambda^{1.6}\|x\|_2^2)$ since the row and column sums of $F$ are bounded. In total the drift error for the signed operator is $O(\logscale^2\lambda^{0.04})$ and the norm of its quadratic variation rate is $O(\lambda^{0.04})$. The same bounds hold for the absolute row drift error and the bracket on deterministic bounded tests for $F$, as in \eqref{eq:row-noise}, by the same estimates and $\|\Diag(h_{i\cdot})h\|^2\lesssim\lambda^{0.04}$. By Lemma~\ref{lem:mg} the martingale part of $\rmd K_{\circ}$ integrated up to the stop has norm $O(\lambda^{0.015})$ with overwhelming probability. Convolution with the exponential kernel in \eqref{eq:kito} and $\|K_{\circ}^2\|\le\frac12\|K_{\circ}\|$ thus give $\|K_{\circ}\|\le2\|(K_{\circ})_0\|+O(\lambda^{0.015})=o(1)$. Increasing the implicit constant, we include this estimate among the stopping conditions. It will ensure $\|V_c\|=o(1)$ in the trace moment argument below.

\paragraph{Control of spatial differences by the graph form.}
The reference inverse and \eqref{hd:gap}--\eqref{hd:fourth} give on the stopped interval, for every $v$,
\begin{equation}\label{hd:X}
    p^2 v^*\mathcal X v\le(1+C\lambda^{0.01})\|Qv\|_2^2+ C t p^2\lambda^2\|v\|_1^2.
\end{equation}
Indeed for $0<|q|<K\sqrt{\rho_0}$ the additional multiplier is bounded by $C\theta(1+(K\rho_0)^2/|q|^2)$, whose normalized sum is at most $C\theta K^d\rho_0^{d/2}\lesssim t p^2\lambda^2$. At higher frequencies use \eqref{hd:fourth}. For a real test $v$ write $v_{ij}=v_i-v_j$, $Z=[\Diag v,h]$. The lower comparison of the graph and the reference gap imply
\begin{equation}\label{hd:short}
    \sum_{ij} k_{ij} v_{ij}^2\lesssim \sum_{ij} F_{ij} v_{ij}^2=\|Z\|_{\HS}^2\asymp p^{-2}\mathcal D(v).
\end{equation}
In fact the left multiplier is bounded by $C\min(1,|q|^2/K^2)$ and $1-\widehat{\mathcal R}_\ell(q)\ge c(1-f_0(q))$. Here $\mathcal R_\ell$ denotes the reference kernel of Lemma~\ref{lem:rowtests}, formed with the new $F_0$. The same bound holds with $k$ replaced by any fixed convolution power of it.

\paragraph{Relative drift.}
We now establish the analogue of the first estimate of Proposition~\ref{prop:rel} for the projected evolution. First we claim
\[
    \|[\Diag v,hCh]\|_{\HS}\lesssim \logscale^2\lambda^{0.04}\|Z\|_{\HS}.
\]
Commuting either outside factor $h$ gives this bound by \eqref{hd:C}. For the middle factor we have $[\Diag v,C]=[\Diag v,C_0]=:Y$, since $C-C_0$ is diagonal. Since
\[
    \|h Y h\|_{\HS}\le\|h\| \max_i\|h e_i\|_2 \Big(\sum_j\big(\sum_i|Y_{ij}|\big)^2\Big)^{1/2}
\]
and columns of $h$ have bounded Euclidean norm, it suffices to bound $\big(\sum_j(\sum_i |Y_{ij}|)^2\big)^{1/2}$ by $C\logscale J_t\|Z\|_{\HS}$. For the diagonal noise part this follows from the column bounds in \eqref{hd:vc} applied to the Schur product with $Z$. For $D_a,E_a$ products carrying an $E_a$ the entries are bounded by $C\lambda^{0.8}\logscale s_t(k^2)_{ij}|v_{ij}|$, giving the result by \eqref{hd:short}. For the mixed $V_c,E_a$ terms the absolute kernel before commutation is bounded by
\[
    B'_{ij}=\lambda^{0.8}\sum_{a,k'}|(V_c)_{ia}|\,|h_{ik'}|\, k_{k'a} k_{ja}
\]
or its transpose. For $B'$ split $|v_{ij}|\le |v_{ik'}|+|v_{k'j}|$. For the first term sum in $i$ by the column norm of $V_c$ against $|Z_{ik'}|$ and use bounded row and column sums of $k$. For the second term use the same bound against $|h_{ik'}|$ and \eqref{hd:short}. For the transpose one needs the squared absolute row sums instead. In the first term Cauchy--Schwarz in $a$ gives $C\logscale J_t(\sum_{k'} |Z_{ik'}|^2)^{1/2}$. For the second put $\beta_a=(\sum_{k',j}k_{k'a}k_{ja}|v_{k'j}|^2)^{1/2}$. After Cauchy--Schwarz the absolute row sum is bounded by $C\logscale J_t(\sum_{a,k'} k_{k'a}|h_{ik'}|^2 \beta_a^2)^{1/2}$, which suffices. This proves the commutator bound.

For the drift of the contraction, the split following \eqref{eq:walk} is applied inside $V_c^{\mathsf T}$ and uses the column bound $C\logscale J_t$ for $V_c^{\mathsf T}$ and $\|h\|\lesssim s_t^{-1}$. The additional squared error satisfies
\[
    \sum_{ija}v_{ij}^2 |(h E_a h)_{ij}|^2
    \lesssim\lambda^{1.6}\|Z\|_{\HS}^2.
\]
Indeed split the difference along $i,k',j',j$ in the bound $\lambda^{0.8}\sum_{k',j'}|h_{ik'}| k_{k'a} k_{j'a}|h_{j'j}|$. For the outside parts replace one $h$ by $Z$ and use the column or row Euclidean norms of $H'$. For the middle use Cauchy--Schwarz with weights $k_{k'a} k_{j'a}$, the row bounds of $h$ and \eqref{hd:short}. Cauchy--Schwarz with the unperturbed two-step walk then bounds all cross terms. The moving diagonal factors have relative drift error $O(\logscale^2\lambda^{0.04})$ and relative bracket $O(\lambda^{0.08})$ by the entry estimates. Their mixed brackets are controlled by the same weighted contraction estimate. Thus the first bound of \eqref{eq:rel} holds with $C\logscale^2\lambda^{0.04}$ in place of its original coefficient.

\paragraph{Quadratic variation in the inverse graph norm.}
We next prove the analogue of the second estimate of Proposition~\ref{prop:rel}. Before applying $I+V_c$ in the noise index, the diagonal noise yields the vectors in \eqref{eq:noisevec}. With the present bounds $b_i\asymp p$ and $\|h\|\lesssim1/s_t$, these satisfy
\[
    \sum_a\|v_a\|_2^2\lesssim p^2\lambda^{0.04}\mathcal D(v),\qquad \sum_a\|v_a\|_1^2\lesssim t^{-1}\mathcal D(v).
\]
Applying $I+V_c$ increases the sum of the squared $\mathcal X$-norms by at most a bounded factor. The extra vectors have entries $-2b_i\sum_j \overline{Z_{ij}}b_j(h E_a h)_{ij}$. Their squared Euclidean sum is $O(p^2\lambda^{1.6}\mathcal D(v))$ by the row estimate on $h E_a h$. For the sum of squared $\ell^1$ norms, write the entries in modulus as at most
\[
    C p^2\lambda^{0.8}H'_{ia}\sum_{j'}k_{j'a}|(\overline Z B_h h)_{ij'}|/p.
\]
Use Cauchy--Schwarz in $i$, bounded column norms of $H'$, and $\|\overline Z B_h h\|_{\HS}\lesssim p s_t^{-1}\|Z\|_{\HS}$. This gives $C\lambda^{1.6}t^{-1}\mathcal D(v)$. For the moving weights use the projection $\nabla\mathcal X\nabla^*$ in the proof of Proposition~\ref{prop:rel} and the relative bracket $O(\lambda^{0.08})$. Combining these estimates with \eqref{hd:X} gives $\sum_a M_a\mathcal X M_a\preceq C\lambda^{0.04}\mathcal D$, where $M_a$ are the noise coefficients of the graph as in \eqref{eq:dit}.

\paragraph{Improving the graph and fourth-power estimates.}
We apply \eqref{eq:xit}, normalizing by the reference inverse at successive integer values of $\ell$. The integrated quadratic variation is $O(\logscale\lambda^{0.04})$ and the relative error in the source $B_h^{-2}$ is $O(\lambda^{0.03})$. Lemma~\ref{lem:mg} and the drift estimate give a relative error $O(\lambda^{0.015})$ in the inverse comparison, strictly improving the third bound of \eqref{hd:stops}.

To control the fourth powers we return to the Fourier multiplier bound used to prove \eqref{hd:X}, before estimating the low frequencies by the $\ell^1$ norm. On the mean-zero subspace the additional multiplier is $C\theta\one_{0<|q|<K\sqrt{\rho_0}}(1+(K\rho_0)^2/|q|^2)$. We invert this bound using $(1+x)^{-1}\ge 1-x$ for $x\ge0$ as in \eqref{eq:fupper}, and test the resulting estimate against $Fe_i$. Since $\|Fe_i\|_1\lesssim1$ and $\|Fe_i\|_2^2\le H_t$, this gives
\[
    (F^3)_{ii}\lesssim N^{-1}+\lambda^{0.01}H_t+t p^2\lambda^2
    \lesssim \lambda^{0.01} H_t,
\]
because $N^{-1}/(t p^2)\lesssim\lambda L^{2-d}/p\lesssim\lambda^2$ by the lower bound on $K$. Put $\mathcal H_i=\sum_j F_{ij}^2$. In its drift the extra noise contractions cost at most $C\lambda^{1.6}H_t$ in $\sum_{ja}F_{ij}|(hE_a h)_{ij}|^2$. Applying Cauchy--Schwarz to the contraction with $F_{ij}\bar h_{ij}$ gives
\[
    \frac{\rmd[\mathcal H_i]}{\rmd\ell}\lesssim \mathcal H_i\sum_{ja} F_{ij}|(hn_a h)_{ij}|^2
    \lesssim\mathcal H_i\big((F^3)_{ii}+\lambda^{1.6}H_t\big).
\]
The $hCh$ drift after dividing by $H_t$ is $O(\logscale^2 (J_t/s_t)^{1/2})$ by interpolating its row maximum $O(\logscale^2J_t)$ and Euclidean bound $O(\logscale^2J_t/s_t)$ to estimate the fourth norm. As $H_t$ is proportional to $t$, the normalized drift is at most the negative of the normalized variable plus $O(\lambda^{0.01})$, with bracket $O(\lambda^{0.01})$. The scalar martingale bound gives a strict improvement of the last inequality in \eqref{hd:stops}. We have thus verified all four estimates up to the common stopping time.

\paragraph{Row tests.}
The argument of Lemma~\ref{lem:rowtests} gives, simultaneously for any prescribed polynomial family of deterministic tests $v$ with $\|v\|_\infty\le1$,
\[
    \|(F-\mathcal R_\ell)v\|_\infty\le\lambda^{c_1},
    \qquad c_1=10^{-6}/(d+1),
\]
with overwhelming probability throughout the stopped interval. We detail the changes of scale. First, $\|F-\mathcal R_\ell\|\lesssim\lambda^{0.01}$ on the stop, the row mass error is $O(\lambda^{0.03})$ and the bracket on a bounded test is $O(\lambda^{0.04})$. By \eqref{hd:gap} the radius in the smoothing estimate for the lazy random walk is $\min(L,(K\rho_0\sqrt\theta)^{-1})$. The same estimate at the first nonzero frequencies controls the second moment of $\mathcal R_\ell^2$ at this radius. In \eqref{eq:row-smooth} one can keep the initial clock $0.0005\log(1/\lambda)$ and take the discarded mass exponent $10c_1$. The interior error is then $O(\lambda^{0.01-7.5dc_1})$, and the initial Gronwall amplification is at most $\lambda^{-0.001}$. A fixed number $m$ of iterations with $0.01m>B_0d/2+1$ absorbs the factor $\sqrt N$ in the remainder. We may therefore impose the weaker bound $\lambda^{c_1/2}$ as a stopping condition for the tests used below.

\subsection{Displacement estimates along the projected flow}

We now use the comparison with $\mathcal R_\ell$ to bound a commutator in operator norm. The proof has two steps. A provisional operator bound gives a spatial tail estimate for the rows of $h$. The bounded tests above then control the second moment of each row. These row estimates allow us to improve the provisional bound by taking high trace moments.

Let $D$ be any of the $2d$ sine and cosine position matrices $D_f$ from Section~\ref{sec:velhp}. Fix $0<\gamma<c_1/1000$ and put
\[
    R_t=\frac{1}{\lambda p\sqrt t},\qquad Z=-\lambda p^2t[D,h],\qquad Y=(I-2i\sqrt t\,h^*B_h)iZ .
\]
All auxiliary widths for a given $E$ use the same $M_\sigma,T_0$. We use a dyadic grid from $\eta_0$ to $C\lambda^2p_0$, augmented by the endpoints and any prescribed widths. As in Lemma~\ref{lem:twist}, we stop at the first contact in variance time $\sigma$ with any preceding barrier, any of the row test bounds specified below or the new bound $\|Z\|\le\lambda^{-\gamma}$. This stopping time is common to all widths and position coordinates. Each individual estimate above remains valid up to this common stop.

\paragraph{Provisional estimates and the row bound.}
Put $N'=N_\sigma+i\eta+u\Diag r$ so that $G^{-1}=m_0I-T_0N'T_0$. By \eqref{hd:coeff} and the entry stop, $\|N'\|_{[n]}\lesssim K^2$. Expanding the inverse from opposite sides and using $g=T_0GT_0$ gives the exact identity
\begin{equation}\label{hd:Gexp}
    G=m_0^{-1}I+m_0^{-2}(T_0N'T_0+T_0N'gN'T_0).
\end{equation}
Consequently $\|G\|\lesssim (tp)^{-1}$ and, by commuting the factors,
\begin{equation}\label{hd:prov}
    \|[D,G]\|\lesssim\frac{1}{K^3}+\frac{1}{Ktp} +\lambda^{-\gamma}\frac{R_t}{tp}
    \lesssim \lambda^{-\gamma}\frac{R_t}{tp}.
\end{equation}
Here we used $\|g\|\lesssim(tp)^{-1}$ from the Ward identity and $\|[D,g]\|\le\lambda^{-\gamma}R_t/(tp)$ from the bound on $Z$. At the initial time this second estimate is strict, as we can check directly. Indeed $\|[D,M_0]\|\lesssim K$, $\|[D,T_0]\|\lesssim1/K$, and $\|[D,g_0]\|\lesssim K/(t_0p)^2+1/(Kt_0p)$ by commuting the initial inverse. Multiplying by $\lambda p^2 t_0^{3/2}$ gives a bounded quantity.

Let $A=\Re G^{-1}$ and $P_v=\one_{\{|A|\le v\}}$. For $tp\le v\lesssim\lambda^2p$ we choose an auxiliary width $\eta'\asymp v$ at the same variance time $\sigma$. We denote the associated quantities by primes. Since $up\le tp\le v$ and $p'\asymp p$, we have $t'p'\asymp v$. Both $\|(G')^{-1}P_v\|$ and $\|P_v(G')^{-1}\|$ are $O(\logscale v)$ since $|r'_i|+|r_i|\lesssim p \logscale$, $p'\asymp p$ and $u p\le v$. Moreover $\|[D,A-(G')^{-1}]\|\lesssim \logscale v/K$. The identity $[D,(G')^{-1}]=-(G')^{-1}[D,G'](G')^{-1}$ and \eqref{hd:prov} therefore give
\[
    \|P_v[D,A]P_v\|\lesssim \logscale^2\lambda^{-\gamma} \frac{\sqrt v}{\lambda\sqrt p},\qquad v\ge tp.
\]
For larger $v$ the bound follows from $\|[D,A]\|\lesssim K$. Putting $W=(A^2+(tp)^2)^{-1/2}$, we obtain
\[
    \|W^{1/2}[D,G^{-1}]W^{1/2}\|\lesssim \logscale^4\lambda^{-\gamma} R_t,
    \qquad \|W^{-1/2}G W^{-1/2}\|\lesssim1.
\]
The first estimate follows from the dyadic decomposition of Lemma~\ref{lem:twist} and $\|[D,\Im G^{-1}]\|\lesssim tp/K$. For the second, we use $\|\Im G^{-1}\|\lesssim tp$ to compare $G$ with $G_0'=(A-itp)^{-1}$. Setting $C'=(G_0')^{-1}-G^{-1}$ gives $\|C'\|\lesssim tp$ and $G=G_0'+G_0'(C'+C'GC')G_0'$. Thus the desired estimate follows from $\|G\|\lesssim1/(tp)$ and $\|W^{-1/2}G_0'\|\le(tp)^{-1/2}$.

\paragraph{Decay away from the diagonal.}
It suffices to obtain polynomial decay of arbitrarily high fixed order. Write $\operatorname{ad}_D X=[D,X]$. For $j\ge2$ the weighted kernel bounds give
\[
    \|W^{1/2}\operatorname{ad}_D^j(G^{-1})W^{1/2}\|
    \lesssim_j K^{2-j}/(tp)\lesssim_j R_t^j
\]
since $KR_t\gtrsim1$ and $tp R_t^2=1/(\lambda^2p)\gtrsim1$. Repeated differentiation of the inverse identity, inserting the two weights at each adjacent pair of factors, yields for every fixed $m$
\[
    \|\operatorname{ad}_D^m h\|\lesssim_m s_t^{-1}(\lambda^{-2\gamma}R_t)^m .
\]
Here $h=\sqrt t\,T_0GT_0$, and the derivatives of $T_0$ of order $j$ cost $O_j(K^{-j})$. Thus the squared row mass beyond $R'=\lambda^{-3\gamma}R_t$ is smaller than any prescribed power, using all the coordinates and the chord comparison. Indeed, $\operatorname{ad}_D^m(h)_{ij}=(D_{ii}-D_{jj})^m h_{ij}$, and at least one coordinate difference has modulus $\gtrsim R'$ for $|i-j|_L>R'$. The discarded squared norm is then at most $C_m s_t^{-2}\lambda^{2m\gamma}$. For the argument it suffices to fix a single $m$ large enough to absorb all polynomial scale and volume factors in the second moment, and take $n$ in \eqref{hd:coeff}--\eqref{hd:E} correspondingly large.

\paragraph{A second moment bound for every row.}
By \eqref{hd:gap}, the walk with kernel $\mathcal R_\ell$ has second moment $O((K\rho_0\sqrt\theta)^{-2})=O(K^2 R_t^2)$. For each center $i$ we include the tests $j\mapsto\min(1,|i-j|_L^2/a^2)$ at deterministic dyadic radii $a$ covering the range of $R'$. At the current value of the clock we take $R'\le a<2R'$. Multiplying the test by $a^2$ gives an upper bound for the squared distance restricted to $|i-j|_L\le R'$, with comparison error at most $C(R')^2\lambda^{c_1/2}=o(R_t^2)$. Combining the two regions gives $\sum_j |i-j|_L^2 F_{ij}\lesssim R_t^2$. Since $\lambda p^2t R_t=s_t$, it follows that
\begin{equation}\label{hd:Zrow}
    \max_i\|Z e_i\|_2^2=\max_i\|Z^*e_i\|_2^2\lesssim s_t^2.
\end{equation}

\paragraph{The evolution of the Hermitian commutator.}
The matrix $Z$ is skew symmetric and $Y$ is Hermitian, with $iZ=(I+2i\sqrt t\,hB_h)Y$ by the Ward identity. The estimates corresponding to \eqref{eq:hightrace-data} are
\begin{align}
    \|Y\|&\lesssim\lambda^{-\gamma},\qquad \|Y e_i\|\lesssim s_t,\qquad \|Y h^*e_i\|\lesssim1,\notag\\
    |Y_{ij}|&\lesssim s_t^2(1+\lambda \logscale s_t |i-j|_L). \label{hd:Y}
\end{align}
Indeed the adjoint of the relation for $iZ$ and \eqref{hd:Zrow} give $\|Y B_h h^* e_i\|\lesssim p$. Replacing $B_h$ by $pI$ costs $O(p\lambda^{0.03-\gamma})$ by the diagonal stopping condition. The entry estimate follows from the definition of $Z$, $|h_{ij}|\lesssim \logscale s_t$ and the row bounds for $h,Y$.

The projected noise also acts on the velocity itself. To identify the extra terms, put
\[
    Q_a=[D,E_a],\qquad L_a=i\lambda p^2 t h^* Q_a h,\qquad \mathcal N_a=-h^* n_a^*Y-Y n_a h.
\]
The stochastic differential of $Y$ is
\begin{align}
    \rmd Y&=(-3Y/2+h^*C^*Y+YCh+J+J')\rmd\ell +\sum_a(\mathcal N_a+L_a)\rmd W_a, \label{hd:dY}\\
    J&=h^*\Big(\sum_a n_a^*Y n_a\Big)h,\notag\\
    J'&=-i\lambda p^2t h^*\Big(\sum_a (n_a^*h^*Q_a+Q_a h n_a)\Big)h. \notag
\end{align}
If $T_0$ is invertible, set $A'= [D,T_0^{-1}M_\sigma T_0^{-1}]$. Then $Z=\lambda p^2\sqrt t\,h A'h$, $Y=i\lambda p^2\sqrt t\,h^* A'h$, and $\rmd A'=\sqrt t\sum_a Q_a\rmd W_a$ with no drift. The product rule gives \eqref{hd:dY}. For singular $T_0$ we argue at each point of the stopped process. We replace its zero eigenvalues by $\varepsilon>0$ and use the local coefficients $\rmd M_\sigma=T_{0,\varepsilon}\mathcal A(\rmd\mathcal B_\sigma)T_{0,\varepsilon}$, holding the current value of $M_\sigma$ fixed. After applying It\^o's formula, \eqref{hd:dY} contains no inverse of $T_{0,\varepsilon}$. Invertibility of $G^{-1}$ and the contraction in the implicit equation for $r$ give continuity of the coefficients, so we can let $\varepsilon\to0$. This pointwise coefficient argument does not require a global choice of $N_\sigma$ outside the remained block.

\paragraph{Bounds on the additional terms.}
We claim that $\|J\|+\|J'\|+\|\sum_a L_a^2\|\lesssim1$ in \eqref{hd:dY}. For the part of $J$ with diagonal matrices alone, $\sum_a n_a^*Y n_a$ uses $Y_{ii}=O(s_t^2)$ and the perturbation in \eqref{hd:vc} has row and column Euclidean norms $O(\logscale J_t)$. Thus the inner operator norm is $O(s_t^2+\logscale J_ts_t)$. The terms involving only $D_a,E_a$ are $O(\lambda^{0.8}s_t^2)$ when an $E_a$ occurs, by \eqref{hd:Y}, the first moments of $k$ and $\lambda \logscale s_t/K\lesssim1$. For the mixed diagonal $V_c$ and $E_a$ terms apply the row and column Schur estimate used in \eqref{hd:C} with $Y$ in place of $h$, gaining $s_t$. Thus $\|J\|\lesssim1$. For $Q_a$, \eqref{hd:E} gives the same localized bound as for $E_a$ with an extra $C/K$ and one lower weight order. The same contraction estimates give $\|J'\|\lesssim\lambda^{1.8}(\logscale s_t+\logscale J_t)/K\lesssim1$. Also
\[
    \Big\|\sum_a L_a^2\Big\|\lesssim \lambda^2p^4t^2 s_t^{-2}\lambda^{1.6}/K^2
    =\lambda^{3.6}s_t^2/K^2\lesssim1 .
\]
Indeed $Q_a^* h h^* Q_a$ summed in $a$ costs $O(\lambda^{1.6}/K^2)$ by bounded row norms of $h$ and \eqref{hd:E}.

\paragraph{Trace moments and the operator bound.}
For even $m\ge4$ we estimate the drift of $\Tr Y^m$ using the nonnegative Hessian form $\mathcal Q$ of Lemma~\ref{lem:hightrace}. The contribution of $D_a+\Diag(V_c e_a)$ is controlled by \eqref{eq:hightrace-mix} with $I+V_c$ in place of $U$. The spectral moment interpolation in that proof now uses the scale $s_t^2$ in place of $t$. Indeed, \eqref{hd:Y} supplies the two second moment bounds and
\[
    \sum_i\left(s_t^{-2}(|Y|^m)_{ii}+(h|Y|^mh^*)_{ii}\right)
    \lesssim s_t^{-2}\Tr |Y|^m .
\]
Also $(hh^*)_{ii}=1+o(1)$ and $\|V_c\|=o(1)$ before the stop. The diagonal noise thus contributes at most $(m+\epsilon)\Tr Y^m+C_{m,\epsilon}N$ for arbitrarily small fixed $\epsilon>0$. For the extra noise $B_a'=-h^* E_a^*Y-Y E_a h$,
\[
    \sum_a (B_a')^2\preceq C\lambda^{1.6}(Y^2+I).
\]
In fact the two middle contractions of $hh^*$ and $Y^2$ with the $E_a$ cost respectively $O(\lambda^{1.6})$ and $O(\lambda^{1.6}s_t^2)$ by \eqref{hd:Y} and \eqref{hd:E}. In an eigenbasis of $Y$ we have $\mathcal Q(B)\le C_m\Tr(|Y|^{m-2} B^2)$. Thus the contributions of $B'_a$ and $L_a$ are together bounded by $\epsilon\Tr Y^m+C_{m,\epsilon}N$ by Young's inequality. The triangle inequality for the Hessian seminorm, with $\epsilon$ chosen sufficiently small, combines these estimates with the diagonal contribution. Using \eqref{hd:C} and the bounds on $J,J'$ in the first-order terms, the drift is at most $-m\Tr Y^m/4+C_mN$ for sufficiently small $\lambda$. The initial norm is bounded by \eqref{hd:prov} at time zero with the direct initial estimate there. Stopping and integrating gives $\E\Tr Y_{\rm stop}^m\lesssim_m N(1+\logscale)$ as in Lemma~\ref{lem:hightrace}. Since $\|Z\|\lesssim\|Y\|$, the probability of reaching the new barrier is at most $C_m N(1+\logscale)\lambda^{m\gamma}$ for each choice of parameters. Taking $m$ sufficiently large for the required failure probability and summing over the polynomial family extends both \eqref{hd:prov} and the bound on $Z$ to the endpoint with overwhelming probability.

\subsection{Velocity of the original operator and removal of the edge cutoff}

At variance time $\lambda^2$ the effective matrix is $S$. The identity $SB=T_1^*(\mathcal H-E)$ now permits us to test the commutator estimate on the spectral subspaces of the original Hamiltonian.

\begin{lemma}[Velocity at a shifted edge]\label{hd:vel-lemma}
For each prescribed polynomial family of shell centers as in \eqref{hd:spacing} and widths $\eta\ge\eta_0$, with overwhelming probability, $P_\eta=\one_{|\mathcal H-E|\le\eta}$ satisfies
\begin{equation}\label{hd:vel}
    \|P_\eta [D,\mathcal H]P_\eta\|
    \lesssim\lambda^{-\gamma}\frac{\sqrt\eta}{\lambda\sqrt{p_0}},
    \qquad \eta\ge\eta_0 .
\end{equation}
\end{lemma}

\begin{proof}
The bound $\|[D,\mathcal H]\|\le2d$ suffices when $\eta\ge C\lambda^2p_0$. For smaller widths we evaluate the projected flow at variance $\lambda^2$. On the event of Lemma~\ref{hd:elim}, $M_{\lambda^2}=S$ and $G^{-1}=S-i\eta T_0^2$. For a unit vector $v\in\operatorname{ran}P_\eta$,
\[
    (S-i\eta T_0^2)Bv=T_0 r_v,\quad r_v=(I+D_{\rm e})^*(\mathcal H-E)v-i\eta T_0 Bv,\qquad \|r_v\|\lesssim\eta .
\]
Here we used $S B=T_1^*(\mathcal H-E)$ and $T_1=(I+D_{\rm e})T_0$. There is an analogous relation with the opposite sign for a left test vector $u$. Commuting $g=T_0GT_0$ and testing against these two residual vectors gives
\[
    |\langle Bu,[D,S]Bv\rangle|\lesssim \eta^2\|[D,g]\|+\eta/K
    \lesssim \lambda^{-\gamma}\sqrt\eta/(\lambda\sqrt p)+\eta/K .
\]
The two outer commutators cost $O(\eta/K)$ since $GT_0r_v=Bv$ and $\|[D,T_0]\|\lesssim K^{-1}$. The commutator of $i\eta T_0^2$ obeys the same bound. In the last inequality we used $t=\eta/p$ in the estimate for $Z$. Direct commutation of $S$ gives
\[
    [D,S]=T_1^*[D,\mathcal H]T_1+ m_0\{ T_1^*[D,B](BT_1-I)+(T_1^*B-I)[D,B]T_1\}.
\]
Since $T_1 Bv=v-R(\mathcal H-E)v$, the correction in braces, tested on $Bu,Bv$ and multiplied by $m_0$, costs $O(\eta/K)$. Replacing $T_1Bv$ by $v$ in the main term costs $O(\eta/K^2)$. This suffices because $\eta/K^2\lesssim \lambda^2(p_0/K^2)\sqrt\eta/(\lambda\sqrt{p_0})$ and $p_0/K^2\le1$. This proves \eqref{hd:vel}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{hd:thm}]
For a shell $J$ with $\mathcal H-\mu_*$ between two fixed positive multiples of $K^2$, the block argument of \eqref{eq:dyn} now gives
\[
    \|[D,U_v]\one_J(\mathcal H)\|
    \lesssim \lambda^{-\gamma}\sqrt{|v|}/(\lambda\sqrt{p_0}),
    \qquad 0<|v|\le\eta_0^{-1}.
\]
For each input cell meeting the shell we choose a deterministic center in the intersection. A fixed multiple of the cell width then covers both cells in the block decomposition. Taking all dyadic widths between $\eta_0$ and a fixed constant suffices, since the spectrum is bounded with overwhelming probability and the starting width can be rounded to within a factor of two of $|v|^{-1}$. For $|v|\le1$ one can use $\|[D,U_v]\|\lesssim |v|$. The entire argument thus uses only polynomially many deterministic energies, coordinates and widths. Scalar shifts and reversal of the sign of the evolution do not change the estimate.

We now apply this estimate to the vector $(1-\chi_w(H))\delta_y$ in \eqref{eq:missing}. Since $|\mu_*|\ll w$, each edge contributes only for $\mathcal H-\mu_*\lesssim w$. We partition this region into sharp dyadic shells from $K_{\min}$ up to $C\sqrt w$ and an innermost interval at the edge. The family of shells is empty if $K_{\min}>C\sqrt w$. By \eqref{hd:mass} the input norm in a shell is $O(K^{d/2})$ and the normalized commutator on that input costs $O(\lambda^{-\gamma}K^{d/2}/\sqrt{p_0})=O(\lambda^{-\gamma}K)$. Here we used $S T\le\eta_0^{-1}$ for small $\lambda$, with $S$ now denoting the fixed time horizon. The geometric sum is $O(\lambda^{-\gamma}\sqrt w)=o(1)$, since \eqref{eq:w} and $L\lambda^2\ge\lambda^{-0.005}$ give $\sqrt w\le\max\{\lambda^{a/(d-2)},\lambda^{0.005/(d-1)}\}$. The remaining bottom and top pieces have norm $O(K_{\min}^{d/2})$ by \eqref{hd:mass} and Lemma~\ref{hd:gs}. On these inputs the smaller of the diameter and ballistic commutator estimates gives the normalized bound
\[
    C\min(\sqrt{h_T},\sqrt{A_T})K_{\min}^{d/2}
    \le C\min(h_T,L\lambda^2)^{-1/(2(d-1))}=o(1).
\]
In this decomposition the sharp spectral projections act on the input of $[D,U_{sT}]$. Thus only the original smooth cutoff needs to be commuted with $D$. The initial commutator $[D,1-\chi_w(H)]$ costs $O(w^{-1})=o(r)$ by Section~\ref{sec:edge}. Summing the sine and cosine coordinates and using the chord comparison of Section~\ref{sec:chord} proves \eqref{eq:missing}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:hd}]
Section~\ref{sec:early} treats $h_T\le\lambda^{-0.01}$. At larger times Section~\ref{sec:long} gives the limiting second moment for the interior packet. Proposition~\ref{hd:thm} and the triangle inequality give \eqref{eq:result} for the full wave. The edge estimate holds for each coordinate since the absolute value of a centered coordinate is bounded by $d_y$. Applying the coordinate version of the interior estimate gives the asserted limit $s c_d/d$. Finally, $M_y(s)\le d\lambda^2L^2/(4T)$ deterministically. This bound grows at most polynomially in $\lambda^{-1}$. Splitting the expectation of the $p$th power at any fixed tolerance and choosing $D_0$ sufficiently large gives convergence in every fixed finite disorder $L^p$ space.
\end{proof}

\section{The shifted spectral edges in dimension three}\label{cub:sec}

In dimension three the displacement of each spectral edge is of order $\lambda^2$, much larger than the width $\lambda^{4-2\varepsilon}$ of the interval that we wish to discard. On this finer scale we need separate estimates on the real and imaginary parts of the resolvent. The real part of the self-energy determines the recentering. The imaginary part determines the density of states, and hence the normalization of the velocity estimate. To control the resulting commutator in the drift of the quadratic form, we introduce a second form with conductances $|h_{ij}|^3$.

\begin{theorem}[Three-dimensional time and volume ranges]\label{cub:thm}
Let $d=3$ and assume \eqref{intro:time}. Then \eqref{eq:result} holds if, for some fixed $0<\varepsilon<1/10$,
\begin{equation}\label{cub:time}
    \min\{h_T\lambda^{10-5\varepsilon},\ A_T\lambda^{6-3\varepsilon}\} \longrightarrow0 .
\end{equation}
In particular, this condition holds throughout the pre-Thouless regime whenever $L\lesssim\lambda^{-B_0}$ for a fixed $2<B_0<10$.
\end{theorem}

By Theorem~\ref{th:main} with $a=9/10$, it suffices to consider the range $h_T\ge\lambda^{-4}$ and $A_T\ge\lambda^{-2}$. Thus $L\ge\lambda^{-5}$, $T\ge\lambda^{-6}$ and $r\ge\lambda^{-4}$. Define
\[
    w=\lambda^{4-2\varepsilon},\quad b_0=\lambda^{9/5},\quad g_* =\int_{\T^3}\frac{\rmd k}{6-\eps(k)},\qquad
    W_\pm=6I\pm H+\lambda^2g_*I .
\]
The change of variables $k\mapsto k+(\pi,\pi,\pi)$ in the integral for $g_*$ gives the same value with $6+\eps(k)$ in the denominator. Thus $W_+$ represents the lower edge and $W_-$ the upper edge. Write $s_\pm(E)=6\pm E+\lambda^2g_*$. We first estimate the contribution from the intervals $s_\pm(E)\le 2w$ by a direct analysis of the Hamiltonian. We then use the resolvent flow to control the intermediate region $w\lesssim s_\pm(E)\lesssim b_0$. At distance $b_0$ this connects with the interior estimate of Section~\ref{sec:long}.

Throughout this section the constants may depend on $\varepsilon$ and the fixed constants in the energy windows. We write $\logscale=1+|\log\lambda|$ and reserve $r=\sqrt T/\lambda$ for the spatial scale. On the characteristic, $r_i$ denotes a diagonal entry of the resolvent.

\subsection{Spectral mass and velocity at the shifted edges}\label{cub:physical}
Let $P_b=\one_{\{W_\pm\le b\}}$ for either sign and $w\le b\le1$. For the coordinates $D_f$ of Section~\ref{sec:velhp} set $A_f=[D_f,H]$. We prove the following estimates simultaneously for both signs, all $b$ in this range and all the indicated coordinates, with overwhelming probability.
\begin{equation}\label{cub:physicalest}
    W_\pm\succeq-CwI,\qquad \max_y\|P_b\delta_y\|_2\lesssim b^{3/4},\qquad \|P_b A_f P_b\|\lesssim\sqrt b .
\end{equation}
The last estimate concerns the velocity between two vectors in the low spectral subspace. In the commutator with the propagator, the remaining matrix elements will be controlled by spectral separation.

\paragraph{The random multiplier.}
Let $\Lambda=6I-H_0=\nabla^*\nabla$ be the positive lattice Laplacian, with one gradient per unoriented nearest-neighbor edge. Absorbing the sign of the potential into $V$, define
\[
    R=(\Lambda+wI)^{-1},\qquad u=\lambda RV,\qquad F_i=e^{-u_i},
    \qquad W'=\Lambda+\lambda\Diag V+\lambda^2 g_*I.
\]
Here $F$ denotes a positive multiplier. The operators $W_\pm$ and $W'$ have the same diagonal, but the sign of the hopping in $W_\pm$ depends on the edge. We claim that
\begin{equation}\label{cub:correct}
    \|F-\one\|_\infty=o(1),\qquad F_i(W'F)_i=(\nabla^*X)_i+O(w),\qquad \|X\|_\infty=o(\sqrt w)
\end{equation}
uniformly with overwhelming probability.

The proof uses the following kernel estimates. For $j=0,1$, $r_x=1+|x|_L$ and any fixed $M$,
\[
    |\nabla^j R(x,0)|\lesssim_M r_x^{-1-j}(1+\sqrt w\,r_x)^{-M}.
\]
Indeed, for the continuous Fourier integral, a smooth dyadic partition of momentum space separates the ball of radius $\sqrt w$ from the shells of radii between $\sqrt w$ and order one. On a piece of radius $a'$ the symbol after $j$ differences has derivatives of order $k$ bounded by $C_k(a')^{j-2-k}$. Integration by parts gives $C_n(a')^{1+j}(1+a'|x|)^{-n}$. Summation and periodization give the asserted bound since $L\sqrt w\gg1$. In particular, writing $\delta u_{ij}=u_i-u_j$ for neighboring sites, we obtain
\begin{align*}
    \E u_i^2&\lesssim\lambda^2/\sqrt w, & \E (\delta u_{ij})^2&\lesssim\lambda^2,\\
    |\E u_k\delta u_{ij}|&\lesssim\lambda^2 \logscale, & |\E \delta u_{ij}\delta u_{km}|&\lesssim\lambda^2/(1+|i-k|_L).
\end{align*}
These follow by convolution of the indicated kernels. For example, the convolution of two $r_x^{-2}$ bounds costs $C/r_x$ by splitting at half the separation and summing the remaining dyadic shells. The same argument retains a factor $(1+\sqrt w\,r_x)^{-M/2}$ if both kernels have the cutoff. Also
\[
    \frac12\sum_{j\sim i}\E(\delta u_{ij})^2
    =\lambda^2\tau_N(\Lambda R^2)
    =\lambda^2(g_*+O(\sqrt w)).
\]
Indeed the continuous integral of the difference of the two multipliers is $O(\sqrt w)$ by radial integration. The quadrature error for $\Lambda R^2$ is smaller by the preceding dyadic integration by parts, since $L\sqrt w$ grows as a power.

Gaussian tails give $\|u\|_\infty\lesssim\lambda^{\varepsilon/2}\logscale$ and $\|\nabla u\|_\infty\lesssim\lambda \logscale$ with overwhelming probability. Expanding $1-e^{\delta u_{ij}}$ to third order in $(W'F)_i/F_i$, we find that the linear term combines with $\lambda V_i$ to give $w u_i$. The expectation of the quadratic term cancels the shift up to $O(\lambda^2\sqrt w)=o(w)$. Hence
\[
    F_i(W'F)_i=Y_i+O(w),\qquad Y_i=-P(u_i)\sum_{j\sim i}
    \left[\frac{(\delta u_{ij})^2-\E(\delta u_{ij})^2}{2} +\frac{(\delta u_{ij})^3}{6}\right],
\]
where $P$ is the Taylor polynomial of $e^{-2x}$ of any fixed degree greater than $8/\varepsilon$. The discarded terms are $O(w)$ by the two maximum bounds and $\lambda^4 \logscale^4=o(w)$.

Wick expansion gives, with $r_{ik}=1+|i-k|_L$,
\[
    |\E Y_i|\lesssim\lambda^4 \logscale^C,\qquad |\operatorname{Cov}(Y_i,Y_k)|
    \lesssim \logscale^C(\lambda^4/r_{ik}^2+\lambda^6/r_{ik}+\lambda^8).
\]
For the centered square all pairings internal to its two gradients cancel. A cubic monomial allows one internal pair at cost $O(\lambda^2)$. Pairing any gradient with an undifferentiated field costs $O(\lambda^2 \logscale)$, and the remaining field pairings are bounded. With at least two gradient pairs across the sites the first bound in the parentheses applies. With one such pair there is at least one additional factor $O(\lambda^2 \logscale)$ on each side. With none there are at least two such factors on each side. The latter argument at one site gives the mean estimate.

Each component of $\nabla R(Y-\E Y)$ and $\sqrt w\, R(Y-\E Y)$ has variance $O(\lambda^4 \logscale^C)$. In fact both kernels are bounded by $C_M r_x^{-2}(1+\sqrt w\,r_x)^{-M}$, so the preceding convolution bound gives a variance at most $C\logscale^C(\lambda^4 \logscale+\lambda^6/\sqrt w+\lambda^8/w)$. For each fixed $q\ge2$, the $L^q(\Prob)$ norm of a Gaussian polynomial of fixed degree is bounded by a constant times its $L^2(\Prob)$ norm. This follows by expanding in homogeneous Wick products and applying Cauchy--Schwarz to each contraction of the coefficient tensors. Markov's inequality with arbitrarily high fixed moments and a union bound therefore bound both maxima by $\lambda^{2-\varepsilon/2}$ with overwhelming probability. Taking $X=\nabla R(Y-\E Y)$ gives \eqref{cub:correct}, since $Y=\E Y+\nabla^*X+w R(Y-\E Y)$ and $\sqrt w=\lambda^{2-\varepsilon}$.

\paragraph{Coercivity and compressed velocity.}
For a vector $v$, set $z_i=F_i v_i$, and choose $\varsigma=-1$ at the lower edge, $\varsigma=1$ at the upper edge. Expansion of the form yields
\[
    \langle z,W_\pm z\rangle
    =\sum_{\{i,j\}} F_i F_j |v_i-\varsigma v_j|^2 +\sum_i F_i(W'F)_i |v_i|^2 .
\]
In the summation by parts in \eqref{cub:correct} use $\big||v_i|^2-|v_j|^2\big|\le |v_i-\varsigma v_j|(|v_i|+|v_j|)$. Cauchy--Schwarz then gives a constant $C$ for which
\begin{equation}\label{cub:form}
    \langle z,W_\pm z\rangle
    \ge \tfrac12\sum_{\{i,j\}}|v_i-\varsigma v_j|^2-Cw\|z\|_2^2 .
\end{equation}
This proves the lower bound in \eqref{cub:physicalest}. For $z$ in the range of $P_b$, the twisted gradient of $v$ consequently has norm at most $C\sqrt b\|z\|_2$. In the pairing of $A_f$ between $Fv$ and $Fv'$, each edge carries the factor $F_iF_j(f_i-f_j)(\overline v_i v'_j-\overline v_j v'_i)$ up to sign. Adding and subtracting $\varsigma\overline v_i v'_i$ in the difference, we obtain the compression bound in \eqref{cub:physicalest} by Cauchy--Schwarz and the bounded increments of $f$. This argument is valid for odd $L$ as well.

\paragraph{Spectral mass.}
Expanding the semigroup in the number of jumps and taking absolute values gives
\[
    |(e^{-tW_\pm})_{ij}|\le (e^{-tW'})_{ij},\qquad t\ge0 .
\]
It thus suffices to estimate the positive semigroup on the right. In the measure $\mu_i=F_i^2$ let $v_t=F^{-1}e^{-tW'}Fv_0$ with $v_0\ge0$, and set $Y_q(t)=\sum_i\mu_i v_t(i)^q$ for $q\ge1$. For $q\ge2$ we test the evolution with $q v_t^{q-1}$. The inequality $(x-y)(x^{q-1}-y^{q-1})\ge 4(q-1)(x^{q/2}-y^{q/2})^2/q^2$ for $x,y\ge0$ and summation by parts in the divergence term give
\[
    Y'_q\le-c\|\nabla v_t^{q/2}\|_2^2+C q^2 w Y_q
    \le-c'Y_q^{5/3}/Y_{q/2}^{4/3}+C' q^2 w Y_q .
\]
Here the divergence term before absorption is bounded by $Cq\|X\|_\infty\|\nabla v_t^{q/2}\|_2\sqrt{Y_q}$. For the second inequality use the torus Nash inequality $\|v\|_2^{10/3}\lesssim (\|\nabla v\|_2^2+L^{-2}\|v\|_2^2) \|v\|_1^{4/3}$, obtained by splitting Fourier modes at a radius $R'$ and optimizing $C(R'+L^{-1})^3\|v\|_1^2+C(R')^{-2}\|\nabla v\|_2^2$. The measures are uniformly comparable and $L^{-2}\lesssim w$.

Suppose $Y_{q/2}\le M$ on an interval of length $h'$. Above the threshold $Y_q\ge C(q^2w)^{3/2}M^2$, the negative term dominates the linear term by a factor of two. Integrating the resulting inequality for $Y_q^{-2/3}$ gives $Y_q\le C((h')^{-1}+q^2w)^{3/2}M^2$ at the end of the interval.

By coercivity, $\sup_{0\le t\le1/b}Y_2(t)\lesssim Y_2(0)$. We now iterate over $q=4,8,\ldots$, increasing the left endpoint at each step by $1/(qb)$ and keeping the right endpoint at $1/b$. As $w\le b$, the bound for $Y_q^{1/q}$ at each step incurs a factor at most $(C q^2 b)^{3/(2q)}$. Since $\sum_{q=4,8,\ldots}q^{-1}=1/2$ and $\sum q^{-1}\log q<\infty$, we obtain $\|e^{-W'/b}\|_{2\to\infty}\lesssim b^{3/4}$. The spectral theorem applied to $P_b e^{W_\pm/b}e^{-W_\pm/b}\delta_y$ now proves \eqref{cub:physicalest}.

\paragraph{Displacement at the innermost scale.}
The velocity estimate in \eqref{cub:physicalest} implies
\begin{equation}\label{cub:physcomm}
    \|[D_f,U_v]P_{2w}\|\lesssim |v|\sqrt w+w^{-1/2}.
\end{equation}
For output in $P_{4w}$, Duhamel's formula and the compressed velocity give $O(|v|\sqrt w)$. On each dyadic output shell $[b,2b]$ with $4w\le b\le1$, the Sylvester estimate of Proposition~\ref{prop:comm-dyn} gives $O(b^{-1/2})$. Above this scale $\|A_f\|\le6$ suffices. Summing proves \eqref{cub:physcomm}. Fix a smooth cutoff $0\le\psi\le1$ equal to one on $(-\infty,1]$ and zero on $[2,\infty)$. With $\psi_w(x)=\psi(x/w)$ we obtain
\begin{equation}\label{cub:packet}
    \sup_{s,y}\|r^{-1}d_y U_{sT}\psi_w(W_\pm)\delta_y\|_2
    \lesssim \frac1{rw} +\min\{\sqrt{h_T}\,w^{5/4},\sqrt{A_T}\,w^{3/4}\}.
\end{equation}
Indeed $\|[D_f,\psi_w(W_\pm)]\|\lesssim 1/w$ by Fourier inversion, extending the rescaled cutoff smoothly below the uniform lower bound in \eqref{cub:physicalest}. Expanding the commutator with the product $U_{sT}\psi_w(W_\pm)$ and using \eqref{cub:physcomm} gives
\[
    r^{-1}\|[D_f,U_{sT}\psi_w(W_\pm)]\delta_y\|
    \lesssim (rw)^{-1}+r^{-1}(T\sqrt w+w^{-1/2})w^{3/4}.
\]
Summing over the sine and cosine coordinates and comparing the chord lengths with $d_y$ gives the first alternative in \eqref{cub:packet}. The other follows by bounding $d_y$ by the diameter of the torus and applying the mass estimate in \eqref{cub:physicalest}.

\subsection{Free data on the shifted shells}\label{cub:free}
We return to the characteristic of Section~\ref{flow:char}. In particular $F=|h|^{\circ2}$ is once again a matrix. For either sign write $s_*=s_\pm(E)$, $P=\sqrt{s_*}$, and assume
\begin{equation}\label{cub:domain}
    c w\le s_*\le C b_0,\qquad \eta_*=\Th^{-1}\le\eta\le C\lambda^2 P .
\end{equation}
The constants $c,C$ in this domain are fixed. Let $p=\Im m$ and $p_i=\Im r_i$. To solve the scalar equation at the lower edge, consider the disk of radius $c'P$ about $m_\infty(-6+s_*+i0)$ for $c'$ sufficiently small. Since this center differs from $g_*$ by $O(P)$ by the H\"older estimate in Section~\ref{free-section}, the argument of the scalar map has real part $-6+s_*+O(\lambda^2P)$ and imaginary part $\nu\asymp\lambda^2P$ throughout the disk. Its continuous transform differs from the center by $O(\lambda\sqrt P)=o(P)$. Write $A(k)=(\eps(k)-E-\lambda^2m-i\eta)^{-1}$ for a trial value of $m$ in this disk. The identity $\int |A|^2=\nu^{-1}\Im\int A$ gives $\int |A|^2\lesssim P/\nu$. Comparing cells as in \eqref{free-cell} bounds the grid error by $O(P/(L\nu))=O((L\lambda^2)^{-1})=o(P)$. The derivative of the scalar map is $O(\lambda/\sqrt P+1/(L\nu))=o(1)$ by the continuous derivative estimate of Section~\ref{free-section} and the same cell comparison. Here $P\gtrsim\lambda^{2-\varepsilon}$ and $L\nu\gtrsim\lambda^{-1-\varepsilon}$. The upper edge has the same proof with center $m_\infty(6-s_*+i0)$ and limiting real part $-g_*$. Consequently
\[
    p\asymp P,\qquad \nu=t_0 p,\qquad t_0\asymp\lambda^2,
    \qquad \|K_0\|\lesssim \lambda^{\varepsilon/2}\logscale .
\]
For the last assertion use \eqref{free-same} with real part separated from zero, multiplied by $t_0$, and its grid error $O(1/(L\nu))$.

For $f_0(q)=\widehat F_0(q)$, we first estimate the gap $1-f_0(q)$. The chart argument for \eqref{eq:gap} with $\Delta=s_*$ gives the lower bound. For the upper bound let $|q|\le\nu/P$ and put $d'=|\eps(k)-\Re(E+\lambda^2m)|$. Then $|\eps(k+q)-\eps(k)|\lesssim |q|(P+\sqrt{d'}+|q|)$. For $d'\ge C\nu$ this is at most $d'/2$ provided $C$ is large, since $\nu=o(P^2)$. For $d'\le C\nu$ the imaginary part alone controls the denominator. Thus $|A(k+q)|\lesssim(d'+\nu)^{-1}$, so $(P^2+d')|A(k+q)|^2\lesssim P^2/\nu^2$. Applying \eqref{free-difference} with $t_0$ in place of $t$ and using $t_0\langle|A|^2\rangle_L=1$ gives the required upper bound in this range. For larger $q$ it follows from stochasticity. We conclude that
\begin{equation}\label{cub:gap}
    1-f_0(q)\asymp\min(1,|q|^2/\lambda^4).
\end{equation}
The change in the surface radius from the real shift is a relative $o(1)$, since $\lambda^2/P=o(1)$. We also need the cubic bounds
\begin{equation}\label{cub:freecubic}
    \sum_j (F_{0,ij})^{3/2}\lesssim \lambda^3 \logscale^C,\qquad
    \sum_j |i-j|_L^2(F_{0,ij})^{3/2}\lesssim\lambda^{-1} \logscale^C .
\end{equation}
To see them, write $B_x$ as in \eqref{eq:bessel}. Off a fixed small neighborhood of the relevant extremum the multiplier, cut off smoothly, has uniformly bounded derivatives of each order. In the neighborhood, coarea at free distance $z$ from the edge gives a density $O(\sqrt z)$. The Fourier transform of normalized surface measure with its coarea weight is $O((1+\sqrt z|x|)^{-1})$. Indeed after scaling about the extremum by $\sqrt z$, the surfaces and smooth densities form a compact smooth family near the unit sphere with principal curvatures bounded away from zero. On charts where the phase is nonstationary use one integration by parts, and near the two stationary points use two-dimensional stationary phase with uniformly nondegenerate Hessian. Integration over $z$ gives $|B_x|\lesssim \logscale/(1+|x|)$.

The symbol can also be continued to imaginary shifts of the momentum of norm $c''\lambda^2$, with denominator bounded below in modulus by $c\nu$. In fact where $|\eps(k)-\Re(E+\lambda^2m)|\le s_*$, the gradient is $O(P)$, so the change is at most $C(c''\lambda^2P+(c'')^2\lambda^4)$. Outside this shell use the gradient bound by a constant times the square root of the distance to the real part and $\lambda^2\ll P$. Contour translation therefore gives $|B_x|\lesssim\nu^{-1} e^{-c\lambda^2|x|}$. Combine the two bounds at radius $C' \logscale/\lambda^2$ and periodize with exponentially small aliasing to prove \eqref{cub:freecubic}. These integral arguments work for either edge regardless of the parity of $L$.

\paragraph{The deterministic comparison form.}
For a symmetric nonnegative kernel $J$, write $D_J(v)=\tfrac12\sum_{ij}J_{ij}|v_i-v_j|^2$ and use $D_J$ also for its matrix. Define
\[
    \theta=t/t_0,\qquad \mathcal R=\theta F_0[I-(1-\theta)F_0]^{-1},
    \qquad D_*=I-\mathcal R,\qquad \rho_t=(\lambda\sqrt t)^{-1}.
\]
By \eqref{cub:gap}, $D_*$ has multiplier comparable to $\min(1,\rho_t^2|q|^2)$. On modes with $f_0\ge0$ it increases in the clock $\ell$, with $D_*(\ell+v)\preceq e^v D_*(\ell)$ for $v\ge0$. For negative multipliers $1-\widehat{\mathcal R}$ decreases but lies in $[1,2]$. Thus $D_*(s)\preceq 2D_*(\ell)$ for $s\le\ell$, and these two forms are comparable if $\ell-s\le1$. The row estimate
\begin{equation}\label{cub:refrow}
    \|\mathcal R\|_{1\to3/2}\lesssim \logscale^C\lambda\sqrt t
\end{equation}
follows from the lazy walk representation in Section~\ref{sec:rowlaw}. For $n\le C'\log N$ use the $\ell^{3/2}$ row bound on $F_0$ from \eqref{cub:freecubic} and stochasticity. Above that cutoff, Parseval, \eqref{cub:gap} and interpolation with $\ell^1$ give a row bound $C(L^{-1}+\lambda^2/\sqrt n)$ for $F_0[(I+F_0)/2]^n$. Average with the geometric weights bounded by $C\theta e^{-c\theta n}$, using $L^{-1}\lesssim\lambda\sqrt t$ by \eqref{cub:domain}.

\subsection{Simultaneous control of the quadratic and cubic forms}\label{cub:flow}
The role of the cubic form is to control the commutator with the drift correction $C_0$. The calculation below shows why a bound on its row sums alone would be insufficient. Fix $\zeta=\varepsilon/1000$ and set
\begin{equation}\label{cub:scales}
    M=|h|^{\circ3}=F^{\circ3/2},\qquad B_t=\lambda^{-100\zeta}(\lambda\sqrt t)^{3/2},\qquad
    \beta_t=\frac{B_t}{p\sqrt t}\lesssim\lambda^{900\zeta}.
\end{equation}
Here $B_t$ is a scalar. The notation $B$ without a subscript still denotes the diagonal matrix in \eqref{eq:graph}. We stop the evolution as soon as any of the following bounds reaches equality.
\begin{align}
    \max_i|p_i/p-1|&\le\lambda^{100\zeta},& \|K\|&\le\lambda^{100\zeta},&
    \cX&\simeq_{\lambda^{100\zeta}}\cX_{\rm ref},\label{cub:graphstop}\\
    \max_i\sum_j M_{ij}&\le B_t,& D_M&\preceq\lambda^{-10\zeta}B_tD_* . \label{cub:cubicstop}
\end{align}
No smallness assumption on the real part of $r_i-m$ is needed. Initially \eqref{cub:cubicstop} follows from \eqref{cub:freecubic} and \eqref{cub:gap}, by testing the translation-invariant cubic form at each frequency and using $1-\cos x\le\min(2,x^2/2)$. All subsequent estimates apply up to this stopping time. Drift and quadratic variation rates are measured in the logarithmic time $\ell$.

\paragraph{Consequences of the stopping conditions.}
We have $\|h\|\lesssim(p\sqrt t)^{-1}$, row squared norms $1+O(\lambda^{100\zeta})$, and $D_F\asymp D_*$ since $\cD\asymp p^2D_F$. Inverting the graph comparison as in \eqref{eq:row-base} also gives $\|F-\mathcal R\|\lesssim\lambda^{100\zeta}$. Write $V'=U-I$ and $R_c=U^2-I$ as in Section~\ref{flow:char}. Both $\|U\|_{\infty\to\infty}$ and $\|U\|_{1\to1}$ are bounded. Indeed, for any fixed $m$ the first $m$ terms of the Neumann expansion are bounded by the row and column sums of powers of $F$. The remainder is $O(\sqrt N\|K\|^m)$, which tends to zero for $m$ sufficiently large. Each row and column of $K,V',R_c,UU^*-I$ has $\ell^{3/2}$ norm $O(B_t^{2/3})$ and $\ell^1$ norm $O(1)$ by $V'=(u/t) K U$ and the factorizations in the proof of \eqref{eq:ubounds}. It follows that
\begin{equation}\label{cub:schur}
    \|C_0\|_{\infty\to\infty}+\|C\|_{\infty\to\infty}\lesssim B_t,
    \qquad \|Z_i h\|^4\lesssim(p^2t)^{-1}(F^3)_{ii}\lesssim\beta_t^2 .
\end{equation}
For the first bound we apply H\"older's inequality to $C_0=h\circ R_c$ and use the bounded Euclidean norms of the rows of $h$ for the diagonal correction in $C$. The second bound follows from \eqref{eq:zi} with the present normalization and the arithmetic-geometric mean inequality $F_{ij}F_{jk}F_{ki}\le(M_{ij}M_{jk}+M_{jk}M_{ki}+M_{ki}M_{ij})/3$.

For $V''=V'$ or $R_c$ and any vector $z$,
\begin{equation}\label{cub:contract}
    \|V''\Diag(z)h\|_{\HS}^2\lesssim \beta_t\|z\|_2^2.
\end{equation}
Indeed the Ward identity gives $hh^*\preceq C(\Im h)/(p\sqrt t)$. The entrywise absolute value of $(V'')^*V''$ is majorized by the product of the transposed absolute matrix with the absolute matrix, whose rows have $\ell^{3/2}$ norm $O(B_t^{2/3})$. The Schur test on its entrywise product with $|h|$ costs $O(B_t)$, proving the estimate.

\paragraph{Imaginary part and signed operator.}
The matrix imaginary part of $KU$ is $U(\Im K)\overline U$ by the resolvent identity and symmetry. The positive matrix $\Im h$ has entries of modulus at most $C\sqrt t p$. Since $|\Im(h_{ij}^2)|\le 2|h_{ij}|\,|\Im h_{ij}|$, we get
\[
    \sum_j |\Im K_{ij}|^2
    \lesssim \sqrt t p\sum_j |h_{ij}|^3\lesssim\sqrt t p B_t .
\]
It follows from \eqref{eq:r} and \eqref{cub:schur} that $p_i/p$ has drift and bracket bounded by $C\beta_t$. Here left multiplication by $U$ uses its bounded absolute row sums. Equation \eqref{eq:kito} has drift error $O(\beta_t^{1/2})$ by \eqref{cub:contract} with $z=h_{i\cdot}$ and $\|Ch\|\lesssim\beta_t$. Its matrix bracket is $O(\beta_t)$ by \eqref{cub:schur}. These estimates, Lemma~\ref{lem:mg}, and the damping $-K+K^2$ give a strict improvement of the first two bounds in \eqref{cub:graphstop}. The same row calculation gives a drift error $O(\beta_t^{1/2})$ and quadratic variation rate $O(\beta_t)$ in \eqref{eq:row-sde}.

\paragraph{Relative drift.}
For a real test vector $v$ let $v_{ij}=v_i-v_j$ and $Z=[\Diag v,h]$. We claim that
\begin{equation}\label{cub:c0}
    \sum_{ij} |(C_0)_{ij}|v_{ij}^2
    \lesssim\lambda^{-10\zeta}B_t D_F(v).
\end{equation}
In fact $|h_{ij}(R_c)_{ij}|\lesssim M_{ij}+|(R_c)_{ij}|^{3/2}$. For each prescribed $D>0$, the Neumann expansion truncated at a sufficiently large fixed $m$ gives the entrywise bound $|R_c|\le C_m\sum_{n=1}^m F^n+O(\lambda^D)$ by the bound on $\|K\|$. Jensen's inequality in $F^n=F F^{n-1}$ and the bounded column sums give $((F^n)_{ij})^{3/2}\lesssim_m (M F^{n-1})_{ij}$. Splitting $v_{ij}$ along the corresponding path of length $n$ yields $C_mD_M(v)$ for the first step and $C_m B_t D_F(v)$ for each subsequent step. The entrywise remainder is negligible because $B_t$ and the spectral gap of $D_*$ on $\one^\perp$ are bounded below by fixed powers of $\lambda$. This proves \eqref{cub:c0}.

For $Y=[\Diag v,C]=[\Diag v,C_0]$ the twice-applied Ward calculation used in \eqref{eq:commut} yields
\begin{align*}
    \|hYh\|_{\HS}^2
    &\lesssim\frac1{p^2t} \sum_{ij,km}|v_{ij}v_{km}(C_0)_{ij}(C_0)_{km}h_{ik}h_{jm}|\\
    &\lesssim \frac{B_t}{p^2 t}\sum_{ij}|(C_0)_{ij}|v_{ij}^2
    \lesssim\lambda^{-10\zeta}\beta_t^2 D_F(v).
\end{align*}
For the middle inequality symmetrize $|v_{ij}v_{km}|$, then use the row and column bounds on $|C_0|$ and the row norms of $h$. The other commutator terms $ZCh$ and $hCZ$ cost at most $C\beta_t\|Z\|_{\HS}$. For the contraction error in \eqref{eq:df}, split the difference inside the noise index as in the proof of Proposition~\ref{prop:rel}, using \eqref{cub:contract} with $z=Z_{i\cdot}$. This bounds the sum of squared errors by $C\beta_t D_F(v)$ and the cross term by $C\sqrt{\beta_t}D_F(v)$. The variations of the two diagonal factors of $B$ cost $O(\sqrt{\beta_t})$ relatively by the imaginary-part bounds. Thus the relative drift error for $\cD$ is $O(\lambda^{400\zeta})$.

\paragraph{Relative quadratic variation and the inverse form.}
By \eqref{cub:gap}, $\cX\preceq Cp^{-2}(I+\rho_t^{-2}\Lambda^+)$. In dimension three the split at $|q|=1/\rho_t$ gives
\begin{equation}\label{cub:dual}
    z^*(I+\rho_t^{-2}\Lambda^+)z
    \lesssim \|z\|_2^2+\rho_t^{-3}\|z\|_1^2 .
\end{equation}
The vectors of \eqref{eq:noisevec} for the variation of $F$ in $\cD$ have total squared $\ell^2$ norm bounded by $Cp^2\beta_t\cD(v)$ by \eqref{cub:schur}, and total squared $\ell^1$ norm bounded by $Ct^{-1}\cD(v)$ by the $\ell^1$ estimate following \eqref{eq:v2}. The relative bracket is therefore bounded by $C(\beta_t+\rho_t^{-3}/(tp^2))\lesssim\beta_t$. The diagonal-weight noise has the same bound by the edge projection argument of Proposition~\ref{prop:rel}. Inverting by \eqref{eq:xit} gives relative error $O(\lambda^{200\zeta})$ apart from the source $QB^{-2}Q-p^{-2}Q$. The latter has relative size $o(\lambda^{100\zeta})$ with overwhelming probability by the strict improvement of the imaginary-part stop. In the deterministic normalizers one uses $\cX_0\succeq (2p^2)^{-1}Q$ and the same logarithmic number of unit intervals as in the proof of \eqref{eq:ximprove}. This improves the last stop in \eqref{cub:graphstop}.

\paragraph{Row sums of the cubic kernel.}
The function $z\mapsto |z|^3$ is $C^2$ even at zero. Applying It\^o's formula to \eqref{eq:h}, we find that the drift of $M_{ij}$ is bounded above by
\begin{equation}\label{cub:mdrift}
    -\tfrac32 M_{ij}+C|h_{ij}|(F^2)_{ij}+C F_{ij}|(hCh)_{ij}|.
\end{equation}
Put $B_i'=\sum_j M_{ij}$. The middle sum in \eqref{cub:mdrift} is bounded by
\[
    B_t^{1/3}\|F Fe_i\|_{3/2}
    \le B_t^{1/3}\left( C\lambda^{(200/3)\zeta} B_t^{2/3}
    + C \logscale^C\lambda\sqrt t\right)\lesssim\lambda^{60\zeta} B_t .
\]
Indeed $F-\mathcal R$ interpolates between a bounded $\ell^1$ norm and $O(\lambda^{100\zeta})$ in $\ell^2$. Apply \eqref{cub:refrow} to $\mathcal R Fe_i$ and use $B_t^{2/3}=\lambda^{-200\zeta/3}\lambda\sqrt t$. Here $e_i$ denotes the $i$th standard basis vector. The last sum is bounded by $C B_t^{2/3}\|(hCh)_{i\cdot}\|_3\lesssim B_t\beta_t^{2/3}$ by interpolation between the row supremum bound $CB_t$ and the Euclidean row bound $C\beta_t$. The quadratic variation rate of $B_i'$ is at most $C B_i'\sum_j |h_{ij}|(F^2)_{ij}$. Indeed the individual rates are at most $CF_{ij}^2(F^2)_{ij}$, and the result follows by Cauchy--Schwarz in $j$ with weights $M_{ij}$. Since $\partial_\ell B_t=-3 B_t/4$, the ratio $B_i'/B_t$ has drift at most $-3 B_i'/(4B_t)+O(\lambda^{60\zeta})$ and bracket $O(\lambda^{60\zeta})$. Lemma~\ref{lem:mg} therefore gives a strict improvement of the first bound in \eqref{cub:cubicstop}.

\paragraph{The cubic form.}
Multiplying \eqref{cub:mdrift} by $v_{ij}^2/2$ and summing gives
\[
    \operatorname{drift}D_M(v)\le-\tfrac32 D_M(v)+CB_t D_F(v).
\]
For the middle term of \eqref{cub:mdrift} we split $v_{ij}$ at the intermediate index $k$ and apply $\sum_j F_{kj}|h_{ij}|\le B_t$ by H\"older's inequality. For the last term we use $\max_{ij}|(hCh)_{ij}|\lesssim B_t$. Up to a numerical constant, the martingale coefficients applied to $v$ are obtained by mixing the following vectors with $U$ in the noise index and taking the real part.
\[
    w_x(i)=h_{ix}\sum_j |h_{ij}|\overline{h_{ij}}v_{ij}h_{xj}.
\]
Cauchy--Schwarz in $j$ and $\sum_j |h_{ij}| F_{xj}\le B_t$ give $\sum_x\|w_x\|_2^2\lesssim B_tD_M(v)$. Also
\begin{align*}
    \sum_x\|w_x\|_1^2
    &\lesssim\sum_{i,x}\left|\sum_j|h_{ij}|\overline{h_{ij}}v_{ij}h_{xj}\right|^2
    \lesssim \frac{D_M(v)}{p\sqrt t}.
\end{align*}
For the latter bound use $h^*h\preceq C(\Im h)/(p\sqrt t)$ for each fixed $i$, then absorb $|h_{ij}|^{3/2}|v_{ij}|$ into each vector. The remaining absolute matrix with entries $|h_{ij}h_{ik}|^{1/2}|h_{jk}|$ has squared Hilbert--Schmidt norm at most $\|F\|\sum_j F_{ij}\lesssim1$. By \eqref{cub:dual} and $\rho_t^{-3}\le B_t^2$, the noise matrices $M_x'$ of $D_M$ thus satisfy on $\one^\perp$
\[
    \sum_x M_x' D_*^{-1} M_x'\preceq C B_t D_M .
\]

For each integer $k\ge1$, we compare $D_M/B_t$ on $0\le\ell\le k$ with the fixed form $D_*(k)$, continuing the deterministic reference to the next integer if necessary. Write $J=D_*(k)^{-1/2}$ on $\one^\perp$ and set $Z'=J(D_M/B_t)J$. Since $D_*(\ell)\preceq 2D_*(k)$, its drift is at most $-3Z'/4+CI$ in matrix order and its bracket is at most $C\lambda^{-10\zeta} I$ before the stop. The supremum of the stopped martingale is at most $\lambda^{-7\zeta}$ with overwhelming probability by Lemma~\ref{lem:mg}. The convolution with the scalar damping costs at most twice that supremum. The initial normalized bound is $o(1)$. For $\ell\in[k-1,k]$ the two deterministic forms are comparable. A union over $k$ shows that the graph ratio is $o(\lambda^{-10\zeta})$ up to the stop, as required. This completes the simultaneous improvement of \eqref{cub:graphstop}--\eqref{cub:cubicstop}.

\subsection{Velocity on the shifted shells}\label{cub:velocity}
We prove for centers in \eqref{cub:domain} and $v\ge\eta_*$
\begin{equation}\label{cub:slice}
    \left\|\one_{|H-E|\le v} A_f\one_{|H-E|\le v}\right\|
    \lesssim\lambda^{-\gamma'}\frac{\sqrt v}{\lambda\sqrt P},
    \qquad \gamma'=10^{-8}\zeta .
\end{equation}
As in Section~\ref{sec:flow}, we may shorten the preceding stopping time by imposing additional bounds on the velocity and the row tests. At each fixed energy all widths use the same Brownian motion in the variance parameter.

\paragraph{Individual rows.}
The argument of Lemma~\ref{bulk:rowlaw} applies with $e$ replaced by $\zeta$, $c$ by $\zeta/400$ and $R_0=\min(L,\rho_t)$, by \eqref{cub:gap}. Indeed $\|F-\mathcal R\|\lesssim\lambda^{100\zeta}$, the row mass error is $O(\lambda^{100\zeta})$, and the row drift and bracket bounds above give martingale supremum $O(\lambda^{200\zeta})$ before stopping. Consequently the row-test barriers with tolerance $\lambda^{\zeta/800}$ are strictly improved for prescribed polynomial families of deterministic bounded tests.

\paragraph{Auxiliary widths and the real diagonal.}
Let $\mathsf K'=p^2\lambda\sqrt t\,hA_fh$. We impose the additional stopping condition $\|\mathsf K'\|\le\lambda^{-\gamma'}$ at auxiliary widths in $[\eta_*,C\lambda^2P]$, including dyadic choices and a sufficiently fine polynomial mesh. The signed and Ward bounds at the mesh points imply $\|K\|\le2\lambda^{100\zeta}$ and $p_i\asymp p$ between mesh points up to the common stop. Indeed the deterministic implicit contraction gap in the proof of \eqref{eq:implicit} is at least $\eta/(\eta+u/\eta)$, its weights have polynomial ratio, and differentiation gives polynomial Lipschitz bounds at fixed variance time, as in Section~\ref{sec:rowlaw}. Differentiating \eqref{eq:implicit} at fixed variance time gives the sharper bound
\[
    \partial_\eta r=i t^{-1} U K\one,\qquad u\|r(\eta')-r(\eta)\|_\infty\lesssim|\eta'-\eta| .
\]
The latter uses $u/t\le1$ and bounded absolute row sums of $U$ and $K$.

At the original width $\eta$ consider the real matrix $H'=H_\sigma-u\Diag\Re r(\eta)$. For $\eta+up=tp\le v\lesssim\lambda^2P$, use the provisional velocity bound at $\eta'\asymp v$. The corresponding $(g')^{-1}$ differs from $H'-E$ by $O(v)$ in norm and $t'\asymp v/P$. Thus the projection onto $|H'-E|\le v$ times $(h')^{-1}$ in either order costs $O(v/\sqrt{t'})$. Solving for $A_f$ gives the provisional version of \eqref{cub:slice} for $H'$. For larger $v$ the bound is trivial. In particular no uniform estimate of $\Re r-m$ divided by $p$ is needed.

Set $W=((H'-E)^2+(tp)^2)^{-1/2}$. Since $g^{-1}$ differs from $H'-E-itp$ by $O(tp)$ and $\|g\|\lesssim(tp)^{-1}$, the dyadic decomposition and inverse comparison in Proposition~\ref{bulk:vel} give
\[
    \|W^{1/2}A_fW^{1/2}\|\lesssim \frac{\logscale^2\lambda^{-\gamma'}}{\lambda p\sqrt t},
    \qquad \|W^{-1/2}gW^{-1/2}\|\lesssim1 .
\]
Conjugating by the exponential weight with parameter $\pm\lambda^{2\gamma'}\lambda p\sqrt t$ gives linear and quadratic perturbations of orders $O(\logscale^2\lambda^{\gamma'})$ and $O(\lambda^{2+4\gamma'}p)$, respectively. Thus $|h_{ij}|$ is smaller than every power of $\lambda$ beyond $R'=\lambda^{-3\gamma'}\rho_t/p$. Apply the row test with entries $\min(1,|i-j|_L^2/(R')^2)$ and a multiplicative grid of radii as in Lemma~\ref{lem:twist}. By \eqref{cub:gap}, the reference second moment is $O(\rho_t^2)$. Hence the second moment of $F$ is $O(\rho_t^2/p^2)$ since $6\gamma'<\zeta/800$. By $\mathsf K'=-p^2\lambda t[D_f,h]$ and the bounded increments of $f$,
\[
    \|\mathsf K'\delta_i\|^2\lesssim (p^2\lambda t)^2\rho_t^2/p^2=p^2t .
\]

\paragraph{The additional drift in the trace moments.}
Let $Y'=ip^2\lambda\sqrt t\,h^*A_fh$ and $a_t=p^2t$. The identities in the proof of Lemma~\ref{lem:hightrace} give $\|Y'\delta_i\|\lesssim p\sqrt t$ and $\|Y'h^*\delta_i\|\lesssim1$ since $\|B/p-I\|\le\lambda^{100\zeta}$ and $\|Y'\|\lesssim\lambda^{-\gamma'}$. They also give
\[
    \max_{ij}|(Y'-i\mathsf K')_{ij}|\lesssim p^2t
\]
by using the row norm of $h$ and the column norm of $Y'$ in $i\mathsf K'=(I+2i\sqrt t\,hB)Y'$. In particular $|Y'_{ii}|\lesssim a_t$. For the drift $J=h^*(\overline{UU^*}\circ Y')h$, the contribution to the inner Schur product from $Y'-i\mathsf K'$ therefore costs $O(a_t)$ in operator norm by bounded absolute row and column sums. The term with $\mathsf K'$ has zero diagonal. For its other entries, restrict to $|i-j|_L\le R'$ by the exponential tail. The $\ell^{3/2}$ row bound on $UU^*-I$ and the cubic row bound give
\[
    \max_i\sum_j |(UU^*-I)_{ij}\mathsf K'_{ij}|
    \lesssim p^2\lambda t R' B_t+O(\lambda^D)
    =O(p^2t\lambda^{-3\gamma'}\beta_t)+O(\lambda^D)
\]
for arbitrarily large fixed $D$. The column estimate is identical. This proves $\|J\|\lesssim1$ as $\|h\|^2\lesssim a_t^{-1}$. For the interpolation in Lemma~\ref{lem:hightrace}, set
\[
    d_i=a_t^{-1}(|Y'|^m)_{ii},\qquad c_i=(h|Y'|^m h^*)_{ii}.
\]
Then $\sum_i(d_i+c_i)\lesssim a_t^{-1}\Tr|Y'|^m$, and each sublinear term has the factor $a_t$ in place of $t$, as in the proof of Proposition~\ref{bulk:vel}. Since $\|U-I\|=o(1)$ from the initial clock onward and $\|Ch\|\lesssim\beta_t$, the negative linear drift absorbs the leading term in \eqref{eq:hightrace-mix}. Thus $\E\Tr(Y'_{\rm stop})^m\lesssim_m N(1+\logscale)$ for every fixed even $m\ge4$. Markov's inequality and a polynomial union bound close the velocity stop, proving \eqref{cub:slice} at $u=0$ by taking the original width $\eta=\eta_*$.

\subsection{Summation over the shifted shells}

\begin{proof}[Proof of Theorem~\ref{cub:thm}]
For an input shell at shifted distance comparable to $b$ with $w\lesssim b\lesssim b_0$, we apply \eqref{cub:slice} with $P\asymp\sqrt b$. The block argument for \eqref{eq:dyn} gives
\[
    \|[D_f,U_{sT}]\one_{\rm shell}(H)\|
    \lesssim \lambda^{-\gamma'}r\, b^{-1/4}
\]
uniformly in $s\in[0,S]$, since $ST\eta_*\to0$. It suffices to choose centers from each dyadic input interval meeting the shell, a deterministic polynomial family. A smooth multiplier $\phi_b$ on this shell has initial norm $\|\phi_b(H)\delta_y\|_2\lesssim b^{3/4}$ by \eqref{cub:physicalest}, and commutator cost $O(1/b)$ for scaled smooth profiles. Consequently
\[
    \sup_{s,y}\|r^{-1}d_y U_{sT}\phi_b(H)\delta_y\|_2
    \lesssim \lambda^{-\gamma'}\sqrt b+\frac1{rb}.
\]
Since $\lambda^2 g_*=o(b_0)$, the difference between $1-\psi_w(W_+)-\psi_w(W_-)$ and the interior filter $\chi_{b_0}(H)$ of Section~\ref{sec:long} is a sum of such dyadic pieces. Summing their bounds gives $O(\lambda^{-\gamma'}\sqrt{b_0}+1/(rw))=o(1)$. Section~\ref{sec:long} with $a=9/10$ applies to $\chi_{b_0}$ since $L\ge\lambda^{-5}$. Thus in the present range the shifted interior filter gives the limiting second moment without any further assumption on the time scale. The contribution of the remaining two intervals is bounded in weighted norm by \eqref{cub:packet}, which tends to zero under \eqref{cub:time}. This proves the first assertion. For the second, the geometric mean of the two quantities in \eqref{cub:time} is $L\lambda^{10-4\varepsilon}$, and we may choose $4\varepsilon<10-B_0$.
\end{proof}

When $P$ is of order $\lambda^2$, the ratio $\beta_t$ in \eqref{cub:scales} is no longer small at the start of the characteristic. We next analyze the exterior of the shifted band, then refine the intermediate cutoff in Section~\ref{lg:sec}. The remaining contribution will be estimated by spatial averaging in Section~\ref{gauss:edge}.

\section{A local form estimate and the exterior of the band}\label{local:form}

We continue in dimension three. The expansion in Section~\ref{cub:physical} controls the shifted operators $W_\pm$ simultaneously over the torus. On a single cube it is effective at a finer spectral scale. We require only that the probability of failure on each cube decay faster than every inverse power of $\logscale=1+|\log\lambda|$. Independence then allows us to separate the exceptional cubes into small components. This yields a bound uniform in time on the contribution from outside the shifted band. We also use the Gaussian moment estimates in Section~\ref{lg:physical}.

\begin{lemma}[Quadratic form on one cube]\label{local:lemma}
Let $1/2<a<1$, $\logscale=1+|\log\lambda|$, and $R=\lfloor C_0\lambda^{-2}\logscale^{-a}\rfloor$ with $C_0>0$ fixed. Assume $L/R\to\infty$, and fix a cube $C^*$ of side at most $24R$. In a lift of $C^*$ to $\Z^3$, multiplication by $(-1)^{x_1+x_2+x_3}$ reverses the sign of the hopping on every interior edge. Applying this conjugation if necessary and absorbing the sign of the Gaussian field into $V$, we can write the restriction of $W_\pm$ as that of $K=\Lambda_0+\lambda\Diag V+\lambda^2g_*I$. For every fixed $\delta>0$ and $n>0$, except on a set of probability $O_{\delta,n}(\logscale^{-n})$, there exists a positive multiplier $F$ on $C^*$ with $\|F-1\|_\infty\le\delta$ such that
\begin{equation}\label{cr:form}
    \left|\langle Fv,KFv\rangle-\|\nabla v\|_2^2\right|
    \le\delta\left(\|\nabla v\|_2^2+R^{-2}\|v\|_2^2\right)
\end{equation}
for every $v$ supported in $C^*$ and vanishing on its inner vertex boundary. The existence of such a multiplier is measurable with respect to the field on $C^*$.
\end{lemma}

\begin{proof}
By decreasing $\delta$ we may assume $0<\delta<1$. The admissible multipliers then lie in the compact box $[1-\delta,1+\delta]^{C^*}$. The inequalities defining the event are closed in the multiplier and the field on $C^*$. Projecting onto the field variables therefore gives a closed set. To estimate its probability we may construct the multiplier using the whole field. As in Section~\ref{cub:physical}, put $R_0=(\Lambda_0+R^{-2})^{-1}$, $u=\lambda R_0 V$ and $F=e^{-u}$. The variance of $u_i$ is $O(\lambda^2 R)$ and the variance of $u_i-u_j$ for $|i-j|\lesssim R$ is $O(\lambda^2|i-j|)$, by integrating the Fourier multiplier with the extra factor $\min(4,|k|^2|i-j|^2)$ on dyadic shells. The same bounds hold on the grid by shell counting. Consider nested dyadic nets of $C^*$ with mesh $2^{-n}R$, stopping at mesh one. There are $O(2^{3n})$ increments from sites of the $n$th net to their parents. For fixed $q>6$, the $L^q(\Prob)$ norm of their maximum is at most $C_q 2^{3n/q}2^{-n/2}\lambda\sqrt R$. Summing these estimates and including the coarsest net gives $\|\sup_{C^*}|u|\|_{L^q(\Prob)}\lesssim_q \logscale^{-a/2}$. For nearest-neighbor increments $\xi_i,\xi_j$ based at $i,j$, respectively, we claim that
\[
    |\E u_i\xi_j|\lesssim\lambda^2,\qquad |\E \xi_i\xi_j|\lesssim\lambda^2/(1+|i-j|_L).
\]
To see the first bound, decompose $(6-\eps(k)+R^{-2})^{-2}$ into dyadic frequency shells, where $\eps(k)$ is the symbol in Section~\ref{intro}. On the shell of radius $h$, the odd sine part of the difference multiplier has sum zero on the symmetric grid at zero displacement. Subtracting its value at zero displacement thus gains a factor $h|i-j|_L$ when $h|i-j|_L\le1$. For $h|i-j|_L>1$, integration by parts followed by periodization gives decay in $h|i-j|_L$. The even part has an extra factor $h$ and is summable. The second bound follows by applying the same decomposition with two differences.

Extend the expression for $K$ to the torus and use the expansion of Section~\ref{cub:physical} on each edge. We obtain
\[
    F_i(KF)_i=R^{-2}u_i e^{-2u_i} +O(\lambda^2/R)e^{-2u_i}+Y_i+Z_i,\qquad Y_i=-e^{-2u_i}\sum_{j\sim i}
    \left(\frac{\xi_{ij}^2-\E\xi_{ij}^2}{2} +\frac{\xi_{ij}^3}{6}\right),
\]
where $\xi_{ij}=u_i-u_j$. The fourth-order remainder satisfies $\sup_i\|Z_i\|_{L^q(\Prob)}\lesssim_q\lambda^4$ for each finite $q$. The deterministic correction follows from $\frac12\sum_{j\sim i}\E\xi_{ij}^2=\lambda^2(g_*+O(R^{-1}))$ by radial integration and periodization as in Section~\ref{cub:physical}. For $Y$ one has
\[
    |\E Y_i|\lesssim\lambda^4,\quad |\operatorname{Cov}(Y_i,Y_j)|
    \lesssim\lambda^4/r_{ij}^2+\lambda^6/r_{ij}+\lambda^8,
    \qquad r_{ij}=1+|i-j|_L.
\]
Indeed, exponential tilting multiplies the Gaussian generating function by a bounded scalar and shifts the mean of each increment by $O(\lambda^2)$. In a centered square the internal pairing cancels. In a cubic monomial an internal pairing contributes $O(\lambda^2)$. Two or more pairs of increments joining the two sites contribute $O(\lambda^4/r_{ij}^2)$. With one such pair the remaining factors contribute $O(\lambda^2)$ at each site, and with none they contribute $O(\lambda^4)$ at each site.

We explain why the same covariance majorant controls higher moments of linear combinations of the centered variables. Expand in orthogonal Gaussian Wick polynomials, and multiply the term of order $n$ by $z^n$ for any fixed $z\ge1$. In the second moment of the resulting variable, each contraction between the two sites acquires a factor $z^2$, while contractions within a site are unchanged. The preceding covariance bounds therefore hold with constants depending on $z$. This computation follows by expanding the two Gaussian exponential generating functions and differentiating for the polynomial factors. Their power series converge absolutely also after the multiplication. For order $n$ with symmetric coefficient tensor $A$, its $L^2$ norm is $\sqrt{n!}\|A\|_2$. The $2k$-th moment is bounded by $(2kn-1)!!\|A\|_2^{2k}$ by Wick's rule and repeated Cauchy--Schwarz on the paired tensor indices. Thus the ratio of its $L^{2k}$ to $L^2$ norm is at most $C_k^n$. Summing by Cauchy--Schwarz with $z>2C_k$ proves the assertion.

Apply this estimate to $X_0=\nabla R_0(Y-\E Y)$ and $Z_0=R^{-1}R_0(Y-\E Y)$. For any fixed $q\ge2$ their pointwise $L^q(\Prob)$ norms are bounded by $C_q\lambda^2\sqrt \logscale$. In fact, writing $r=1+|x|_L$ in the kernel estimates, both kernels are bounded by $C_m r^{-2}(1+r/R)^{-m}$ as in Section~\ref{cub:physical}. Their absolute self-convolutions are bounded by $C_m r^{-1}(1+r/R)^{-m}$, as follows by splitting the sum at half the displacement and summing dyadic shells. Pairing this estimate with the covariance majorant gives $C(\lambda^4 \logscale+\lambda^6R+\lambda^8R^2)$ for the squared norm. The resolvent identity now gives $Y=\E Y+\nabla^*X_0+R^{-1}Z_0$. For the spatial estimates we use the normalized $L^p$ norm on a cube of side comparable to $R$ containing $C^*$ and its nearest neighbors. We use the analogous normalization for edges. Write $F_i(KF)_i=(\nabla^*X_0)_i+Z'_i$. Since $R\lambda^2\sqrt \logscale\to0$ by the choice of $a$, the preceding bounds, Minkowski's inequality and Markov's inequality imply
\[
    R\|X_0\|_{L^6}+R^2\|Z'\|_{L^6}+\|F-1\|_{\ell^\infty(C^*)}=o(1)
\]
outside an event of probability $O_m(\logscale^{-m})$ for each fixed $m$. Indeed the first two rescaled norms decay at least as a fixed positive power of $\logscale^{-1}$ in every fixed disorder moment, by the pointwise estimates. The last term follows from the bound on the maximum of $|u|$ on $C^*$ and the inequality $|e^{-x}-1|\le 2|x|$ for $|x|\le 1/2$.

For functions supported in $C^*$ the discrete Sobolev inequality gives
\[
    \|v\|_{L^6}\lesssim R\|\nabla v\|_{L^2}+\|v\|_{L^2}.
\]
This follows by trilinear interpolation on unit cubes and the three-dimensional Sobolev inequality, using equivalence of the vertex and polynomial norms on a single unit cube. After summation by parts the term involving $\nabla^*X_0$ is bounded in normalized measure by $C\|X_0\|_{L^6}\|v\|_{L^3}\|\nabla v\|_{L^2}$, by H\"older's inequality with exponents $6,3,2$. The term involving $Z'$ is bounded by $\|Z'\|_{L^6}\|v\|_{L^{12/5}}^2$. In the ground state identity of Section~\ref{cub:physical}, the factors $F_i F_j$ are uniformly $1+o(1)$. Combining these estimates and returning to counting measure proves \eqref{cr:form}.
\end{proof}

\subsection{The exterior spectral tail}\label{tail:sec}

For either choice $W=W_\pm$, absorb the sign of the potential into $V$ and write $W=\Lambda_\xi+\lambda\Diag V+\lambda^2 g_* I$ as in Section~\ref{hd:sec}. We now estimate the evolution in the spectral region $W\le -b$.

\begin{theorem}[Uniform displacement outside the shifted band]\label{tail:th}
Suppose $d=3$, $\lambda^{-2}\le L\le\lambda^{-B_0}$, $1<a<2$ and $b=\lambda^4\logscale^a$. With overwhelming probability, for both signs simultaneously,
\begin{equation}\label{tail:all}
    \sup_{y,\ v\in\R,\ m}\|d_y U_v m(W)\delta_y\|_2
    \lesssim \lambda^{-2} \logscale^6\sqrt{\lambda \logscale}.
\end{equation}
Here $m$ ranges over all Borel functions of modulus at most one vanishing on $(-b,\infty)$. In particular this includes the sharp projection $\one_{W\le-b}$. The right side divided by $r$ tends to zero for every $T\ge\lambda^{-2}$. The same conclusions hold with $d_yU_vm(W)\delta_y$ replaced by $[D,U_v]m(W)\delta_y$ for any diagonal coordinate $D$ with Lipschitz constant at most one.
\end{theorem}

\begin{proof}
On the event $\|V\|_\infty\le \logscale$, which has overwhelming probability, every unit vector $z\in\operatorname{ran}\one_{W\le-b}$ satisfies $\langle z,\Lambda_\xi z\rangle\lesssim\lambda \logscale$. By Cauchy--Schwarz in Fourier space,
\[
    |z_y|^2\le \Big(\frac1N\sum_k\frac1{a_\xi(k)+L^{-2}}\Big) \langle z,(\Lambda_\xi+L^{-2})z\rangle
    \lesssim\lambda \logscale .
\]
Here $a_\xi$ is the free symbol from Section~\ref{hd:sec}. The sum is bounded by counting shells about $\xi$ down to radius $L^{-1}$, also when $\xi$ is off the grid. Consequently $\|\one_{W\le-b}\delta_y\|_2\lesssim\sqrt{\lambda \logscale}$ uniformly in $y$. This and the diameter bound prove \eqref{tail:all} if $L\le\lambda^{-2}\logscale^6$. Assume henceforth $L>\lambda^{-2}\logscale^6$.

\paragraph{A lower bound away from exceptional boxes.}
Let $R=\lfloor C_0 b^{-1/2}\rfloor$ for a sufficiently large fixed constant $C_0$. Partition the torus into boxes $C$ of side lengths between $R$ and $2R$. For each $C$, choose a cube $C^*$ containing its $10R$-neighborhood and of side at most $24R$. We call $C$ good if
\[
    \langle z,Wz\rangle\ge -R^{-2}\|z\|^2
\]
for every $z$ supported in $C^*$ and vanishing on its inner vertex boundary. This event depends only on the Gaussian variables in $C^*$. The probability that $C$ is bad is $O_n(\logscale^{-n})$ for every fixed $n$. Indeed, Lemma~\ref{local:lemma} applies with exponent $a/2$. Choosing $\delta$ with $\delta/(1-\delta)^2<1$ and writing $z=Fv$ in the local gauge gives the required lower bound.

Let $\mathcal B$ be the union of the bad boxes. For $z$ vanishing on $\mathcal B$ we claim
\begin{equation}\label{tail:gap}
    \langle z,Wz\rangle\ge-\tfrac12 b\|z\|^2.
\end{equation}
For each $C$ consider $(1-\dist(x,C)/R)_+$, where $\dist$ is the periodic graph distance. Normalization in $\ell^2$ over $C$ gives a quadratic partition of unity $\sum_C\chi_C^2=1$. The normalizing factor is at least one, the overlap is bounded, and nearest-neighbor increments are $O(R^{-1})$. If $\chi_C z$ is nonzero, its support meets a good box. The corresponding enlargement contains the support of $\chi_C z$ in its interior. Expanding the edge squares, the difference between $\sum_C\langle\chi_C z,W\chi_C z\rangle$ and $\langle z,Wz\rangle$ has modulus at most $\sum_{i\sim j}|z_i z_j|\sum_C|\chi_C(i)-\chi_C(j)|^2 \lesssim R^{-2}\|z\|^2$. This works for both hopping signs. Thus the total error including the local lower bounds is $O(R^{-2})\|z\|^2$. Choosing $C_0$ large proves \eqref{tail:gap}.

\paragraph{Components of the exceptional set.}
Let $h=\lceil R\logscale^4\rceil$. Join any two bad boxes at distance at most $6h$ and let $\mathcal C$ denote a connected component of this graph. With overwhelming probability each component has fewer than $q=\lceil \logscale\rceil$ boxes. Indeed, the graph on all boxes with this distance rule has degree $O(\logscale^{12})$. There are at most $N(C\logscale^{12})^{2q}$ connected sets of $q$ boxes, as one sees by traversing a spanning tree. Since each enlargement intersects only a bounded number of others, every such set contains at least $cq$ boxes with disjoint enlargements. Independence bounds the probability that a given set consists entirely of bad boxes by $(C_n \logscale^{-n})^{cq}$. Choosing $n$ sufficiently large proves the claim, since every larger component contains a connected set of size $q$.

For a collection $A$ of at most $q$ boxes let $\Omega_A$ be the closed $h$-neighborhood of their union and $W_A$ the principal submatrix on $\Omega_A$. With overwhelming probability all nonempty collections $A,A'$ with disjoint neighborhoods satisfy
\begin{equation}\label{tail:sep}
    \dist(\operatorname{spec} W_A,\operatorname{spec} W_{A'}) > 2e^{-\logscale^3}.
\end{equation}
For a fixed pair, condition on the field outside $\Omega_A$ and the centered field in it. The independent remaining Gaussian shifts every eigenvalue of $W_A$ by the same scalar of standard deviation $\lambda/\sqrt{|\Omega_A|}$. A union over the pairs of eigenvalues bounds the failure probability by $C N^{5/2}\lambda^{-1}e^{-\logscale^3}$. There are at most $(N+1)^{2q}=\exp(O(\logscale^2))$ pairs of collections. This deterministic enumeration allows the use of \eqref{tail:sep} for the random components without conditioning on their labels. The neighborhoods of distinct components are disjoint, and each $\Omega_{\mathcal C}$ has diameter at most $C qh$.

\paragraph{Exponential decay and localization to a single component.}
If $\mathcal B$ is empty, \eqref{tail:gap} excludes the whole interval $(-\infty,-b]$ from the spectrum. Otherwise let $Wz=Ez$, $E\le-b$, $\|z\|=1$, and put $d(i)=\dist(i,\mathcal B)$, $g_i=e^{\beta d(i)}-1$, $\beta=c_0\sqrt b$. Since $gz$ vanishes on $\mathcal B$,
\[
    \tfrac b2\|gz\|^2
    \le\langle gz,(W-E)gz\rangle
    \le\sum_{i\sim j}|z_i z_j|(g_i-g_j)^2
    \le C\beta^2(\|gz\|^2+1).
\]
The middle inequality follows by subtracting the real part of $\langle g^2 z,(W-E)z\rangle$ and expanding on each edge. Taking $c_0$ small gives $\|\one_{d\ge h}z\|\le Ce^{-c \logscale^4}$.

Write $z_{\mathcal C}$ for the restriction to $\Omega_{\mathcal C}$. Every outside neighbor of this region is at distance at least $h$ from all bad boxes by the definition of the connections. The only errors in its Dirichlet equation are the omitted edges, so $\|(W_{\mathcal C}-E)z_{\mathcal C}\|\le Ce^{-c \logscale^4}$. By \eqref{tail:sep} at most one component has spectrum within $e^{-\logscale^3}$ of $E$. On every other component the restricted norm is at most $Ce^{\logscale^3-c \logscale^4}$. Since there are at most $N$ components and the mass outside their union is exponentially small, exactly one such component must exist. The norm outside its neighborhood is at most $Ce^{-c' \logscale^4}$ with $c'>0$.

Finally, expand $U_v m(W)$ in an orthonormal eigenbasis of $W$. When $|x-y|_L>C qh$, every contributing eigenvector is exponentially small at one or both sites. Therefore the corresponding matrix entry is bounded by $CN e^{-c'\logscale^4}$ uniformly in $v,m$. The weighted norm outside this radius is negligible. Inside the radius it is at most $C qh\|\one_{W\le-b}\delta_y\|_2$. Since $qh\lesssim \lambda^{-2}\logscale^6$, this proves \eqref{tail:all}. For the commutator bound, subtract $D(y)I$ from $D$ and apply \eqref{tail:all} at times $v$ and zero.
\end{proof}

\section{The logarithmic cutoff in dimension three}\label{lg:sec}

The proof of Theorem~\ref{cub:thm} treats the interior of the band down to a distance $\lambda^{4-2\varepsilon}$ from either shifted edge. To apply the spatial averaging argument in Section~\ref{gauss:edge}, we need to reduce this distance to $\lambda^4$ times a fixed logarithmic power. We keep the notation $W_\pm,g_*,s_\pm$ of Section~\ref{cub:sec} and write $\logscale=1+|\log\lambda|$. Define
\[
    M_{\log}=10^{12},\qquad w_0=\lambda^4 \logscale^{2000M_{\log}},
    \qquad b_0=\lambda^{9/5},\qquad G_0=10^{-8}M_{\log} .
\]
The large fixed exponent $M_{\log}$ accommodates the logarithmic losses below. As in Section~\ref{cub:sec}, we assume $d=3$, \eqref{intro:time}, $h_T\ge\lambda^{-4}$ and $A_T\ge\lambda^{-2}$. The complementary range follows from Theorem~\ref{th:main}.

\begin{theorem}[Interior moment at the logarithmic cutoff]\label{lg:th}
Under the preceding assumptions set $P_{\rm in}=I-\psi_{w_0}(W_+)-\psi_{w_0}(W_-)$. With overwhelming probability at each fixed tolerance,
\begin{equation}\label{lg:interior}
    \sup_{y,\,0\le s\le S}
    \left|r^{-2}\|d_y U_{sT}P_{\rm in}\delta_y\|_2^2-s c_3\right|=o(1).
\end{equation}
In particular, the unfiltered limit \eqref{eq:result} holds if
\begin{equation}\label{lg:time}
    \min\{h_T\lambda^{10}\logscale^{5000M_{\log}},\ A_T\lambda^6\logscale^{3000M_{\log}}\}\to0.
\end{equation}
The latter conclusion holds also if $L\lambda^{10}\logscale^{4000M_{\log}}\to0$.
\end{theorem}

We describe the modifications to the proof of Theorem~\ref{cub:thm}. Two losses require particular care. To bound the maximum of the random multiplier over polynomially many sites, we use Gaussian moments of order comparable to $\logscale$. To compare individual rows, we replace the factor $\sqrt N$ in the earlier iteration by an estimate on the spatial tails. No fixed power of $\logscale$ would offset that volume factor.

\subsection{The random multiplier at the logarithmic cutoff}\label{lg:physical}

Both \eqref{cub:physicalest} and \eqref{cub:packet} continue to hold with $w_0$ in place of $w$. Only the proof of \eqref{cub:correct} changes. In the definition of $Y_i$ we keep $e^{-2u_i}$ in place of its Taylor polynomial $P(u_i)$. The fourth-order remainder in the gradient expansion is $O(\lambda^4 \logscale^4)=o(w_0)$ with overwhelming probability. The maximum of $|u_i|$ is $O(\logscale^{1-500M_{\log}})$. Here the real-space kernels have the cutoff radius $w_0^{-1/2}$.

We apply the Wick expansion of Section~\ref{local:form} at order $k=\lceil \logscale\rceil$. For a homogeneous Wick polynomial $A_n$ of degree $n$, the pairing count and the inequality $n!\ge(n/e)^n$ give
\[
    \|A_n\|_{L^{2k}}\le \frac{((2kn-1)!!)^{1/(2k)}}{\sqrt{n!}}\|A_n\|_{L^2}
    \le(2ek)^{n/2}\|A_n\|_{L^2}.
\]
Put $z=10\sqrt{2ek}$ and $T_z(\sum_n A_n)=\sum_n z^n A_n$. Summing by Cauchy--Schwarz and using orthogonality shows that $\|\sum_n A_n\|_{L^{2k}}\le2\|T_z(\sum_n A_n)\|_{L^2}$. To estimate the right side for a linear combination of the centered $Y_i$, weight every pairing across the two sites in the covariance by $z^2$. The exponential generating factor remains bounded since $z^2\lambda^2/\sqrt{w_0}=O(\logscale^{1-1000M_{\log}})$. Each gradient paired to an exponential costs at most $C\lambda^2 \logscale^2$. A pair of gradients across the sites costs $C\logscale\lambda^2/r_{ij}$. There are at most six gradients. Internal pairings of a centered square still cancel, and internal pairs of a cubic monomial cost $C\lambda^2$. Hence the ordinary covariance bound in Section~\ref{cub:physical} remains valid for the reweighted centered variable with a factor $C\logscale^{20}$ in place of $\logscale^C$. The mean costs $O(\lambda^4 \logscale^4)$. This use of the generating functions is justified also for $z>1$ by absolute convergence for exponentials of linear Gaussian functions times polynomials.

The same convolution with $\nabla R$ or $\sqrt{w_0} R$ gives a bound $C\lambda^2\logscale^{11}$ in $L^{2k}$ at every site for the two centered fields. Markov's inequality at $\lambda^2\logscale^{13}$ bounds the failure probability at one site by $(C \logscale^{-2})^{2k}$. This is smaller than any power of $\lambda$ even after a union bound over the torus. Since $\lambda^2 \logscale^{13}=o(\sqrt{w_0})$, we obtain \eqref{cub:correct} at this width. The form, Nash iteration and velocity compression arguments of Section~\ref{cub:physical} apply unchanged.

\subsection{Estimates along the characteristic}\label{lg:flow}

Consider the domain \eqref{cub:domain} with $w_0$ in place of $w$. In Sections~\ref{cub:free}--\ref{cub:flow} we replace each occurrence of $\lambda^\zeta$ by $\logscale^{-M_{\log}}$. This yields $p\asymp P=\sqrt{s_*}\gtrsim \lambda^2 \logscale^{1000M_{\log}}$, $B_t=\logscale^{100M_{\log}}(\lambda\sqrt t)^{3/2}$, $\beta_t=B_t/(p\sqrt t)\lesssim \logscale^{-900M_{\log}}$. The three bounds in \eqref{cub:graphstop} now have tolerance $\logscale^{-100M_{\log}}$, and the upper bound on $D_M$ in \eqref{cub:cubicstop} becomes $\logscale^{10M_{\log}}B_t D_*$.

The initial signed norm is $O(\logscale^{1-500M_{\log}})$ by the same-sign integral and the cell estimate. The relative scalar contraction errors are $O(\logscale^{-500M_{\log}}+1/(L\nu))$, with $L\nu\gtrsim\lambda^{-1}$. The gap proof uses only $\nu=o(P^2)$ and the grid bounds. In \eqref{cub:freecubic} one can take $\logscale^6$ for the logarithmic factor by summing $C\logscale^3/(1+|x|)^3$ out to $C\logscale/\lambda^2$, and using the exponential bound thereafter. In \eqref{cub:refrow} one can therefore take $\logscale^8$, including the $O(\log N)$ short steps.

We record how the logarithmic losses enter the estimates of Section~\ref{cub:flow}. The absolute row and column sums in \eqref{eq:ubounds} are $O(\logscale)$ for $U$ and $O(\logscale^2)$ for $R_c,UU^*-I$. Factoring out $K$ as in that calculation, we see that the corresponding $\ell^{3/2}$ bounds in Section~\ref{cub:flow} lose a factor at most $C\logscale^2$. Thus the bound on $C_0,C$ in \eqref{cub:schur} costs at most $C\logscale^3$, and \eqref{cub:contract} costs at most $C\logscale^4$ on the right. In \eqref{cub:c0} use the Neumann series up to order $\lceil C_D \logscale\rceil$ for any prescribed polynomial accuracy $O(\lambda^D)$. The row and column sums of every $F^n$ used are bounded by $(1+C\logscale^{-100M_{\log}})^n\le2$, and the coefficients of $K^n$ are bounded by $n+1$. Consequently Jensen's inequality for the sum of powers contributes a factor at most $C\logscale^3$ after taking the $3/2$ power. Splitting the difference along the path adds at most $C\logscale^2$, giving a total factor of at most $C\logscale^5$. This leaves the relative drift error at most $O(\logscale^{-400M_{\log}})$, since the largest term before these logarithmic losses is $O(\sqrt{\beta_t}+\logscale^{5M_{\log}}\beta_t)$. By \eqref{cub:dual} and the same contraction estimates, the relative quadratic variation rate is at most $C\logscale^{10}\beta_t$. The drift and quadratic variation rate of the normalized imaginary part are also at most $C\logscale^{10}\beta_t$. For the signed operator and the bounded row tests the drift errors are bounded by $C\logscale^{10}\sqrt{\beta_t}$ and the quadratic variation rates by $C\logscale^{10}\beta_t$. For the graph, signed operator and diagonal, Lemma~\ref{lem:mg} at threshold $\logscale^{-200M_{\log}}$ on a horizon $O(\logscale)$ gives failure smaller than any power of $\lambda$. Indeed the exponent in the martingale bound is at least $c \logscale^{500M_{\log}-11}$. The same estimate applies to the bounded row tests. In \eqref{eq:xit} the improved diagonal bound controls the source $QB^{-2}Q-p^{-2}Q$.

In the cubic row drift the interpolation gain $\logscale^{-200M_{\log}/3}$ absorbs the displayed logarithmic losses, giving error and bracket $O(\logscale^{-60M_{\log}})$ after normalization. In the cubic graph drift the inhomogeneous bound after normalization is at most $C\logscale^3 I$. The mixing of the martingale coefficients in the cubic form requires only the operator norm of $U$. At threshold $\logscale^{7M_{\log}}$, a quadratic variation rate of $O(\logscale^{10M_{\log}})$ gives a failure probability of at most $2N\exp(-c \logscale^{4M_{\log}-1})$ by Lemma~\ref{lem:mg}. These estimates give strict improvements of all the stopping conditions in Section~\ref{cub:flow}. In particular, with $\mathcal E_s=F_s-\mathcal R_s$ and $\rho_s=(\lambda\sqrt{t(s)})^{-1}$ for logarithmic clock $s$,
\begin{equation}\label{lg:row}
    \|\mathcal E_s\|\lesssim \logscale^{-100M_{\log}},\quad \|\mathcal E_s\|_{\infty\to\infty}\le 3,\quad
    \|\mathcal E_s\|_{3\to\infty}\lesssim \logscale^{70M_{\log}}/\rho_s,\quad
    \|\mathcal E_s\|_{3\to3}\lesssim \logscale^{-60M_{\log}}.
\end{equation}
The third bound follows from the cubic row estimate and \eqref{cub:refrow}. Interpolation between the first two bounds gives the fourth.

\subsection{A volume-independent estimate for individual rows}

Let $a_0=M_{\log}/1000$ and $s_0=M_{\log}\log \logscale$. We enlarge the collection of bounded deterministic tests to include all indicators $\one_{|j-i|_L>R'}$ for each $i$ and all distinct lattice radii $R'$. This adds at most polynomially many tests. As in Section~\ref{sec:rowlaw}, choose a deterministic net of terminal times $b'$ in the logarithmic clock with mesh at most $\lambda$, including the final time. For each pair $(b',f)$ set
\[
    w_s=\exp\!\left(\int_s^{b'}(\mathcal R_v-I)\rmd v\right)f,
    \qquad Y_s=\mathcal E_s w_s \quad (s\le b').
\]
We stop when $\|Y_s\|_\infty$ first reaches $\logscale^{-a_0}$ for any such pair. Up to that time we have
\begin{equation}\label{lg:tail}
    \sup_i\sum_{|j-i|_L>\logscale^{a_0}\rho_s}|(\mathcal E_s)_{ij}|
    \lesssim \logscale^{-a_0}.
\end{equation}
For this estimate, fix $s$ and use the first net clock $b'\ge s$ and the indicator $f$ outside the indicated ball. Since $\|\mathcal R_v-I\|_{\infty\to\infty}\le2$, we have $\|w_s-f\|_\infty\le 2\lambda$. Hence $\|\mathcal E_s f\|_\infty\le \logscale^{-a_0}+6\lambda$. The reference row has tail $O(\logscale^{-2a_0})$ by its second moment. Since $F_s$ and $\mathcal R_s$ are entrywise nonnegative, the absolute row sum of their difference outside the ball is bounded by the sum of their tails. This proves \eqref{lg:tail} under the stopping condition.

We next show that the threshold cannot be reached on the event of the preceding martingale estimates. For $s\ge s_0$, we use the smoothing argument of \eqref{eq:row-smooth}, keeping the terms of the lazy walk with at least $n_0$ steps, where
\[
    n_0=\lceil \logscale^{-10a_0}/\theta\rceil\ge \logscale^{M_{\log}-10a_0}.
\]
Thus $e^{-c n_0}$ is smaller than every power of $\lambda$. The remained part has rows of Euclidean norm $O(\logscale^{(30/4)a_0}R_0^{-3/2})$ for $R_0=\min(L,\rho_s)$ by Parseval and \eqref{cub:gap}. The discarded mass is $O(\logscale^{-10a_0})$. On the ball of radius $\logscale^{10a_0}R_0$, the absolute row sum of the remained part times $\mathcal E_s$ is bounded by
\[
    C(\logscale^{10a_0}R_0)^{3/2} \logscale^{(30/4)a_0}R_0^{-3/2}\logscale^{-100M_{\log}}
    \le C \logscale^{-100M_{\log}+30a_0}
\]
by \eqref{lg:row}. Outside the ball the row mass of $\mathcal R_s^2$ is $O(\logscale^{-20a_0})$. Comparing the row sums of the two nonnegative matrices $\mathcal R_sF_s$ and $\mathcal R_s^2$ as in \eqref{eq:row-smooth} now gives $\|\mathcal R_s\mathcal E_s\|_{\infty\to\infty}\lesssim \logscale^{-10a_0}$. Up to $s_0$, the deterministic backward test and Gronwall's inequality amplify the preceding martingale and drift errors by a factor at most $\logscale^{2M_{\log}}$. Consequently on the remaining stopped interval,
\[
    Y_s=b_s'+\int_{s_0}^s\mathcal E_vY_v\rmd v,\qquad \sup_s\|b_s'\|_\infty\lesssim \logscale^{1-10a_0}.
\]
If the interval ends before $s_0$, the initial Gronwall bound suffices.

Iterating this integral equation six times, we bound the terms containing $b'$ by $O(\logscale^{7-10a_0})$. For $s\ge v_1\ge\cdots\ge v_6\ge s_0$, the absolute row mass of $\mathcal E_{v_1}\cdots\mathcal E_{v_6}$ outside the ball of radius $6\logscale^{a_0}\rho_{v_1}$ about that row's starting point is $O(\logscale^{-a_0})$. This follows from \eqref{lg:tail} since one step must be long and $\rho_{v_j}\le\rho_{v_1}$. On the ball use H\"older, the third bound of \eqref{lg:row} on the first factor and the fourth bound on the other five. The absolute row mass there is at most
\[
    C(\logscale^{a_0}\rho_{v_1})\, \frac{\logscale^{70M_{\log}}}{\rho_{v_1}}(C\logscale^{-60M_{\log}})^5
    =o(\logscale^{-a_0}).
\]
Applying the product to $Y_{v_6}$ and integrating in time bounds the remainder by $O(\logscale^{6-2a_0})$. Both this bound and $O(\logscale^{7-10a_0})$ are $o(\logscale^{-a_0})$, which strictly improves the stopping condition without a factor depending on $\sqrt N$.

\subsection{The velocity estimate and the interior second moment}

We apply the argument of Section~\ref{cub:velocity} with threshold $\logscale^{G_0}$ and radius $\logscale^{3G_0}\rho_t/p$. The derivative bound on $u\partial_\eta r$ now costs $O(\logscale)$. Both auxiliary inverse comparisons on a slice cost an extra $O(\logscale)$, giving the weighted velocity bound with an extra $O(\logscale^4)$ including the dyadic sums. The exponent for conjugation is $\pm \logscale^{-2G_0}\lambda p\sqrt t$. The linear error is $O(\logscale^{4-G_0})$, and the tail beyond the stated radius is bounded by a polynomial times $\exp(-c \logscale^{G_0})$. Since $6G_0<a_0$, the bounded tests of Section~\ref{cub:velocity} give the same column estimate. Once the velocity bound is established, we obtain \eqref{cub:slice} for $v\ge\eta_*$ with $\logscale^{G_0}$ replacing $\lambda^{-\gamma'}$ and $p\asymp P$ on the new shells. At the endpoint $u=0$ the inverse is exactly $H-E-i\eta_*$, so the logarithmic losses of the auxiliary comparisons disappear.

\paragraph{Trace moments of increasing order.}
Up to the stopping time we have the column estimate on $\mathsf K'$ and hence the bounds on $Y'$ and $Y'h^*e_i$ of Section~\ref{cub:velocity}. The new absolute row sums in the computation of $J$ give $\|J\|\le C\logscale^2$, since the off-diagonal error costs at most $C\logscale^{3G_0+2}\beta_t=o(1)$ after the outer factors. Take the even integer $m=2\lceil \logscale\rceil$. In the proof of Lemma~\ref{lem:hightrace} the leading mixed term is $m(1+O(\logscale^{-100M_{\log}}))\Tr (Y')^m$. Each other sum before the numerical prefactors is bounded by $C N^{1-a}(\Tr (Y')^m)^a$ with $1-a\ge1/(m-2)$. The constant $C$ is independent of $m$ since the moment interpolation uses only powers between zero and one of the second-moment bounds. There are $O(m)$ such sums with prefactor $m$, and $\|U-I\|=O(\logscale^{-100M_{\log}})$. For $x=\Tr (Y')^m/N$ their combined sublinear cost divided by $N$ is at most $Cm^2(1+x^{1-1/m})$. The $J$ term adds at most $Cm\logscale^2 x^{1-1/m}$. Thus when $x\ge [C'(m+\logscale^2)]^m$ these costs are at most $mx/4$ by increasing $C'$. Below that threshold the drift is bounded above by $N(C\logscale^5)^m$. The deterministic initial norm is bounded. Integration up to stopping gives a bound $N(C\logscale^6)^m$ on the expected stopped trace. Markov's inequality bounds the probability of reaching the stopping threshold by $N(C\logscale^{6-G_0})^m$. This is smaller than every power of $\lambda$ even after a union bound over the polynomial nets. This proves the required velocity bound.

\begin{proof}[Proof of Theorem~\ref{lg:th}]
The sum over shells down to $w_0$ is $O(\logscale^{G_0}\sqrt{b_0}+1/(rw_0))=o(1)$ since $r\ge\lambda^{-4}$. Together with Section~\ref{sec:long} this proves \eqref{lg:interior}. The displacement estimate \eqref{cub:packet} at width $w_0$ gives the unfiltered assertion under \eqref{lg:time}. The last assertion follows by taking the geometric mean of the two expressions in \eqref{lg:time} and using $\sqrt{h_TA_T}=L\lambda^2$.
\end{proof}

\subsection{Simultaneous bounds for lower moments and truncated distances}\label{ob:sec}

Three further consequences hold simultaneously at every starting site. For $q>0$ let
\[
    m_q(v)=\sum_x (d_y(x)/r)^q |v(x)|^2 ,
    \qquad v_{s,y}=U_{sT}\delta_y .
\]
The center $y$ is kept fixed in each application of $m_q$.

\begin{corollary}[Uniform moment bounds in three dimensions]\label{ob:th}
Let $d=3$ and assume \eqref{intro:time}. With overwhelming probability the following estimates hold uniformly in $y$ and $0\le s\le S$.
\begin{enumerate}
\item If $\min\{h_T w_0^{5/2}, A_T w_0^{3/2}\}=O(1)$, then $m_2(v_{s,y})=O(1)$. This includes the entire pre-Thouless range when $L\lambda^{10}\logscale^{4000M_{\log}}=O(1)$.
\item For fixed $0<q<2$ with $q(B_0-4)<12$,
\begin{equation}\label{ob:q}
    m_q(v_{s,y})=\int_{\R^3}|z|^q\,\rmd\nu_s(z)+o(1).
\end{equation}
\item For any deterministic $J_\lambda\to\infty$ with $J_\lambda w_0^{3/4}\to0$,
\[
    \sum_x\min\{(d_y(x)/r)^2,J_\lambda^2\} \big|(U_{sT})_{xy}\big|^2
    =s c_3+o(1).
\]
For instance one may take $J_\lambda=\lambda^{-3+\delta}$ for any fixed $0<\delta<3$.
\end{enumerate}
\end{corollary}

\begin{proof}
If $h_T<\lambda^{-4}$ or $A_T<\lambda^{-2}$, use Theorem~\ref{th:main} with $a=9/10$ and the bounded tests of Theorem~\ref{main:profile}. The truncation argument below applies directly to the full vector in this case.

Otherwise split $v_{s,y}$ into its interior part from Theorem~\ref{lg:th} and the two edge vectors $v_\pm=U_{sT}\psi_{w_0}(W_\pm)\delta_y$. By \eqref{cub:physicalest} and \eqref{cub:packet} at width $w_0$,
\[
    \|v_\pm\|^2\lesssim w_0^{3/2},\qquad m_2(v_\pm)\lesssim_S (rw_0)^{-2} + w_0^{3/2}\min\{h_T w_0,A_T\}.
\]
Here $rw_0\to\infty$. The triangle inequality in the weighted norm $\sqrt{m_2}$ proves the first claim. For the sufficient condition on $L$ take the geometric mean as in \eqref{lg:time}.

For $0<q<2$, H\"older's inequality gives
\begin{align*}
    m_q(v_\pm)&\le \|v_\pm\|^{2-q}m_2(v_\pm)^{q/2}\\
    &\le o(1)+C_S w_0^{3/2} (\lambda^2 L\sqrt{w_0})^{q/2}.
\end{align*}
The last term is bounded by a fixed logarithmic power times $\lambda^{6+2q-qB_0/2}$, which vanishes under the stated condition. For the interior vector the contribution of $d_y>Kr$ to $m_q$ is at most $C_S K^{q-2}$ by \eqref{lg:interior}. The same tail bound holds for $\nu_s$. The bounded test $\min\{|z|^q,K^q\}$ differs on the full and interior vectors by at most $C K^q w_0^{3/4}$ by Cauchy--Schwarz. Apply Theorem~\ref{main:profile} at fixed $K$, then let $K\to\infty$. The triangle inequality in $\sqrt{m_q}$ now gives \eqref{ob:q}.

For the growing truncation the contribution of the edge vectors to the truncated weighted norm is at most $C J_\lambda w_0^{3/4}$. Thus the full interior second moment gives the required upper bound. Every fixed truncation gives a lower bound for small $\lambda$. Let its radius tend to infinity as in the proof of Corollary~\ref{cor:hpmsd}.
\end{proof}

\addtocontents{toc}{\protect\tocgroup{IV. Spatial averages in dimension three}}
\section{Spatial averages at the two spectral edges}\label{gauss:edge}

In dimension three, Theorem~\ref{lg:th} determines the contribution of all energies except those within distance $2w$ of the shifted spectral edges, where
\[
    w=\lambda^4 \logscale^{C_0},\qquad \logscale=1+|\log\lambda|,\qquad C_0=2000\cdot10^{12}.
\]
By \eqref{cub:physicalest}, the spectral measure of a point source assigns mass $O(w^{3/2})$ to each of these intervals. This alone does not control the second moment, since a small part of the mass can travel a large distance. We will bound the displacement contributed by these intervals in a spatial average. The order of the operations in \eqref{edge:local} is important. We first maximize over the observation times at each site and then average over the starting sites. Thus a single exceptional set suffices for the full range of times.

Recall the two operators $W_\pm=6I\pm H+\lambda^2g_*I$ of Section~\ref{cub:sec}. Write $P_\pm=\psi(W_\pm/w)$, where $\psi$ is the smooth real cutoff used in Theorem~\ref{lg:th}, equal to one on $(-\infty,1]$ and zero on $[2,\infty)$, with $0\le\psi\le1$. Denote the torus ball of radius $R$ about $z$ by $B_R(z)$ and let $d_{y,R}=\min(d_y,R)$. Throughout Sections~\ref{gauss:edge}--\ref{ag:sec}, the notation $\lesssim_{\log}$ and $O_{\log}$ allows a factor bounded by a fixed power of $\logscale$.

\begin{theorem}[Displacement at the shifted edges]\label{edge}
Let $\lambda^{-5}\le L\le\lambda^{-B_0}$, and fix $S<\infty$ and $0<\xi<1$. With overwhelming probability, simultaneously for both signs, all centers $z$ and $\lambda^{-2}\le R\le L$,
\begin{equation}\label{edge:local}
    \frac1{R^3}\sum_{y\in B_R(z)} \sup_{\lambda^{-4}\le T\le\Th}\ \sup_{0\le v\le ST}
    \frac{\lambda^2}{T}\|d_{y,R} U_v P_\pm\delta_y\|_2^2
    \le\lambda^{8-\xi}.
\end{equation}
The assertion also holds for each deterministic family of smooth functions $\psi_\lambda$ in place of $\psi$, provided the supports lie in a common compact set and $\|\psi_\lambda\|_\infty\lesssim 1$, $\|\psi_\lambda'\|_\infty\lesssim_{\log} 1$.
\end{theorem}

\begin{corollary}[The critical scale]\label{cr:th}
Let $b=\lambda^4\logscale^\alpha$ with $\alpha<2$ fixed, and take $\varphi\in C_c^\infty(\R)$. Under the size assumptions of Theorem~\ref{edge}, put $P=\varphi(W_\pm/b)$ and fix $S<\infty$ and $0<\xi<1$. With overwhelming probability,
\begin{equation}\label{cr:claim}
    \frac1N\sum_y\sup_{\lambda^{-4}\le T\le\Th} \sup_{0\le v\le ST}\frac{\lambda^2}{T}\|d_y U_v P\delta_y\|_2^2
    \le\lambda^{8-\xi}.
\end{equation}
At any prescribed site the expectation of the summand is at most $\lambda^{8-\xi}$ for sufficiently small $\lambda$.
\end{corollary}

\begin{proof}
The rescaled cutoff $\psi_\lambda(u)=\varphi(uw/b)$ satisfies the derivative bound in Theorem~\ref{edge} since $w/b=\logscale^{C_0-\alpha}$. At $R=L$ the ball in \eqref{edge:local} is the whole torus and $d_{y,L}=d_y$, since the diameter is at most $\sqrt3 L/2$. This proves \eqref{cr:claim}. By translation invariance, the expectation at a prescribed site equals the expectation of the spatial average. Applying \eqref{cr:claim} with $\xi/2$ and using the deterministic polynomial bound on the summand on the exceptional event gives the last assertion.
\end{proof}

\subsection{From spatial averages to a prescribed starting site}

\begin{proof}[Proof of Theorem~\ref{main:three} and Corollary~\ref{main} assuming Theorem~\ref{edge}]
For $h_T<\lambda^{-4}$ or $A_T<\lambda^{-2}$, Theorem~\ref{th:main} applies with $a=9/10$. In this case the error tends to zero with overwhelming probability at every fixed tolerance, and its deterministic polynomial bound gives convergence in every fixed finite moment. It remains to consider the range in which
\[
    h_T\ge\lambda^{-4},\qquad A_T\ge\lambda^{-2},
    \qquad T\ge\lambda^{-6},\qquad L\ge\lambda^{-5}.
\]
The last two inequalities follow from the first two by \eqref{intro:scale}. Set $P_{\rm int}=I-P_+-P_-$ and write
\begin{align*}
    I_y(u)&=\frac{\lambda^2}{T}\|d_y U_{uT}P_{\rm int}\delta_y\|_2^2, \\
    Z_y&=\sum_\pm\sup_{\lambda^{-4}\le t\le\Th} \sup_{0\le v\le St}\frac{\lambda^2}{t} \|d_y U_vP_\pm\delta_y\|_2^2 .
\end{align*}
Theorem~\ref{lg:th} gives $\sup_{y,0\le u\le S}|I_y(u)-u c_3|=o(1)$ with overwhelming probability at every fixed tolerance. Taking $R=L$ in \eqref{edge:local} with loss $\xi/2$ gives $N^{-1}\sum_y Z_y\le 2\lambda^{8-\xi/2}$ with overwhelming probability. Translation invariance and the deterministic diameter bound on the exceptional event therefore yield $\sup_y\E Z_y\le 3\lambda^{8-\xi/2}$ for small $\lambda$.

The norm of the sum of the two weighted edge contributions, after division by $r$, is at most $\sqrt{2Z_y}$. Expanding the squared norm and applying Cauchy--Schwarz therefore gives the deterministic estimate
\begin{equation}\label{gauss:split}
    \sup_{0\le u\le S}|M_y(u;T)-I_y(u)|
    \le 2\sqrt{2 Z_y}\,\sup_{0\le u\le S}\sqrt{I_y(u)}+2 Z_y .
\end{equation}
Write $\mathcal E_{\mathrm{int}}=\sup_{y,0\le u\le S}|I_y(u)-u c_3|$ and $\overline Z=N^{-1}\sum_y Z_y$. Averaging \eqref{gauss:split} and using Cauchy--Schwarz in $y$ gives
\[
    \frac1N\sum_y\mathcal E_y(T)\le \mathcal E_{\mathrm{int}} + 2\sqrt{2\overline Z\,(Sc_3+\mathcal E_{\mathrm{int}})}
    + 2\overline Z=o(1)
\]
with overwhelming probability. Moreover, when $\mathcal E_{\mathrm{int}}\le\varepsilon/2$, a site with $\mathcal E_y(T)>\varepsilon$ must have $Z_y\ge c_{\varepsilon,S}>0$. The fraction of such sites is at most $\overline Z/c_{\varepsilon,S}$, which proves \eqref{main:exception}. Translation invariance now gives \eqref{main:rate} by taking expectations and absorbing constants with the margin $\lambda^{\xi/2}$. Applying the same argument to the spatial mean of $\mathcal E_y(T)$, with its deterministic polynomial bound on the exceptional event, gives \eqref{main:prescribed}.

For the $L^p$ assertion, let $Z_y(T)$ be defined as $Z_y$ with the outer supremum restricted to $t=T$. The inequality \eqref{gauss:split} holds with $Z_y(T)$ in place of $Z_y$. In the remaining range $r=\sqrt T/\lambda$ satisfies $rw\ge1$, so \eqref{cub:packet} at the width of Theorem~\ref{lg:th} gives
\begin{equation}\label{gauss:cap}
    Z_y(T)\lesssim_S 1+ \min\{\lambda^2 T w^{5/2},\,(\Th/T)w^{3/2}\}
    \lesssim_{\log} 1+L\lambda^{10}
\end{equation}
with overwhelming probability. Indeed, the minimum is bounded by the geometric mean $L\lambda^2w^2$. On this event we bound $Z_y(T)^{p-1}$ by \eqref{gauss:cap} and use the first moment estimate on $Z_y(T)\le Z_y$. The complementary event contributes a negligible error by the diameter bound. Thus, for every fixed $D_0$,
\[
    \E Z_y(T)^p\lesssim_{\log} (1+L\lambda^{10})^{p-1} \lambda^{8-\xi/2}+O(\lambda^{D_0}).
\]
For $(p-1)(B_0-10)<8$ the right side tends to zero upon choosing $\xi$ sufficiently small. Applying Cauchy--Schwarz to the $p$th power of the cross term in \eqref{gauss:split} proves the assertion.
\end{proof}

\subsection{Resolvent commutators and the choice of spatial weights}

Multiplication by a coordinate difference can be implemented by a commutator. In particular, for a diagonal matrix $X$ and any matrix $B$,
\[
    \|[X,B]\|_{\HS}^2=\sum_{x,y}|X_x-X_y|^2|B_{xy}|^2.
\]
We choose $X$ supported near $B_R(z)$ so that a finite sum of such expressions controls the spatial weight in \eqref{edge:local}. The main estimate, Proposition~\ref{gp:prop}, bounds these commutators for the resolvent after integration in energy.

Section~\ref{sc:sec} derives a Gaussian integration by parts identity for the squared Hilbert--Schmidt norm of a resolvent commutator. One term has a definite sign. Section~\ref{sm:sec} preserves this sign in the estimates of higher moments and allows the imaginary part of the spectral parameter to vary from site to site. In Section~\ref{sec:packet} we vary it only near the support of $X$, which gives the factor $R^3$ in place of the total volume. Finally, Section~\ref{sec:time} uses time increments to take both suprema in \eqref{edge:local} inside the spatial average.

\section{Gaussian integration by parts for resolvent commutators}\label{sc:sec}

The key cancellation follows from the rank of the perturbation at a single site. Varying one diagonal entry of the potential rescales the corresponding resolvent row and hence leaves the orthogonal projection onto its span unchanged. The overlaps between these projections form a positive semidefinite matrix. The Schur product theorem will then give a sign for the contribution of distinct sites.

Consider a finite real symmetric $K=K_0+\lambda\Diag V$, where $K_0$ is deterministic, $V_i$ are independent standard Gaussians, and the dimension is $N$. Either sign of the potential can be absorbed in $V$. For fixed real $E$ and $s>0$, define
\[
    G=(K-E-is)^{-1},\qquad A=sG,\quad q_i=\Im A_{ii},\quad c=s/\lambda,\quad C=c\,\Diag(V_i/q_i),\qquad M=A^* C A.
\]
Here $M$ denotes an auxiliary matrix. We first estimate its second moment, and then show how it enters the derivative of the commutator norm as $s$ decreases. We have $A^{\mathsf T}=A$ and $AA^*=A^*A=\Im A$. In particular $\|A\|\le1$, $q_i>0$ and $I+2iA$ is a unitary matrix satisfying $(I+2iA) A^*=A$. Let $a_i$ be row $i$ of $A$, $E_i=e_i e_i^{\mathsf T}$, and write
\[
    P_i=\frac{a_i^*a_i}{q_i},\qquad T_{ij}=\Tr(P_iP_j)=\frac{(\Im A_{ij})^2}{q_iq_j}.
\]
Thus $P_i$ is a rank-one orthogonal projection. In this calculation $T=(T_{ij})$ denotes the Gram matrix of the projections in the Hilbert--Schmidt inner product. Its entries belong to $[0,1]$. We use the real Gaussian derivatives $D_i=c\,\partial_{V_i}$ at fixed $s$. The subscripted $D_i$ will always denote a derivative in this part of the proof. All integrations by parts below are justified for fixed parameters by polynomial growth. Indeed the least singular value of $A$ is at least
\[
    \gamma=\frac{s}{\|K_0\|+\lambda\max_i |V_i|+|E|+s},
\]
so $q_i\ge\gamma^2$. For $i\ne j$, the squared distance of $a_i$ from the span of $a_j$ is at least $\gamma^2$, whence $1-T_{ij}\ge\gamma^2/q_i\ge\gamma^2$.

\begin{lemma}[A Gaussian second moment]\label{sc:identity}
Put $F(t)=\log(1-t)+t$ for $0\le t<1$. Then
\begin{equation}\label{sc:exact}
    \E\|M\|_{\HS}^2
    =Nc^2+2\Re \E\big(\Tr A^2-\sum_i A_{ii}^2\big) +c^2 \E\sum_{i\ne j} V_iV_j F(T_{ij}).
\end{equation}
In particular, if $0<\lambda,s\le1$, $N$ and $s^{-1}$ grow at most polynomially in $1/\lambda$, and $\|K_0\|$ and $|E|$ remain bounded, then with $\logscale=1+|\log\lambda|$,
\begin{equation}\label{sc:bound}
    \E\|A C A\|_{\HS}^2=\E\|M\|_{\HS}^2
    \le C_1 N c^2 \logscale+2\Re\E\Tr A^2 .
\end{equation}
The constant depends only on the polynomial and boundedness assumptions.
\end{lemma}

\begin{proof}
We have
\[
    D_i A=-A E_i A,\qquad D_i q_j=-\Im(A_{ij}^2),\qquad D_i P_j=-A^*E_iP_j-P_j E_i A+\kappa_{ij}P_j,\qquad
    \kappa_{ij}=\frac{\Im(A_{ij}^2)}{q_j}.
\]
In particular $D_i P_i=0$. This expresses the fact that varying one diagonal entry only rescales its own resolvent row. Since $M=c\sum_j V_j P_j$ and $M$ is Hermitian,
\begin{align*}
    \E\Tr M^2&=\E\sum_i\Tr(P_i D_i M),\\
    D_i M&= c^2 P_i-A^* E_i M-M E_i A +c\sum_j V_j\kappa_{ij}P_j .
\end{align*}
The contribution of the two matrix products with minus signs is $-2\Re\E\Tr M A$ in the first line, since $E_i A P_i=E_i A$. A second integration by parts yields
\[
    \E\Tr M A=\E\sum_i\Tr(P_iD_i A)
    =-\E\sum_i\Tr(P_i A E_i A)=-\E\Tr A^2.
\]
The terms with $i=j$ from the last sum in $D_iM$ contribute $c\,\E\sum_i V_i\kappa_{ii}=-2\Re\E\sum_i A_{ii}^2$, because $\kappa_{ii}=2\Re A_{ii}$ and $T_{ii}=1$. For $i\ne j$, differentiation of $T_{ij}$ gives
\[
    D_i T_{ij}=-\kappa_{ij}(1-T_{ij}),\qquad D_i F(T_{ij})=\kappa_{ij}T_{ij}.
\]
For example, with $A_{ij}=x+iy$, the derivative of the numerator $y^2$ is $-2q_i xy-2(\Re A_{ii})y^2$, and the latter term cancels the derivative of $q_i$ in the quotient. The off-diagonal contribution to the expectation is therefore
\[
    c\,\E\sum_{i\ne j} V_j D_i F(T_{ij})
    =c^2\,\E\sum_{i\ne j} V_iV_j F(T_{ij}).
\]
This proves \eqref{sc:exact}.

The singularity of $F$ at $1$ prevents us from including the diagonal in this sum directly. For each realization we therefore set $\delta=\gamma^2/(2N)$ and $F_\delta(t)=F(t/(1+\delta))$. The matrix $F_\delta(T)$, with $F_\delta$ applied entrywise, is negative semidefinite by the Schur product theorem and the absolutely convergent series $F(t)=-\sum_{n\ge2} t^n/n$. For $i\ne j$, $|F(T_{ij})-F_\delta(T_{ij})|\le\delta/\gamma^2\le1/(2N)$. It follows pointwise that
\[
    \sum_{i\ne j} V_iV_j F(T_{ij})
    \le \left(-F_\delta(1)+1\right)\sum_i V_i^2
    \lesssim (1+\log N+|\log\gamma|)\sum_i V_i^2 .
\]
Its expectation is $O(N\logscale)$ by Cauchy--Schwarz and the Gaussian maximum bound.

To estimate the diagonal correction, we show that $|\E A_{ii}^2|\lesssim c^2$. Conditionally on all other entries, $A_{ii}=c/(V_i-z_i)$ for $\Im z_i>0$ by the Schur complement. With $\rho$ the standard Gaussian density, the integral of $(v-z_i)^{-2}\rho(v)$ equals the integral of $(v-z_i)^{-1}\rho'(v)$. The latter is uniformly bounded, by subtracting $\rho'(\Re z_i)$ on the unit interval to either side of $\Re z_i$, integrating the constant explicitly, and using $\|\rho'\|_1$ elsewhere. This gives \eqref{sc:bound}, using $A C A=(I+2iA)M$.
\end{proof}

\begin{lemma}[Evolution of a commutator]\label{sc:gen}
Let $X$ be a deterministic real diagonal matrix, $Q=[X,A]$ and $d=\|Q\|_{\HS}^2$. Write $Q_{i,*}$ for row $i$ of $Q$. For $s=\sigma e^{-\tau}$, with fixed $\sigma>0$, we have
\begin{equation}\label{sc:genid}
    \partial_\tau \E d
    =-2\E\sum_i\frac{|a_i Q_{i,*}^*|^2}{q_i} +2\Re\E\Tr Q^* A C Q .
\end{equation}
Consequently
\begin{equation}\label{sc:genbound}
    \partial_\tau\E d\le \epsilon\E d+\frac1{\epsilon s^2} \E\left[\|M\|_{\HS}^2\|[X,K]A\|^2\right]
\end{equation}
for every $\epsilon>0$.
\end{lemma}

\begin{proof}
Consider the differential operator $\mathcal L=\frac12\sum_i D_i(q_i^{-1}D_i)$. Its action on $A$ cancels the quadratic term in the derivative with respect to $\tau$. Indeed, since $D_i^2 A=2A_{ii}A E_i A$ and $D_i q_i=-2q_i\Re A_{ii}$, we have $\mathcal L A=iA^2$. The width derivative is $\partial_\tau A=-A-iA^2$, giving $(\partial_\tau+\mathcal L)Q=-Q$. Also $Q^{\mathsf T}=-Q$ and
\[
    D_i Q=-A E_i Q-Q E_i A,\qquad \|D_i Q\|_{\HS}^2=2q_i\|Q_{i,*}\|^2-2|a_i Q_{i,*}^*|^2 .
\]
The product rule therefore gives $(\partial_\tau+\mathcal L)d=-2\sum_i |a_i Q_{i,*}^*|^2/q_i$. Under the Gaussian law,
\[
    \E\mathcal L d=\frac c2\E\sum_i V_i q_i^{-1}D_i d
    =-2\Re\E\Tr Q^* A C Q ,
\]
where the two terms from $D_i Q$ give equal contributions by transposition. This proves \eqref{sc:genid}. Substitution of $Q=-A[X,K]A/s$ in the last factor of $\Tr Q^* A C Q$ gives
\[
    |\Tr Q^* A C Q|\le s^{-1}\|Q\|_{\HS}\|M\|_{\HS}\|[X,K]A\|,
\]
where we used $\|A C A\|_{\HS}=\|M\|_{\HS}$. Dropping the nonpositive term in \eqref{sc:genid} and applying Young's inequality gives \eqref{sc:genbound}.
\end{proof}

\section{Higher moments with spatially varying damping}\label{sm:sec}

Two modifications of the preceding argument will be needed. First, we estimate a moment of the energy integral of $\|[X,A]\|_{\HS}^2$. Differentiating this moment introduces a power of the same integral as a weight in the Gaussian calculation. Second, we replace the scalar damping by a positive diagonal matrix. This will allow us to vary the damping in a neighborhood of the support of $X$ while keeping it fixed elsewhere.

Let $D=\Diag(d_i)>0$ be deterministic, with $\max_i d_i\le1$ and $\min_i d_i$ bounded below by a power of $\lambda$. We set
\[
    G=(K-E-iD)^{-1},\qquad A=D^{1/2}G D^{1/2},\qquad c_i=d_i/\lambda,\qquad D_i=c_i\partial_{V_i}.
\]
The symbol $D_i$ denotes a derivative and $d_i$ is a scalar. We keep the definitions of $a_i,E_i,q_i,P_i,T_{ij},\kappa_{ij}$ from Section~\ref{sc:sec} with this choice of $A$. Since
\[
    A=\big(D^{-1/2}(K-E)D^{-1/2}-iI\big)^{-1},
\]
the identities $A^{\mathsf T}=A$, $A^*A=AA^*=\Im A$ and $D_i A=-A E_i A$ still hold. The derivative formulas for the projections and their overlaps are therefore unchanged. The singular value bound now holds with
\[
    \gamma=\frac{\min_i d_i} {\|K_0\|+\lambda\max_i |V_i|+|E|+\|D\|}.
\]
For a deterministic real diagonal $W=\Diag(w_i)$ with at most $n$ nonzero entries define
\[
    C_W=\Diag(c_i w_i V_i/q_i),\qquad M_W=A^* C_W A=\sum_i c_i w_i V_i P_i,\qquad b_W=\max_i d_i |w_i|.
\]
By homogeneity it suffices to estimate these matrices when $\|W\|\le1$, and we impose that normalization in the next lemma. We keep the polynomial and boundedness assumptions in Lemma~\ref{sc:identity}. Throughout the section, $O_{\log}$ allows a fixed power of $\logscale=1+|\log\lambda|$.

Take a real deterministic diagonal $X$, of at most polynomial norm, and a deterministic nonnegative smooth compactly supported energy weight $\chi$ with bounded values and bounded support. Put
\[
    Q=[X,A],\qquad d(E)=\|Q\|_{\HS}^2,\qquad \mathcal E=\int\chi(E)d(E)\,\rmd E,\qquad f=\mathcal E^{m-1}
\]
for a fixed integer $m\ge1$. All derivatives $D_i$ treat $X,D,\chi$ as fixed. Note that $D_i$ does not depend on $E$. We have
\begin{equation}\label{sm:der}
    \sum_i |D_i d(E)|\le4 d(E),\qquad |D_i d(E)|\le16\|X\|^2 q_i,\qquad \sum_i |D_i f|\le4(m-1)f .
\end{equation}
Indeed $D_i d=-4\Re\Tr Q^* A E_i Q$ by skew symmetry. Summing and using Cauchy--Schwarz gives the first bound since $\|A\|\le1$. For the second use $\|Q_{i,*}\|\le2\|X\|\sqrt{q_i}$ and $\|Q^* A e_i\|\le2\|X\|\sqrt{q_i}$. The third follows by integration and differentiation.

\begin{lemma}[Weighted Gaussian estimate]\label{sm:weighted}
For any fixed $P>0$, uniformly in the indicated parameters,
\begin{align}
    \E f\,\|M_W\|_{\HS}^2
    &\le C_m \logscale^C(1+n b_W^2/\lambda^2)\E f+O(\lambda^P) \nonumber\\
    &\quad+4\Re\E f\left(\Tr W A W A-\sum_i w_i^2 A_{ii}^2\right). \label{sm:basic}
\end{align}
The same estimate holds with $\|A C_W A\|_{\HS}$ in place of $\|M_W\|_{\HS}$.
\end{lemma}

\begin{proof}
As in Lemma~\ref{sc:identity}, integration by parts gives
\[
    \E f\Tr M_W^2=\sum_i w_i \E D_i(f\Tr P_i M_W).
\]
We separate the terms where a derivative falls on $f$ from those already present in Lemma~\ref{sc:identity}. Since $D_iP_i=0$, the latter come from
\[
    D_i M_W=c_i^2 w_i P_i -A^*E_i M_W-M_W E_i A +\sum_j c_j w_j V_j\kappa_{ij} P_j .
\]
The two middle terms in the contraction against $w_i P_i$ give $-2\Re\Tr M_W W A$. Integrating by parts again,
\[
    \E f\Tr M_W W A = -\E f\Tr W A W A +\sum_i w_i\E (D_i f)\Tr P_i W A ,
\]
where we used $E_i A P_i=E_i A$. The diagonal terms with $\kappa_{ii}=2\Re A_{ii}$ contribute
\[
    2\Re\sum_i w_i^2\E\big[(D_i f)A_{ii}- f A_{ii}^2\big]
\]
by $D_i A_{ii}=-A_{ii}^2$. For $i\ne j$ use $D_i F(T_{ij})=\kappa_{ij} T_{ij}$. Thus, writing $u_i=c_i w_i V_i$,
\begin{align*}
    \E f\Tr M_W^2
    &=\big(\sum_i c_i^2 w_i^2\big)\E f +2\Re\E f\left(\Tr W A W A-\sum_i w_i^2 A_{ii}^2\right)
    +\E f\sum_{i\ne j} u_i u_j F(T_{ij}) \\
    &\quad+\E\sum_i w_i(D_i f)\left[ \Tr P_i M_W-2\Re\Tr P_i W A +2 w_i\Re A_{ii} -\sum_{j\ne i}u_j F(T_{ij})\right].
\end{align*}
Here and below the expectation acts on the entire product in each term. The last line contains precisely the derivatives of the extra weight $f$.

On $\max_i |V_i|\le \logscale$, we have $|\log\gamma|\lesssim \logscale$. As in Lemma~\ref{sc:identity}, put $\delta=\gamma^2/(2N)$ and $B=-F_\delta(T)\succeq0$. Let $Z=u^{\mathsf T}Bu\ge0$. Then $\max_i B_{ii}\lesssim \logscale$, and
\begin{align*}
    \sum_{i\ne j}u_i u_j F(T_{ij})&\le -Z+C \logscale\|u\|^2,\\
    \max_i \left|\sum_{j\ne i}u_j F(T_{ij})\right|
    &\le C\sqrt{\logscale Z}+C \logscale\|u\|_\infty.
\end{align*}
The second line uses $|(Bu)_i|\le\sqrt{B_{ii}Z}$, the diagonal correction, and the entrywise off-diagonal error at most $1/(2N)$. The bracket in the preceding identity is therefore bounded in absolute value by $\|M_W\|_{\HS}+4+C\sqrt{\logscale Z}+C \logscale\|u\|_\infty$. By \eqref{sm:der}, the terms containing $D_i f$ are bounded in absolute value by
\[
    C_m f\big(\|M_W\|_{\HS}+1+\sqrt{\logscale Z}+\logscale\|u\|_\infty\big).
\]
Young's inequality bounds this by $\tfrac12 f\|M_W\|_{\HS}^2+fZ+C_m \logscale^2 f(1+\|u\|^2)$. The term $fZ$ is canceled by the nonpositive quadratic form above, and $\|u\|^2\le n \logscale^2 b_W^2/\lambda^2$ on the event under consideration. All contributions from the complementary event are $O(\lambda^P)$ for any prescribed $P$ by Gaussian tails, since all factors have polynomial bounds in $\lambda^{-1}$ and $1+\max_i|V_i|$ by the singular value estimate. This proves \eqref{sm:basic}. Finally $A C_W A=(I+2iA)M_W$.
\end{proof}

\subsection{Integration in the energy variable}

The trace term on the right of \eqref{sm:basic} is a product of two resolvents in the same half-plane. We exploit analyticity to estimate its energy integral even when some of the $d_i$ are very small.

Suppose $w=\lambda^4 \logscale^{C_0}$ for a sufficiently large fixed $C_0$, $\|D\|\le w$, and $\chi$ is supported in $[-Cw,Cw]$ with derivatives of orders $j=0,1,2,3$ bounded by $C_j w^{-j}$ times fixed powers of $\logscale$. Assume also that with overwhelming probability the spectral projections of $K$ satisfy, uniformly for $w\le e\le C'$,
\begin{equation}\label{sm:mass}
    \sup_i\|\one_{K\le e}e_i\|^2\lesssim_{\log} e^{3/2}.
\end{equation}
Here $e_i$ is a basis vector and $C'$ may be any fixed positive constant. For $\|W\|\le1$ these assumptions give
\begin{equation}\label{sm:integral}
    \E f\int\chi(E)\|M_W\|_{\HS}^2\,\rmd E
    \le C_m \logscale^C\big(w+n b_W^2\lambda^2\big)\E f+O(\lambda^P).
\end{equation}

To prove this, set $R(z)=(K-z-iD)^{-1}$, $\Im z>0$. For $|E|\le Cw$, one has $\|(K-E-2iw)^{-1}e_i\|\lesssim_{\log} w^{-1/4}$ on the event \eqref{sm:mass}, by the low spectral projection up to $(2C+2)w$ and dyadic summation above it. The same bound holds for $R(E+2iw)e_i$ by the resolvent identity and $\|R(E+2iw)\|\le(2w)^{-1}$. Another resolvent identity implies
\[
    \|R(E+ih)e_i\|\lesssim_{\log} w^{3/4}/h,\qquad 0<h\le2w.
\]
With $H_W=DW$, the analytic function
\[
    g(z)=\Tr H_W R(z) H_W R(z)-\sum_i (d_i w_i)^2 R_{ii}(z)^2
\]
has boundary value at $z=E$ given by the last parenthesis of \eqref{sm:basic}. By transpose symmetry and the column estimate, $|g(E+ih)|\lesssim_{\log} n b_W^2 w^{3/2}/h^2$. For a smooth cutoff $\theta$ supported in $[0,2)$ on the half-line and equal to one near zero, extend $\chi$ by
\[
    \widetilde\chi(E+ih)=\theta(h/w) \big(\chi(E)+ih\chi'(E)-h^2\chi''(E)/2\big),\qquad h\ge0.
\]
Then $|\partial_{\bar z}\widetilde\chi|\lesssim_{\log} h^2/w^3$. Integration by parts in the upper half-plane gives
\[
    \left|\int\chi(E)g(E)\,\rmd E\right|
    \le 2\int_0^{2w}\int_{\R} |\partial_{\bar z}\widetilde\chi(E+ih)|\,|g(E+ih)| \,\rmd E\,\rmd h
    \lesssim_{\log} n b_W^2 \sqrt w.
\]
The boundary at $h=0$ is regular since $\min_i d_i>0$. The random variable $f$ is constant in the variable of integration, so this estimate also bounds the trace contribution after multiplication by $f$ and expectation. The exceptional event contributes $O(\lambda^P)$ by the deterministic polynomial bounds. Integrating \eqref{sm:basic} gives \eqref{sm:integral}, since $w/\lambda^2$ and $\sqrt w$ are both $O_{\log}(\lambda^2)$.

\subsection{Differential inequality for the moments}

Let $D=\eta I+s\Phi$ with $\eta>0$, $s=\sigma e^{-\tau}$ and $\Phi$ a fixed diagonal with entries in $[0,1]$. Put $W=s\Phi D^{-1}$. The real diagonal $X$ can depend differentiably on $\tau$, with $\dot X$ denoting its derivative. We keep the energy cutoff fixed and take $\eta$ and $\sigma$ such that $D$ satisfies the preceding hypotheses along the path. Under these assumptions,
\begin{align}
    \partial_\tau\E\mathcal E^m
    &\le 2m\Re\E f\int\chi\Tr Q^*\big(A C_W Q+[\dot X,A]\big)\,\rmd E +C_m \logscale^C w\|X\|^2 \E f .\label{sm:generator}
\end{align}

To prove \eqref{sm:generator}, fix $E$ and consider $\mathcal L=\tfrac12\sum_i w_iD_i(q_i^{-1}D_i)$. The identities $\mathcal L A=i A W A$ and $\partial_\tau A=-(WA+AW)/2-i A W A$ imply
\[
    (\partial_\tau+\mathcal L)d
    =-2\sum_i w_i |a_i Q_{i,*}^*|^2/q_i+ 2\Re\Tr Q^*[\dot X,A]
\]
by the calculation in Lemma~\ref{sc:gen}. Multiplying by $f$ and integrating by parts in the Gaussian law gives
\[
    \E f\mathcal L d
    =-2\Re\E f\Tr Q^* A C_W Q -\tfrac12\E\sum_i w_i (D_i f)q_i^{-1}D_i d .
\]
By \eqref{sm:der}, the absolute value of the final sum, including the expectation, is at most $C_m\|X\|^2\E f$. Using $\partial_\tau\mathcal E^m=m f\partial_\tau\mathcal E$ and $\int\chi\lesssim_{\log} w$ gives \eqref{sm:generator} after integration in energy. We have performed Gaussian integration by parts at fixed energy because $\mathcal L$ depends on $E$, whereas the weight $f$ is common to the whole energy integral.

We record two useful bounds on the trace in \eqref{sm:generator}. Suppose that $\Phi$ equals one at both endpoints of every pair $i,j$ with $K_{ij}(X_i-X_j)\ne0$, and let $B_X=[X,K]$. Then
\[
    Q=-A B_X A/(\eta+s),\qquad |\Tr Q^* A C_W Q|
    \le \|Q\|_{\HS}\|M_W\|_{\HS} \min\{\|B_X A\|/(\eta+s),\ \|X\|\}.
\]
The first bound follows from the resolvent identity since $D^{-1/2} B_X D^{-1/2}=B_X/(\eta+s)$. For the second, expand $Q=XA-AX$ on the right. The term with $A C_W X A$ vanishes by its transpose symmetry against the skew matrix $Q^*$.

\section{Resolvent commutators near the shifted spectral edges}\label{sec:packet}

We again assume $d=3$ and $\lambda^{-5}\le L\le\lambda^{-B_0}$. We take $K=W_\pm$, absorbing the sign of the potential into the Gaussian variables. In this section $W$ without a subscript denotes the weight of Section~\ref{sm:sec}. Write $w=\lambda^4\logscale^{C_0}$ as in Section~\ref{gauss:edge}.

\paragraph{Spectral projections and the quadratic form.}
By \eqref{cub:physicalest} at the width of Section~\ref{lg:physical}, \eqref{sm:mass} holds with overwhelming probability. On the same event $\|K\|\le C$ and, for a positive diagonal multiplier $F=1+o(1)$,
\begin{equation}\label{gp:coerc}
    \langle u,(K+C_* w)u\rangle \ \gtrsim\ \|\nabla_\varsigma(u/F)\|^2+w\|u\|^2 .
\end{equation}
Here $\nabla_\varsigma v$ has entries $v_i-\varsigma v_j$ on the edges, where $-\varsigma$ is the hopping sign. This is the form inequality from Section~\ref{cub:physical}, obtained by absorbing the divergence in \eqref{cub:correct} into half the gradient term. It is valid also for odd $L$. Choose $C_*$ large enough that $K\ge-(C_*-1)w$. We call the intersection of these events with $\{\max_i|V_i|\le \logscale\}$ the good event. Its complement has probability smaller than every power of $\lambda$.

Let $R$ satisfy $\lambda^{-2}\le R\le L$ and let $X$ be a real diagonal supported in a ball of radius $C_X R$, with $\|X\|\le C_XR$ and nearest-neighbor increments bounded by $C_X$. For $R$ comparable to $L$ the support can be the whole torus. The estimates below are uniform over deterministic choices with these bounds. By a union bound they hold simultaneously for any deterministic family of polynomial size. Fix a sufficiently large constant $C_1$ and let $\chi$ be a smooth function taking values in $[0,1]$, equal to one on $[-C_1w,C_1w]$ and zero outside $[-2C_1w,2C_1w]$, with a fixed rescaled profile. Write $\sigma=\lambda^4$.

\begin{proposition}[Local commutator estimate]\label{gp:prop}
Let $\eta\in[\lambda^{P_1},\sigma]$, where $P_1>4$ is fixed. Then, for each $\epsilon>0$, with overwhelming probability,
\begin{equation}\label{gp:res}
    \eta^2\int\chi(E)\|[X,(K-E-i\eta)^{-1}]\|_{\HS}^2\rmd E
    \le R^3\lambda^{6-\epsilon}.
\end{equation}
\end{proposition}

We prove Proposition~\ref{gp:prop} by interpolating between two choices of the damping. Initially we add a positive imaginary part of size $\sigma$ near the support of $X$. There the resolvent decays on a short spatial scale, which gives a bound on the initial energy integral. As the extra damping decreases, the decay length increases. We partition the relevant columns into boxes of this length and apply \eqref{sm:integral} separately on each box. This localization makes the error in the moment inequality proportional to the volume $R^3$ throughout the interpolation.

\subsection{Spatial decay in the region of added damping}

Write $\dist$ for nearest-neighbor graph distance. Let $\Omega$ be the $10R$-neighborhood of the support of $X$ for this distance. Write $\Phi=\one_\Omega$ and take
\[
    D=\eta I+s\Phi,\quad s=\sigma e^{-\tau},\qquad A=D^{1/2}(K-E-iD)^{-1}D^{1/2},\quad Q=[X,A].
\]
We consider $0\le\tau\le P_2 \logscale$ with $P_2$ a sufficiently large fixed constant. For $|E|\le2C_1 w$ and
\[
    R_s=\logscale^{C_0+5}\lambda^2/s
\]
we claim that \eqref{gp:coerc} implies, for every fixed $P>0$,
\[
    |A_{ij}|\le C_P\lambda^P
    \quad\text{if}\quad R_s\le R,\quad i\in\operatorname{supp}X,\quad \dist(i,j)\ge R_s.
\]

To verify this, set $h(x)=\min(\dist(i,x),R_s)$ and $\theta=c s/\sqrt w$ for a small constant $c>0$. We call an edge varying if the values of $h$ at its endpoints differ. The $(w^{-1/2}+2)$-neighborhood of all varying edges lies in $\Omega$ since $w^{-1/2}\le\lambda^{-2}\le R$. For the conjugated operator $K_\theta=e^{\theta h} K e^{-\theta h}$ solve
\[
    (K_\theta-E-iD)z=D^{1/2}v,\qquad \|v\|=1,\qquad J=\|D^{1/2}z\|.
\]
Take $g$ with $0\le g\le1$, equal to one on both endpoints of every varying edge, supported with one extra layer inside $\Omega$ and with increments bounded by $C\sqrt w$. The real part of the equation against $g^2z$, the edge cutoff identity and \eqref{gp:coerc} give
\[
    \|\nabla_\varsigma(gz/F)\|^2
    \lesssim J + wJ^2/s +\theta^2 J^2/s .
\]
Indeed the difference between $\Re\langle g^2 z,Kz\rangle$ and $\langle gz,Kgz\rangle$ is the sum of $-\varsigma(g_i-g_j)^2\Re(\overline z_i z_j)$ over unoriented edges. It is bounded by $CwJ^2/s$ because $\|\Phi z\|\le J/\sqrt s$. The term linear in $\theta$ on the varying edges is real skew and makes zero contribution to this real part. The higher order terms are bounded by $C\theta^2\|\Phi z\|^2$ by the finite range of $K$. Testing the imaginary part against $z$, we exploit the antisymmetry of the linear term. Write $v'_i=z_i/F_i$. On a varying edge we have
\[
    \left|\Im(\overline z_i z_j)\right|
    =F_iF_j\left|\Im\big(\overline v'_i(v'_j-\varsigma v'_i)\big)\right|
    \lesssim |z_i|\,|v'_j-\varsigma v'_i|.
\]
Since $g_i=g_j=1$ on these edges, Cauchy--Schwarz gives
\[
    J^2\le J+C\theta (J/\sqrt s)\|\nabla_\varsigma(gz/F)\| +C\theta^2 J^2/s .
\]
Substituting the preceding gradient bound and using $s\le w$ gives
\[
    J^2\le J+C cJ^{3/2}+C(c+c^2)J^2.
\]
For sufficiently small $c$ this implies $J\lesssim1$. The conjugated operator is invertible by similarity, so the estimate for $J$ gives $\|e^{\theta h} A e^{-\theta h}\|\lesssim1$. By transpose symmetry, $|A_{ij}|\lesssim e^{-\theta R_s}$ for $\dist(i,j)\ge R_s$. This proves the claim since $\theta R_s\gg \logscale$. The argument requires no lower bound on the damping outside $\Omega$ other than its positivity.

\subsection{Initial value and localized Gaussian terms}

At the initial value $s=\sigma$ we have $R_\sigma=\lambda^{-2} \logscale^{C_0+5}$. If $R<R_\sigma$ then $|X_i-X_j|\le C R_\sigma$ by the bound on $\|X\|$. If $R\ge R_\sigma$, the same estimate holds by the increment condition whenever $\dist(i,j)\le R_\sigma$. For pairs farther apart the entries of $Q$ are negligible by spatial decay, since $X_i\ne X_j$ implies that at least one endpoint belongs to $\operatorname{supp}X$.

We next bound the mass of a row of the resolvent in the relevant energy interval. For $G=(K-E-iD)^{-1}$ we claim that, uniformly in $0\le s\le\sigma$,
\begin{equation}\label{gp:mass}
    \int\chi(E)(\Im G)_{ii}\,\rmd E\lesssim_{\log}\lambda^6 .
\end{equation}
Indeed, $\Im G=G^*DG$ and $\int_\R\Im G\,\rmd E=\pi I$. The integral identity follows by closing the contour for $G$ in the upper half-plane, where it has no poles and is $-I/z+O(|z|^{-2})$ at infinity, and taking imaginary parts. Decompose $e_i$ into spectral projections of $K$. For the projection onto $(-\infty,(4C_1+4)w]$, the integral identity and \eqref{sm:mass} bound the contribution to \eqref{gp:mass} by $O_{\log}(w^{3/2})$. On a dyadic spectral band of height $e$ above that range, the operator norm of $D^{1/2}G$ restricted to the band is $O(\sqrt\sigma/e)$. Indeed $D^{1/2}G(K-E)=(I+iA)D^{1/2}$ and $\|A\|\le1$. By \eqref{sm:mass}, the norm of the projection of $e_i$ onto this band is $O_{\log}(e^{3/4})$. Summing the column norms before squaring therefore bounds the contribution of the higher bands by
\[
    O_{\log}\bigg(w\sigma\Big(\sum_{e\gtrsim w}e^{-1/4}\Big)^2\bigg)=O_{\log}(\lambda^6),
\]
where the sum is dyadic. This proves \eqref{gp:mass}.

Since $\sum_j |A_{ij}|^2=q_i=d_i(\Im G)_{ii}$ and at least one endpoint in any nonzero entry of $[X,A]$ belongs to $\operatorname{supp}X$, the initial value of the integral $\mathcal E$ of Section~\ref{sm:sec} satisfies
\begin{equation}\label{gp:initial}
    \mathcal E(0)\lesssim_{\log} R^3 R_\sigma^2 \sigma\lambda^6
    \lesssim_{\log} R^3\lambda^6 .
\end{equation}
The corresponding moment estimates follow from $\|A\|\le1$, the polynomial bound on $\|X\|$, and the small probability of the complement of the good event.

We now estimate the contribution of the Gaussian terms uniformly along the interpolation. For $W=s\Phi D^{-1}$ and $f=\mathcal E^{m-1}$, we claim
\begin{equation}\label{gp:error}
    \E f\int\chi\|A C_W Q\|_{\HS}^2\rmd E
    \lesssim_{\logscale,m} R^3\lambda^6\,\E f+O(\lambda^P),
\end{equation}
for every fixed $P>0$. We distinguish two cases, according to whether the decay length exceeds the radius of the support.

\paragraph{Decay length larger than the radius.}
Suppose $R_s>R$. The commutator identity $Q=XA-AX$ gives
\[
    A C_W Q=A C_{WX} A - A C_W A X .
\]
Since $\|A C_W A\|_{\HS}=\|M_W\|_{\HS}$, we can apply \eqref{sm:integral} to $W$ and $WX/(C_XR)$. Both weights have at most $C R^3$ nonzero entries and their $b_W$ parameters are at most $s$. The bound obtained, apart from the negligible term, is
\[
    C_m \logscale^C R^2(w+R^3s^2\lambda^2)\E f
    \lesssim_{\logscale,m} R^3\lambda^6\,\E f
\]
since $R\ge\lambda^{-2}$ and $sR<\logscale^{C_0+5}\lambda^2$.

\paragraph{Decay length at most the radius.}
Suppose $R_s\le R$. We partition the columns within distance $2R_s$ of $\operatorname{supp}X$ into $O((R/R_s)^3)$ sets $B$ of diameter at most $R_s$ by a deterministic grid of rounded cubes. The remaining columns of $Q$ are negligible by spatial decay. For each $B$ let $J_B$ be its $3R_s$-neighborhood. In columns of $B$ we may replace $C_W$ by $C_{W\one_{J_B}}$. Indeed, for $i\notin J_B$ and $j\in B$ we have $\dist(i,j)>R_s$. Either $X_i=X_j$, or at least one of the two endpoints belongs to the support of $X$. In both cases $Q_{ij}$ is negligible. The replacement error remains negligible after multiplication by $C_W$, since the singular value bound controls every $q_i^{-1}$ by a polynomial on the event $\max_i|V_i|\le \logscale$.

Subtract from $X$ the value $x_B$ at any site of $B$. In these columns the decomposition now reads
\[
    A C_{W\one_{J_B}} Q\one_B
    = A C_{W\one_{J_B}(X-x_B)} A\one_B -A C_{W\one_{J_B}} A(X-x_B)\one_B .
\]
The two diagonal weights use at most $C R_s^3$ sites and the coordinate oscillation on $J_B$ is at most $C'R_s$. After normalizing the first weight by $C'R_s$, both weights satisfy the hypotheses of \eqref{sm:integral} with $b_W\le s$. Summing the squared estimates over disjoint sets of columns gives
\[
    C_m \logscale^C(R/R_s)^3 R_s^2(w+R_s^3s^2\lambda^2)\E f
    \lesssim_{\logscale,m}R^3\lambda^6\,\E f .
\]
Here $R_s\gtrsim\lambda^{-2}$ and $sR_s=\logscale^{C_0+5}\lambda^2$. The errors on the good event are smaller than any fixed power of $\lambda$, even after summation over the polynomially many boxes. On its complement the polynomial bounds from Section~\ref{sm:sec} give a contribution of order $O(\lambda^P)$ for every fixed $P>0$. This proves \eqref{gp:error}.

\subsection{Conclusion of the moment estimate}

In \eqref{sm:generator} we take $\dot X=0$. Young's inequality bounds the trace term using \eqref{gp:error}, and H\"older's inequality gives $\E f\le(\E\mathcal E^m)^{1-1/m}$. Since $w\|X\|^2\lesssim_{\log} R^3\lambda^6$, for $Y(\tau)=\E\mathcal E^m$ and each fixed $\delta>0$ we have
\[
    Y'\le m\delta Y+C_{m,\delta} \logscale^C R^3\lambda^6 Y^{1-1/m} +O(\lambda^P).
\]
At $m=1$ we take $Y^0=1$. Put $a=R^3\lambda^6\ge1$ and $Z=(Y+a^m)^{1/m}$. Then $Z'\le\delta Z+C_{m,\delta}\logscale^C a$. Integrating this inequality up to $P_2 \logscale$ and using \eqref{gp:initial} bounds $Z$ by $C_{m,\delta} \logscale^C R^3\lambda^6 e^{\delta P_2 \logscale}$. At $\tau=P_2\logscale$ the replacement of $D$ by $\eta I$ has negligible cost on the scale of \eqref{gp:res}. Indeed, writing $A_\eta=\eta(K-E-i\eta)^{-1}$ and taking $s\le\eta$, the resolvent identity and $\|D^{1/2}-\sqrt\eta I\|\le s/\sqrt\eta$ give $\|A-A_\eta\|\le Cs/\eta$. The induced difference of the two energy integrals is at most $C w N\|X\|^2s/\eta$, by the contraction bounds on $A$ and $A_\eta$. First choose $P_2$ sufficiently large that the replacement error is $o(1)$ uniformly for $\eta\ge\lambda^{P_1}$. Next take $\delta>0$ such that $\delta P_2<\epsilon/4$. For every fixed $m$, the $m$th root of the moment of the left side of \eqref{gp:res}, divided by $R^3\lambda^{6-\epsilon}$, is then at most $\lambda^{\epsilon/2}$ for small $\lambda$. Markov's inequality bounds the failure probability by $\lambda^{m\epsilon/2}$. Since $m$ may be arbitrarily large, this proves Proposition~\ref{gp:prop}.

\section{From resolvent commutators to estimates uniform in time}\label{sec:time}

We now prove Theorem~\ref{edge}. The first step extends the energy integral in Proposition~\ref{gp:prop} to the whole real line after restricting the input to the spectral edge. Plancherel's theorem then gives a bound on the sum of squared column norms at each fixed time. To allow a different time in every column we use a dyadic decomposition of the time increments.

We keep the notation of Proposition~\ref{gp:prop} and return to scalar damping. Let $P=\psi(K/w)$ or $P=\psi_\lambda(K/w)$ as in Theorem~\ref{edge}. Take $C_1$ large enough that the part of the spectrum where $P\ne0$ lies in $[-C_1 w/2,C_1 w/2]$ on the good event. This is possible by \eqref{gp:coerc}. Put $J=[X,K]$, $G_\eta(E)=(K-E-i\eta)^{-1}$ and $U'_v=e^{-ivK}$.

\subsection{Separation of high energies}

Let $P_w$ be the spectral projection onto $(-\infty,4C_1 w)$ and, for $e=2^j4C_1 w$ with $j\ge0$, let $P_e$ be the spectral projection onto $[e,2e)$. With the convention that $e=w$ denotes the lowest band, we claim
\begin{equation}\label{gt:bands}
    \|P_{e'}J P_e\|_{\HS}^2\lesssim_{\log} R^3 e^{3/2}e',
    \qquad \|P_{e'}J P_e\|\lesssim\sqrt{e'},
    \qquad w\le e\le e'.
\end{equation}
For the operator norm bound we write the two vectors in the pairing for $J$ as $Fv$ and $Fv'$. Up to uniformly bounded coefficients, each edge contributes
\[
    \overline v_i v'_j-\overline v_jv'_i
    =\overline v_i(v'_j-\varsigma v'_i) -(\overline v_j-\varsigma\overline v_i)v'_i .
\]
Each term contains one twisted gradient. By \eqref{gp:coerc}, this gradient applied to the quotient by $F$ has operator norm at most $C\sqrt{e'}$ on either band. Evaluation at the endpoints of the edges is bounded on $\ell^2$ since the graph has bounded degree. This gives the second inequality of \eqref{gt:bands}.

For the Hilbert--Schmidt bound, choose a real cutoff $g$ supported in an enlarged ball of volume $O(R^3)$, equal to one within distance one of every edge on which $X$ varies, and with nearest-neighbor increments bounded by $C/R$. For an orthonormal basis of eigenfunctions $u$ in the range of $P_e$, the site estimate \eqref{sm:mass} gives $\sum_u\|gu\|^2\lesssim_{\log} R^3 e^{3/2}$. The cutoff identity from the spatial decay argument gives
\[
    \sum_u\|\nabla_\varsigma(gu/F)\|^2
    \lesssim_{\log} (e+R^{-2})R^3e^{3/2}\lesssim_{\log} R^3 e^{5/2}.
\]
Here $R^{-2}\le w$ by the lower bound on $R$. In the preceding expansion of the edge pairing, we apply these local Hilbert--Schmidt bounds to the vector from $P_e$ and the global operator bounds to the vector from $P_{e'}$. Since $g=1$ at the relevant endpoints this leaves the pairing unchanged. We obtain the first estimate in \eqref{gt:bands}. Transposition interchanges the two bands.

On the low band the divided differences of the multiplier in $P$ are $O_{\log}(w^{-1})$ by the derivative bound. On a pair consisting of the lowest band and a high band of scale $e$, the divided difference is $O(e^{-1})$ by spectral separation. It vanishes if neither energy lies in the lowest band. Thus \eqref{gt:bands} gives
\begin{equation}\label{gt:cut}
    \|[X,P]\|_{\HS}^2\lesssim_{\log} R^3
    \left(w^{-2}w^{5/2}+\sum_{e\gtrsim w} e^{-1}w^{3/2}\right)
    \lesssim_{\log} R^3\lambda^2 ,
\end{equation}
where sums over $e$ hereafter are dyadic. For output on the low band, Duhamel's formula and \eqref{gt:bands} give an operator bound $C|v|\sqrt w$ for $[X,U'_v]$ acting on spectral inputs in the support of $P$. For a high output band the block of $X$ from the spectral support of $P$ to this band has norm $O(e^{-1/2})$. Indeed its Sylvester equation has right side the corresponding block of $J$, of norm $O(\sqrt e)$, and gap comparable to $e$. The inverse norm bound by the reciprocal gap follows by integrating the two semigroups shifted to a common level between the bands. Thus
\begin{equation}\label{gt:short}
    \sup_{y,t}\|[X,U'_v]P U'_t\delta_y\|^2
    \lesssim_{\log}(|v|\sqrt w+w^{-1/2})^2 w^{3/2}
    \lesssim_{\log}\lambda^2\quad (|v|\le (S+1)\lambda^{-4}),
\end{equation}
using \eqref{sm:mass}.

Now take $T\in[\lambda^{-4},\Th]$ and $\eta=1/T$. We use Proposition~\ref{gp:prop} with $P_1>2B_0$, so that $\eta\ge\lambda^{P_1}$. Outside $|E|\le C_1 w$ we use $[X,G_\eta]=-G_\eta JG_\eta$. For output in the low band, bound the first resolvent by $\eta^{-1}$ and the second on $P$ by $C/|E|$. For output on a high band $e$, split at $|E|=e/2$, using $e$ as the lower endpoint of that band. Below the split the two resolvent bounds are $2/e$ and $C/|E|$. Above it use $C/e$ on the right and $\int_{\R}G_\eta^*G_\eta\,\rmd E=\pi I/\eta$ on the left. This gives
\[
    \eta^2\!\int_{|E|> C_1 w}\!\|[X,G_\eta]P\|_{\HS}^2\,\rmd E
    \lesssim_{\log} R^3\left( w^{3/2}+ \sum_{e\gtrsim w} e w^{3/2} \big(\eta^2/(e^2w)+\eta/e^2\big)\right)
    \lesssim_{\log} R^3\lambda^6 .
\]
Combining this estimate with \eqref{gp:res} and using $\|P\|\lesssim1$, we obtain, with overwhelming probability for every fixed $\epsilon>0$,
\[
    \eta^2\int_{\R}\|[X,G_\eta(E)]P\|_{\HS}^2\,\rmd E\le R^3\lambda^{6-\epsilon}.
\]
Here we have applied Proposition~\ref{gp:prop} with loss $\epsilon/2$.

\subsection{Time inversion and the order of the suprema}

Define $B(v)=\|[X,U'_v]P\|_{\HS}$. Since $P$ commutes with the propagator, the group law gives
\[
    [X,U'_{v+t}]P=U'_v[X,U'_t]P+[X,U'_v]P U'_t .
\]
Unitarity then implies that $B$ is subadditive and, by taking $t=-v$, that $B$ is even. For $0\le v\le ST$, we average the inequality $B(v)^2\le2B(t)^2+2B(t-v)^2$ over $ST\le t\le(S+1)T$. On the resulting intervals the exponential weight $e^{-2\eta t}$ is bounded below by a positive constant depending only on $S$. The one-sided time Fourier transform of $e^{-\eta t}U'_t$ is a resolvent up to a scalar of modulus one. Plancherel gives
\[
    \sup_{0\le v\le ST} B(v)^2
    \le C_S\eta\int_0^\infty e^{-2\eta t}B(t)^2\,\rmd t
    =\frac{C_S\eta}{2\pi}\int_{\R}\|[X,G_\eta(E)]P\|_{\HS}^2\,\rmd E.
\]
In particular for every $\epsilon>0$, with overwhelming probability,
\begin{equation}\label{gt:hs}
    \frac{\lambda^2}{T}\sup_{0\le v\le ST} \|[X,U_v]P\|_{\HS}^2\le R^3\lambda^{8-\epsilon}.
\end{equation}
In this step we used the whole-line estimate with a smaller exponent loss. The two propagators differ by a scalar phase and, at one edge, a reversal of time. Evenness of $B$ handles either sign. In \eqref{gt:short} time reversal simply replaces $v,t$ by $-v,-t$, so complex-valued smooth multipliers are allowed.

\paragraph{A maximal estimate for each column.}
In \eqref{gt:hs} the supremum lies outside the sum over columns. To reverse the order, let $h_j=2^j\lambda^{-4}$ up to $\Th$ and impose \eqref{gt:hs} at these $O(\logscale)$ scales, with $S$ enlarged to at least one. Write $B_h'=[X,U_h]P$. The identity $B'_{t+h}=U_h B'_t+B'_h U_t$ gives
\[
    \big|\|B'_{t+h}\delta_y\|-\|B'_t\delta_y\|\big|
    \le\|B'_h U_t\delta_y\|.
\]
Fix $h_n\le T<2h_n$. The dyadic expansion of $0\le v\le 2S h_n$ decomposes the interval $[0,v]$ into at most $\lfloor2S\rfloor$ steps of size $h_n$, at most one step of each smaller size in descending order, and a remainder of size at most $h_0$. Every step of size $h_j$ starts at a multiple of $h_j$. At level $j$, summing the squares over all possible starting times of a step and using unitarity gives
\[
    \sum_{y\in B_R(z)}\max_{0\le k\le 2S\,2^{n-j}} \|B'_{h_j}U_{k h_j}\delta_y\|^2
    \le C_S 2^{n-j}\|B'_{h_j}\|_{\HS}^2
\]
where the maximum runs over integers $k$. We apply \eqref{gt:short} to the remainder. After multiplication by $\lambda^2/h_n$, each of these bounds is at most $C_S R^3\lambda^{8-\epsilon}$ since $2^{n-j}h_j=h_n$. The remainder costs at most $C_{\log} R^3\lambda^2(\lambda^2/h_n)\lesssim_{\log} R^3\lambda^8$. The triangle inequality in $\ell^2(B_R(z))$ therefore gives
\[
    \frac{\lambda^2}{h_n}\sum_{y\in B_R(z)} \sup_{0\le v\le 2S h_n}\|B'_v\delta_y\|^2
    \lesssim_{\logscale,S} R^3\lambda^{8-\epsilon}.
\]
The maximum over $T$ inside the sum over $y$ is bounded by the sum over the $O(\logscale)$ possible indices $n$. Replacing $B'_v$ by $[X,U_vP]$ adds $U_v[X,P]$, whose column norm is independent of $v$ and whose contribution is controlled by \eqref{gt:cut} since $\lambda^2/T\le\lambda^6$.

\paragraph{Recovery of the distance weight.}
For $R<L/20$ choose a cutoff $g$ of values in $[0,1]$ equal to one on $B_R(z)$ and zero outside $B_{2R}(z)$, with increments $O(1/R)$. Use $X=Rg$ and $X=(x_j-z_j)g$ in the local lift, $j=1,2,3$. For $y\in B_R(z)$ the length of the vector of four coordinate differences dominates $c\min(d_y(x),R)$. When $g(x)\le1/2$ use the first coordinate. Otherwise the other three give $g(x)(x-y)$ after subtracting $(g(x)-1)(y-z)$, whose norm is bounded by the first difference. For $R\ge L/20$ use sine and cosine of $2\pi x_j/L$ times $L/(2\pi)$. The sum of squared differences is comparable to $d_y(x)^2$ by the chord inequality. There are only polynomially many centers and dyadic radii. We include $L$ as a final radius, take the union bound over these choices and round an arbitrary $R$ up to the next radius. This increases the ball and the truncated weight, while changing the volume factor by at most eight. Taking $\epsilon<\xi$ absorbs the constants and logarithmic factors, which proves Theorem~\ref{edge}.

\subsection{Removal of the spatial truncation}

\begin{corollary}[Untruncated local averages]\label{lc:th}
Under the size assumptions of Theorem~\ref{edge}, let $P=\varphi(W_\pm/b)$ for fixed $\varphi\in C_c^\infty(\R)$ and $\lambda^4 \logscale^{-C_b}\le b\le w$, with $C_b$ fixed. Then \eqref{edge:local} holds for $P$. Moreover, with overwhelming probability, simultaneously for all centers $z$, all $\lambda^{-2}\le R\le L$ and all $\lambda^{-4}\le T\le\Th$,
\begin{equation}\label{lc:ballistic}
    \frac1{R^3}\sum_{y\in B_R(z)}\sup_{0\le v\le ST} \frac{\lambda^2}{T}\|d_y U_vP\delta_y\|^2
    \le\lambda^{8-\xi}
    \left(1+\frac{\min\{L,T\lambda^2\}^2}{R^2}\right).
\end{equation}
\end{corollary}

\begin{proof}
Apply Theorem~\ref{edge} with $\psi_\lambda(u)=\varphi(uw/b)$. To remove the distance cutoff we use the small velocity of the selected energies. Write $K=W_\pm$. By \eqref{cub:physicalest} at width $w$ and the bound on $\|H\|$, the spectrum of $K$ lies in $[-c_1w,2c_2-c_1w]$ for suitable constants $c_1,c_2>0$ with overwhelming probability. Parametrize this interval by $E=c_2(1-\cos\theta)-c_1 w$. Apart from a scalar phase the multiplier of $U_vP$ becomes the even periodic function $e^{\pm ivE}\varphi(E/b)$, supported on $|\theta|\lesssim\sqrt w$ modulo $2\pi$. Its $j$th derivative is bounded by $C_j \logscale^{C_j}(T\lambda^2)^j$. In fact $E'=O(\sqrt w)$ on the support, the higher derivatives of $E$ are bounded, and $T+b^{-1}\lesssim_{\log} T\le(T\lambda^2)^2$.

Fix $0<\tau<\xi/8$. Integrating by parts $j$ times bounds the absolute Fourier tail beyond $n=\lceil T\lambda^{2-\tau}\rceil$ by $C_j \logscale^{C_j}(T\lambda^2)\lambda^{\tau(j-1)}$. Since $T$ is polynomially bounded, choosing $j$ large gives any prescribed power of $\lambda$. The retained cosines are polynomials in $E$ of degree at most $n$. Thus, uniformly in $v$ and $T$, the operator differs negligibly from a matrix of range $n$ in graph distance. On this range
\[
    d_y\le C\left(1+\frac{\min\{L,T\lambda^{2-\tau}\}}R\right)d_{y,R}.
\]
Multiplication of the approximation error by the polynomial diameter still gives a negligible term. Applying \eqref{edge:local} with loss $\xi/2$ absorbs the additional factor $C\lambda^{-2\tau}$, giving \eqref{lc:ballistic}.
\end{proof}

\subsection{Maxima over prescribed cubes}\label{exc:local}

A union bound over a cube of side $\lambda^{-2}$ would lose a factor of order $\lambda^{-6}$ in \eqref{main:rate}. Instead, we factor the edge cutoff through the semigroup generated by the shifted operator. The resulting spatial average offsets the volume of the cube. This allows the choice of the starting site within the cube to depend on the potential.

\begin{proposition}[A maximum over prescribed cubes]\label{exc:prop}
Let $m=\lceil\lambda^{-2}\rceil$. Under the assumptions of Corollary~\ref{main}, for every $\delta>0$, $0<\xi<1$ and deterministic set $A$ covered by $k$ cubes of side at most $m$,
\begin{equation}\label{exc:cover}
    \Prob\{\max_{y\in A}\mathcal E_y(T)>\delta\}\le k\lambda^{8-\xi}.
\end{equation}
If $k\le\lambda^{-8+\alpha}$ for some fixed $\alpha>0$, then $\E\max_{y\in A}\mathcal E_y(T)=o(1)$. For instance this holds throughout a prescribed cube of side $\lambda^{-14/3+\beta}$ for every fixed $\beta>0$. For a deterministic tiling into cubes or boxes with side lengths between $m$ and $2m$, with overwhelming probability the fraction of boxes containing even one site with $\mathcal E_y(T)>\delta$ is at most $\lambda^{8-\xi}$.
\end{proposition}

\begin{proof}
When $h_T<\lambda^{-4}$ or $A_T<\lambda^{-2}$, the assertion follows from Theorem~\ref{th:main} and the deterministic polynomial bound. In the remaining range consider one of the two shifted operators $K$, and write
\[
    P=\widetilde P e^{-K/w},\qquad \widetilde P=\widetilde\psi(K/w),
\]
on the good event, where $\widetilde\psi(s)=e^s\psi(s)$ above $-C_*$, extended smoothly to have compact support. By \eqref{sm:mass} and a sum over dyadic bands, $\|e^{-K/w}\delta_y\|_2^2\lesssim_{\log}\lambda^6$ uniformly. Its norm beyond graph distance $m$ is smaller than any power of $\lambda$. Indeed conjugate by $e^{b d}$ with graph distance $d$ from $y$ and $b=\sqrt w$. The conjugated generator $K$ has real part bounded below by $-Cw$ since the linear term is skew and the remainder has norm $O(b^2)$. It follows that $\|e^{bd}e^{-K/w}\delta_y\|_2\le e^C$, and hence the norm outside the ball of radius $m$ is bounded by $e^{C-bm}$. Since $bm\ge \logscale^{C_0/2}$, this is negligible.

For a box $B$ of sides at most $2m$ let $B^+$ be its $m$-neighborhood. Write $Z_y(P)$ for the summand of \eqref{edge:local} at $R=L$ for this sign. For $y\in B$ the preceding localization gives
\[
    \max_{y\in B} Z_y(P)
    \lesssim_{\log} \lambda^6\sum_{x\in B^+} Z_x(\widetilde P) +\lambda^8 .
\]
Indeed, write $U_v P\delta_y$ as a linear combination of columns of $U_v\widetilde P$ with coefficients $(e^{-K/w})_{xy}$. The contribution of $x\notin B^+$ is negligible in the weighted norm by the polynomial diameter. For $x\in B^+$ we have $d_y\le d_x+C m$. By Cauchy--Schwarz in $x$, the square of the norm of the remaining sum is at most
\[
    2\|e^{-K/w}\delta_y\|_2^2\sum_{x\in B^+}
    \left(\|d_x U_v\widetilde P\delta_x\|_2^2+C^2m^2\|\widetilde P\delta_x\|_2^2\right).
\]
After multiplication by $\lambda^2/T\le\lambda^6$, the second term contributes at most $C \logscale^C\lambda^6 |B^+|\lambda^6 m^2\lambda^6\lesssim_{\log}\lambda^8$ by \eqref{sm:mass}. The first term yields the stated sum of $Z_x(\widetilde P)$ after taking both time suprema. The bound is independent of the choice of $y\in B$.

By Theorem~\ref{edge}, translation invariance and the polynomial bound on the complement of the good event, $\E\max_{y\in B}Z_y(P)\le\lambda^{8-\xi/2}$ for small enough $\lambda$, using a smaller loss in that theorem. For a tiling, sum the same pointwise inequality and use the bounded overlap of the $B^+$ and $m^3\asymp\lambda^{-6}$. The mean over boxes of their maxima is bounded by $\lambda^{8-\xi/2}$ with overwhelming probability. Combine the two signs with the uniform interior estimate and the triangle inequality \eqref{gauss:split}. This proves the tiling claim and \eqref{exc:cover}. For the expectation of the maximum, sum the expected edge maxima over the covering boxes with $\xi<\alpha$, and use Cauchy--Schwarz on the cross term with the interior. A cube of the stated side requires $O(1+\lambda^{-8+3\beta})$ boxes.
\end{proof}

\subsection{One event throughout a pre-Thouless window}\label{window:sec}

\begin{corollary}[Uniformity in the observation scale]\label{window:cor}

Let $a_\lambda,b_\lambda\to\infty$ at any rates and consider the deterministic nonempty interval
\[
    \mathcal T_\lambda= [\lambda^{-2}a_\lambda,\Th/b_\lambda].
\]
All conclusions of Theorem~\ref{main:three}, Corollary~\ref{main} and Proposition~\ref{exc:prop} remain valid with the deviation replaced throughout by
\[
    \mathcal E_y^{\rm win}=\sup_{T\in\mathcal T_\lambda} \sup_{0\le u\le S}|M_y(u;T)-u c_3|.
\]
In particular the exceptional set can be chosen once for the whole interval. In $d\ge4$ the analogous strengthening of Theorem~\ref{main:hd} holds with $c_3$ replaced by $c_d$.
\end{corollary}

\begin{proof}
For $d\ge4$ we apply Theorem~\ref{main:hd}. In dimension three we apply Theorem~\ref{th:main} with $a=9/10$ on the portion of the window where $h_T<\lambda^{-4}$ or $A_T<\lambda^{-2}$, and use the interior estimate of Theorem~\ref{lg:th} on the remaining portion. Each of these fixed-tolerance probability estimates holds uniformly in deterministic $T$ in the indicated range. Otherwise we could choose a sequence of deterministic times violating the estimate, while still satisfying the hypotheses of the corresponding theorem.

To pass to a single event, partition the window at the regime boundaries and take a polynomially fine mesh on each subinterval. On the event $\|H\|\le 2d+1$, differentiation in $T$ bounds the Lipschitz constants of the normalized second moments for the full and interior evolutions by a polynomial in $\lambda^{-1}$, uniformly in $u$ and $y$. Indeed, the diameter and $T$ are polynomially bounded, $T\ge1$, and the spectral cutoffs have bounded norm and are independent of $T$. Taking a maximum over $u$ or a spatial average preserves the Lipschitz bound. Applying the estimates on the mesh with half the prescribed tolerance and a sufficiently large probability exponent, we obtain the desired uniform bounds by interpolation. This proves the probability assertion for $d\ge4$, and the deterministic diameter estimate gives convergence in every fixed finite moment.

For the remaining three-dimensional regime we must avoid a loss in the exponent $8-\xi$. The variable $Z_y$ of Section~\ref{gauss:edge} and its local version in Proposition~\ref{exc:prop} already include the supremum over the entire time range. Moreover, the pointwise bound $O_{\log}(1+L\lambda^{10})$ on $Z_y(T)$ holds simultaneously in this regime by \eqref{cub:packet} and \eqref{gauss:cap}. We can therefore take the supremum over $T$ in \eqref{gauss:split} before repeating the spatial and moment estimates of Section~\ref{gauss:edge} and Proposition~\ref{exc:prop}.
\end{proof}

\section{Dirichlet form comparison for arbitrary spatial weights}\label{ag:sec}

The preceding estimates were obtained for prescribed spatial coordinates. We now extend them to every real function on the torus, including functions that depend on the realization of the potential. The relevant normalization is the discrete Dirichlet form
\[
    \cD(g)=\sum_{\{x,y\}:\,x\sim y}|g(x)-g(y)|^2
\]
in which each unoriented edge is counted once. This is the ordinary gradient energy for either choice of the spectral edge.

\begin{theorem}[Spatial Dirichlet form comparison]\label{ag:th}
Under the hypotheses of Theorem~\ref{edge}, fix $0<\xi<1$ and $P_1>4$. With overwhelming probability the following estimates hold simultaneously for both shifted edges and every real function $g$ on the torus. With $K$, $\chi$ and $P$ as in Sections~\ref{sec:packet}--\ref{sec:time}, we have
\begin{align}
    &\sup_{\lambda^{P_1}\le\eta\le\lambda^4} \eta^2\int\chi(E)\sum_{x,y}|g(x)-g(y)|^2 |(K-E-i\eta)^{-1}_{xy}|^2\,\rmd E
    \le\lambda^{6-\xi}\cD(g),\label{ag:res}\\
    &\sum_y\sup_{\lambda^{-4}\le T\le\Th}\sup_{0\le v\le ST} \frac{\lambda^2}{T}\sum_x |g(x)-g(y)|^2 |(U_v P)_{xy}|^2
    \le\lambda^{8-\xi}\cD(g). \label{ag:time}
\end{align}
\end{theorem}

\begin{proof}
We first establish both estimates for a deterministic family of localized tests. We then expand $g$ on a sequence of dyadic grids and bound the coefficients in terms of $\cD(g)$. The key point in the first step is that the sum in \eqref{ag:time} includes \emph{all} starting sites, even those outside the support of the test.

\paragraph{Individual tests down to the lattice spacing.}
Consider a deterministic family of polynomially many test functions $X$ with the support, size and increment conditions before Proposition~\ref{gp:prop}, now allowing $1\le R\le L$. We use $X$ for both the function and the associated diagonal matrix. For $R\ge\lambda^{-2}$ the left side of \eqref{ag:res} at $g=X$ is at most $R^3\lambda^{6-\epsilon}$ by \eqref{gp:res} with a smaller loss. Uniformity in $\eta$ follows from a union bound over a polynomially fine mesh and the resolvent identity, since $\|G_\eta\|\le\lambda^{-P_1}$. For $R<\lambda^{-2}$, \eqref{gp:mass} with scalar damping gives
\[
    \eta^2\int\chi(E)\|[X,G_\eta(E)]\|_{\HS}^2\,\rmd E
    \lesssim_{\log} R^5\eta\lambda^6\le R^3\lambda^6 \logscale^{O(1)}.
\]

We next claim that for all these tests the left side of \eqref{ag:time} is at most $R^3\lambda^{8-\epsilon}$. For $R\ge\lambda^{-2}$ and the dyadic steps $h\in[\lambda^{-4},\Th]$ used below, we apply \eqref{gt:hs} at $T=h$ with $S$ enlarged to at least one and with a smaller exponent loss. If $R<\lambda^{-2}$, the same step bound follows from
\[
    \|[X,U_h]P\|_{\HS}^2\le4\|X P\|_{\HS}^2
    \lesssim_{\log} R^5\lambda^6\le R^3 h\lambda^6 ,
\]
where logarithmic factors are understood in the last comparison. The first inequality uses $P U_h=U_h P$. Since $P$ is normal and $X$ is real diagonal, $\|PX\|_{\HS}=\|XP\|_{\HS}$. Hence the same upper bound $4\|XP\|_{\HS}^2$ holds for $\|[X,P]\|_{\HS}^2$, extending \eqref{gt:cut} to the smaller radii.

For $0<h\le\lambda^{-4}$, the spatial estimates \eqref{sm:mass} and \eqref{gp:coerc} give the deterministic bound
\begin{equation}\label{ag:step}
    \|[X,U_h]P\|_{\HS}^2\lesssim_{\log} R^3 h\lambda^6.
\end{equation}
If $h\ge R^2$ the preceding unweighted estimate suffices. For $h<R^2$, we repeat the proof of \eqref{gt:bands} with input in the support of $P$ and output at scale $e\ge w$. Keeping the cutoff error $R^{-2}$ there gives
\[
    \|P_e [X,K]P\|_{\HS}^2
    \lesssim_{\log} R^3 w^{3/2}(e+R^{-2}).
\]
Indeed the squared Hilbert--Schmidt norm of the localized twisted gradient on the input is at most $C \logscale^C R^3 w^{3/2}(w+R^{-2})$, and the output gradient has operator norm $O(\sqrt e)$. In the spectral basis the squared divided difference of the propagator is bounded by $h^2$ for the low band and $C\min(h^2,e^{-2})$ for the separated bands. Now $h^2(w+R^{-2})\lesssim_{\log} h$ and $\min(h^2,e^{-2})(e+R^{-2})\lesssim h$. Summation proves \eqref{ag:step}.

To sum over all starting sites, we extend the dyadic decomposition of Section~\ref{sec:time} to smaller time steps. We take $h_j=2^j\lambda^{-4}$ also for negative $j$, down to a step $h_{-k}\le\lambda^{P_2}$ with $k=O(\logscale)$ and $P_2$ sufficiently large. For the final remainder of length at most $h_{-k}$, Duhamel's formula gives a bound $C h_{-k}$ on the operator norm of $[X,U_h]P$ by the increment condition. Even after summing the squares over $N$ sites this is negligible. At each other level, the sum of squared maximal increments over all sites is at most $C_S 2^{n-j}\|[X,U_{h_j}]P\|_{\HS}^2$ for $h_n\le T<2h_n$. By \eqref{ag:step} and the larger-step bounds, division by $h_n/\lambda^2$ gives $C_S R^3\lambda^{8-\epsilon/2}$ per level, using smaller losses if necessary. Summing square roots over the levels, summing over $n$, and using \eqref{gt:cut} for the cutoff term proves the claim. All these estimates hold on one event by the polynomial union bound.

\paragraph{A deterministic expansion.}
Identify the torus with lattice points on a continuous torus of side $L$. Use periodic dyadic grids of mesh $r_j=L/2^j$, $0\le j\le J=\lfloor\log_2 L\rfloor$. Let $I_j g$ be the continuous piecewise trilinear interpolant with nodal values the averages of $g$ on the lattice cubes of radius $r_j$ in maximum norm about the grid vertices, using the whole torus when the radius covers it. In particular $I_0g$ is constant. The spaces are nested. Thus
\[
    g=I_0g+\sum_{j=1}^J (I_jg-I_{j-1}g)+(g-I_Jg)
\]
on lattice points. Expand each difference in nodal hat functions $\varphi_{j,a}$ on its finer grid, with coefficients $b_{j,a}$. For the last remainder, set $r_{J+1}=1$, $\varphi_{J+1,a}=\one_{\{a\}}$ and $b_{J+1,a}=g(a)-I_Jg(a)$ at each lattice point $a$.

At every level
\begin{equation}\label{ag:coef}
    r_j\sum_a |b_{j,a}|^2\lesssim \cD(g).
\end{equation}
In fact $b_{j,a}$ is a difference of a local average and a convex combination of averages on neighboring coarser cubes. Each such average uses at least $c r_j^3$ sites in a common cube of radius $C r_j$ about $a$. Subtract the mean on this common cube. Cauchy--Schwarz and the box Poincar\'e inequality bound the squared difference by $C r_j^{-1}$ times the gradient energy on that cube. The cubes have bounded overlap at each level. When the cube covers the torus, use the periodic Poincar\'e inequality with $L\lesssim r_j$. The same proof works for the last level because $1\le r_J<2$.

Apply the individual estimates to $X_{j,a}=r_j\varphi_{j,a}$ with $R=r_j$. Their supports have bounded overlap at any one level, so for each pair $x,y$ at most a fixed number of the differences at that level are nonzero. Hence
\[
    |g(x)-g(y)|^2\lesssim \logscale\sum_{j,a} |b_{j,a}|^2 r_j^{-2}|X_{j,a}(x)-X_{j,a}(y)|^2 .
\]
All terms in \eqref{ag:res} and \eqref{ag:time} are nonnegative, so we may move each supremum inside the resulting sum. The individual estimates contribute a factor $r_j^3$ at level $j$. Together with $r_j^{-2}$ this gives precisely the weight in \eqref{ag:coef}. There are $O(\logscale)$ levels, so choosing $\epsilon<\xi$ absorbs the logarithmic factors. The event used in this argument depends only on the deterministic tests $X_{j,a}$, and the conclusion therefore holds simultaneously for every $g$.
\end{proof}

\addtocontents{toc}{\protect\tocgroup{V. Infinite volume and further consequences}}
\section{From the torus to the infinite lattice}\label{sec:infty}

We compare the two evolutions by expanding in the hopping operator. Since the potential enters the expansion only through factors of modulus one, the resulting estimate is uniform in the potential. This uniformity allows us to treat the unbounded Gaussian potential on $\Z^d$ directly.

\begin{lemma}[Comparison of position laws]\label{inf:compare}
Let $L$ be odd and identify $\Z_L^d$ with the cube $\{-m,\ldots,m\}^d$, where $m=(L-1)/2$. Assume that the real potentials on $\Z_L^d$ and $\Z^d$ agree on this cube. Set
\[
    u_t^L=e^{-itH_L}\delta_0,\qquad u_t^\infty=e^{-itH_\lambda}\delta_0,
\]
extending $u_t^L$ by zero outside the cube. There exist constants $c,C>0$ depending only on $d$ such that
\begin{equation}\label{inf:tail}
    \sup_{|t|\le cL} \sum_{x\in\Z^d}(1+|x|^2)\left|\,|u^\infty_t(x)|^2-|u^L_t(x)|^2\right|
    \le C e^{-c L}.
\end{equation}
\end{lemma}

\begin{proof}
Write $H=V'+H_0$ with $V'$ the entire diagonal part. In the interaction representation the hopping at time $u$ is $e^{iuV'}H_0 e^{-iuV'}$. Each of its nonzero entries has modulus one and its absolute column sums are $2d$. The iterated Duhamel series from $\delta_0$ thus converges absolutely in $\ell^1$ for each bounded time interval, including for unbounded real $V'$. Equivalently one can first truncate $V'$ and use the same summable bound to pass to the limit along each finite path.

Every path of fewer than $m$ steps is identical in the two expansions, with the same endpoint phase. In either space the centered distance to the origin after $n$ hops is at most $n$. It follows that
\[
    \sum_x(1+|x|^2)|u^\infty_t(x)-u^L_t(x)|
    \le 2\sum_{n\ge m}(1+n^2)\frac{(2d|t|)^n}{n!}.
\]
For $|t|\le cL$ with $c$ small the summands decay geometrically, by $n!\ge(n/e)^n$. The bound \eqref{inf:tail} now follows from $\big||a|^2-|b|^2\big|\le2|a-b|$ for $|a|,|b|\le1$, after decreasing $c$ if necessary.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{main:infty}]
By translation invariance it suffices to take $y=0$. We choose an odd integer $L$ comparable to $\lambda^{-A-2}$, and use the infinite potential restricted to the centered cube to define the torus potential. Its entries are independent with the required law. We have $ST=o(L)$ and $T/\Th=O(\lambda^{A+2})$. Lemma~\ref{inf:compare} changes the normalized displacement by less than every power of $\lambda$, uniformly for $0\le s\le S$. Theorem~\ref{main:hd} or Corollary~\ref{main}, applied with $B_0=A+3$, therefore gives the respective conclusion. In dimension three use the tolerance $\varepsilon/2$ and the exponent loss $\xi/2$. The bounded-test assertion and lower bound follow by the same argument for each prescribed center, followed by a polynomial union bound. Independence of the different comparisons is unnecessary.
\end{proof}

\subsection{Why the starting site matters in infinite volume}

In infinite volume, arbitrarily large regions with arbitrarily small potential occur almost surely. On any fixed time interval the evolution from the center of such a region can approximate the free evolution. The next proposition rules out an upper bound of diffusive order uniform over the entire lattice in the regime $\lambda^2T\to\infty$.

\begin{proposition}[Rare nearly free regions]\label{inf:free}
At each fixed $\lambda>0$ and $t>0$,
\[
    \sup_{y\in\Z^d}M_{2,\infty}(t,y)\ \ge\ 2d\,t^2
    \qquad\text{almost surely}.
\]
\end{proposition}

\begin{proof}
For the free evolution the Fourier amplitude is $e^{-it \eps(k)}$. Parseval's identity gives
\[
    M_{2,\mathrm{free}}(t,0)= t^2\int_{\T^d}|\nabla \eps(k)|^2\,\rmd k=2d\,t^2 .
\]
Given $\varepsilon>0$, choose a fixed odd $L$ so large that the comparison error in \eqref{inf:tail} is below $\varepsilon/3$ both for the free and for the random evolution. On a torus of this size the Duhamel bound $\|U_t-e^{-itH_0}\|\le |t|\|\lambda V\|_\infty$ makes the difference in second moments less than $\varepsilon/3$ when the potential is sufficiently small at every site. This event has positive probability and occurs independently in disjoint translates of the cube. Almost surely at least one translate realizes it. Apply the comparison at its center and take a countable sequence of tolerances decreasing to zero.
\end{proof}

\subsection{A consequence for observables of quadratic growth}\label{sec:quadratic}

The two principal conclusions can be expressed in terms of a single class of test functions. We state the consequence for the finite torus. Lemma~\ref{inf:compare} gives the corresponding infinite-volume statement at a prescribed site.

\begin{corollary}[Tests of at most quadratic growth]\label{cor:growth}
Let $g\colon\R^d\to\R$ be continuous and satisfy $|g(z)|\le C_g(1+|z|^2)$. In the regime \eqref{intro:time} let
\[
    D_y^g=\sup_{0\le s\le S}
    \left|\int g\,\rmd\nu^{L,y}_{s,T}-\int g\,\rmd\nu_s\right|.
\]
In dimensions $d\ge4$, $\max_y D_y^g=o(1)$ with overwhelming probability. In dimension three, $\sup_y\E D_y^g\to0$ and \eqref{main:exception} and \eqref{main:rate} hold with $D_y^g$ in place of $\mathcal E_y(T)$.
\end{corollary}

\begin{proof}
For $R\ge1$ put $b_R(z)=\min\{|z|^2,R^2\}$ and let $\chi_R$ be a continuous cutoff taking values in $[0,1]$, equal to one for $|z|\le2R$ and zero for $|z|\ge3R$. Then $|(1-\chi_R)g|\le 3C_g(|z|^2-b_R)$. For any $s$ the empirical integral of $|z|^2-b_R$ is bounded by
\[
    \mathcal E_y(T)+
    \left|\int b_R\,\rmd(\nu^{L,y}_{s,T}-\nu_s)\right| +\int (|z|^2-b_R)\,\rmd\nu_s.
\]
The last term tends to zero uniformly in $s\le S$ by the dilation formula for $\nu_s$. Choose $R$ at the prescribed tolerance, then use Theorem~\ref{main:profile} on $b_R$ and $\chi_R g$. The probability statements follow from the second-moment estimates, with a smaller exponent loss in dimension three. For the $L^1$ claim take expectations, use boundedness of the two truncated tests for fixed $R$, and finally let $R\to\infty$.
\end{proof}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}

\bibliographystyle{abbrv}
\bibliography{references}

\end{document}